\documentclass[11pt]{article}
\usepackage[margin=1.03in]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Strict Log-Convexity of Normalized Cumulants for Exponential Matchings: Selected Sizes, Long Rectangles, and the Square Assignment Cost},pdfauthor={Tohid Atashbar}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\title{Strict Log-Convexity of Normalized Cumulants for Exponential Matchings\thanks{Related papers by the author on random matching markets and random games: \emph{Pittel's second-moment conjecture for nearly balanced stable matching markets is false}; \emph{The Typical Random Game Has Fewer Nash \mbox{Equilibria} Than the Average}; and \emph{The Second-Moment Exponent of the Number of Nash Equilibria in Random Bimatrix Games Is Attained at a Symmetric Point}. They are not used here. All papers, with programs: \url{https://github.com/tatashbar/tatashbar/blob/main/REPOSITORIES.md}}\\[6pt] \large Selected Sizes, Long Rectangles, and the Square Assignment Cost}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 2.2, 15 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $C_{k,m,n}$ be the minimum weight of a $k$-edge matching in an $m$ by $n$ matrix of independent unit-rate exponential costs, and let $a_p=\kappa_p/p!$. W\"astlund observed that $a_p$ appeared log-concave. We prove the opposite strict inequality $a_p^2<a_{p-1}a_{p+1}$ at every order $p\ge2$ for every admissible rectangle when $k\le3$ and when $k=7$, $8$ or $9$, and for every $k\ge2$ when $\max(m,n)\ge10^{6}k^{5}$, also for the tilted laws at every tilt below the first pole; at a fixed order $p$ it suffices that $\max(m,n)\ge600p^3k^2$. With constants that are not given numerically, the same holds when $\max(m,n)\ge Ck^{5/2}$, when $\min(m,n)=k$ and $\max(m,n)\ge Ck^{9/4}$, when $\max(m,n)\ge C\beta^{-2}k^2$ with $\beta=1-k/\min(m,n)>0$, when $\min(m,n)\ge2k$ and $\max(m,n)\ge Ck\log(k+1)$, and when $(1+\eta)k\le\min(m,n)\le Mk$ with fixed $\eta>0$, $M>1+\eta$ and $\max(m,n)\ge C(\eta,M)k$. The proofs are analytic for $k\le2$ and for the long rectangles, where they use an exact recurrence for the moment generating function that is in earlier public notes, and computer-assisted, with exact and directed-rounding certificates, for $k=3,7,8,9$. In all these cases every cumulant is positive. This case of W\"astlund's Conjecture 10 is in part not new: earlier public notes state positivity when $\max(m,n)\ge1024k^4$, when $\min(m,n)=k$ and $\max(m,n)\ge1024k^3$, and for $k=3$ on every rectangle; they also state his Conjecture 11 when $\max(m,n)\ge10k^2$, when $\max(m,n)\ge Ck$, and on every rectangle for $4\le k\le14$. For $k=4,5,6$ and $k\ge10$ the rectangles below the bounds are not treated. For the $n\times n$ perfect matching cost $C_n$ we prove that $n^{p-1}\kappa_p(C_n)=K_p+O(n^{-1}(\log n)^{A_p})$ for every fixed $p$. For $p=3$ we prove that $K_3$ is the zeta-value constant that W\"astlund predicted, with an explicit rate; for $p=4$ we give a closed form in zeta values, $K_4=10.8278\ldots$, by a computer-assisted evaluation. The standardized cost has Edgeworth expansions of every fixed order, with constants that are not explicit; the first term gives its Kolmogorov and Wasserstein distances to the normal law as $0.1009\ldots/\sqrt n$ and $0.2448\ldots/\sqrt n$ up to smaller terms. The normal limit itself was known, from Mordant for uniform costs and from public notes for exponential costs. A computer-assisted enclosure of the limits gives $a_p^2<a_{p-1}a_{p+1}$ on the square for $p=2,\dots,5$ and all sufficiently large $n$, without an explicit cutoff. With Mordant's change of variables, the $k\times k$ cost is a positive mixture of Gamma distributions of shape $2k-1$ with rates at least $k$. The $2\times2$ case gives $a_2^2-a_1a_3=-97/3072$.
\end{abstract}

\section{Statement and related work}
Let $1\le k\le\min(m,n)$ be integers, and put
\[
 F_{k,m,n}(t)=\E\exp(tC_{k,m,n}),\qquad
 a_p=[t^p]\log F_{k,m,n}(t),\qquad D_p=a_p^2-a_{p-1}a_{p+1}.
\]
Each matching uses $k$ entries with no common row or column. The logarithm is the analytic branch at the origin with value zero. In \cite[\S4.2]{W26}, immediately after Conjecture 10, W\"astlund suggests that, for fixed $k,m,n$, the coefficient sequence $a_p$ is log-concave. No restriction to large dimensions or orders is stated. Its literal inequality is $D_p\ge0$ for integers $p\ge2$.

\begin{theorem}\label{thm:main}
For all integers $1\le k\le3$, $m,n\ge k$, and $p\ge2$,
\[
 a_p^2<a_{p-1}a_{p+1}.
\]
The proof is analytic for $k=1,2$ and computer-assisted for $k=3$.
\end{theorem}

\begin{theorem}\label{thm:seven}
For $k=7$, $k=8$ and $k=9$, and all integers $m,n\ge k$ and $p\ge2$,
\[
 a_p^2<a_{p-1}a_{p+1}.
\]
The proof is computer-assisted.
\end{theorem}

\begin{theorem}\label{thm:allk}
Let $k\ge2$ and $m,n\ge k$ be integers. For real $t_0$ with $0\le t_0<mn/k$ put
$a_p(t_0)=(\log F_{k,m,n})^{(p)}(t_0)/p!$, so that $a_p(0)=a_p$.
\begin{itemize}
\item[(i)] If $\max(m,n)\ge10^{6}k^{5}$, then $a_p(t_0)^2<a_{p-1}(t_0)\,a_{p+1}(t_0)$ for all
  integers $p\ge2$ and all $0\le t_0<mn/k$.
\item[(ii)] If $p\ge2$ is an integer and $\max(m,n)\ge600\,p^3k^2$, then
  $a_p(t_0)^2<a_{p-1}(t_0)\,a_{p+1}(t_0)$ for this $p$ and all $0\le t_0<mn/k$.
\end{itemize}
The proof is analytic and uses no computer certificate.
\end{theorem}

Theorem~\ref{thm:main} is proved in Sections 2 to 4, Theorem~\ref{thm:seven} in Sections~\ref{sec:seven}, \ref{sec:eight} and~\ref{sec:nine}, and Theorem~\ref{thm:allk} in Section~\ref{sec:allk}. Theorem~\ref{thm:allk} covers every matching size, every smaller side and every tilt, but only rectangles in which one side is very long compared with $k$; its bounds are explicit and polynomial in $k$, and their constants are not optimized. Section~\ref{key:sec} lowers the order of the bound to $k^3$, to $k^{5/2}$ when the shorter side equals $k$, and to $\beta^{-2}k^2$ when $\beta=(\min(m,n)-k)/\min(m,n)>0$ (Theorem~\ref{key:thm}); its constant $C$ is absolute but is not given numerically, so that this theorem settles no explicit rectangle.

Three further theorems improve these widths, at every order and every tilt below the first pole, with constants that are not given numerically. Theorem~\ref{rat:thm} (Section~\ref{rat:sec}) makes the width linear in $k$ when the shorter side stays proportional to $k$: if $(1+\eta)k\le\min(m,n)\le Mk$ with fixed $\eta>0$ and $M>1+\eta$, then $\max(m,n)\ge C(\eta,M)k$ suffices, with a constant depending on $\eta$ and $M$. Theorem~\ref{wid:main} (Section~\ref{wid:sec}) gives $\max(m,n)\ge Ck\log(k+1)$ when $\min(m,n)\ge2k$, with an absolute constant. Theorem~\ref{nar:thm} (Section~\ref{nar:sec}) improves cases (i) and (ii) of Theorem~\ref{key:thm}: $\max(m,n)\ge Ck^{5/2}$ suffices for every shape, and so does $\max(m,n)\ge C(1+\min(m,n)-k)^{1/2}k^{9/4}$, which is $Ck^{9/4}$ when $\min(m,n)=k$. As in Corollary~\ref{cor:positive}, all cumulants are positive in the ranges of Theorems~\ref{key:thm}, \ref{rat:thm}, \ref{wid:main} and~\ref{nar:thm}. For $k=4,5,6$ and $k\ge10$ the rectangles below the bounds are not treated. Sections~\ref{sec:allk}, \ref{key:sec}, \ref{rat:sec}, \ref{wid:sec} and~\ref{nar:sec} rest on an exact recurrence for $F_{k,m,n}$ derived from W\"astlund's recurrence; this recurrence is in the public notes \cite{TM26}, as are zero-free disks of radius $mn/k$ in a wider range than any obtained here along the way, down to $\max(m,n)\ge Ck$. Corollary~\ref{cor:positive} in Section~\ref{sec:allk} draws two consequences: all cumulants are positive when $k\le3$, when $k\in\{7,8,9\}$ and when $\max(m,n)\ge1000k^3$, and the moment generating function has no zero in the closed disk of radius $(1+1/(8k))\,mn/k$ when $\max(m,n)\ge1000k^2$. The proofs for $k=7$, $8$ and $9$ also give a zero-free closed disk of radius $mn/k$ (remarks at the ends of Sections~\ref{sec:seven}, \ref{sec:eight} and~\ref{sec:nine}), reported earlier by others. The main results concern an unnumbered observation and do not refute W\"astlund's numbered Conjectures 10 and 11; in the cases of Corollary~\ref{cor:positive} they agree with them.

Section~\ref{sec:cum3} treats a different question about the same cumulants. For the square case $k=m=n$ it proves the asymptotic value of the third cumulant, with a remainder (Theorem~\ref{thm:cum3}). The value itself was predicted in \cite[\S1.4]{W26}.

Section~\ref{sec:connected} studies all cumulants of the same square cost. Bounds on the logarithm of an auxiliary generating series in W\"astlund's recurrence give $|\kappa_p(C_n)|\le M_pn^{1-p}$ for every fixed order and the normal limit (Theorem~\ref{thm:cumbound}), the limit of $n^{p-1}\kappa_p(C_n)$ as an integral (Proposition~\ref{prop:limits}), and a bound that holds for all orders at once (Proposition~\ref{prop:fact}). Together with an independent Gamma component of the cost, these give the first Edgeworth term with error $O(1/n)$ (Theorem~\ref{thm:edge1}) and the leading terms of the Kolmogorov and Wasserstein distances to the normal law (Proposition~\ref{cor:dist}). The normal limit itself is known; see the beginning of Section~\ref{sec:connected}.

Section~\ref{sec:cum4} evaluates the fourth limit. The integral of Proposition~\ref{prop:limits} for $p=4$ is written with iterated integrals, the limit equation is solved exactly in these terms, and the result is reduced to ordinary zeta values: $K_4/24$ is a rational combination of $\zeta(2),\dots,\zeta(7)$ and of four products of two of them, and $K_4=10.8278876771944\ldots$ (Theorem~\ref{thm:cum4}). The evaluation of the iterated integrals, one step of the reduction and the enclosures are done by programs; the other steps are by hand, and a further program, which uses no iterated integrals, confirms the value to sixty digits. Section~\ref{sec:edgeall} shows that $n^{p-1}\kappa_p(C_n)=K_p+O(n^{-1}(1+\log n)^{A_p})$ for every fixed $p$ (Proposition~\ref{prop:rate}). With it, the distribution function and the density of the standardized cost have Edgeworth expansions of every fixed order $r$, with error $O(n^{-(r+1)/2})$ and constants that are not explicit (Theorem~\ref{thm:edgeworth}); at order two the expansion is written with $K_3$ and $K_4$ (Proposition~\ref{cor:second}).

Section~\ref{sec:squaresigns} returns to the signs of $D_p$ on the square. With $\beta_p=K_p/p!$, the scaled determinant $n^{2p-2}D_p$ tends to $\beta_p^2-\beta_{p-1}\beta_{p+1}$, and certified enclosures of $\beta_1,\dots,\beta_6$ give $a_p^2<a_{p-1}a_{p+1}$ for $p=2,\dots,5$ and all sufficiently large $n$ (Theorem~\ref{thm:squaresigns}). The proof is computer-assisted; the size beyond which the inequality holds is not explicit, and nothing is claimed for $p\ge6$. Section~\ref{sec:mixture} shows, with Mordant's change of variables to shortest-path potentials \cite{M26}, that the $k\times k$ cost is a positive mixture of Gamma distributions of shape $2k-1$ with rates at least $k$ (Proposition~\ref{prop:mixture}). The zero-free wedge for the moment generating function that it gives (Corollary~\ref{cor:wedge}) was stated earlier, for every rectangle, in the notes \cite{TM26}; the mixture gives neither log-convexity nor a case of W\"astlund's Conjecture~11.

\paragraph{Earlier work.}
Coppersmith and Sorkin \cite{CS99} studied exact finite expectations for rectangular partial assignments. Aldous \cite{A01} established the $\zeta(2)$ asymptotic assignment limit. Linusson and W\"astlund \cite{LW04} and Nair, Prabhakar and Sharma \cite{NPS05} independently proved finite expectation formulas in the exponential model. W\"astlund \cite{W05} expressed every moment as an expectation over an urn process and proved the asymptotic value of the variance in the square case. Mordant \cite{M26} proved the normal limit of the square assignment cost for uniform costs. Alm and Sorkin \cite{AS02} computed Laplace transforms for small matching sizes, including $k\le4$ with general admissible rectangular dimensions. The distributional transforms used here are not claimed as new. W\"astlund \cite{W26} provides a general triangular recurrence and rational representation for the moment generating function; his \S4.3 recalls the comparison functions $J_{k,m,n}$ suggested by Svante Janson, as reported by Alm and Sorkin; these agree with $F_{k,m,n}$ for $k\le2$ but not for $k=3$, where W\"astlund compares the zeros of $F_{3,m,n}$ with those of $J_{3,m,n}$.

\paragraph{Recent related work and scope.}
The numbered Conjecture 10 asserts strict positivity of all cumulants, while Conjecture 11 concerns a zero-free disk of radius $mn/k$. A public result note of September 2026 \cite{AHT26} treats the zero-free disk for $k=4$. Blue's December 2026 working paper \cite{Blue26} reports machine-checked results on zero-free disks of radius $mn/k$ for $k=4,5$, and of the smaller radius $mn/(5k^2)$ for every $k$, and investigates structural obstructions, including cumulant Hankel minors, renewal coefficients, and log-convexity properties of auxiliary recurrence sequences. These are different tests from consecutive determinants of the sequence $\kappa_p/p!$. The Left to Solve entry \cite{LTS26} also targets the zero-free disk, not the unnumbered log-concavity observation. Public research notes of December 2026 \cite{TM26} contain results close to ours. A note of 8 December observes that the log-concavity suggestion already fails on the $1\times1$ board, and shows that on each fixed rectangle with $k\le3$ the strict inequality $a_p^2<a_{p-1}a_{p+1}$ holds at all sufficiently large orders; Theorem~\ref{thm:main} gives it at every order $p\ge2$. On Conjecture~10 the notes state positivity of all cumulants when $\max(m,n)\ge1024k^4$, when $\min(m,n)=k$ and $\max(m,n)\ge1024k^3$, and for $k=3$ on every rectangle. On Conjecture~11 they state a zero-free open disk of radius $mn/k$ when $\max(m,n)\ge10k^2$, when $\max(m,n)\ge18000k^{3/2}$, and when $\max(m,n)\ge Ck$ with an absolute constant $C$; a zero-free disk of a fixed radius $r_*\,mn/k$, with an absolute $r_*>0$, about the origin, for every rectangle; a zero-free half-plane $\Re t<\max(m,n)$ when $\min(m,n)=k$ and $\max(m,n)\ge18k$; and the conjecture on every rectangle for $4\le k\le14$, in Lean for $k=4,5$ and by exact certificates for the other sizes. The computation \cite{MO26} treats $k=4,\dots,8$ on every rectangle. The notes also contain the exact recurrence of Section~\ref{sec:allk}, derived from W\"astlund's Theorem~8, the coefficient criterion for Conjecture~11 recalled at the end of Section~\ref{key:sec}, and the zero-free wedge of Corollary~\ref{cor:wedge}, for every rectangle. Their zero-free disk for $\max(m,n)\ge Ck$ is not used in Sections~\ref{rat:sec}, \ref{wid:sec} and~\ref{nar:sec}, which prove their own estimates of the correction factor. Corollary~\ref{cor:positive} overlaps with these notes: its positivity statement extends the stated range substantially only when $\min(m,n)>k$ (when $\min(m,n)=k$ it lowers $1024k^3$ to $1000k^3$), and its zero-free disk lies in their range apart from the larger closed radius. The notes do not state the inequality at every order for $k=2,3$, for $k=7,8,9$, or in the ranges of Theorems~\ref{thm:allk}, \ref{key:thm}, \ref{rat:thm}, \ref{wid:main} and~\ref{nar:thm}; they do not state strict log-convexity at every order for growing $k$. For growing boards the same notes contain cumulant bounds of every fixed order, the normal limit and a Kolmogorov bound of order $1/\sqrt k$ with an unspecified constant; Section~\ref{sec:connected} says how its results relate to these. No priority is claimed. In fact, even the exact $3\times3$ cumulant coefficients printed in \cite[\S2.4]{W26} give $D_2=-309313/20155392$, so the counterexample itself is already implicit in the source.

\section{Analytic proof for matching sizes one and two}
Write $M=mn$. For $k=1$, the minimum of $M$ independent unit exponentials has rate $M$. Thus $a_p=M^{-p}/p$, and
\[
 D_p=-\frac{M^{-2p}}{p^2(p^2-1)}<0.
\]
For $k=2$, let $E$ be the cheapest edge cost and condition on its location. After subtracting $E$ from every entry, the other residuals are independent unit exponentials and independent of $E\sim\mathrm{Exp}(M)$. Let $A,B,D$ be the minimum residuals respectively outside the winning row and column, in the winning row excluding the winning edge, and in the winning column excluding the winning edge. These independent exponential variables have rates
\[
 \alpha=(m-1)(n-1),\qquad \beta=n-1,\qquad \gamma=m-1.
\]
The residual minimum cost is $\min(A,B+D)$. The value $A$ is achieved using the winning edge, and the two row and column residual minima giving $B+D$ are disjoint. Conversely, any two-edge matching either uses an interior edge, costing at least $A$, or uses one edge from each of the winning row and column, costing at least $B+D$. Therefore $C_{2,m,n}=2E+\min(A,B+D)$ in this decomposition. The conditional law does not depend on which edge was cheapest.

The Laplace transform of the survival function of $B+D$ at $s>0$ is
\[
 \int_0^\infty e^{-su}\PP(B+D>u)\,du
 =\frac{1-\beta\gamma/((s+\beta)(s+\gamma))}{s}
 =\frac{s+\beta+\gamma}{(s+\beta)(s+\gamma)}.
\]
Multiplying the survival function by $e^{-\alpha u}$ for the minimum with $A$, and then using the independent factor for $2E$, gives
\begin{equation}\label{eq:F2}
 F_{2,m,n}(t)=
 \frac{1-t/M}{(1-2t/M)(1-t/[m(n-1)])(1-t/[n(m-1)])}.
\end{equation}
The formula includes the case $\beta=\gamma$ without a limiting argument. Put $b=m/(m-1)$ and $c=n/(n-1)$. Taking logarithms of \eqref{eq:F2},
\[
 M^p a_p=\frac{2^p+b^p+c^p-1}{p}
 =\int_1^2 u^{p-1}\,du+\int_0^b u^{p-1}\,du+\int_0^c u^{p-1}\,du.
\]
This is the moment of order $p-1$ of a fixed nonnegative measure, positive on an interval. Cauchy--Schwarz applied to $u^{(p-2)/2}$ and $u^{p/2}$ is strict because the coordinate $u$ is not almost everywhere constant under the measure. The factor $M^p$ cancels from the desired inequality.

In the $2\times2$ case the two perfect matching costs are independent $\Gamma(2,1)$ sums. The minimum consequently has survival $e^{-2u}(1+u)^2$, a second check on \eqref{eq:F2}. Its first three coefficients are $5/4$, $11/32$, and $23/192$, giving $D_2=-97/3072$.

\section{Size three: rational transform and high orders}
\subsection{Correct normalization}
Set $M=mn$, $R=M/3$ and $q_{ij,d}=(m-i)(n-j)-dt$. With the raw factors from \cite[Eq.~(36)]{W26}, put
\[
 Q=\prod_{\substack{i,j\ge0\\i+j<3}}q_{ij,3-i-j},\qquad
 S=q_{20,0}q_{11,0}q_{02,0},\qquad P_J=q_{00,2}q_{10,1}q_{01,1}.
\]
The normalized formulas are
\begin{equation}\label{eq:F3}
 F_{3,m,n}(t)=\frac{S(P_J-t^2)}{Q},\qquad J_{3,m,n}(t)=\frac{SP_J}{Q}.
\end{equation}
The expanded cubic terms in \cite[Eqs.~(37)--(38)]{W26} are printed with coefficient $+2$; the factored expression for $P_J$ gives $-2$. With the displayed factors for $Q$ the factor $S$ is necessary: $Q(0)=S P_J(0)$. The factor does not affect zeros or positive-order log coefficients. The corrected expression agrees with the source's exact $3\times3$ transform.

For a second check of the algebra, use \cite[Eq.~(41)]{W26}, with $L_{0,0}=1$ and out-of-domain cells zero. For $1\le i\le3$ and $0\le j<i$ set
\[
 L_{i,j}=\frac{(m-j)(n-3+i)}{(m-j)(n-3+i)-(i-j)t}
 \left(\frac{L_{i-1,j}}{m-j}
       +\frac{(i-j+1)t}{n-3+i}L_{i,j-1}+L_{i-1,j-1}\right).
\]
On the diagonal use the last two terms, with prefactor $1$; omitting the absent term avoids a spurious $0/0$ when $m=i$. Substitution gives $QL_{3,3}-S(P_J-t^2)=0$ in $\mathbb Q(m,n,t)$. The program \texttt{symbolic\_identity.py} verifies the identity exactly. All remaining divisions in the recurrence are valid at $t=0$ for $m,n\ge3$.

\subsection{Zero separation and sign bounds}
For $u\in(0,1/2)$, on $|t|=uM$ each of the three factors of $P_J$ is minimized in modulus at $t=uM$. Hence $|P_J(t)|>|t|^2$ holds whenever
\begin{equation}\label{eq:rouche}
 (1-2u)[m(1-u)-1][n(1-u)-1]>u^2.
\end{equation}
All zeros of $P_J$ lie outside that circle, so Rouch\'e's theorem puts all zeros of $P_J-t^2$ outside as well. At $u=3/8$, valid for every $m,n\ge3$, the left side is at least $49/256>36/256$. In the following use unreduced factors throughout: a canceled pole and zero contribute opposite terms and therefore cause no change to the power sums.

Let $c_i$ be the six positive reciprocal poles in the rescaled variable $z=t/R$, meaning we substitute $t=Rz$ in $F$. Let $d_i$ be the three reciprocal zeros of that rescaled MGF as read from the numerator. Logarithmic differentiation gives
\[
 b_j=jR^j a_j=B_j-Z_j,\qquad B_j=\sum_i c_i^j,\qquad Z_j=\sum_i d_i^j.
\]
Here $B_j$ is positive and log-convex, by Cauchy--Schwarz. The number $d$ of pole factors at $z=1$ is at least one, so $B_j\ge d$. If $|d_i|\le q<1$, then for $j=p-1,p,p+1$,
\[
 |Z_j|/B_j\le e=3q^{p-1}/d.
\]
If $4p^2e<1$, the desired sign follows:
\[
 p^2 b_{p-1}b_{p+1}-(p^2-1)b_p^2
 \ge B_p^2\bigl[p^2(1-e)^2-(p^2-1)(1+e)^2\bigr]>0.
\]
The last bracket is $1-(4p^2-2)e+e^2$. It is positive under the sufficient bound; in particular $1-e>0$ in the product comparison.

By transposition assume $m\le n$. For $n\ge26$ and $m\ge4$, choose $u=49/100$. The left side of \eqref{eq:rouche} is at least $0.255008>0.2401$, with both decimals exact. Thus $q=100/147$ and $d=1$ suffice at $p\ge24$. For $n\ge26$ and $m=3$, choose $u=12/25$. The lower bound is $0.280448>0.2304$, giving $q=25/36$; three pole factors are at $z=1$, so $d=3$ suffices at $p\ge22$. For $q=A/B$ these cutoffs follow by the integer tests
\[
 12 p^2 A^{p-1}<d B^{p-1},\qquad A(p+1)^2\le Bp^2
\]
at the first order of each tail. The second inequality persists because $(p+1)/p$ decreases, so the first inequality then persists.

For the small rectangle region it is convenient to use a single global tail $p\ge111$. At the radius $3M/8$ all reciprocal zeros have magnitude $<8/9$. From the list of pole factors, every reciprocal pole other than $1$ is at most $8/9$: the six reciprocals are
\[
 1,\quad \frac{2m}{3(m-1)},\quad\frac{2n}{3(n-1)},\quad
 \frac{m}{3(m-2)},\quad\frac{n}{3(n-2)},\quad\frac{mn}{3(m-1)(n-1)}.
\]
Terms equal to one are counted in $d$. It follows that
$|b_j-d|\le8(8/9)^j$. Comparing with the constant sequence $d$ exactly as above gives the sign once $32p^2(8/9)^{p-1}<1$. This holds at $p=111$ by integer arithmetic and persists by the same ratio test.

\section{Size three: exact completion of the remaining orders}
\subsection{Finite rectangle and Newton sums}
For $3\le m\le n\le25$, compute the power sums of the cubic reciprocal zeros without finding roots. Use scale $t=Mv$ and put $h=(m-1)(n-1)$. The normalized numerator in $v$ is
\[
 1-\frac{4M-3m-3n+2}{h}v
  +\frac{5M-2m-2n-1}{h}v^2-\frac{2M}{h}v^3.
\]
Let $L$ be the product of the denominators of the six reciprocal poles in variable $v$, using the explicit denominators $1,m-1,n-1,m-2,n-2,h$. Scale all reciprocal zeros and poles by $L$. The three elementary symmetric functions $\mathcal A,\mathcal B,\mathcal C$ of the scaled reciprocal zeros are the displayed positive-sign coefficient expressions multiplied respectively by $L,L^2,L^3$. All can be evaluated exactly as integers. Their power sums $T_j$ satisfy
\[
 T_0=3,\quad T_1=\mathcal A,\quad T_2=\mathcal A^2-2\mathcal B,
 \quad T_j=\mathcal A T_{j-1}-\mathcal B T_{j-2}+\mathcal C T_{j-3}\quad(j\ge3).
\]
Subtract $T_j$ from the six corresponding pole powers. Calling the result $U_j$, the exact comparison is
$p^2U_{p-1}U_{p+1}>(p^2-1)U_p^2$; geometric factors cancel. The program \texttt{finite\_orders.py} verifies it for all 276 rectangles and $2\le p\le110$ (30,084 comparisons), with neighboring terms tested positive. The same program checks the integer tests for the three tail thresholds of the previous section.

\subsection{Continuous covering certificate}
For the remaining rectangles put $x=1/n$, $y=1/m$. The admissible set $n\ge26$ lies in the union
\[
 [0,1/26]\times[0,1/4]\quad\cup\quad[0,1/26]\times\{1/3\}.
\]
It suffices to certify $2\le p\le23$ on this larger set. In variable $z=t/R$, define
\[
 A=\frac1{3(1-x)},\quad B=\frac1{3(1-y)},\quad H=\frac23,\qquad
 V(z)=\frac{xy\,z^2}{9(1-x)(1-y)(1-Az)(1-Bz)(1-Hz)}.
\]
Equation~\eqref{eq:F3} gives $F(Rz)=J(Rz)(1-V(z))$. If $v_j=[z^j]V$ and $u_j=[z^{j-1}]V'/(1-V)$, then $u_1=0$ and
\[
 u_j=j v_j+\sum_{i=2}^{j-1}v_i u_{j-i}.
\]
Truncate at degree $24$ using geometric-series recurrence, and compute
$b_j=\sum_i c_i^j-A^j-B^j-H^j-u_j$. All operations before the subtractions use nonnegative real inputs; the reciprocals have denominators bounded away from zero on the cover.

The two programs \texttt{interval\_cover.js} and \texttt{interval\_cover\_second.js} enclose every arithmetic operation using 70-bit directed dyadic integer rounding. For a closed box, let $L_j,U_j$ be the resulting lower and upper bounds on $b_j$ (here the symbols refer to interval endpoints). Accept the box only if for all $2\le p\le23$ both neighboring lower bounds are positive and
\[
  p^2 L_{p-1}L_{p+1}>(p^2-1)\max(|L_p|,|U_p|)^2.
\]
If a box fails, bisect a coordinate at its dyadic midpoint and check both closed children. Rational interval endpoints are initially rounded outward. The first program splits the widest side and accepted 2,823 leaves, at depth at most 15. The second, written separately, alternates axes in the full rectangle and splits only the first coordinate on the thin strip; it accepted 22,115 and 2 leaves respectively, at depths at most 18 and 1. The checks compare scaled integers, not floating-point samples. Every accepted leaf satisfies the inequality everywhere in the box and the inclusive subdivisions cover the parent. This closes the remaining cases and proves Theorem~\ref{thm:main}.

\section{Size seven}\label{sec:seven}
\subsection{Rational form and comparison numerator}
Throughout this section $k=7$, $R=mn/7$, $z=t/R$, $x=1/n$ and $y=1/m$, so that $0<x,y\le1/7$. The transform is symmetric in $m$ and $n$; assume $m\le n$. The recurrence \cite[Eq.~(41)]{W26} is used with the conventions of Section~3.1, with $n-7+i$ in place of $n-3+i$ and $1\le i\le7$. Its $28$ pole factors are, up to factors free of $z$,
\[
 \lambda_{ij}(z)=7(1-ix)(1-jy)-(7-i-j)z,\qquad i,j\ge0,\quad i+j<7 .
\]
Let $Q_7$ be their product. Clearing denominators in the recurrence gives
\begin{equation}\label{eq:F7}
 F_{7,m,n}(Rz)=c_7(x,y)\,\frac{P_7(x,y,z)}{Q_7(x,y,z)},
\end{equation}
where $P_7$ is a polynomial with integer coefficients, of degree $21$ in $z$, with $3{,}032$ monomials, and the factor $c_7$ is free of $z$ and fixed by $F(0)=1$. Since $E_7$ below has no terms of degree $0$ in $z$, $P_7(x,y,0)=J_7(x,y,0)$, which is symmetric in $x$ and $y$; as $F$ and $Q_7$ are symmetric in $m$ and $n$, the rational function $P_7(x,y,z)/P_7(x,y,0)$ is symmetric at all points $x=1/n$, $y=1/m$ with $m,n\ge7$, hence identically. Therefore the polynomial $P_7$ is symmetric in $x$ and $y$. The program computes $P_7$ exactly in two separately written ways, once in the variables $m,n,t$ and once in $x,y,z$, and checks that all $3{,}032$ coefficients agree. As in Section~3.2 we use unreduced factors: a canceled pole and zero contribute opposite terms to the power sums.

The numerator of Janson's comparison function $J_{7,m,n}$ \cite[\S4.3]{W26}, at the same scale, is
\[
 J_7=\prod_{\substack{i,j\ge0\\ i+j<6}}\ell_{ij},\qquad \ell_{ij}(z)=7(1-ix)(1-jy)-(6-i-j)z ,
\]
a product of $21$ factors. Put $E_7=P_7-J_7$; for size three the corresponding difference is $-t^2$. Exact expansion shows that $E_7$ has $2{,}140$ monomials, that each is divisible by $z^2$, and that for a fixed ordering $\ell_0,\dots,\ell_{20}$ of the factors
\begin{equation}\label{eq:nested}
 E_7=z^2\sum_{h=0}^{18}C_h(x,y)\prod_{i<h}\ell_i(z),
\end{equation}
with polynomials $C_h$ in $x,y$ with rational coefficients. The program finds the $C_h$ by successive division and then verifies \eqref{eq:nested} by clearing denominators and expanding both sides.

\subsection{Zero separation and tail thresholds}
Each $\ell_i$ has a positive constant term and a negative slope in $z$. Let $r>0$ be such that $\ell_i(r)>0$ for every $i$. Then $|\ell_i(z)|\ge\ell_i(r)$ on $|z|=r$, the polynomial $J_7$ has no zero in $|z|\le r$, and by \eqref{eq:nested}
\begin{equation}\label{eq:rouche7}
 \left|\frac{E_7(z)}{J_7(z)}\right|\le r^2\sum_{h=0}^{18}\frac{|C_h(x,y)|}{\prod_{i\ge h}\ell_i(r)}\qquad(|z|=r).
\end{equation}
If the right side is smaller than one, Rouch\'e's theorem shows that $P_7$ has no zero in $|z|\le r$. Every reciprocal zero of the numerator then has modulus at most $q=1/r$. The radii used below are larger than one.

The reciprocal poles in the variable $z$ are the $28$ positive numbers
\[
 c_{ij}=\frac{7-i-j}{7(1-ix)(1-jy)},\qquad i,j\ge0,\quad i+j<7 .
\]
Here $c_{00}=1$, and when $m=7$ the seven poles with $i=0$ are all equal to one. Let $d$ be the number of reciprocal poles equal to one. With $B_p$ the sum of the $p$th powers of the $c_{ij}$ and $Z_p$ the sum of the $p$th powers of the at most $21$ reciprocal zeros, $b_p=pR^pa_p=B_p-Z_p$ as in Section~3.2. The sequence $B_p$ is positive and log-convex, $B_p\ge d$, and $|Z_j|/B_j\le e=21q^{p-1}/d$ for $j=p-1,p,p+1$. The argument of Section~3.2 gives the desired sign at order $p$ once $4p^2e<1$. For $q=A/B$ this is the integer test
\[
 84\,p^2A^{p-1}<d\,B^{p-1},
\]
and it persists to all larger orders if $A(p+1)^2\le Bp^2$. The first order at which both tests hold is called the tail start and is denoted $N$; the orders $2\le p<N$ remain.

\subsection{Rectangles with \texorpdfstring{$n\le64$}{n at most 64}}
There are $1{,}711$ rectangles with $7\le m\le n\le64$. For each, the program \texttt{size7\_finite.js} computes the Taylor coefficients of $F$ to order $21$ from an integer-scaled form of the recurrence and multiplies by the pole factors; since the numerator is a constant multiple of $P_7$, of degree at most $21$ in $z$ by Section~5.1, this gives its integer coefficients. Let $d_0\le21$ be its degree. A zero-free disk is then certified without finding roots. Let $g$ be the numerator in a variable scaled so that the candidate radius becomes one, $g(w)=\sum_{j=0}^{d_0}g_jw^j$, and let $g^*(w)=w^{d_0}g(1/w)$. The symmetric integer matrix
\[
 H_{ij}=\sum_{s=0}^{\min(i,j)}\bigl(g_{i-s}g_{j-s}-g_{d_0-i+s}\,g_{d_0-j+s}\bigr),\qquad 0\le i,j<d_0,
\]
satisfies $(1-w\bar v)\sum_{i,j}H_{ij}w^i\bar v^j=g(w)\overline{g(v)}-g^*(w)\overline{g^*(v)}$. If $H$ is positive definite, $g$ has no zero in the closed unit disk: at a zero $w$ in the open disk the quadratic form $\sum_{i,j}H_{ij}w^i\bar w^j=-|g^*(w)|^2/(1-|w|^2)$ would be nonpositive; at a zero on the unit circle $g^*$ vanishes too, since the coefficients are real, and the quadratic form there, a positive number, would equal the limit of $(|g|^2-|g^*|^2)/(1-|w|^2)$ along the radius, which is zero. Positive definiteness is checked by fraction-free elimination in exact integer arithmetic, with all pivots positive. The candidate bounds for the reciprocal zeros are $q=a/512$ with $a\in\{432,448,464,480,496,504,508,510,511\}$, tried in this order; the first that passes is used. With this $q$, with the exact multiplicity $d$ and with $d_0$ in place of $21$, the program finds the tail start $N$ and verifies the orders $2\le p<N$ by exact integer Newton sums, as in Section~4.1. All $1{,}711$ rectangles pass. The largest tail start is $N=997$, at $m=n=7$ with $q=504/512$.

\subsection{Rectangles with \texorpdfstring{$n\ge64$}{n at least 64}}
The remaining rectangles have $x\le1/64$. They lie on the $57$ segments $y=1/m$, $7\le m\le63$, $x\in[0,1/64]$, or in the square $[0,1/64]^2$. The program \texttt{size7\_exterior.js} works on closed boxes in $(x,y)$ with $96$-bit dyadic interval arithmetic rounded outward. On a segment the coefficients $C_h$ are first specialized exactly at $y=1/m$, and $d=7$ is used for $m=7$ and $d=1$ otherwise. On each box the program tries the radii $r\in\{5/4,\,6/5,\,7/6,\,8/7,\,9/8,\,10/9,\,20/19\}$ in this order and takes the first for which every $\ell_i(r)$ has a positive lower bound and the upper bound of the right side of \eqref{eq:rouche7} is smaller than one. It then computes the tail start $N$ for $q=1/r$.

For the orders $2\le p<N$ write $V=E_7/J_7$, so that $P_7=J_7(1+V)$, and let $w_j=[z^j]\,V'/(1+V)$. Logarithmic differentiation of \eqref{eq:F7} gives
\[
 b_p=\sum_{i,j}c_{ij}^{\,p}-\sum_{i}\mu_i^{\,p}+w_{p-1},
\]
where the $\mu_i$ are the $21$ reciprocal zeros of $J_7$. The Taylor coefficients of $V$ are obtained from \eqref{eq:nested} by one geometric-series recurrence for each factor $1/\ell_i$, and $w_j=(j+1)\nu_{j+1}-\sum_{i=2}^{j}\nu_iw_{j-i}$ with $\nu_j=[z^j]V$. With $u=b_p-b_{p-1}$, $v=b_{p+1}-b_p$ and $\Delta=b_{p-1}-2b_p+b_{p+1}$,
\[
 p^2b_{p-1}b_{p+1}-(p^2-1)b_p^2=b_p^2+p^2\,(b_p\Delta-uv).
\]
The differences are formed term by term: a term $\pm\lambda^{p}$ of $b_p$, from a reciprocal pole or a reciprocal zero $\lambda$ of $J_7$, contributes $\pm\lambda^{p-1}(\lambda-1)$, $\pm\lambda^{p}(\lambda-1)$ and $\pm\lambda^{p-1}(\lambda-1)^2$ to $u$, $v$ and $\Delta$; the $w$ terms are differenced directly. A box is accepted if a radius is found, $N<350$, and for every $2\le p<N$ the lower bounds of $b_p$ and of the right side above are positive. A box that fails is bisected at the dyadic midpoint of its longer side, and both closed halves are treated in the same way. The program accepts $1{,}762$ boxes, at depth at most $14$, with largest tail start $104$. Every accepted box satisfies the inequality at each of its points for all $p\ge2$, and the accepted boxes cover the segments and the square. Rectangles with $n=64$ are covered by both parts. This proves Theorem~\ref{thm:seven} for $k=7$. (Inside the programs the two coordinates are labeled in the opposite order; since $P_7$ and $J_7$ are symmetric in $x$ and $y$, this is immaterial.)

\paragraph{A zero-free disk.} Both parts certify, for every $m,n\ge7$, a radius $r>1$ such that the numerator $P_7$ has no zero in $|z|\le r$. By \eqref{eq:F7}, $F_{7,m,n}$ therefore, as a rational function, has no zero in the closed disk $|t|\le mn/7$. This is the case $k=7$ of \cite[Conjecture~11]{W26}, with the same computer assistance as Theorem~\ref{thm:seven}. The disk itself is not new. The notes \cite{TM26} of 4 December 2026 report exact certificates that for $k=7,8,9,10$ and all real $m,n\ge k$ the numerator has no zero in a closed disk of radius slightly larger than $mn/k$, apart from one real boundary zero on the square $m=n=k$; they state the conjecture on every rectangle for $4\le k\le14$. The computation \cite{MO26} of 7 December 2026 treats $k=4,\dots,8$ on all integer rectangles. Zero-free disks are also reported for $k=4$ in \cite{AHT26} and for $k=4,5$ in \cite{Blue26}.

\section{Size eight}\label{sec:eight}
The proof of Theorem~\ref{thm:seven} for $k=8$ follows Section~\ref{sec:seven} step by step, with separate programs; we list what changes. Now $R=mn/8$ and $z=t/R$, again with $x=1/n$, $y=1/m$ and $m\le n$, so that $0<x,y\le1/8$.

\paragraph{Rational form.} There are $36$ pole factors $\lambda_{ij}(z)=8(1-ix)(1-jy)-(8-i-j)z$, $i,j\ge0$, $i+j<8$, with product $Q_8$, and $F_{8,m,n}(Rz)=c_8\,P_8/Q_8$ with $c_8$ free of $z$. The numerator $P_8$ has integer coefficients, degree $28$ in $z$, degree $21$ in each of $x$ and $y$, and $7{,}183$ monomials; it is symmetric in $x$ and $y$. It is again computed exactly in two separately written ways, which agree on all coefficients. The comparison numerator is
\[
 J_8=\prod_{\substack{i,j\ge0\\ i+j<7}}\ell_{ij},\qquad \ell_{ij}(z)=8(1-ix)(1-jy)-(7-i-j)z ,
\]
a product of $28$ factors. The difference $E_8=P_8-J_8$ has $5{,}516$ monomials, each divisible by $z^2$, and for a fixed ordering of the factors
\begin{equation}\label{eq:nested8}
 E_8=z^2\sum_{h=0}^{25}C_h(x,y)\prod_{i<h}\ell_i(z),
\end{equation}
verified as before by clearing denominators and expanding.

\paragraph{Zero separation and tail.} The bound \eqref{eq:rouche7} holds for $E_8/J_8$ with the sum over $0\le h\le25$, by \eqref{eq:nested8}, and Rouch\'e's theorem is applied in the same way. The reciprocal poles are the $36$ positive numbers $(8-i-j)/[8(1-ix)(1-jy)]$; the one with $i=j=0$ equals one, and when $m=8$ the eight with $i=0$ equal one. The numerator $P_8$ has at most $28$ reciprocal zeros, and $J_8$ has $28$, so $e=28q^{p-1}/d$, and the integer test for the tail start is $112\,p^2A^{p-1}<d\,B^{p-1}$ together with $A(p+1)^2\le Bp^2$.

\paragraph{Rectangles with $n\le64$.} There are $1{,}653$ rectangles with $8\le m\le n\le64$. The program \texttt{size8\_finite.js} treats each as in Section~5.3, with $28$ in place of $21$ (Taylor coefficients to order $28$, $d_0\le28$), with the candidate bounds $q=a/512$, $a\in\{464,480,496,504,508,510,511\}$. All $1{,}653$ rectangles pass. The largest tail start is $N=2{,}223$, at $m=n=8$ with $q=508/512$.

\paragraph{Rectangles with $n\ge64$.} These lie on the $248$ segments $y=1/m$, $8\le m\le255$, $x\in[0,\min(1/64,1/m)]$, or in the square $[0,1/256]^2$: if $m\le255$ then $x=1/n\le\min(1/64,1/m)$ because $n\ge m$ and $n\ge64$, and if $m\ge256$ then both coordinates are at most $1/256$. The program \texttt{size8\_exterior.js} uses $320$-bit dyadic interval arithmetic rounded outward, the same list of radii, $d=8$ for $m=8$ and $d=1$ otherwise, and the same acceptance rule as in Section~5.4. It accepts $4{,}933$ boxes, at depth at most $10$, with largest tail start $140$. As for size seven, the programs label the two coordinates in the opposite order, which is immaterial by symmetry. This proves Theorem~\ref{thm:seven} for $k=8$.

\paragraph{A zero-free disk.} As at the end of Section~\ref{sec:seven}, both parts certify for every $m,n\ge8$ a radius $r>1$ with no zero of $P_8$ in $|z|\le r$. Hence $F_{8,m,n}$ has no zero in the closed disk $|t|\le mn/8$, the case $k=8$ of \cite[Conjecture~11]{W26}, with the same computer assistance. As for $k=7$, this disk was reported earlier in \cite{TM26,MO26}.

\section{Size nine}\label{sec:nine}
For $k=9$ the scheme of Sections~\ref{sec:seven} and~\ref{sec:eight} is kept for the rectangles with $n\le64$ and for the low orders when $n\ge64$. The high orders for $n\ge64$ need a new argument, because some zeros of the numerator are now too close to the smallest pole for the comparison used before. The first three subsections give that argument; the last two contain the parts that follow the earlier scheme. All programs of this section are separate from those of the smaller sizes.

\subsection{Rational form and where the zeros lie}
Throughout this section $k=9$, $R=mn/9$, $z=t/R$, $x=1/n$ and $y=1/m$ with $m\le n$, so that $0<x\le y\le1/9$. There are $45$ pole factors $\lambda_{ij}(z)=9(1-ix)(1-jy)-(9-i-j)z$, $i,j\ge0$, $i+j<9$, with product $Q_9$, and
\begin{equation}\label{eq:F9}
 F_{9,m,n}(Rz)=c_9(x,y)\,\frac{P_9(x,y,z)}{Q_9(x,y,z)},
\end{equation}
with $c_9$ free of $z$. The numerator $P_9$ has integer coefficients, degree $36$ in $z$, degree $28$ in each of $x$ and $y$, and $15{,}283$ monomials; it is symmetric in $x$ and $y$. The program \texttt{size9\_model.js} computes $P_9$ exactly from \cite[Eq.~(41)]{W26}, clearing the named denominators and dividing exactly by the factors free of $z$, computes separately the numerator of the case $m=9$ as a polynomial in $x$ and $z$ ($667$ monomials), and checks that it equals $P_9(x,1/9,z)$. As before we use unreduced factors.

The reciprocal poles are the $45$ numbers
\[
 c_{ij}=\frac{9-i-j}{9(1-ix)(1-jy)},\qquad i,j\ge0,\quad i+j<9 .
\]
Each $c_{ij}$ is positive and nondecreasing in $x$ and in $y$ on $[0,1/9)^2$. At the corner $(x,y)=(1/64,1/9)$ all $c_{ij}$ are at most one and exactly the nine with $i=0$ equal one; at the corners $(1/64,1/10)$ and $(1/10,1/64)$ all are at most one and only $c_{00}$ equals one (exact check in \texttt{size9\_checks.js}). Since $c_{0j}=1$ identically on $y=1/9$ and $c_{00}=1$ identically, monotonicity gives: on the set $x\le1/64$, $y=1/9$ exactly nine reciprocal poles equal one, and on $[0,1/64]\times[0,1/10]$ exactly one does; all others are smaller than one. Let $\mu_1,\dots,\mu_{36}$ be the reciprocal zeros of $P_9(x,y,\cdot)$, with multiplicity (fewer if the degree drops). As in Section~3.2,
\begin{equation}\label{eq:b9}
 b_p=pR^pa_p=\sum_{i,j}c_{ij}^{\,p}-\sum_{l}\mu_l^{\,p}.
\end{equation}

\paragraph{What is new.} For $k=7$ and $k=8$ all zeros of the numerator lie outside one circle $|z|=r$ with $r>1$, and the high orders follow by comparing the zero power sums with the pole power sums. For $k=9$ and $n\ge64$ some zeros have modulus between $283/256$ and $314/256$; for instance at $(m,n)=(9,64)$ a numerical root computation (not used in the proof) gives four real smallest zeros, with moduli $283.50/256$, $288.00/256$, $294.004/256$ and $302.44/256$. With the single radius $283/256$ the integer test of Section~5.2, $144\,p^2(256/283)^{p-1}<d$, first holds (together with $256(p+1)^2\le283p^2$) at $p=125$ for $d=9$ and at $p=151$ for $d=1$, beyond the orders $p\le53$ and $p\le115$ covered by the interval programs below. We locate the zeros near the circle individually and absorb the real ones into the unit poles.

\begin{lemma}\label{lem:axis9}
As polynomials in $y$ and $z$,
\[
 P_9(0,y,z)=\prod_{\substack{i,j\ge0\\ i+j\le7}}\bigl(9(1-jy)-(8-i-j)z\bigr),
\]
so that $P_9(0,1/9,z)=\prod_{i+j\le7}\bigl((9-j)-(8-i-j)z\bigr)$. Moreover
\[
 P_9(x,y,0)=K\prod_{i=1}^{7}(1-ix)^{8-i}(1-iy)^{8-i}
\]
with $K=22528399544939174411840147874772641$.
\end{lemma}
\begin{proof}
Computer-assisted: the program \texttt{size9\_checks.js} expands the products with exact integers and compares them with all coefficients of $P_9$ of $x$-degree zero, respectively of $z$-degree zero; the constant in the first identity is exactly one. It checks the two identities also for the separately computed numerator of the case $m=9$, which equals $P_9(x,1/9,z)$; its constant term is $K\prod_{i=1}^7(1-i/9)^{8-i}\prod_{i=1}^7(1-ix)^{8-i}$, with $K\prod_{i=1}^7(1-i/9)^{8-i}=59463021447701323327733760000$.
\end{proof}

In particular $P_9(x,y,0)>0$ for $0\le x,y<1/7$, and at $x=0$ the zeros of $P_9$ are the $36$ numbers $9(1-jy)/(8-i-j)$, $i+j\le7$.

\subsection{Zero counts on circles}
The edge is the segment $\mathcal E=\{(x,1/9):0\le x\le1/64\}$ ($m=9$, $n\ge64$), the bulk is the square $\mathcal B=[0,1/64]\times[0,1/10]$ (by symmetry, $n\ge64$ and $m\ge10$). Both are closed and connected and contain points with $x=0$.

\begin{lemma}\label{lem:circles9}
For $r\in\{283,294,302,314\}/256$ on $\mathcal E$ and for $r\in\{283,291\}/256$ on $\mathcal B$, $P_9(x,y,z)\neq0$ whenever $|z|=r$ and $(x,y)$ lies in the closed set.
\end{lemma}
\begin{proof}
Computer-assisted, by the program \texttt{size9\_tails.js}. Since $P_9$ has real coefficients it suffices to treat the closed arcs $\arg z\in[0,\pi/2]$ and $\arg z\in[\pi,3\pi/2]$. Write $z=\sigma r(1+iu)/(1-iu)$ with $\sigma=\pm1$ and $u\in[0,1]$, and $x=X/64$, $y=Y/10$ with $X,Y\in[0,1]$ (on the edge $y=1/9$ is fixed). Multiplying by $(1-iu)^{36}$ and by powers of $256$, $64$ and $10$ gives $A+iB$, where $A$ and $B$ are polynomials in $(X,Y,u)$ with integer coefficients; $A$ collects the even and $B$ the odd powers of $u$. The program forms the tensor Bernstein coefficients of $A$ and $B$ on $[0,1]^3$ (on $[0,1]^2$ for the edge) exactly. A box is accepted when all Bernstein coefficients of $A$, or all of $B$, have one strict sign; then $A$, respectively $B$, does not vanish on the box. Otherwise the box is halved by exact de Casteljau subdivision at the midpoint, cyclically in $u,u,Y,u,X$ in the bulk and $u,X,u$ on the edge. Every run ends with all boxes accepted ($230+14$, $184+15$, $168+14$, $158+12$ boxes for the four edge radii and the two signs $\sigma$, and $1{,}495+85$, $1{,}704+87$ for the two bulk radii). Since $1-iu\ne0$, the claim follows.
\end{proof}

\begin{lemma}\label{lem:counts9}
Let $N_r(x,y)$ be the number of zeros of $P_9(x,y,\cdot)$ in $|z|<r$. Then on $\mathcal E$, $N_r=0,2,3,4$ for $r=283/256,294/256,302/256,314/256$, and on $\mathcal B$, $N_r=0,1$ for $r=283/256,291/256$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:circles9}, $N_r=\frac1{2\pi i}\oint_{|z|=r}P_9'/P_9\,dz$ is a continuous integer-valued function on the connected set, hence constant, and it may be evaluated at a point with $x=0$. There Lemma~\ref{lem:axis9} gives the zeros $9(1-jy)/(8-i-j)$. On the edge they are $(9-j)/(8-i-j)$; the smallest are $9/8,8/7,7/6,6/5$, that is $288$, $292.57$, $298.67$ and $307.2$ over $256$, followed by $5/4=320/256$. In the bulk the smallest is $9/8$ for every $y$, and all others are at least $9(1-y)/7\ge296.2/256$ for $y\le1/10$.
\end{proof}

\begin{lemma}\label{lem:bulkzero9}
On $\mathcal B$ the polynomial $P_9$ has exactly one zero $\zeta$ in $|z|<291/256$; it is real and $283/256<\zeta<291/256$. All other zeros satisfy $|z|>291/256$.
\end{lemma}
\begin{proof}
The zero set is invariant under conjugation and $N_{291/256}=1$, so $\zeta$ is real. It is simple, hence continuous in $(x,y)$, being equal to $\frac1{2\pi i}\oint zP_9'/P_9\,dz$ over $|z|=291/256$. By Lemmas~\ref{lem:circles9} and~\ref{lem:counts9} it never lies in $|z|\le283/256$, so it cannot change sign; at $x=y=0$ it equals $9/8$. The last statement is Lemma~\ref{lem:circles9}.
\end{proof}

\begin{lemma}\label{lem:edgezeros9}
For every point of $\mathcal E$, with $X=64x\in[0,1]$, put
\[
 \gamma_1=\tfrac{11340-180X}{10000},\qquad \gamma_2=\tfrac{11550-180X}{10000},\qquad \gamma_3=\tfrac{11800-175X}{10000}.
\]
Then $P_9$ has exactly four zeros in $|z|<314/256$. They are real, simple and positive, and
\[
 \tfrac{283}{256}<z_1<\gamma_1<z_2<\gamma_2<z_3<\gamma_3<z_4<\tfrac{314}{256},\qquad z_3>\tfrac{294}{256},\qquad z_4>\tfrac{302}{256}.
\]
\end{lemma}
\begin{proof}
On each segment $X\mapsto(X/64,\gamma_s(X))$, $P_9$ is a polynomial in $X$ with integer coefficients after scaling. The program \texttt{size9\_tails.js} certifies by exact univariate Bernstein signs, with midpoint subdivision, that $P_9(x,\gamma_1)<0$, $P_9(x,\gamma_2)>0$ and $P_9(x,\gamma_3)<0$ for all $X\in[0,1]$ (computer-assisted). Next, $P_9(x,\cdot)>0$ on $[0,283/256]$ and $P_9(x,314/256)>0$ for all $x\in[0,1/64]$. Indeed, by Lemmas~\ref{lem:circles9} and~\ref{lem:counts9} these values never vanish (the points lie in the zero-free disk $|z|\le283/256$ or on the certified circle), so their signs do not depend on $x$; at $x=0$, Lemma~\ref{lem:axis9} gives a product of $36$ linear factors with positive constant, of which none is negative at $z\in[0,283/256]$ and exactly four are negative at $z=314/256$. The program \texttt{size9\_checks.js} confirms these three signs at $x=0$ exactly. Since $283/256<\gamma_1<\gamma_2<\gamma_3<314/256$, the signs $+,-,+,-,+$ of $P_9$ at $283/256,\gamma_1,\gamma_2,\gamma_3,314/256$ give a zero in each of the four intervals between them. By Lemma~\ref{lem:counts9} there are no others in $|z|<314/256$, so each is simple. As $N_{294/256}=2$ and $N_{302/256}=3$ and no zero lies on these circles, $z_3>294/256$ and $z_4>302/256$.
\end{proof}

Consequently, on the edge the four largest reciprocal zeros are positive and satisfy $\mu_1\le256/283$, $\mu_2\le10000/11160$ (as $\gamma_1\ge1.116$), $\mu_3\le256/294$ and $\mu_4\le256/302$, and the remaining (at most $32$) satisfy $|\mu_l|<256/314$. In the bulk one reciprocal zero is positive and at most $256/283$, and the remaining (at most $35$) satisfy $|\mu_l|<256/291$.

\subsection{High orders}
Put $G_p(b)=p^2b_{p-1}b_{p+1}-(p^2-1)b_p^2$. Since $a_j=b_j/(jR^j)$, multiplying $a_p^2<a_{p-1}a_{p+1}$ by $p^2(p^2-1)R^{2p}>0$ shows that it is equivalent to $G_p(b)>0$, whatever the signs of the $b_j$.

\begin{lemma}\label{lem:absorb9}
Let $d$ reciprocal poles equal one, and let $0<\mu_l\le q_l\le1$ for $l=1,\dots,a$ with $a\le d$. Put $\beta_j=\sum_{i,j'}c_{ij'}^{\,j}-\sum_{l\le a}\mu_l^{\,j}$. Then $0\le\beta_j\le\sum c_{ij'}^{\,j}$, and for $p\ge2$
\[
 G_p(\beta)\ \ge\ L(p):=d^2-\sum_{l=1}^{a}\Bigl[2d\,q_l^{\,p}+d\,p^2q_l^{\,p-1}(1-q_l)^2\Bigr].
\]
\end{lemma}
\begin{proof}
Since $1-\mu^j=j\int_\mu^1s^{j-1}ds$ and $c^j=j\int_0^cs^{j-1}ds$, we have $\beta_j=j\,m_{j-1}$ with $m_h=\int s^h\,d\nu$ and $d\nu=h(s)\,ds$,
\[
 h=d\,\mathbf 1_{[0,1]}-\sum_{l\le a}\mathbf 1_{[0,\mu_l]}+\sum_{c_{ij'}\ne1}\mathbf 1_{[0,c_{ij'}]}\ \ge\ g:=d\,\mathbf 1_{[0,1]}-\sum_{l\le a}\mathbf 1_{[0,q_l]}\ \ge0 .
\]
This gives $0\le\beta_j\le\sum c^j$. Moreover
\begin{align*}
 G_p(\beta)&=p^2(p^2-1)\bigl(m_{p-2}m_p-m_{p-1}^2\bigr)\\
 &=\frac{p^2(p^2-1)}2\iint(st)^{p-2}(s-t)^2\,d\nu(s)\,d\nu(t).
\end{align*}
The kernel is nonnegative and $\nu\ge g\,ds\ge0$, so the double integral is at least the one for $g$. For $g$ the same identity, read backwards, gives $G_p(D)$ with $D_j=d-\sigma_j$, $\sigma_j=\sum_lq_l^{\,j}$. Now $D_p^2\ge d^2-2d\sigma_p$, and $D_{p-1}D_{p+1}-D_p^2=-d(\sigma_{p-1}-2\sigma_p+\sigma_{p+1})+(\sigma_{p-1}\sigma_{p+1}-\sigma_p^2)\ge-d\sum_lq_l^{\,p-1}(1-q_l)^2$ by Cauchy--Schwarz. Hence $G_p(D)=D_p^2+p^2(D_{p-1}D_{p+1}-D_p^2)\ge L(p)$.
\end{proof}

\begin{lemma}\label{lem:perturb9}
In the setting of Lemma~\ref{lem:absorb9}, let $b_j=\beta_j-T_j$, where $T_j$ is the sum of the $j$th powers of the remaining reciprocal zeros. If all $c_{ij}\le1$, $U\ge\sum c_{ij}^{\,p-1}$ and $e\ge\sum|\mu|^{p-1}$ over the remaining zeros, all of modulus less than one, then $G_p(b)\ge G_p(\beta)-4p^2Ue-2p^2e^2$.
\end{lemma}
\begin{proof}
The absorbed zeros are real, so the remaining ones form a conjugation-invariant set and $T_j$ is real. Since $c\le1$ and $|\mu|<1$, $0\le\beta_j\le U$ and $|T_j|\le e$ for $j=p-1,p,p+1$. Expanding,
$G_p(b)-G_p(\beta)=-p^2(\beta_{p-1}T_{p+1}+\beta_{p+1}T_{p-1})+2(p^2-1)\beta_pT_p+p^2T_{p-1}T_{p+1}-(p^2-1)T_p^2$, whose modulus is at most $2p^2Ue+2(p^2-1)Ue+p^2e^2+(p^2-1)e^2\le4p^2Ue+2p^2e^2$.
\end{proof}

\begin{proposition}\label{prop:tails9}
For every $(x,y)\in\mathcal E$ and every $p\ge54$, and for every $(x,y)\in\mathcal B$ and every $p\ge116$, $G_p(b)>0$.
\end{proposition}
\begin{proof}
On the edge take $d=9$, the four zeros of Lemma~\ref{lem:edgezeros9} with the bounds $q_1=256/283$, $q_2=10000/11160$, $q_3=256/294$, $q_4=256/302$, and $e(p)=32\,(256/314)^{p-1}$. In the bulk take $d=1$, the zero of Lemma~\ref{lem:bulkzero9} with $q=256/283$, and $e(p)=35\,(256/291)^{p-1}$. In both cases $a\le d$. Since each $c_{ij}$ is nondecreasing in $x$ and $y$, $U(p)=\sum_{i,j}c_{ij}^{\,p-1}$ evaluated at $(x,y)=(1/64,1/9)$, respectively $(1/64,1/10)$, bounds the pole sum on the whole set (by symmetry the transposed corner gives the same value). By Lemmas~\ref{lem:absorb9} and~\ref{lem:perturb9}, $G_p(b)\ge L(p)-\mathrm{Err}(p)$ with $\mathrm{Err}(p)=4p^2U(p)e(p)+2p^2e(p)^2$, uniformly on the set. The program \texttt{size9\_tails.js} compares $L$ and $\mathrm{Err}$ in exact rational arithmetic: $L(54)=78.458\ldots>\mathrm{Err}(54)=66.996\ldots$ on the edge and $L(116)=0.998779\ldots>\mathrm{Err}(116)=0.961727\ldots$ in the bulk. At $p=53$, respectively $p=115$, the comparison fails, so these tail starts are the first possible ones for this bound. Moreover $q(p+1)^2\le p^2$ holds at these orders for every $q$ among the absorbed bounds and the shell bounds $256/314$, $256/291$, and then for all larger $p$, because $(p/(p+1))^2$ increases. Under this condition $q^p$ and $p^2q^{p-1}$ are nonincreasing in $p$, so $L$ is nondecreasing, and $p^2e(p)$ and $e(p)$ are nonincreasing. Since all $c_{ij}\le1$, $U$ is nonincreasing. Hence $\mathrm{Err}=4U\,(p^2e)+2(p^2e)\,e$ is nonincreasing, and $L(p)>\mathrm{Err}(p)$ for all larger $p$.
\end{proof}

The orders $2\le p\le53$ on the edge and $2\le p\le115$ in the bulk, and the rectangles with $9\le m\le n\le64$, are the subject of the next two subsections.

\subsection{Rectangles with \texorpdfstring{$n\le64$}{n at most 64}}\label{sec:nine-finite}
There are $1{,}596$ rectangles with $9\le m\le n\le64$. For each, the program \texttt{size9\_finite.js} computes the Taylor coefficients of $F$ to order $36$ from an integer-scaled form of the recurrence and multiplies them by the $45$ pole factors. Since the numerator is a constant multiple of $P_9$, which has degree $36$ in $z$, this gives its integer coefficients. Let $d_0\le36$ be its degree. Its constant coefficient is positive, because $F(0)=1$ and all scale factors are positive.

A zero-free disk is certified by the Schur--Cohn test. Let $g(w)=\sum_{j=0}^{d_0}g_jw^j$ be the numerator in a variable scaled so that the candidate radius becomes one, and let $g^*(w)=w^{d_0}g(1/w)$. If $|g_0|>|g_{d_0}|$, put $Tg=g_0\,g-g_{d_0}\,g^*$. Its coefficient of $w^{d_0}$ vanishes, so $Tg$ has degree less than $d_0$. Apply the same step to $Tg$, and so on down to a constant. The test passes if $|g_0|>|g_{d_0}|$ holds at every step.

If it passes, $g$ has no zero in the closed unit disk. By induction $Tg$ has none. A zero $w_0$ of $g$ with $|w_0|=1$ would also be a zero of $g^*$, since the coefficients are real, and hence a zero of $Tg$; so $g$ has no zero on the circle. On the circle $|g_{d_0}g^*|=|g_{d_0}|\,|g|<|g_0|\,|g|$. By Rouch\'e's theorem $g$ and $Tg$ therefore have the same number of zeros in the open disk, namely none.

The program runs this recursion on the coefficients normalized by $g_0$. It uses $384$-bit dyadic intervals rounded outward, and returns success only if every step certifies $|g_{d_0}|<1$. Whenever a step is undecided, it repeats the test in exact integer arithmetic, fraction-free: each new row is divided by an earlier leading coefficient, and the program checks that every such division is exact. Neither the sign nor the size of the divisor affects the zeros or the test.

The candidate bounds for the reciprocal zeros are $q=a/512$, where $a$ is one of $464$, $480$, $496$, $504$, $508$, $510$, $511$, tried in this order; the first that passes is used. With this $q$, with the exact number $d$ of reciprocal poles equal to one, and with $d_0$ in place of the number of zeros, the program finds the tail start. This is the first $N$ with
\[
 4\,d_0\,N^2A^{N-1}<d\,B^{N-1}\qquad\text{and}\qquad A(N+1)^2\le BN^2,
\]
where $q=A/B$. These tests give the sign for all $p\ge N$ by the argument of Section~5.2. The program then verifies $p^2b_{p-1}b_{p+1}>(p^2-1)b_p^2$ for $2\le p<N$ by exact integer Newton sums, as in Section~4.1.

All $1{,}596$ rectangles pass. The largest tail start is $N=2{,}241$, at $m=n=9$, with $q=508/512$ and $d_0=36$; there $d=17$. The program \texttt{size9\_finite\_rows.js} runs the same certificate split over six processes by the residue of $m$ modulo $6$. The six runs together treat every $m$ from $9$ to $64$ exactly once, with $1{,}596$ rectangles in total and no exception.

\paragraph{The bound on the zeros.} In every rectangle with $9\le m\le n\le64$, every reciprocal zero of the numerator has modulus strictly less than $508/512$. Equivalently, $P_9$ has no zero in the closed disk $|z|\le512/508$.

Indeed, the certified bound is $a/512$ with $a$ the accepted candidate. Suppose $a\in\{510,511\}$ were accepted in some rectangle. Since $d_0\ge1$ and $d\le45$, the tail test would first hold at some $N\ge3{,}562$, which exceeds the largest tail start $2{,}241$ found in the run.

\subsection{Low orders for \texorpdfstring{$n\ge64$}{n at least 64}}
Janson's numerator at this scale is
\[
 J_9=\prod_{\substack{i,j\ge0\\ i+j<8}}\ell_{ij},\qquad \ell_{ij}(z)=9(1-ix)(1-jy)-(8-i-j)z ,
\]
a product of $36$ factors. Its reciprocal zeros are $\mu_{ij}=(8-i-j)/[9(1-ix)(1-jy)]$ (not to be confused with the reciprocal zeros $\mu_l$ of $P_9$ in the preceding subsections). Order the factors $\ell_0,\dots,\ell_{35}$ by increasing $i+j$, and within each level by decreasing $i$. The programs \texttt{size9\_edge.js} and \texttt{size9\_bulk.js} find polynomials $C_l(x,y)$ with rational coefficients by successive division, such that
\begin{equation}\label{eq:nested9}
 E_9=P_9-J_9=z^2\sum_{l=0}^{33}C_l(x,y)\prod_{h<l}\ell_h(z).
\end{equation}
The identity has $34$ terms. It uses the first $33$ factors; the three factors $\ell_{25},\ell_{16},\ell_{07}$ do not occur in the products. Each program verifies \eqref{eq:nested9} by clearing denominators and expanding both sides in exact integer arithmetic, with monomials packed into one integer index. The difference $E_9$ has $12{,}418$ monomials, each divisible by $z^2$. The packing is exact because every term $z^2C_l\prod_{h<l}\ell_h$ has degree at most $32$ in $y$ and at most $35$ in $z$, and $E_9$ has degree at most $28$ in $y$ and $35$ in $z$. All of these are below the field width $64$.

The program \texttt{size9\_linkage.js} checks the following:
\begin{itemize}
\item these degree bounds;
\item the identity \eqref{eq:nested9} again, with unpacked monomials;
\item that the numerator built inside each of the two programs equals, term by term, the numerator $P_9$ of \texttt{size9\_model.js} ($15{,}283$ monomials);
\item that $P_9$ is symmetric in $x$ and $y$;
\item that its specialization at $y=1/9$ equals the separately computed $667$-term edge expansion.
\end{itemize}

\paragraph{Formal expansion.} Put $V=E_9/J_9$, so that $P_9=J_9(1+V)$ with $V=O(z^2)$, and let $w_j=[z^j]\,V'/(1+V)$. Logarithmic differentiation of $F_{9,m,n}(Rz)=c_9P_9/Q_9$ gives
\[
 b_p=\sum_{i+j<9}c_{ij}^{\,p}-\sum_{i+j<8}\mu_{ij}^{\,p}+w_{p-1},
\]
with the reciprocal poles $c_{ij}=(9-i-j)/[9(1-ix)(1-jy)]$. This is an identity of formal power series at $z=0$, valid because $J_9(0)>0$ and $V(0)=0$. No convergence and no zero-free disk of $P_9$ are used for these finitely many orders. The location of the zeros enters only the high orders.

For an order $p$, the programs need the coefficients of $V$ only up to $z^{p+1}$. They obtain them exactly from \eqref{eq:nested9} by a Horner scheme: each division by $\ell_h=\ell_h(0)(1-\mu_hz)$ is the truncated recurrence $\nu_j\leftarrow\nu_j/\ell_h(0)+\mu_h\nu_{j-1}$, applied for increasing $j$. Then $w_j=(j+1)\nu_{j+1}-\sum_{i=2}^{j}\nu_iw_{j-i}$.

The tested quantity is
\[
 p^2b_{p-1}b_{p+1}-(p^2-1)b_p^2=b_p^2+p^2\,(b_p\Delta-uv),
\]
with $u$, $v$ and $\Delta$ formed term by term as in Section~5.4. A cell is accepted if, for every order in its range, the lower bounds of $b_p$ and of this quantity are positive. A cell that fails is bisected at the dyadic midpoint of its longer side.

\paragraph{The edge $m=9$.} The program \texttt{size9\_edge.js} treats $y=1/9$ and $x\in[0,1/64]$. It uses $320$-bit dyadic intervals rounded outward. The coefficients $C_l$ are specialized exactly at $y=1/9$, and the factors use an interval of one unit in the last place around $1/9$. It accepts $628$ cells, at depth at most $12$. Each accepted cell is certified for all orders $2\le p\le53$; order $53$ uses $b_{54}$.

\paragraph{The bulk $m\ge10$.} The program \texttt{size9\_bulk.js} treats two sets:
\begin{itemize}
\item the $310$ segments $y=1/m$, $10\le m\le319$, $x\in[0,\min(1/64,1/m)]$, with $C_l$ specialized exactly at $y=1/m$;
\item the square $[0,1/320]^2$.
\end{itemize}
It uses first-order affine arithmetic on a $320$-bit grid. A quantity is $a+b\xi+\delta$ with $|\xi|\le1$ and $|\delta|\le E$. Here $\xi$ is the one shared variable, an affine function of $x$ on the cell, and $y$ enters only through the error terms.

Products keep the constant term and the slope, and bound the remainder by $|b_1b_2|+(|a_1|+|b_1|)E_2+(|a_2|+|b_2|)E_1+E_1E_2$. For a reciprocal, put $h=|b|+E$ and require $a-h>0$; otherwise the program stops. The result is $1/a-(b/a^2)\xi$ with error $E/a^2+h^2/(a^2(a-h))$, by the exact remainder $\eta^2/(a^2(a+\eta))$ of the tangent line. Every operation adds one grid unit for each rounded component, and a sign is accepted only if $a-|b|-E>0$.

The program accepts $1{,}550$ cells, at depth at most $6$, each certified for all orders $2\le p\le115$. It may discard a segment cell that contains no point $x=1/n$ with $n\ge\max(64,m)$, a test decided by exact reciprocal ceilings; no cell was discarded.

\paragraph{Covering.} Since $F_{9,m,n}=F_{9,n,m}$, the reduction to $m\le n$ is free of loss. The pole set and $J_9$ are symmetric under the exchange $(x,i)\leftrightarrow(y,j)$, and $P_9$ is symmetric by the check above, so it is immaterial which coordinate a program fixes on a segment. Let $9\le m\le n$.
\begin{itemize}
\item If $n\le64$, the rectangle is one of the $1{,}596$ treated above, for all $p\ge2$.
\item If $n>64$ and $m=9$, then $x=1/n<1/64$ lies on the edge.
\item If $n>64$ and $10\le m\le319$, then $x=1/n\le\min(1/64,1/m)$ because $n\ge\max(65,m)$, so the point lies on a segment.
\item If $m\ge320$, then $x\le y=1/m\le1/320$, so the point lies in the square.
\end{itemize}
The edge and bulk cells give the orders $2\le p\le53$ for $m=9$ and $2\le p\le115$ for $m\ge10$. Proposition~\ref{prop:tails9} gives $p\ge54$ for $m=9$ and $p\ge116$ for $m\ge10$, both when $n\ge64$. Together these prove Theorem~\ref{thm:seven} for $k=9$.

\paragraph{A zero-free disk.} By Lemmas~\ref{lem:circles9} and~\ref{lem:counts9}, when $n\ge64$ the numerator $P_9$ has no zero in the closed disk $|z|\le283/256$, both for $m=9$ and for $m\ge10$. When $n\le64$ it has no zero in $|z|\le512/508$, by the bound on the zeros in Section~\ref{sec:nine-finite}. Hence, by \eqref{eq:F9}, $F_{9,m,n}$ has no zero in the closed disk $|t|\le mn/9$ for all $m,n\ge9$. This is the case $k=9$ of \cite[Conjecture~11]{W26}, with the same computer assistance as the rest of this section. As for $k=7$ and $k=8$, this disk was reported earlier in \cite{TM26}.

\section{Elongated rectangles: an exact transfer and explicit bounds}\label{sec:allk}
This section proves Theorem~\ref{thm:allk} and Corollary~\ref{cor:positive}. Subsections~\ref{clk:sec-rec} and~\ref{clk:sec-clock} give an exact recurrence for $F_{k,m,n}$ and a restatement of the law of $C_{k,m,n}$; they are tools, and their content is in the public notes \cite{TM26}, as said there. Subsections~\ref{quad:norm} to~\ref{quad:coeff} prove the explicit bounds. Section~\ref{key:sec} uses the same recurrence for bounds whose constant is absolute but not numerical.

\subsection{The ordered-opening recurrence}\label{clk:sec-rec}
Let $1\le k\le\min(m,n)$. In this subsection no ordering of $m$ and $n$ is assumed; later it is applied with $n=\max(m,n)$. Put
\[
 a=m-k,\qquad \lambda_i=n-i,\qquad q_i=1-\frac{t}{a+i}\qquad(1\le i\le k),
\]
so that $q_i=1-mnz/(k(a+i))$ in the variable $z=kt/(mn)$. Define rational functions $f_i(r)\in\mathbb Q(t)$ for $0\le r\le i\le k+1$ by $f_{k+1}(r)=1$ for $0\le r\le k+1$ and, for $i=k,k-1,\dots,0$,
\begin{equation}\label{clk:rec}
 f_i(0)=f_{i+1}(1),\qquad (\lambda_i+r q_i)\,f_i(r)=r\,f_i(r-1)+\lambda_i\,f_{i+1}(r+1)\quad(1\le r\le i),
\end{equation}
solved for $r=1,2,\dots,i$ in turn. The coefficient $\lambda_i+rq_i=(n-i+r)-rt/(a+i)$ is a nonzero element of $\mathbb Q(t)$, because $n-i+r\ge r\ge1$ and $a+i\ge1$ for $i\ge1$. In the case $n=k$ we have $\lambda_k=0$, and \eqref{clk:rec} gives $f_k(r)=q_k^{-r}$.

\begin{proposition}\label{clk:transfer}
For all integers $1\le k\le\min(m,n)$,
\[
 F_{k,m,n}(t)=f_1(1)=f_0(0)
\]
as formal power series in $t$; $f_1(1)$ is a rational function without poles on $(-\infty,0]$.
\end{proposition}

The recurrence \eqref{clk:rec}, in the forward form of Remark~\ref{clk:forward} below and with $m$ and $n$ exchanged, is the ``death queue'' recurrence of the notes \cite{TM26}, where it is also derived from W\"astlund's Theorem~8. We give a short proof in the present notation. It rests on an identity for all the auxiliary functions of the ghost recurrence. Recall from Section~\ref{sec:connected} the functions $F^{(d)}_{k,m,n}$ of \cite[Eq.~(8)]{W26} and the recurrence \cite[Eq.~(9) and Theorem~8]{W26}. For $0\le r\le i\le k$ put
\[
 \Psi_i(r)=F^{(r)}_{k-i+r,\,m,\,n-i+r}(t),
\]
which is $L_{k-i+r,\,k-i}$ in the notation of Section~3.1. The triples here satisfy $k-i+r\le\min(m,n-i+r)$, and $m-(k-i+r)+r=a+i$. Theorem~8 of \cite{W26}, written for these triples, says that $\Psi_k(0)=1$, that
\begin{equation}\label{clk:ghost0}
 \Psi_i(0)=\frac{t}{n-i}\,\Psi_{i+1}(1)+\Psi_{i+1}(0)\qquad(0\le i\le k-1),
\end{equation}
and that, for $1\le r\le i\le k$,
\begin{equation}\label{clk:ghost}
 \Bigl(1-\frac{rt}{(a+i)(n-i+r)}\Bigr)\Psi_i(r)=\frac{\Psi_i(r-1)}{a+i}+\frac{(r+1)t}{n-i+r}\,\Psi_{i+1}(r+1)+\Psi_{i+1}(r),
\end{equation}
where for $i=k$ the last two terms are absent. Processing $i=k,k-1,\dots,0$, and inside each $i$ first $r=0$ by \eqref{clk:ghost0} and then $r=1,\dots,i$ by \eqref{clk:ghost}, these relations determine all $\Psi_i(r)$, since every division is by a nonzero element of the field $\mathbb Q((t))$ of formal Laurent series. In particular $F_{k,m,n}=\Psi_0(0)$.

Write $\nabla$ for the backward difference in $r$, so that $\nabla^r f_i(r)=\sum_{j=0}^{r}(-1)^j\binom rj f_i(r-j)$.

\begin{lemma}\label{clk:table}
For $0\le r\le i\le k$,
\[
 t^r\,\Psi_i(r)=\binom{n-i+r}{r}\,\nabla^r f_i(r).
\]
\end{lemma}

\begin{proof}
For $0\le r\le i\le k+1$ let $\Phi_i(r)=\binom{n-i+r}{r}t^{-r}\nabla^r f_i(r)\in\mathbb Q(t)$. Since $f_{k+1}$ is constant, $\Phi_{k+1}(r)=0$ for $r\ge1$; this matches the absent terms at $i=k$, so it suffices to show that the $\Phi_i(r)$ with $i\le k$ satisfy $\Phi_k(0)=1$, \eqref{clk:ghost0} and \eqref{clk:ghost}. By uniqueness they are then the $\Psi_i(r)$.

First, $\Phi_k(0)=f_k(0)=f_{k+1}(1)=1$. Next, for $i\le k-1$,
\[
 \frac{t}{n-i}\Phi_{i+1}(1)+\Phi_{i+1}(0)=\bigl(f_{i+1}(1)-f_{i+1}(0)\bigr)+f_{i+1}(0)=f_{i+1}(1)=f_i(0)=\Phi_i(0),
\]
which is \eqref{clk:ghost0}. For \eqref{clk:ghost}, fix $1\le r\le i\le k$ and write $N=n-i+r$, so that $N-r=\lambda_i$, and $\tau=t/(a+i)=1-q_i$. Multiply \eqref{clk:ghost} for the $\Phi$ by $N t^r/\binom Nr$. With $\binom{N-1}{r-1}/\binom Nr=r/N$, $\binom N{r+1}/\binom Nr=(N-r)/(r+1)$ and $\binom{N-1}r/\binom Nr=(N-r)/N$, it becomes
\[
 (\lambda_i+rq_i)\,\nabla^r f_i(r)=r\tau\,\nabla^{r-1}f_i(r-1)+\lambda_i\bigl(\nabla^{r+1}f_{i+1}(r+1)+\nabla^rf_{i+1}(r)\bigr).
\]
The bracket equals $\nabla^r f_{i+1}(r+1)$. So the claim is
\begin{equation}\label{clk:target}
 (\lambda_i+rq_i)\,\nabla^r f_i(r)=r\tau\,\nabla^{r-1}f_i(r-1)+\lambda_i\nabla^r f_{i+1}(r+1).
\end{equation}
Set $f_i(-1)=0$. Then \eqref{clk:rec} holds for every $0\le\rho\le i$ in the form $(\lambda_i+\rho q_i)f_i(\rho)=\rho f_i(\rho-1)+\lambda_if_{i+1}(\rho+1)$; for $\rho=0$ it is $f_i(0)=f_{i+1}(1)$ multiplied by $\lambda_i$. Apply $\nabla^r$ in $\rho$ and evaluate at $\rho=r$; only $0\le\rho\le r$ enter. For any function $g$ on the integers, multiplication by $\rho$ and the shift $Eg(\rho)=g(\rho-1)$ satisfy $\rho E=E\rho+E$, hence $\rho\nabla-\nabla\rho=-E$ and $\nabla^r\rho=\rho\nabla^r+rE\nabla^{r-1}$, that is,
\[
 \nabla^r(\rho g)(r)=r\,\nabla^rg(r)+r\,\nabla^{r-1}g(r-1).
\]
With $g=f_i$ the left side of \eqref{clk:rec} gives $(\lambda_i+rq_i)\nabla^rf_i(r)+rq_i\nabla^{r-1}f_i(r-1)$. With $g(\rho)=f_i(\rho-1)$ the term $\rho f_i(\rho-1)$ gives $r\nabla^rf_i(r-1)+r\nabla^{r-1}f_i(r-2)=r\nabla^{r-1}f_i(r-1)$. Therefore
\[
 (\lambda_i+rq_i)\nabla^rf_i(r)+rq_i\nabla^{r-1}f_i(r-1)=r\nabla^{r-1}f_i(r-1)+\lambda_i\nabla^rf_{i+1}(r+1),
\]
which is \eqref{clk:target} because $1-q_i=\tau$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{clk:transfer}]
Lemma~\ref{clk:table} with $i=r=0$ gives $F_{k,m,n}=\Psi_0(0)=f_0(0)$, and $f_0(0)=f_1(1)$ by \eqref{clk:rec}. For real $t\le0$ every coefficient $\lambda_i+rq_i=(n-i+r)-rt/(a+i)$ with $r\ge1$ is at least $1$, so no division in \eqref{clk:rec} vanishes and $f_1(1)$ has no pole on $(-\infty,0]$.
\end{proof}

Lemma~\ref{clk:table} also identifies each auxiliary function of the ghost recurrence: up to the factor $\binom{n-i+r}r t^{-r}$ it is an $r$-th difference of the $f_i$. The proof uses no property of the matching problem beyond Theorem~8 of \cite{W26}. The program \texttt{clock\_recurrence\_check.py} compares, in exact rational arithmetic, $f_1(1)$ with $L_{k,k}$ from \cite[Eq.~(41)]{W26} and checks Lemma~\ref{clk:table} for $158$ triples with $k\le8$, among them $m=k$, $n=k$ and $m=n$, at seven rational values of $t$ each. With $m$, $n$ and $t$ symbolic it confirms $f_1(1)=L_{k,k}$ for $k\le5$. These are checks only; the proof above does not use them.

\begin{remark}[Forward form]\label{clk:forward}
Let $n>k$, put $\gamma_i=mi/(k(a+i))$, so that $n\gamma_iz=it/(a+i)$, and $D_i(d)=(n-d)-(i-d)t/(a+i)$. Define $P_1(0)=1$ and, for $1\le i\le k$ and $d=0,1,\dots,i$ in turn,
\[
 D_i(d)\,P_{i+1}(d)=n(1-\gamma_iz)\,P_i(d)+(i-d+1)\,P_{i+1}(d-1),
\]
with $P_i(d)=0$ for $d<0$ or $d\ge i$. Then $P_i(0)=1$ for all $i$, and
\[
 F_{k,m,n}=p_0F_0\sum_{d=0}^{k}P_{k+1}(d),\qquad p_0F_0=\prod_{i=1}^k\frac{1-i/n}{1-\gamma_iz}.
\]
Indeed, for $1\le i\le k$ write \eqref{clk:rec} for $0\le r\le i$ as $A_if_i=\lambda_iSf_{i+1}$, where $A_i$ is the lower bidiagonal matrix with diagonal $\lambda_i+rq_i$ and subdiagonal $-r$ (row $r$), and $(Sf_{i+1})(r)=f_{i+1}(r+1)$. For row vectors $\pi_i$ on $\{0,\dots,i\}$ with $\pi_1=(0,1)$ and $\pi_{i+1}(\rho)=\lambda_i\,(\pi_iA_i^{-1})(\rho-1)$, $\pi_{i+1}(0)=0$, we get $\pi_if_i=\pi_{i+1}f_{i+1}$, so $f_1(1)=\pi_{k+1}f_{k+1}=\sum_\rho\pi_{k+1}(\rho)$. The equation $(\pi_iA_i^{-1})A_i=\pi_i$ reads, at $r=i-d$, $\bigl((n-d)-(i-d)\tau\bigr)\pi_{i+1}(i+1-d)=\lambda_i\pi_i(i-d)+(i-d+1)\pi_{i+1}(i+2-d)$ with $\tau=t/(a+i)$. Hence $P_i(d)=\pi_i(i-d)\prod_{j<i}(1-\gamma_jz)/(1-j/n)$ satisfies the displayed recurrence, since $\lambda_i\cdot(1-\gamma_iz)/(1-i/n)=n(1-\gamma_iz)$. Here $d$ counts the closed labels of Proposition~\ref{clk:clock} at the $i$-th opening. For $n=k$ the factor $p_0$ vanishes and one uses \eqref{clk:rec} directly.
\end{remark}

\subsection{A stopped-clock restatement}\label{clk:sec-clock}
Recurrence \eqref{clk:rec} is the first-step equation of a Markov chain, which gives a continuous-time description of the law of $C_{k,m,n}$. It is the queue of \cite{TM26} written in clock time and is not claimed as new. W\"astlund's urn processes \cite{W05} describe the moments of the cost through auxiliary points.

Take $n$ labels. Label $\ell$ opens at time $E_\ell$ and closes at time $E_\ell+E'_\ell$, where $E_1,\dots,E_n,E'_1,\dots,E'_n$ are independent unit exponentials. Let $O(s)$ be the number of labels opened by time $s$ and $A(s)$ the number open and not yet closed. Let $T^{*}$ be the time of the $(k+1)$-st opening, and $T^{*}=\infty$ if $n=k$.

\begin{proposition}\label{clk:clock}
For all integers $1\le k\le\min(m,n)$,
\[
 C_{k,m,n}\ \overset{d}{=}\ \int_0^{T^{*}}\frac{A(s)}{m-k+O(s)}\,ds,
\]
where the integrand is read as $0$ while $O(s)=0$. If $n=k$ the integral is finite almost surely, because every label closes.
\end{proposition}

\begin{proof}
The pair $(O,O-A)$ of opened and closed counts is a Markov chain. In a state $(o,c)$ with $c\le o\le k$ the next opening comes at rate $n-o$ and the next closing at rate $o-c$, and the integrand is the constant $w=(o-c)/(m-k+o)$, with $w=0$ if $o=c$. The integral is finite almost surely: the chain leaves each state $(o,c)$ with $c<n$ at the positive rate $n-c$, the run ends at the $(k+1)$-st opening, and if $n=k$ the integrand vanishes once all labels are closed. For real $t\le0$ let $V(o,c)=\E\exp(tJ)$, where $J$ is the part of the integral accumulated after the chain enters $(o,c)$; it lies in $(0,1]$. Put $V=1$ after the $(k+1)$-st opening, and $V(k,k)=1$ if $n=k$. The holding time $H$ in $(o,c)$ is exponential of rate $n-c$, independent of the next state, which is an opening with probability $(n-o)/(n-c)$. Since $\E e^{twH}=(n-c)/(n-c-tw)$, the strong Markov property gives
\[
 \Bigl(n-c-\frac{(o-c)t}{m-k+o}\Bigr)V(o,c)=(o-c)\,V(o,c+1)+(n-o)\,V(o+1,c).
\]
With $o=i$ and $c=i-r$ this is \eqref{clk:rec} for $f_i(r)=V(i,i-r)$, including the boundary values $f_{k+1}=1$ and $f_i(0)=f_{i+1}(1)$. Hence the Laplace transform of the integral at $t\le0$ is $V(0,0)=f_0(0)=f_1(1)$.

On the other hand $C_{k,m,n}$ is at most the cost of one fixed $k$-matching, a sum of $k$ independent unit exponentials, so $F_{k,m,n}$ is analytic in $\Re t<1$. The rational function $f_1(1)$ is analytic there outside finitely many poles, none of them on $(-\infty,0]$. Both are analytic on this connected open set and have the same Taylor series at $0$ by Proposition~\ref{clk:transfer}; hence they agree on $(-\infty,0]$. Two nonnegative random variables with the same Laplace transform on $(-\infty,0]$ have the same law.
\end{proof}

The proposition concerns the law of the scalar cost only. It does not describe the optimal matching or the joint law of its edge costs, and the labels are not identified with vertices of the graph. In the variable $z=kt/(mn)$ the normalized cost $(mn/k)C_{k,m,n}$ accumulates at speed $mnA/(k(m-k+O))$, and the factor $q_i$ of \eqref{clk:rec} is the holding factor of the state with $i$ openings. Neither \eqref{clk:rec} nor Proposition~\ref{clk:clock} by itself gives Conjecture~10 or~11 of \cite{W26}, or log-convexity; the bounds of the following sections use \eqref{clk:rec} only as an exact identity.

\subsection{A normalized form of the transfer}\label{quad:norm}
In this subsection and the next three, $k\ge2$, and by transposition, which does not change $F_{k,m,n}$, we assume $m\le n$, so that $n=\max(m,n)$. Put
\[
 a=m-k,\qquad x=\frac{k^2}{n},\qquad \gamma_i=\frac{mi}{k(a+i)}\ (1\le i\le k),\qquad r=1+\frac1{8k},\qquad T=\frac{mn}{k},
\]
and use the variable $z=t/T$. Then $0<\gamma_1<\dots<\gamma_k=1$. We assume $n\ge1000k^2$; in particular $n\ge2000k$ and $x\le1/1000$.

Put $u_i=\gamma_iz$ and, for $0\le d\le i$,
\[
 Q_i(d)=1-u_i+d\Bigl(\frac{u_i}{i}-\frac1n\Bigr).
\]
By Proposition~\ref{clk:transfer}, written with the number $d$ of closed labels in place of the number of live ones, $F_{k,m,n}(Tz)=y_1(0)$, where $y_{k+1}(d)=1$ for all $d$ and, for $i=k,k-1,\dots,1$ and $d=i,i-1,\dots,0$,
\[
 n\,Q_i(d)\,y_i(d)=(i-d)\,y_i(d+1)+(n-i)\,y_{i+1}(d)
\]
(the coefficient of $y_i(i+1)$ is zero). Indeed $n-i+(i-d)\bigl(1-nu_i/i\bigr)=nQ_i(d)$. Let
\[
 \Pi_i=\prod_{j=i}^{k}\frac{n-j}{n(1-u_j)},\qquad g_i(d)=\frac{y_i(d)}{\Pi_i},\qquad G=g_1(0).
\]
Since $\Pi_{i+1}/\Pi_i=n(1-u_i)/(n-i)$, the recurrence becomes
\begin{equation}\label{quad:grec}
 Q_i(d)\,g_i(d)=(1-u_i)\,g_{i+1}(d)+\frac{i-d}{n}\,g_i(d+1),\qquad g_{k+1}\equiv1,
\end{equation}
and, with $p_0=\prod_{j=1}^k(1-j/n)$,
\begin{equation}\label{quad:factor}
 F_{k,m,n}(Tz)=\Pi_1(z)\,G(z)=p_0\prod_{j=1}^{k}(1-\gamma_jz)^{-1}\;G(z)
\end{equation}
as rational functions of $z$. The product is the transform of the path on which no label closes, and $G$ is the correction.

\begin{lemma}\label{quad:analytic}
For $1\le d\le i\le k$, $Q_i(d)$ has no zero in $|z|\le r$. The function $G$ is rational and has no pole in $|z|\le r$.
\end{lemma}

\begin{proof}
For $d=i$, $Q_i(i)=1-i/n>0$. For $1\le d<i$, $Q_i(d)=0$ means $u_i=(1-d/n)/(1-d/i)$. This quotient increases with $d$, because its derivative in $d$ is $(1/i-1/n)/(1-d/i)^2>0$; hence $|z|=|u_i|/\gamma_i\ge(1-1/n)/(1-1/k)$. Since $1/n\le1/(2k)$, we have $1-1/n\ge1-1/(2k)>(1-1/k)(1+1/(2k))$, so $|z|>1+1/(2k)>r$.

Solve \eqref{quad:grec} for $i=k,\dots,1$ and, inside a row, for $d=i,\dots,0$. For $d\ge1$ the divisor $Q_i(d)$ has no zero in $|z|\le r$. We claim that for $d\ge1$, $g_i(d)=(1-u_i)h_i(d)$ with $h_i(d)$ rational and without pole in $|z|\le r$. For $d=i$ this is \eqref{quad:grec}, which has no last term; for $d<i$ it follows by descending induction on $d$, since both terms on the right of \eqref{quad:grec} contain the factor $1-u_i$, once $g_{i+1}(d)$ is known to have no pole there (induction on $i$). For $d=0$, $Q_i(0)=1-u_i$, and \eqref{quad:grec} gives $g_i(0)=g_{i+1}(0)+(i/n)h_i(1)$, which has no pole in $|z|\le r$. Hence $G=g_1(0)$ has no pole there.
\end{proof}

\subsection{A product of nearly diagonal operators}\label{quad:product}
Fix $z$ with $1\le|z|\le r$ and $u_i\ne1$ for $1\le i\le k$ (this excludes at most one point of each circle). Put
\[
 \delta_i=\frac{u_i/i-1/n}{1-u_i},\qquad c_i=\frac{1}{nu_i/i-1}=\frac{a+i}{Tz-(a+i)},
\]
so that $Q_i(d)=(1-u_i)(1+d\delta_i)$ and $c_i\delta_i=1/\bigl(n(1-u_i)\bigr)$; the denominator of $c_i$ does not vanish because $|Tz|\ge T\ge2m>a+i$. Put
\[
 h=\frac{ka}{4m},\qquad L=k+h+1,\qquad w_i(d)=\frac{L^d}{(i+h)(i+h-1)\cdots(i+h-d+1)}\quad(0\le d\le i\le k+1).
\]
Vectors are indexed by $d=0,\dots,k$, matrices are $(k+1)\times(k+1)$, $|v|=\max_d|v(d)|$, and $\|X\|$ is the largest row sum of the moduli of the entries of $X$, the operator norm for $|\cdot|$. Define diagonal matrices $R_i$, $J_i$ and a matrix $B_i$ with only one nonzero diagonal by
\[
 R_i(d,d)=\frac1{1+d\delta_i},\quad J_i(d,d)=1-\frac{d}{i+h+1}\quad(d\le i),\qquad B_i(d,d+1)=\frac{L(i-d)}{i+h-d}\quad(d<i),
\]
all other entries zero, and $A_i=c_iB_i$. By Lemma~\ref{quad:analytic}, $1+d\delta_i=Q_i(d)/(1-u_i)\ne0$ for $1\le d\le i$.

\begin{lemma}\label{quad:conj}
Let $v_i(d)=g_i(d)/w_i(d)$ for $d\le i$ and $v_i(d)=0$ for $i<d\le k$, and let $v_{k+1}(d)=1/w_{k+1}(d)$. Then
\[
 v_i=\mathrm e^{-A_i}R_i\,\mathrm e^{A_i}J_i\,v_{i+1}\qquad(1\le i\le k),\qquad G=v_1(0).
\]
\end{lemma}

\begin{proof}
Divide \eqref{quad:grec} by $(1-u_i)w_i(d)$. Since $w_{i+1}(d)/w_i(d)=(i+h+1-d)/(i+h+1)=J_i(d,d)$ and $(i-d)w_i(d+1)/w_i(d)=B_i(d,d+1)$, this gives, for $d\le i$,
\[
 (1+d\delta_i)\,v_i(d)-c_i\delta_i\,B_i(d,d+1)\,v_i(d+1)=J_i(d,d)\,v_{i+1}(d),
\]
that is $(I+\delta_iN-\delta_iA_i)v_i=J_iv_{i+1}$ on the coordinates $d\le i$, where $N=\operatorname{diag}(0,1,\dots,k)$. Since $B_i$ has nonzero entries only at $(d,d+1)$, $NB_i-B_iN=-B_i$; as $A_i$ commutes with $[A_i,N]=A_i$, $\mathrm e^{-A_i}N\mathrm e^{A_i}=N-A_i$, and hence
\[
 I+\delta_iN-\delta_iA_i=\mathrm e^{-A_i}(I+\delta_iN)\,\mathrm e^{A_i}.
\]
The matrix $\mathrm e^{\pm A_i}$ acts on the coordinates $d\le i$ and is the identity on the others, and $R_i$ is the inverse of $I+\delta_iN$ on the coordinates $d\le i$ and zero on the others. Hence $v_i=\mathrm e^{-A_i}R_i\mathrm e^{A_i}J_iv_{i+1}$. Finally $w_1(0)=1$.
\end{proof}

\begin{lemma}\label{quad:norms}
Let $|z|=\tau$ with $1\le\tau\le r$ and $u_i\ne1$ for all $i$. Then:
\begin{itemize}
\item[(a)] $|c_i|\le2k(a+i)/(mn)\le2k/n$ and $|c_{i+1}-c_i|\le4k/(mn)$;
\item[(b)] $\|R_i\|\le3$, $\|R_iJ_i\|\le1$ for $2\le i\le k$, and $\|R_1J_1\|\le\theta_\tau:=\bigl(1-(\tau-1)-2/n\bigr)^{-1}$;
\item[(c)] $\|A_i\|\le7x/2$ and $\sum_{i=1}^{k-1}\|A_iJ_i-J_iA_{i+1}\|\le21x$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) Since $n\ge2k$, $T\ge2m\ge2(a+i+1)$, so $|Tz-(a+j)|\ge|Tz|/2$ for $j\le i+1$. Hence $|c_i|\le2(a+i)/|Tz|\le2(a+i)/T$, and $c_{i+1}-c_i=Tz/\bigl((Tz-a-i-1)(Tz-a-i)\bigr)$ has modulus at most $4/|Tz|\le4/T$.

(b) Let $1\le d\le i$, $U=\gamma_i\tau$, $\eta_i=(U/i+1/n)/(1+U)$. We show $|R_i(d,d)|\le(1-d\eta_i)^{-1}$. Write $R_i(d,d)=(1-u_i)/Q_i(d)$ and $Q_i(d)=(1-d/n)-u_i(1-d/i)$. On the circle $u_i=U\mathrm e^{\mathrm i\varphi}$ both squared moduli are affine functions of $\cos\varphi$, and the denominator does not vanish (Lemma~\ref{quad:analytic}); a quotient of two affine functions whose denominator has no zero on $[-1,1]$ is monotone there, so the maximum is at $u_i=-U$ or $u_i=U$. At $u_i=-U$ the modulus is $(1+U)/\bigl(1+U-d(U/i+1/n)\bigr)=(1-d\eta_i)^{-1}$. At $u_i=U\le1$, the denominator is $(1-U)+d(U/i-1/n)\ge(1-U)(1-d/n)>0$ (as $i\le n$), so the modulus is at most $(1-d/n)^{-1}\le(1-d\eta_i)^{-1}$, because $\eta_i\ge1/n$. At $u_i=U>1$, the numerator is $U-1\le\tau-1\le1/(8k)$ and the denominator is at least $d(U/i-1/n)-(U-1)\ge1/k-1/n-1/(8k)>1/(8k)$, so the modulus is below $1$. Moreover $d\eta_i\le(U+i/n)/(1+U)\le(17/16+1/256)/(33/16)<2/3$, since $U\le r\le17/16$ and $i/n\le1/256$. Hence $|R_i(d,d)|\le3$, and $\|R_i\|\le3$.

The entries of $R_iJ_i$ are at most $(1-d/(i+h+1))/(1-d\eta_i)$, which is at most $1$ if $\eta_i\le1/(i+h+1)$, that is if
\[
 \frac{(h+1)U}{i}+\frac{i+h+1}{n}\le1 .
\]
Here $(h+1)\gamma_i/i=(a/4+m/k)/(a+i)$, and $m/k=1+a/k\le1+a/2$. For $i\ge2$ this gives $(h+1)\gamma_i/i\le3/4$, so the first term is at most $3\tau/4\le51/64$; and $i+h+1\le L\le5k/4+1\le7k/4$, so the second is at most $7k/(4n)<1/64$. This proves $\|R_iJ_i\|\le1$ for $i\ge2$. For $i=1$ we have $(h+1)\gamma_1\le(3a/4+1)/(a+1)\le1$, so $(h+1)U\le\tau$ and
\[
 \eta_1(h+2)=\frac{(h+1)U+U+(h+2)/n}{1+U}\le1+\frac{\tau-1+(h+2)/n}{1+U},
\]
whence $\eta_1\le q+\epsilon$ with $q=1/(h+2)\le1/2$ and $\epsilon=(\tau-1)/2+1/n$. The only entry of $R_1J_1$ other than $1$ is at $d=1$ and is at most $(1-q)/(1-q-\epsilon)\le(1-2\epsilon)^{-1}=\theta_\tau$.

(c) $\|B_i\|\le L$, so $\|A_i\|\le(2k/n)(7k/4)=7x/2$. For $d\le i$ the only nonzero entry of row $d$ of $B_iJ_i-J_iB_{i+1}$ is
\[
 \frac{L(i-d)}{i+h-d}\cdot\frac{i+h-d}{i+h+1}-\frac{i+h+1-d}{i+h+1}\cdot\frac{L(i+1-d)}{i+h+1-d}=-\frac{L}{i+h+1}
\]
at column $d+1$ (for $d=i$ the first term is absent and the formula still holds), and rows $d>i$ vanish; also $\|B_iJ_i\|\le L$. From $A_iJ_i-J_iA_{i+1}=(c_i-c_{i+1})B_iJ_i+c_{i+1}(B_iJ_i-J_iB_{i+1})$ and (a),
\[
 \|A_iJ_i-J_iA_{i+1}\|\le L\Bigl(\frac{4k}{mn}+\frac{2k(a+i+1)}{mn(i+h+1)}\Bigr)\le L\Bigl(\frac{4k}{mn}+\frac8n\Bigr),
\]
because $a/m=4h/k$ and $m\ge k$ give $(a+i+1)/m\le4(h+i+1)/k$. Summing over $i\le k-1$ and using $k\le m$ and $L\le7k/4$ gives at most $(7k/4)(4k+8k)/n=21x$.
\end{proof}

\begin{proposition}\label{quad:bound}
If $n\ge1000k^2$, then for $|z|\le r$
\[
 |G(z)-1|\le86x\le0.086,\qquad |\operatorname{Log}G(z)|\le100x,
\]
where $\operatorname{Log}$ is the principal logarithm.
\end{proposition}

\begin{proof}
Let $|z|=r$ and $u_i\ne1$ for all $i$. By Lemma~\ref{quad:conj}, $G=e_0^{\top}X_0X_1\cdots X_kv_{k+1}$, where $e_0$ is the first unit vector, $X_0=\mathrm e^{-A_1}$, $X_i=R_iH_i$ with $H_i=\mathrm e^{A_i}J_i\mathrm e^{-A_{i+1}}$ for $1\le i<k$, and $X_k=R_k\mathrm e^{A_k}J_k$. Compare with $Y_0=I$ and $Y_i=R_iJ_i$. All $Y_i$ are diagonal with entry $1$ at $d=0$, and $v_{k+1}(0)=1$, so $e_0^{\top}Y_0\cdots Y_kv_{k+1}=1$. By Lemma~\ref{quad:norms}, $\|X_0-Y_0\|\le\mathrm e^{7x/2}-1$ and $\|X_k-Y_k\|\le3(\mathrm e^{7x/2}-1)$. For $1\le i<k$, the derivative of $s\mapsto\mathrm e^{sA_i}J_i\mathrm e^{-sA_{i+1}}$ is $\mathrm e^{sA_i}(A_iJ_i-J_iA_{i+1})\mathrm e^{-sA_{i+1}}$, so $\|H_i-J_i\|\le\mathrm e^{7x}\|A_iJ_i-J_iA_{i+1}\|$ and $\|X_i-Y_i\|\le3\mathrm e^{7x}\|A_iJ_i-J_iA_{i+1}\|$. Hence the errors $\epsilon_j=\|X_j-Y_j\|$ satisfy
\[
 \sum_{j=0}^{k}\epsilon_j\le S(x):=4\bigl(\mathrm e^{7x/2}-1\bigr)+63x\,\mathrm e^{7x}.
\]
Expanding the product of the $X_j=Y_j+(X_j-Y_j)$, and using $\|Y_j\|\le1$ for $j\ne1$ and $\|Y_1\|\le\theta_r$ with $\theta_r\ge1$,
\[
 \|X_0\cdots X_k-Y_0\cdots Y_k\|\le\prod_j(\|Y_j\|+\epsilon_j)-\prod_j\|Y_j\|\le\theta_r\Bigl(\prod_j(1+\epsilon_j)-1\Bigr)\le\theta_r\bigl(\mathrm e^{S(x)}-1\bigr).
\]
Since $w_{k+1}(d)\ge1$ (each factor $L/(k+1+h-j)$ is at least $1$), $|v_{k+1}|\le1$, and therefore $|G-1|\le\theta_r(\mathrm e^{S(x)}-1)$. The function $\mathrm e^{S(x)}-1$ is convex and vanishes at $0$, so for $x\le1/1000$ it is at most $1000x(\mathrm e^{S(1/1000)}-1)$; with $\theta_r\le(1-1/16-1/2000)^{-1}$ this gives $|G-1|\le86x$ (in decimals, $\theta_r(\mathrm e^{S(1/1000)}-1)<0.08597$). By continuity the bound holds on the whole circle $|z|=r$, and by Lemma~\ref{quad:analytic} and the maximum principle on the disk $|z|\le r$. Finally $|\operatorname{Log}G|\le-\log(1-86x)\le86x/(1-0.086)<100x$.
\end{proof}

\subsection{Consequences for the coefficients}\label{quad:coeff}
\begin{lemma}\label{quad:powers}
Let $k\ge2$ and $r=1+1/(8k)$. Then $p\,r^{-p}<8k$ for every integer $p\ge1$, and $p^3r^{-(p-1)}\le1000k^3$ for every integer $p\ge2$.
\end{lemma}

\begin{proof}
$r^p\ge1+p/(8k)>p/(8k)$. For the second bound, $\log(1+u)\ge u/(1+u)$ gives $\log r\ge1/(8k+1)$, so $r^{-(p-1)}=r\cdot r^{-p}\le\frac{17}{16}\mathrm e^{-p/(8k+1)}$. The maximum of $\xi^3\mathrm e^{-\xi/c}$ over $\xi>0$ is $(3c/\mathrm e)^3$; with $c=8k+1\le17k/2$ and $\mathrm e\ge8/3$, $p^3r^{-(p-1)}\le\frac{17}{16}(153k/16)^3<930k^3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:allk}]
For $k\ge2$ we keep the notation above; in both parts $n=\max(m,n)\ge4800k^2$, so Proposition~\ref{quad:bound} applies. Let $0\le t_0<T$, $z_0=t_0/T\in[0,1)$, $w=1-z_0$, and let $b_j=[v^j]\log F_{k,m,n}\bigl(T(z_0+wv)\bigr)$, so that $a_j(t_0)=(Tw)^{-j}b_j$. A common factor $\rho^j$ with $\rho>0$ does not change the inequality $a_p^2<a_{p-1}a_{p+1}$, so it suffices to prove $b_p^2<b_{p-1}b_{p+1}$. By \eqref{quad:factor}, near $v=0$,
\[
 \log F_{k,m,n}\bigl(T(z_0+wv)\bigr)=\text{const}-\sum_{i=1}^k\log(1-\varphi_iv)+\operatorname{Log}G(z_0+wv),\qquad \varphi_i=\frac{\gamma_iw}{1-\gamma_iz_0},
\]
because $1-\gamma_i(z_0+wv)=(1-\gamma_iz_0)(1-\varphi_iv)$. Here $0<\varphi_i\le1$ and $\varphi_k=1$. Hence $jb_j=s_j+e_j$ with
\[
 s_j=\sum_{i=1}^k\varphi_i^{\,j}\ge1,\qquad e_j=j\,[v^j]\operatorname{Log}G(z_0+wv).
\]
The disk $|z-z_0|\le r-z_0$ lies in $|z|\le r$, and $(r-z_0)/w=1+(r-1)/w\ge r$; so Proposition~\ref{quad:bound} and Cauchy's estimate give $|e_j|\le100x\,j\,r^{-j}$. For $p\ge2$ and $j\in\{p-1,p,p+1\}$ we have $j\,r^{-j}\le(p+1)r^{-(p-1)}$, so $|e_j|\le\epsilon_p s_j$ with $\epsilon_p=100x(p+1)r^{-(p-1)}$. By the Cauchy--Schwarz inequality, $s_{p-1}s_{p+1}\ge s_p^2$. If $4p^2\epsilon_p<1$, then $\epsilon_p<1$ and
\[
 p^2(p^2-1)\bigl(b_{p-1}b_{p+1}-b_p^2\bigr)
 \ge s_p^2\bigl[p^2(1-\epsilon_p)^2-(p^2-1)(1+\epsilon_p)^2\bigr]
 =s_p^2\bigl[1-(4p^2-2)\epsilon_p+\epsilon_p^2\bigr]>0,
\]
where we used $(p-1)b_{p-1}\ge(1-\epsilon_p)s_{p-1}>0$, $(p+1)b_{p+1}\ge(1-\epsilon_p)s_{p+1}>0$ and $p|b_p|\le(1+\epsilon_p)s_p$. Since $p+1\le3p/2$,
\[
 4p^2\epsilon_p\le600\,x\,p^3r^{-(p-1)}.
\]
In part (ii), $r^{-(p-1)}<1$ and $n\ge600p^3k^2$ give $4p^2\epsilon_p<600p^3k^2/n\le1$. In part (i), Lemma~\ref{quad:powers} gives $4p^2\epsilon_p\le6\cdot10^5k^5/n\le0.6$ for every $p\ge2$.
\end{proof}

\noindent The value of $t_0$ enters only through the positive numbers $\varphi_i$, and the smaller side $\min(m,n)$ only through $\gamma_i\le1$; this is why the bounds are uniform in both. For $k=1$ we have $F_{1,m,n}(t)=(1-t/(mn))^{-1}$, $a_p(t_0)=p^{-1}(mn-t_0)^{-p}$, and the inequality holds at every order and tilt. Its threshold $10^6k^5$ is $1.0\times10^9$ for $k=4$, $3.1\times10^9$ for $k=5$, and $10^{11}$ for $k=10$; the constants are not optimized. Rectangles with $\max(m,n)<10^6k^5$ are not covered by part (i), and for $k=4,5,6$ and $k\ge10$ the log-convexity at every order on these rectangles is not proved here; Section~\ref{key:sec} lowers the order of the threshold, with a constant that is not numerical.

\begin{corollary}\label{cor:positive}
Let $1\le k\le\min(m,n)$.
\begin{itemize}
\item[(a)] If $k\le3$, or $k\in\{7,8,9\}$, or $k\ge2$ and $\max(m,n)\ge1000k^3$, then all cumulants $\kappa_p(C_{k,m,n})$, $p\ge1$, are positive. In the last case, moreover, $(\log F_{k,m,n})^{(p)}(t_0)>0$ for all $p\ge1$ and $0\le t_0<mn/k$.
\item[(b)] If $k\ge2$ and $\max(m,n)\ge1000k^2$, then $F_{k,m,n}$ has no zero in the closed disk $|t|\le(1+1/(8k))\,mn/k$.
\end{itemize}
\end{corollary}

\begin{proof}
(a) For $k\le3$ and $k\in\{7,8,9\}$, Theorems~\ref{thm:main} and~\ref{thm:seven} give $a_p^2<a_{p-1}a_{p+1}$ for every $p\ge2$. The cost is positive and has a density, so $a_1=\E C_{k,m,n}>0$ and $a_2=\operatorname{Var}(C_{k,m,n})/2>0$; if $a_{p-1}>0$ and $a_p>0$ for some $p\ge2$, then $a_{p+1}>a_p^2/a_{p-1}>0$. By induction $\kappa_p=p!\,a_p>0$ for all $p$. In the last case, with the notation of the proof of Theorem~\ref{thm:allk} and Lemma~\ref{quad:powers}, $jb_j\ge s_j-|e_j|\ge1-100x\,j\,r^{-j}>1-800k^3/n\ge1/5$ for all $j\ge1$, and $(\log F_{k,m,n})^{(j)}(t_0)=j!\,(Tw)^{-j}b_j$.

(b) By \eqref{quad:factor} and Proposition~\ref{quad:bound}, $F_{k,m,n}(Tz)$ is the product of $G$, which has no zero in $|z|\le r$, and of $p_0\prod_j(1-\gamma_jz)^{-1}$, which has no zero. At a point where some factor $1-\gamma_jz$ vanishes, $F_{k,m,n}(Tz)$ has a pole, since $G\ne0$ there. Hence $F_{k,m,n}$ has no zero with $|t|\le r\,mn/k$.
\end{proof}

\noindent Part (a) is the case of \cite[Conjecture~10]{W26}, and part (b) contains the case of \cite[Conjecture~11]{W26}, for these $k,m,n$; the positivity of all cumulants also gives a zero-free disk through \cite[Proposition~13]{W26}. Both parts overlap with the notes \cite{TM26}. They state positivity of all cumulants when $\max(m,n)\ge1024k^4$, and when $\min(m,n)=k$ and $\max(m,n)\ge1024k^3$, and for $k=3$ on every rectangle; the range $\max(m,n)\ge1000k^3$ in part (a) extends the known range substantially only when $\min(m,n)>k$ (when $\min(m,n)=k$ it lowers $1024k^3$ to $1000k^3$). They also state a zero-free open disk of radius $mn/k$ when $\max(m,n)\ge10k^2$, among other ranges, and for every rectangle when $4\le k\le14$. Part (b) is stated because it is a step of the proof of Theorem~\ref{thm:allk}; only its larger closed radius goes beyond their statements. No priority is claimed.

\noindent The program \texttt{transfer\_triangular\_check.py} compares, in exact rational arithmetic, the backward and the forward form of the transfer with W\"astlund's triangular recurrence \cite[Eq.~(41)]{W26}. The program \texttt{operator\_norm\_bounds\_check.py} evaluates in floating point the operators of Subsection~\ref{quad:product}, their norms and the bound of Proposition~\ref{quad:bound} on the circles $|z|=1$ and $|z|=r$, and \texttt{explicit\_constants\_check.py} checks the numerical constants of this section with outward rounding, the parameter inequalities in exact arithmetic and the coefficient bound in floating point. These are checks only; the proofs do not use them.

\section{All orders and all tilts at cubic width}\label{key:sec}

This section proves the following theorem. Its constant is absolute but is not given numerically.

\begin{theorem}\label{key:thm}
There is an absolute constant $C$ with the following property. Let $1\le k\le m\le n$ and $\beta=(m-k)/m$. Suppose that
\[
\text{(i) } n\ge Ck^3,\qquad\text{or (ii) } m=k\text{ and } n\ge Ck^{5/2},\qquad\text{or (iii) } \beta>0\text{ and } n\ge C\beta^{-2}k^2 .
\]
Then for every real $t_0$ with $0\le t_0<mn/k$ and every $p\ge2$ the coefficients $a_p(t_0)=[(t-t_0)^p]\log F_{k,m,n}(t)$ satisfy
\[
a_p(t_0)^2<a_{p-1}(t_0)\,a_{p+1}(t_0).
\]
Since $F_{k,m,n}=F_{k,n,m}$, the same holds with $n=\max(m,n)$ and $m=\min(m,n)$ for every rectangle.
\end{theorem}

At $t_0=0$ this is the strict inequality $D_p<0$ for all $p\ge2$. Under these hypotheses the correction factor of Subsection~\ref{key:setting} does not vanish at $t=mn/k$ (Proposition~\ref{key:logU}), so this point is the first pole of $F_{k,m,n}$, and the theorem covers every nonnegative tilt at which the tilted law exists. Case (iii) is stronger than case (i) when $\beta>k^{-1/2}$. None of the three cases covers rectangles with both sides below the stated bounds. The inequality at every order is not proved here for those rectangles, except for the sizes treated in the earlier sections and the explicit range of Theorem~\ref{thm:allk}.

\subsection{Setting}\label{key:setting}

This section reuses the letters $n=\max(m,n)$, $m=\min(m,n)$, $a$, $\gamma_i$, $x$ and $z$ of Section~\ref{sec:allk}, with the same meaning, and the forward form of the transfer (Remark~\ref{clk:forward}), with $c$ in place of $d$. The correction factor called $G$ in Section~\ref{sec:allk} is called $U$ here, and $G$ denotes a region of the $z$-plane. The letters $A_i$, $B_i$, $R_i$, $J$, $\theta$, $\lambda_i$, $s_p$ and $K$ have a meaning different from that in Section~\ref{sec:allk} or are new, $w$ is defined again in Subsection~\ref{key:coef}, and $C,C_0,\dots,C_4$ denote absolute constants, unrelated to the cost $C_{k,m,n}$.

Throughout $1\le k\le m\le n$ and $n>k$, $a=m-k$, $A_i=a+i$, $M_i=mn/(kA_i)$, $\gamma_i=iM_i/n=mi/(kA_i)$ for $1\le i\le k$, and
\[
z=\frac{kt}{mn},\qquad x=\frac{k^2}{n},\qquad L_i=M_iz-1,\qquad B_i=n(1-\gamma_iz),\qquad D_i(c)=B_i+cL_i .
\]
One has $0<\gamma_i\le1$, $\gamma_k=1$, $M_i\ge M_k=n/k$, and $m/(kA_i)\le1$ (because $k(a+1)-m=(k-1)a\ge0$). For $1\le c\le i$,
\begin{equation}\label{key:Dfact}
D_i(c)=(n-c)\bigl(1-\gamma_{i,c}z\bigr),\qquad \gamma_{i,c}=\gamma_i\,\frac{1-c/i}{1-c/n},\qquad \gamma_i\Bigl(1-\frac ci\Bigr)\le\gamma_{i,c}\le\gamma_i ,
\end{equation}
as one checks by expanding both sides; in particular $\gamma_i-\gamma_{i,c}\le c\gamma_i/i$.

We use the forward form of the exact transfer, Remark~\ref{clk:forward}, which is derived from Proposition~\ref{clk:transfer}: with $P_1(0)=1$ and $P_{i+1}(c)$ for $0\le c\le i$,
\begin{equation}\label{key:transfer}
D_i(c)\,P_{i+1}(c)=B_i\,P_i(c)+(i-c+1)\,P_{i+1}(c-1)\qquad(1\le i\le k),
\end{equation}
where $P_i(i)=0$ and $P_{i+1}(-1)=0$, and
\[
F_{k,m,n}(t)=p_0\,F_0(z)\,U(z),\qquad U=\sum_{c=0}^kP_{k+1}(c),\qquad F_0(z)=\prod_{i=1}^k\frac1{1-\gamma_iz},\qquad p_0=\prod_{i=1}^k\Bigl(1-\frac in\Bigr).
\]
For $c=0$ the relation \eqref{key:transfer} reads $B_iP_{i+1}(0)=B_iP_i(0)$, and we read it as $P_{i+1}(0)=P_i(0)=1$ for every $z$; this is the value at all $z$ with $B_i\ne0$ and therefore the analytic one. We write $R_i(0)=1$ and $R_i(c)=B_i/D_i(c)$ for $1\le c\le i$.

\begin{lemma}\label{key:poles}
$U$ is a rational function of $z$ whose poles lie in the real interval $[1+1/(2k),\infty)$ when $n\ge2k$.
\end{lemma}

\begin{proof}
By \eqref{key:transfer}, $P_{i+1}(c)$ for $c\ge1$ is obtained from earlier values by one division by $D_i(c)$. If $c=i$ then $D_i(i)=n-i>0$. If $1\le c<i$, by \eqref{key:Dfact} the only zero of $D_i(c)$ is $z=1/\gamma_{i,c}$. Since $(i-1)/(a+i)$ increases in $i$, $\gamma_i(1-1/i)\le1-1/k$, so $\gamma_{i,c}\le\gamma_{i,1}\le(1-1/k)/(1-1/n)$ and $1/\gamma_{i,c}-1\ge(1/k-1/n)/(1-1/k)\ge1/(2k)$.
\end{proof}

\subsection{Stay factors}\label{key:stay}

Fix $\theta\in[0,1/64]$ and put $r_G=1+1/(32k)$ and
\[
G=\{|z|<r_G\}\cup\{|z|<9/8,\ \operatorname{Re}z<1+\theta|\operatorname{Im}z|\}.
\]
$G$ is star-shaped with respect to $0$, hence simply connected, and its closure meets the real axis in $[-9/8,r_G]$. By Lemma~\ref{key:poles}, $U$ is analytic on a neighbourhood of $\overline G$ when $n\ge2k$. Every point of $\partial G$ has modulus at least $1$.

\begin{lemma}\label{key:stay-lemma}
Let $n\ge8k$, $1\le c\le i\le k$, and $\xi^0_i=1/(n-k)+(9/8)\gamma_i/i$. Then $D_i(c)\ne0$ and $\log|R_i(c)|\le c\,\xi_i$ at the following points $z$:
\begin{enumerate}
\item[(a)] $|z|\le r$ with $1\le r\le1+1/(16k)$, with $\xi_i=\xi^0_i$;
\item[(b)] $\operatorname{Re}z\le1$ and $|z|\le9/8$, with $\xi_i=\xi^0_i$;
\item[(c)] $z=1+\delta+iy$ with $0<\delta\le\theta|y|$ and $|z|\le9/8$, with
\[
\xi_i=\xi^0_i+\varepsilon_i,\qquad \varepsilon_i=25\,\theta\,\frac{\gamma_i}{i}\,\frac{|y|}{(1-\gamma_i+|y|)^2}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{key:Dfact}, $\log|R_i(c)|=\log\frac n{n-c}+f(\gamma_i)-f(\gamma_{i,c})$ with $f(u)=\log|1-uz|$, and $\log\frac n{n-c}\le\frac c{n-c}\le\frac c{n-k}$.

(a) Here $\gamma_{i,c}r<1$, because $(1-1/k)(1+1/(16k))<1-1/n$. So $D_i(c)$ has no zero on $|z|\le r$ and $R_i(c)$ is analytic there; its modulus is largest on $|z|=r$. With $z=re^{i\varphi}$, $|R_i(c)|^2$ equals $(n/(n-c))^2(1-2\gamma_ir\cos\varphi+\gamma_i^2r^2)/(1-2\gamma_{i,c}r\cos\varphi+\gamma_{i,c}^2r^2)$, a fractional linear function of $\cos\varphi$ whose denominator does not vanish on $[-1,1]$; it is monotone, so the maximum is at $z=r$ or $z=-r$. At $z=r$, $L_i(r)\ge n/k-1\ge 7n/(8k)$. If $B_i(r)\ge0$ then $0\le B_i\le D_i(c)$; if $B_i(r)<0$ then $|B_i|=n(\gamma_ir-1)\le n/(16k)$ and $D_i(c)\ge L_i-|B_i|\ge|B_i|$. In both cases $|R_i(c)(r)|\le1$. At $z=-r$, by \eqref{key:Dfact} and the concavity of $s\mapsto\log(1+s\gamma_ir)$ on $[0,1]$,
\[
\log\frac{1+\gamma_ir}{1+\gamma_{i,c}r}\le\log(1+\gamma_ir)-\log\Bigl(1+\bigl(1-\tfrac ci\bigr)\gamma_ir\Bigr)\le\frac ci\log(1+\gamma_ir)\le\frac{c\,\gamma_ir}{i}\le\frac98\,\frac{c\gamma_i}{i}.
\]

(b) We have $f'(u)=(u|z|^2-\operatorname{Re}z)/|1-uz|^2$ wherever $1-uz\ne0$, and we show $f'(u)\le9/8$ for $0\le u\le1$. Write $x_0=\operatorname{Re}z$, $Q=|z|^2\le81/64$. If $0\le x_0\le1$, then $f'(u)\le1$ is equivalent to $1+x_0(1-2u)-u(1-u)Q\ge0$; for $u\le1/2$ the left side is at least $1-Q/4>0$, and for $u\ge1/2$ it is at least $2(1-u)-u(1-u)Q=(1-u)(2-uQ)\ge0$. If $x_0<0$, put $s=-x_0\in(0,|z|]$; then $f'(u)\le|z|$ is equivalent to $|z|+2u|z|s+u^2|z|^3-u|z|^2-s\ge0$, which is linear in $s$ and holds at $s=0$ (the value is $|z|(1-u|z|+u^2|z|^2)>0$) and at $s=|z|$ (the value is $u|z|^2+u^2|z|^3$). The only point of (b) where $1-uz$ vanishes for some $u\in[\gamma_{i,c},\gamma_i]$ is $z=1$ with $u=\gamma_i=1$, where $R_i(c)=0$. Otherwise $f(\gamma_i)-f(\gamma_{i,c})\le\frac98(\gamma_i-\gamma_{i,c})\le\frac98\,c\gamma_i/i$. Also $D_i(c)\ne0$, since $\gamma_{i,c}<1$.

(c) Put $z'=1+iy$; then $|y|\le|z|\le9/8$ and $|z'|\le|z|$, and $z'$ is a point of (b) with $\operatorname{Re}z'=1$, so the computation in (b) gives $f_{z'}'(u)\le1$. Since $f_z'(u)=\operatorname{Re}\frac{-z}{1-uz}$,
\[
f_z'(u)-f_{z'}'(u)\le\Bigl|\frac{z'}{1-uz'}-\frac z{1-uz}\Bigr|=\frac{\delta}{|1-uz|\,|1-uz'|}.
\]
We claim $|1-uw|\ge(1-u+|y|)/5$ for $w\in\{z,z'\}$ and $0\le u\le1$. If $u\le1/2$, $|1-uw|\ge1-\frac9{16}=\frac7{16}$, while $(1-u+|y|)/5\le(1+\frac98)/5<\frac7{16}$. If $u\ge1/2$, then $|\operatorname{Im}(1-uw)|=u|y|\ge|y|/2$ and $|\operatorname{Re}(1-uw)|\ge1-u-\delta\ge(1-u)-\theta|y|$; if $3|y|\ge2(1-u)$ the first bound gives the claim, and otherwise $(1-u)-\theta|y|\ge(1-u+|y|)/5$ because $4(1-u)>6|y|\ge(1+5\theta)|y|$. Hence $f'_z(u)\le1+25\theta|y|/(1-u+|y|)^2$, which for $u\le\gamma_i$ is at most $1+25\theta|y|/(1-\gamma_i+|y|)^2$. Since $y\ne0$, $1-uz\ne0$ for $u>0$. Integrating over $[\gamma_{i,c},\gamma_i]$ gives the bound.
\end{proof}

\begin{lemma}\label{key:extra}
Let $\theta=\beta/16384$. At every point of (c) with $k|y|\ge1/64$, $\sum_{i=1}^k\varepsilon_i\le0.2$.
\end{lemma}

\begin{proof}
If $\beta=0$ there is nothing to prove. Put $j=k-i$ and $\tau=1-j/m\in(0,1]$. Then $\gamma_i/i=1/(k\tau)$ and $1-\gamma_i=\beta j/(k\tau)$, so the summand of $\sum\varepsilon_i/(25\theta)$ is $\tau k|y|/(\beta j+\tau k|y|)^2$. For $j=0$ it equals $1/(k|y|)\le64$. For $1\le j\le k/2$ we have $\tau\ge1/2$ and the summand is at most $(2/k)|y|/(\beta j/k+|y|)^2$, which decreases in $j$; its sum over $j\ge1$ is at most $\int_0^\infty(2/k)|y|(\beta t/k+|y|)^{-2}dt=2/\beta$. For $j>k/2$ the summand is at most $1/(4\beta j)<1/(2\beta k)$, and there are fewer than $k/2$ such $j$. So $\sum\varepsilon_i\le25\theta(64+2.25/\beta)\le\frac{1600}{16384}+\frac{56.25}{16384}<0.2$.
\end{proof}

\subsection{The M\"obius gauge}\label{key:gauge}

For a polynomial $g(v)=\sum_jg_jv^j$ and $\rho\ge0$ put $\|g\|_\rho=\sum_j|g_j|\rho^j$. This norm is multiplicative ($\|gh\|_\rho\le\|g\|_\rho\|h\|_\rho$), increasing in $\rho$, and if $\varphi$ is a power series with $\varphi(0)=0$ and $\sum_j|\varphi_j|\rho^j\le\sigma$ then $\|g\circ\varphi\|_\rho\le\|g\|_\sigma$.

\begin{lemma}[M\"obius gauge]\label{key:gauge-lemma}
Let $n\ge16k$ and let $z$ with $|z|\ge5/8$ satisfy $D_i(c)\ne0$ for $1\le c\le i\le k$. Suppose that numbers $\xi_i\ge0$ satisfy $|R_i(c)|\le e^{c\xi_i}$ for $1\le c\le i\le k$. Put $S_{k+1}=2$ and $S_i=2\exp\sum_{j=i}^k(\xi_j+\frac1{16j})$, and suppose $S_i\le|L_i|/64$ for all $i$. Then
\[
|U-1|\le\exp\Bigl(2x+3\sum_{i=1}^k\frac{S_i}{|L_i|}\Bigr)-1 .
\]
\end{lemma}

\begin{proof}
Since $M_i\ge n/k\ge16$ and $|z|\ge5/8$, $|L_i|\ge M_i|z|-1\ge M_i/2\ge8$. Let $p_i(s)=\sum_cP_i(c)s^c$, a polynomial of degree less than $i$ with $p_i(0)=1$. Multiplying \eqref{key:transfer} by $s^c$ and summing gives
\begin{equation}\label{key:ode}
B_i\,p_i(s)=B_i\,p_{i+1}(s)+L_i\,s\,p_{i+1}'(s)-i\,s\,p_{i+1}(s)+s^2p_{i+1}'(s).
\end{equation}
Introduce $v=s/(s+L_i)$, so $s=L_iv/(1-v)$, $1+s/L_i=(1-v)^{-1}$ and $s(s+L_i)\,d/ds=L_i\,v\,d/dv$, and define the polynomial $g_{i+1}$ of degree at most $i$ by $p_{i+1}(s)=(1-v)^{-i}g_{i+1}(v)$. A direct computation turns the right side of \eqref{key:ode} into $(1-v)^{-i}(B_i+L_iv\,d/dv)g_{i+1}(v)$. On the left, write $p_i(s)=(1+s/L_{i-1})^{i-1}g_i(v')$ with $v'=s/(s+L_{i-1})$ for $i\ge2$. With $\mu_i=L_i/L_{i-1}$ one has $v'=\mu_iv/(1+(\mu_i-1)v)$ and $1-v'=(1-v)/(1+(\mu_i-1)v)$, so $(1-v)^ip_i(s)=h_i(v)$ with
\[
h_i(v)=(1-v)\bigl(1+(\mu_i-1)v\bigr)^{i-1}g_i\Bigl(\frac{\mu_iv}{1+(\mu_i-1)v}\Bigr)\quad(i\ge2),\qquad h_1(v)=1-v .
\]
Comparing coefficients of $v^j$ in $(B_i+L_iv\,d/dv)g_{i+1}=B_ih_i$ gives $D_i(j)g_{i+1,j}=B_ih_{i,j}$, that is,
\begin{equation}\label{key:diag}
g_{i+1,j}=R_i(j)\,h_{i,j}\qquad(j\ge1),\qquad g_{i+1}(0)=h_i(0)=1,
\end{equation}
the constant terms being $p_{i+1}(0)=p_i(0)=1$. Finally $U=p_{k+1}(1)=(1+1/L_k)^k\,g_{k+1}\bigl(1/(1+L_k)\bigr)$.

From $L_i-L_{i-1}=z(M_i-M_{i-1})=-zM_{i-1}/A_i$ we get $|\mu_i-1|=|z|M_{i-1}/(A_i|L_{i-1}|)\le2/A_i\le2/i$, since $|z|M_{i-1}\ge2$.

Put $\rho_i=S_i/|L_{i-1}|$ for $2\le i\le k+1$ and $\varrho_i=S_{i+1}e^{\xi_i}/|L_i|=S_ie^{-1/(16i)}/|L_i|\le1/64$. By \eqref{key:diag} and $|R_i(j)|\le e^{j\xi_i}$, $\|g_{i+1}\|_{\rho_{i+1}}\le\|h_i\|_{\varrho_i}$. For $i\ge2$ the substituted variable $\mu_iv\sum_{l\ge0}(-(\mu_i-1)v)^l$ has coefficient sum at radius $\varrho_i$ at most $|\mu_i|\varrho_i/(1-|\mu_i-1|\varrho_i)$; since $|\mu_i-1|\varrho_i\le1/(32i)$ and $(1-1/(32i))^{-1}\le e^{1/(16i)}$, this is at most $S_{i+1}e^{\xi_i}e^{1/(16i)}/|L_{i-1}|=\rho_i$. Hence
\[
\|h_i\|_{\varrho_i}\le(1+\varrho_i)\,(1+2\varrho_i/i)^{i-1}\,\|g_i\|_{\rho_i}\le e^{3\varrho_i}\|g_i\|_{\rho_i},
\]
and $\|h_1\|_{\varrho_1}=1+\varrho_1$. By induction $\|g_{k+1}\|_{\rho_{k+1}}\le\exp(3\sum_i\varrho_i)$. As $|L_k|\ge8$, $|1/(1+L_k)|\le2/|L_k|=\rho_{k+1}$, so $|g_{k+1}(1/(1+L_k))-1|\le\|g_{k+1}\|_{\rho_{k+1}}-1$, using $g_{k+1}(0)=1$. Also $|L_k|\ge M_k/2=n/(2k)$, so $|(1+1/L_k)^k-1|\le e^{k/|L_k|}-1\le e^{2x}-1$. Multiplying the two factors gives the bound.
\end{proof}

\begin{lemma}\label{key:radii}
Let $x\le1/3200$, $\theta=\beta/16384$, and let $z\in\partial G$. With $\xi_i$ as in Lemma~\ref{key:stay-lemma} (case (b) if $\operatorname{Re}z\le1$, case (a) with $r=r_G$ if $|z|=r_G$ and $\operatorname{Re}z>1$, case (c) otherwise), $S_i/|L_i|\le50(k/n)(k/i)^{3/16}\le1/64$.
\end{lemma}

\begin{proof}
Points of $\partial G$ in case (c) lie on the rays $z=1+\theta h\pm ih$ outside $|z|<r_G$ or on $|z|=9/8$; there $r_G\le|z|\le1+(1+\theta)|y|$, so $k|y|\ge1/64$, and Lemma~\ref{key:extra} gives $\sum\varepsilon_i\le0.2$. Also $\sum_{j\le k}1/(n-k)\le0.01$, $\sum_{j=i}^k1/j\le1+\log(k/i)$, and
\[
\sum_{j=i}^k\frac{\gamma_j}j=\frac mk\sum_{A=A_i}^{m}\frac1A\le\frac mk\Bigl(\frac1{A_i}+\log\frac m{A_i}\Bigr).
\]
Hence $S_i\le2e^{0.2725}(k/i)^{1/16}e^{\frac98\frac m{kA_i}}(m/A_i)^{9m/(8k)}$. Since $|L_i|\ge M_i/2=mn/(2kA_i)$,
\[
\frac{S_i}{|L_i|}\le4e^{0.2725}\,\frac kn\Bigl(\frac ki\Bigr)^{1/16}e^{9/8}\Bigl(\frac m{A_i}\Bigr)^{\frac98\frac{m-k}k}\Bigl(\frac m{A_i}\Bigr)^{1/8}
\le4e^{0.2725+9/4}\,\frac kn\Bigl(\frac ki\Bigr)^{3/16},
\]
using $m/(kA_i)\le1$, $(m/A_i)^{(m-k)/k}\le(1+k/a)^{a/k}\le e$ (equal to $1$ if $a=0$), and $m/A_i=(a+k)/(a+i)\le k/i$. Finally $4e^{2.5225}<50$, and $(k/n)(k/i)^{3/16}\le x\le1/3200$.
\end{proof}

\begin{proposition}\label{key:logU}
If $x\le1/3200$ then $U$ has no zero on $\overline G$ (for $\theta=\beta/16384$), and the branch of $\log U$ that is real on $(-9/8,r_G)$ is analytic on a neighbourhood of $\overline G$ and satisfies $|\log U|\le220\,x$ on $\overline G$.
\end{proposition}

\begin{proof}
By Lemmas~\ref{key:stay-lemma} and \ref{key:radii}, Lemma~\ref{key:gauge-lemma} applies at every point of $\partial G$ and gives $|U-1|\le\exp(2x+3\cdot50\cdot\frac{16}{13}x)-1\le e^{187x}-1\le0.061$, using $\sum_{i\le k}i^{-3/16}\le\frac{16}{13}k^{13/16}$. $U$ is analytic on a neighbourhood of $\overline G$ (Lemma~\ref{key:poles}), so the maximum principle extends the bound to $\overline G$ and, by continuity, $|U-1|<1/2$ on a neighbourhood. The principal logarithm then satisfies $|\log U|\le|U-1|/(1-|U-1|)\le187x\,e^{187x}/0.939\le220x$.
\end{proof}

In particular $F_{k,m,n}$ has no zero in $|t|<r_G\,mn/k$ when $n\ge3200k^2$. Zero-free disks for the moment generating function in rectangles of this shape, including the range $\max(m,n)\ge10k^2$, were stated earlier in \cite{TM26}; the proposition is stated here because the estimate of $\log U$ on the larger region $G$, and not the absence of zeros, is what the rest of the section uses. Lemmas~\ref{key:poles}--\ref{key:gauge-lemma} use only the exact transfer and can serve any other estimate of $U$ on a disk.

\subsection{Coefficient bounds at a tilt}\label{key:coef}

Fix $z_0\in[0,1)$, $w=1-z_0$, and the local variable $v$ with $z=z_0+wv$. Put $\Phi(v)=\log U(z_0+wv)$, $e_p=[v^p]\Phi$ (real numbers), $\theta=\beta/16384$,
\[
\Lambda_p=\min(\theta^{-1},\sqrt p)\ (\Lambda_p=\sqrt p\text{ if }\beta=0),\qquad K=\max(1,kw),\qquad \eta=\frac1{32kw},\qquad R_\theta=\bigl|1+\tfrac\theta2+\tfrac i2\bigr| .
\]
Then $\sqrt5/2\le R_\theta<9/8$ and $\Lambda_p\ge1$.

\begin{lemma}\label{key:coef-lemma}
There is an absolute constant $C_0$ such that, if $x\le1/3200$, for $j\in\{0,1,2\}$ and $p\ge1$,
\[
\bigl|[v^p](1-v)^j\Phi(v)\bigr|\le C_0\,x\,p^{-j-1}\Lambda_p^{\,j+1}e^{-p/(160K)} .
\]
\end{lemma}

\begin{proof}
Let $V=\{|v|\le1+\eta\}\cup\{|v|\le R_\theta,\ \operatorname{Re}v\le1+\theta|\operatorname{Im}v|\}$. If $v\in V$ then $z=z_0+wv\in\overline G$: in the first case $|z|\le z_0+w+1/(32k)=r_G$; in the second $|z|\le z_0+wR_\theta\le R_\theta$ and $\operatorname{Re}z-1=w(\operatorname{Re}v-1)\le\theta|\operatorname{Im}z|$. By Proposition~\ref{key:logU}, $\Phi$ is analytic on a neighbourhood of $V$ and $|\Phi|\le220x$ on $V$. By Cauchy's formula on $\partial V$,
\[
\bigl|[v^p](1-v)^j\Phi\bigr|\le\frac{220x}{2\pi}\int_{\partial V}|1-v|^j|v|^{-p-1}|dv| .
\]
If $1+\eta\ge R_\theta$, the circle $|v|=R_\theta$ lies in $V$ and we integrate over it instead; on it the integrand is at most $(17/8)^j(4/5)^{(p+1)/2}$; this is at most $C\,e^{-0.11p}\le C'p^{-3}e^{-p/160}$. Otherwise $\partial V$ consists of three parts.

\emph{Rays} $v=1+\theta h\pm ih$, $h_*\le h\le1/2$, where $h_*$ is defined by $|1+\theta h_*+ih_*|=1+\eta$; the end at $h=1/2$ lies on $|v|=R_\theta$. Here $|v|^2\ge1+X$ with $X=2\theta h+h^2\le0.26$, so $\log|v|\ge0.4X\ge0.4(\theta h+h^2)$; also $|1-v|\le1.01h$ and $|dv|\le1.01\,dh$. From $2\eta+\eta^2=2\theta h_*+(1+\theta^2)h_*^2$ we get $\eta\le\theta h_*+h_*^2$. Hence the ray integral is at most
\[
C\,e^{-0.2p\eta}\int_0^\infty h^je^{-0.2p(\theta h+h^2)}dh\le C\,e^{-0.2p\eta}\min\bigl((\theta p)^{-j-1},p^{-(j+1)/2}\bigr)=C\,e^{-0.2p\eta}p^{-j-1}\Lambda_p^{j+1}.
\]

\emph{Inner arc}: the part of $|v|=1+\eta$ with $\operatorname{Re}v-1\ge\theta|\operatorname{Im}v|$. Its length is at most $\pi h_*$, on it $|1-v|\le\eta+\frac\pi2h_*\le3h_*$, and since $\eta<R_\theta-1<1/8$, $2.125\,\eta\ge2\eta+\eta^2\ge2\theta h_*+h_*^2$, so $\eta\ge0.47(\theta h_*+h_*^2)$. With $\log(1+\eta)\ge0.94\eta$, the integrand is at most $(3h_*)^je^{-0.4p\eta}e^{-0.25p(\theta h_*+h_*^2)}$, and $\sup_{h>0}h^{j+1}e^{-0.25p(\theta h+h^2)}\le C\min((\theta p)^{-j-1},p^{-(j+1)/2})$.

\emph{Outer arc}: the part of $|v|=R_\theta$ with $\operatorname{Re}v\le1+\theta|\operatorname{Im}v|$, bounded as in the first case.

Since $\eta=1/(32kw)$, $e^{-0.2p\eta}\le e^{-p/(160kw)}\le e^{-p/(160K)}$ when $kw\ge1$; when $kw<1$ we have $\eta>1/32$ and $e^{-0.2p\eta}\le e^{-p/160}$. The outer contributions are at most $Cp^{-3}e^{-p/160}\le Cp^{-j-1}\Lambda_p^{j+1}e^{-p/(160K)}$. Adding the parts proves the lemma.
\end{proof}

Write $E_p=p\,e_p$. Applying the lemma with $j=0,1,2$ to $e_p$, $e_{p+1}-e_p=[v^{p+1}](1-v)\Phi$ and $e_{p+1}-2e_p+e_{p-1}=[v^{p+1}](1-v)^2\Phi$, and using
\begin{gather*}
E_{p+1}-E_p=(p+1)(e_{p+1}-e_p)+e_p,\\
E_{p+1}-2E_p+E_{p-1}=p\,(e_{p+1}-2e_p+e_{p-1})+(e_{p+1}-e_p)+(e_p-e_{p-1}),
\end{gather*}
$\Lambda_{p\pm1}\le\sqrt2\Lambda_p$ and $\Lambda_p\ge1$, we obtain with an absolute constant $C_1$, for $p\ge2$ and $\Theta_p=x\,e^{-p/(160K)}$,
\begin{equation}\label{key:Ebounds}
|E_q|\le C_1\Lambda_p\Theta_p\ (q=p,p\pm1),\qquad |E_{p\pm1}-E_p|\le C_1\frac{\Lambda_p^2}p\Theta_p,\qquad |E_{p+1}-2E_p+E_{p-1}|\le C_1\frac{\Lambda_p^3}{p^2}\Theta_p .
\end{equation}

\subsection{The product part}\label{key:product}

Near $v=0$, $\log F_{k,m,n}=\log p_0+\log F_0(z_0)-\sum_i\log(1-\lambda_iv)+\Phi(v)$ with
\[
\lambda_i=\frac{\gamma_iw}{1-\gamma_iz_0}\in(0,1],\qquad \lambda_k=1 .
\]
So $p[v^p]\log F_{k,m,n}=s_p+E_p$ with $s_p=\sum_i\lambda_i^p\ge1$. With $d=k-i$ and $\varkappa=\beta/w$ one computes $(1-\gamma_i)/\gamma_i=\beta d/(k-d)$, hence
\begin{equation}\label{key:lambda}
\lambda_{k-d}=\frac1{1+\psi_d},\qquad \psi_d=\frac{\varkappa d}{k-d}\qquad(0\le d\le k-1).
\end{equation}
The sequence $\psi_d$ is convex in $d$ with $\psi_0=0$.

\begin{lemma}\label{key:sums}
There is an absolute constant $C_2$ such that for $p\ge4$ and $j\in\{1,2\}$
\[
\sum_i\lambda_i^{p-1}(1-\lambda_i)^j\le C_2\,s_p\,p^{-j}.
\]
\end{lemma}

\begin{proof}
By \eqref{key:lambda}, $\lambda^{p-1}(1-\lambda)^j=\psi^j(1+\psi)^{-p-j+1}\le\psi^j(1+\psi)^{-p}=:\chi(\psi)$ and $\lambda^p=(1+\psi)^{-p}$. If $\varkappa=0$ the left side is $0$. Let $J\ge1$ be the number of $d$ with $\psi_d<1/p$. These terms contribute at most $p^{-j}s_p$ to the left side and at least $J(1+1/p)^{-p}\ge J/e$ to $s_p$. If $J<k$, convexity and $\psi_0=0$ give $\psi_{d+1}-\psi_d\ge\psi_J-\psi_{J-1}\ge\psi_J/J\ge1/(pJ)$ for $d\ge J-1$, so the remaining points $\psi_d$ are spaced at least $1/(pJ)$ apart. The function $\chi$ increases on $[0,j/(p-j)]$ and decreases afterwards, so the sum of $\chi$ over points spaced at least $h$ apart is at most $h^{-1}\int_0^\infty \chi+\max \chi$. Here $\int_0^\infty \chi=j!/((p-1)\cdots(p-1-j))\le Cp^{-j-1}$ and $\max \chi\le(j/(p-j))^j\le Cp^{-j}$. The remaining terms are therefore at most $C(J+1)p^{-j}\le2eC\,s_p\,p^{-j}$.
\end{proof}

\begin{lemma}\label{key:slow}
Let $kw>1$, $H=p/(kw)$. Then $s_p\ge(4e)^{-1}\bigl(1+\min(k,1/(H\beta))\bigr)$, with $1/(H\beta)=\infty$ if $\beta=0$.
\end{lemma}

\begin{proof}
For $d\le k/2$, $\psi_d\le2\varkappa d/k$, which is at most $1/p$ when $d\le k/(2p\varkappa)=1/(2H\beta)$. Each such $d$ gives a term $(1+\psi_d)^{-p}\ge1/e$, and the number of integers in $[0,Y]$, $Y=\frac12\min(k,1/(H\beta))$, is at least $(1+Y)/2$.
\end{proof}

\subsection{The determinant}\label{key:det}

Put $\mathcal B_q=s_q+E_q=q[v^q]\log F_{k,m,n}$. Since $z-z_0=k(t-t_0)/(mn)=wv$, $a_q(t_0)=(k/(mnw))^q\,\mathcal B_q/q$, so
\[
a_{p-1}(t_0)a_{p+1}(t_0)-a_p(t_0)^2=\Bigl(\frac k{mnw}\Bigr)^{2p}\frac{N(\mathcal B)}{p^2(p^2-1)},\qquad N(\mathcal B)=\mathcal B_p^2+p^2\bigl(\mathcal B_{p-1}\mathcal B_{p+1}-\mathcal B_p^2\bigr).
\]
By the Cauchy--Schwarz inequality $s_{p-1}s_{p+1}\ge s_p^2$, so $N(s)\ge s_p^2$. We must show $N(\mathcal B)>0$.

\begin{lemma}[small orders]\label{key:small}
There is an absolute $x_1>0$ such that $N(\mathcal B)>0$ for $p\in\{2,3\}$ when $x\le x_1$.
\end{lemma}

\begin{proof}
By \eqref{key:Ebounds} (or directly by Lemma~\ref{key:coef-lemma} with $j=0$), $|E_q|\le2C_0x$ for $q\le4$. Take $x_1\le1/3200$ with $2C_0x_1\le1/72$. Then $\mathcal B_q=s_q(1+\epsilon_q)$ with $|\epsilon_q|\le\epsilon_0:=1/72\le1/(8p^2)$, as $s_q\ge1$, and
\[
\frac{\mathcal B_{p-1}\mathcal B_{p+1}}{\mathcal B_p^2}\ge\frac{s_{p-1}s_{p+1}}{s_p^2}\Bigl(\frac{1-\epsilon_0}{1+\epsilon_0}\Bigr)^2\ge1-4\epsilon_0\ge1-\frac1{2p^2}>\frac{p^2-1}{p^2},
\]
which is $N(\mathcal B)>0$.
\end{proof}

For $p\ge4$ write $s=s_p$, $s_{p-1}=s+\sigma_-$, $s_{p+1}=s-\sigma_+$, $\omega=\sigma_--\sigma_+$, and $E=E_p$, $E_{p-1}=E+\alpha_-$, $E_{p+1}=E+\alpha_+$. Then $\sigma_-=\sum\lambda^{p-1}(1-\lambda)$, $\sigma_+=\sum\lambda^p(1-\lambda)\le\sigma_-$ and $\omega=\sum\lambda^{p-1}(1-\lambda)^2$, so by Lemma~\ref{key:sums}
\begin{equation}\label{key:sig}
0\le\sigma_+\le\sigma_-\le C_2s/p,\qquad 0\le\omega\le C_2s/p^2 .
\end{equation}
Expanding,
\[
N(\mathcal B)-N(s)=2sE+E^2+p^2\bigl[(s+E)(\alpha_-+\alpha_+)+E\,\omega+\sigma_-\alpha_+-\sigma_+\alpha_-+\alpha_-\alpha_+\bigr].
\]
Put $Z=\Lambda_p^3\Theta_p/s$. By \eqref{key:Ebounds}, \eqref{key:sig}, $s\ge1$ and $\Lambda_p\ge1$, each term divided by $s^2$ is at most an absolute multiple of $Z$ or of $Z^2$: $2|E|/s\le2C_1Z$; $p^2|\alpha_-+\alpha_+|/s\le C_1Z$; $p^2|E||\alpha_-+\alpha_+|/s^2\le C_1^2Z^2$; $p^2|E|\omega/s^2\le C_1C_2Z$; $p^2(\sigma_-|\alpha_+|+\sigma_+|\alpha_-|)/s^2\le2C_1C_2Z$; $(E^2+p^2|\alpha_-\alpha_+|)/s^2\le2C_1^2Z^2$. Hence
\begin{equation}\label{key:rel}
|N(\mathcal B)-N(s)|\le C_3\,(Z+Z^2)\,s^2
\end{equation}
with an absolute $C_3$, and $N(\mathcal B)>0$ as soon as $Z\le z_*:=\min(1,1/(4C_3))$.

\begin{lemma}\label{key:Zbound}
With an absolute constant $C_4$, for all $p\ge4$ and $z_0\in[0,1)$,
\[
Z\le C_4\,x\cdot\begin{cases}k&\text{always},\\ \sqrt k&\text{if }\beta=0,\\ \beta^{-2}&\text{if }\beta>0.\end{cases}
\]
\end{lemma}

\begin{proof}
Recall $Z=x\Lambda_p^3e^{-p/(160K)}/s_p$ and $\Lambda_p\le16384\min(\beta^{-1},\sqrt p)$. If $kw\le1$ then $K=1$ and $Z\le xp^{3/2}e^{-p/160}\le Cx$. Let $kw>1$, $H=p/(kw)$, so $e^{-p/(160K)}=e^{-H/160}$ and $p\le Hk$.

If $\beta=0$ or $H\beta k\le1$, Lemma~\ref{key:slow} gives $s_p\ge k/(4e)$, and $\Lambda_p^3\le(Hk)^{3/2}$, so $Z\le Cx\,H^{3/2}e^{-H/160}\sqrt k\le Cx\sqrt k$. If moreover $\beta>0$: for $\beta\ge1/k$ use instead $\Lambda_p^3\le C\beta^{-3}$, giving $Z\le Cx\beta^{-3}/k\le Cx\beta^{-2}$; for $\beta<1/k$, $\sqrt k\le\beta^{-1/2}\le\beta^{-2}$.

If $\beta>0$ and $H\beta k>1$, Lemma~\ref{key:slow} gives $1/s_p\le4eH\beta$, so $Z\le Cx\,He^{-H/160}\min(\beta^{-2},\beta p^{3/2})$. The minimum is at most $\beta^{-2}$, and it is at most $p$ (compare $\beta$ with $p^{-1/2}$), hence at most $Hk$. So $Z\le Cx\beta^{-2}$ and $Z\le Cx\,H^2e^{-H/160}k\le Cxk$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{key:thm}]
Let $C$ be so large that each hypothesis implies $x\le x_1$ (Lemma~\ref{key:small}; $x_1\le1/3200$, so also $n\ge2k$ and Proposition~\ref{key:logU} applies) and $C_4xk\le z_*$, $C_4x\sqrt k\le z_*$ when $\beta=0$, $C_4x\beta^{-2}\le z_*$ when $\beta>0$, respectively; this is possible because $\beta\le1$. For $p\in\{2,3\}$ apply Lemma~\ref{key:small}; for $p\ge4$, Lemma~\ref{key:Zbound} gives $Z\le z_*$ and \eqref{key:rel} gives $N(\mathcal B)\ge s_p^2-|N(\mathcal B)-N(s)|\ge s_p^2/2>0$. In both cases $a_{p-1}(t_0)a_{p+1}(t_0)-a_p(t_0)^2>0$.
\end{proof}

The constants $C_0,\dots,C_4$, $x_1$ and $C$ are absolute and could be made explicit along the proof; this has not been done. The proof uses no computation. Computer evaluation of $\log U$ and of its weighted Taylor coefficients for $k\le34$, $m\in\{k,k+1,2k,10k,n\}$, $n$ between $3200k^2$ and $20000k^2$ and tilts $z_0$ from $0$ to $0.999$ agrees with Lemmas~\ref{key:stay-lemma}--\ref{key:Zbound}; it is only a check (programs \texttt{keyhole\_bounds\_check.py} and \texttt{keyhole\_coefficients\_check.py}).

\paragraph{Remark (a coefficient criterion for Conjecture~11).}\label{bdry:remark}
Fix $k$, put $a=m-k\ge0$, $b=n-k>0$, $z=kt/(mn)$ and $s=(1+z)/(1-z)$, so that $|z|<1$ exactly when $\operatorname{Re}s>0$.
Multiplying the forward form of the transfer (Remark~\ref{clk:forward}, with $c$ in place of $d$) by $2k(a+i)/(1-z)$ gives, for $1\le c\le i\le k$, with $\pi_1(0)=\pi_{i+1}(0)=1$ and $\pi_i(c)=0$ for $c\ge i$,
\[
H_{i,c}\,\pi_{i+1}(c)=E_i\,\pi_i(c)+k(a+i)(i-c+1)(1+s)\,\pi_{i+1}(c-1),
\]
where $E_i=2nmi+na(k-i)(1+s)$ and $H_{i,c}=2nm(i-c)+\{na(k-i)+c\,(k(k-i)+mb)\}(1+s)$. Then
$\Phi_k=\sum_c\pi_{k+1}(c)\prod_{i,c}H_{i,c}$ is a polynomial in $a,b,s$ with nonnegative integer coefficients, of exact degree $k(k+1)/2$ in $s$ with positive leading coefficient, and $F_{k,m,n}(mnz/k)$ equals $\Phi_k(a,b,s)$ times a factor without zeros in $|z|\le1$ that is analytic there except for a pole at $z=1$. If every coefficient of $\Phi_k(a,b,iy)\,\Phi_k(a,b,-iy)$, as a polynomial in $a$, $b$ and $y^2$, is nonnegative, then $|\Phi_k(a,b,iy)|\ge\Phi_k(a,b,0)>0$ for real $a\ge0$, $b>0$, $y$, so no zero of $\Phi_k$ crosses the imaginary axis as $b$ varies over $(0,\infty)$, and none enters from infinity. As $b\to\infty$, $b^{-k(k+1)/2}\Phi_k$ tends to $\prod_{i,c}\{2m(i-c)+(a(k-i)+cm)(1+s)\}$, whose zeros are real and at most $-1$. Hence $\Phi_k$ has no zero with $\operatorname{Re}s\ge0$, and $F_{k,m,n}$ has no zero in $|t|\le mn/k$ when $\max(m,n)>k$; the square $m=n=k$ follows for the open disk by letting $n\downarrow k$ in the transfer and Hurwitz's theorem. So the sign condition for a given $k$ implies \cite[Conjecture~11]{W26} for that $k$ on every rectangle. This criterion is in the public notes \cite{TM26}, which state that its boundary faces hold for every $k$, report verifying it by exact computation for $11\le k\le14$, and state Conjecture~11 on every rectangle for $4\le k\le14$. Whether the sign condition holds for every $k$ is open, and so is Conjecture~11 in general.

\section{Bounded positive slack: all orders and all tilts at linear width}\label{rat:sec}

This section proves the following theorem. Its constant is not given numerically.

\begin{theorem}\label{rat:thm}
Let $\eta>0$ and $M>1+\eta$. There is a constant $C=C(\eta,M)$ with the following property. Let $1\le k\le m\le n$ with
\[
(1+\eta)k\le m\le Mk\qquad\text{and}\qquad n\ge Ck .
\]
Then for every real $t_0$ with $0\le t_0<mn/k$ and every $p\ge2$, $a_p(t_0)^2<a_{p-1}(t_0)\,a_{p+1}(t_0)$.
\end{theorem}

Since $F_{k,m,n}=F_{k,n,m}$, the theorem covers every rectangle whose smaller side lies between $(1+\eta)k$ and $Mk$ and whose larger side is at least $C(\eta,M)k$. Theorem~\ref{key:thm} needs $n\ge C\beta^{-2}k^2$ in this range; here the width is linear in $k$. What is new in this section: the region $G'$ and the stay bounds on it (Lemma~\ref{rat:stay}); an estimate of $\log U$ away from $z=1$ at linear width (Proposition~\ref{rat:away-b}); an estimate of $\log U$ near $z=1$ that grows with $|1-z|$ (Proposition~\ref{rat:near}); and the weighted coefficient bound (Lemma~\ref{rat:coef}). The proof of the determinant step is that of Subsection~\ref{key:det}, with the weighted bounds in place of \eqref{key:Ebounds}.

\subsection{Notation and constants}\label{rat:not}
We keep the notation of Subsection~\ref{key:setting}: $a=m-k$, $A_i=a+i$, $M_i=mn/(kA_i)$, $\gamma_i=mi/(kA_i)$, $z=kt/(mn)$, $B_i=n(1-\gamma_iz)$, $L_i=M_iz-1$, $D_i(c)=B_i+cL_i$, $R_i(c)=B_i/D_i(c)$, the forward rows $P_i(c)$ of \eqref{key:transfer} and $U=\sum_cP_{k+1}(c)$. Put
\[
\delta=\frac kn,\qquad \ell_i=k-i,\qquad \eta'=\frac{\eta}{1+\eta},\qquad \kappa=\frac1{3(M-1)},\qquad \tau_i=\frac{L_i}{B_i},\qquad \vartheta_i=\frac1{B_i},
\]
the last two wherever $B_i\ne0$; then $R_i(c)=1/(1+c\tau_i)$. We also use $R_i(c)$ for integers $c>i$ (``formal'' degrees), defined by the same formula whenever $D_i(c)\ne0$. For a power series $f(X)=\sum_df_dX^d$ we write $[X^d]f=f_d$ and $\|f\|_\rho=\sum_d|f_d|\rho^d$ as in Subsection~\ref{key:gauge}. Formal logarithms are taken of power series with constant term $1$.

In this section the hypothesis $m\ge(1+\eta)k$ is used through the following facts. Since $k\le m/(1+\eta)$, $a\ge\eta'm\ge\eta'k$. Hence, for $1\le i\le k$,
\begin{equation}\label{rat:facts}
\frac{\gamma_i}{i}=\frac m{kA_i}\le\frac1{\eta'k},\qquad \frac nk\le M_i\le\frac n{\eta'k},\qquad 1-\gamma_i=\frac{a\ell_i}{kA_i}\in\Bigl[\frac{\eta'\ell_i}k,\frac{\ell_i}k\Bigr].
\end{equation}
The hypothesis $m\le Mk$ gives $a/m\le1-1/M=1/(1+3\kappa)$. The letters $C,c$ with or without indices denote positive constants that depend only on $\eta$ and $M$, unless other dependence is stated; they are unrelated to the cost $C_{k,m,n}$. Fix
\[
\theta=\frac{\eta'}{16384},\qquad \nu=\frac\theta{16},\qquad R_0=\frac{17}{16},\qquad
G'=\{|z|<1+\nu/k\}\cup\{|z|<R_0,\ \operatorname{Re}z<1+\theta|\operatorname{Im}z|\}.
\]
$G'$ is star-shaped with respect to $0$ (for the second set, if $\operatorname{Re}z\ge0$ and $0\le s\le1$ then $\operatorname{Re}(sz)\le s+\theta|\operatorname{Im}(sz)|$), and $\overline{G'}\cap\mathbb R=[-R_0,1+\nu/k]$. By Lemma~\ref{key:poles}, if $n\ge2k$ then $U$ is analytic on a neighbourhood of $\overline{G'}$, because $\nu<1/2$.

\begin{lemma}[stay factors on $\overline{G'}$]\label{rat:stay}
Let $n\ge8k$ and $z\in\overline{G'}$. Then $D_i(c)\ne0$ for $1\le c\le i\le k$, and there are numbers $\xi_i\ge0$ with $|R_i(c)|\le e^{c\xi_i}$ for $1\le c\le i\le k$ and
\[
\text{(a) }\ \sum_{i=1}^k\xi_i\le C_{\rm st},\qquad\text{(b) }\ \xi_i\le C_{\rm st}\Bigl(\frac1k+\frac1{1+k|1-z|}\Bigr)\quad(1\le i\le k).
\]
\end{lemma}

\begin{proof}
Take $\xi_i$ from Lemma~\ref{key:stay-lemma}: case (a) with $r=1+\nu/k\le1+1/(16k)$ if $|z|\le1+\nu/k$; case (b) if $\operatorname{Re}z\le1$; case (c), with our $\theta\le1/64$, otherwise. In cases (a) and (b), $\xi_i=\xi^0_i\le\frac1{n-k}+\frac98\frac1{\eta'k}\le\frac2{\eta'k}$ by \eqref{rat:facts}, which gives (a) and (b). In case (c), $z=1+\delta'+\mathrm iy$ with $0<\delta'\le\theta|y|$ and $|z|>1+\nu/k$; since $|z|\le1+|z-1|\le1+(1+\theta)|y|$, we have $k|y|\ge\nu/2$, and $|1-z|\le2|y|$. Then $\varepsilon_i\le25\theta\frac{\gamma_i}{i|y|}\le\frac{50\theta}{\eta'k|y|}\le\frac{100\theta}{\eta'}\min\Bigl(\frac2\nu,\frac{1}{k|1-z|}\cdot2\Bigr)$, which is at most $C(1+k|1-z|)^{-1}$; this gives (b). For (a), the proof of Lemma~\ref{key:extra} (whose computation uses only $\theta\le\beta/16384$, true here since $\beta=a/m\ge\eta'$) gives $\sum_i\varepsilon_i\le25\theta\bigl(1/(k|y|)+2.25/\beta\bigr)\le25\theta(2/\nu+3/\eta')\le801$.
\end{proof}

\subsection{The region away from \texorpdfstring{$z=1$}{z=1}}\label{rat:awaysec}
For $\theta_0\in(0,1/64]$ and $D_0\in(0,1/16]$ put
\[
\mathcal A_{\theta_0}(D_0)=\{z:\ |z|\le R_0,\ |1-z|\ge D_0,\ \operatorname{Re}z\le1+\theta_0|\operatorname{Im}z|\}.
\]
This set is closed, connected, and contains $[-R_0,1-D_0]$.

\begin{proposition}[away from the pole]\label{rat:away-b}
For all $\theta_0\in(0,1/64]$ and $D_0\in(0,1/16]$ there are $C_A$ and $k_A$, depending only on $\theta_0$, $D_0$ and $\eta$, such that for all integers $k_A\le k\le m\le n$ with $m\ge(1+\eta)k$ and $n\ge C_Ak$: $U$ has no zero on $\mathcal A_{\theta_0}(D_0)$, and the continuous logarithm $\mathcal L$ of $U$ on $\mathcal A_{\theta_0}(D_0)$ that is real at $z=0$ satisfies $|\mathcal L(z)|\le C_Ak^2/n$.
\end{proposition}

The continuous logarithm is unique because the set is connected. The hypothesis $m\ge(1+\eta)k$ enters through \eqref{rat:facts}; for $m$ close to $k$ the proof below does not apply, because then $\gamma_i/i$ is of order $1/i$ and not $1/k$.

We use the forward rows as polynomials, $P_i(X)=\sum_cP_i(c)X^c$, so that $P_1=1$, $P_i(0)=1$, $\deg P_i<i$, and $U=P_{k+1}(1)$. Dividing \eqref{key:transfer} by $B_i\ne0$ gives
\begin{equation}\label{rat:coefrec}
(1+c\tau_i)\,P_{i+1}(c)=P_i(c)+(i-c+1)\,\vartheta_i\,P_{i+1}(c-1)\qquad(c\ge1),
\end{equation}
which holds for every $c\ge1$ (for $c>i$ both sides vanish), that is, $P_i=(1+\tau_iX\partial_X)P_{i+1}-\vartheta_i(iX-X^2\partial_X)P_{i+1}$.

\begin{lemma}[formal logarithm without gauge]\label{rat:envA}
Let $1\le H\le k$ and suppose that, at some point $z$, $B_i\ne0$, $|\tau_i|\le C_\tau/k$ and $|\vartheta_i|\le C_\vartheta/n$ for $1\le i\le k$, and $HC_\tau\le k/2$. Let $h_i=\log P_i$ (formal). There are $A,K,B>0$ depending only on $C_\tau,C_\vartheta$ such that, if $K\delta e^{2B}\le1/4$,
\[
|h_{i,d}|\le A\,i\,(K\delta)^d e^{Bdi/k}d^{-3}\qquad(1\le d\le H,\ 1\le i\le k+1).
\]
\end{lemma}

\begin{proof}
Since $P_i/P_{i+1}=1-\Theta_i$ with $\Theta_i=i\vartheta_iX-(\tau_i+\vartheta_iX)Xh_{i+1}'$, we have $h_i=h_{i+1}+\log(1-\Theta_i)$, that is,
\begin{equation}\label{rat:logrecA}
(1+d\tau_i)h_{i+1,d}=h_{i,d}+[X^d]\Bigl(i\vartheta_iX-\vartheta_iX^2h_{i+1}'+\sum_{r\ge2}\frac{\Theta_i^r}r\Bigr).
\end{equation}
The coefficients $\Theta_{i,1}=i\vartheta_i-\tau_ih_{i+1,1}$ and $\Theta_{i,j}=-j\tau_ih_{i+1,j}-(j-1)\vartheta_ih_{i+1,j-1}$ ($j\ge2$) involve $h_{i+1}$ only in degrees $\le j$, so the right side of \eqref{rat:logrecA} involves $h_{i+1}$ only in degrees $<d$, and \eqref{rat:logrecA} determines $h_{i+1,d}$ by induction on $d$. For $d\le H$, $|d\tau_i|\le1/2$, so $|1+d\tau_i|^{-1}\le e^{2C_\tau d/k}\le e$.

We use $\omega_j=j^{-2}$: $\sum_{j=1}^{d-1}\omega_j\omega_{d-j}\le C_\omega\omega_d$ with $C_\omega=8\sum_{j\ge1}j^{-2}<14$ (split at $j=d/2$). Hence if $|f_j|\le s\rho^jj^{-2}$ for $j\ge1$ and $f_0=0$, then $|[X^d]f^r|\le s^rC_\omega^{r-1}\rho^dd^{-2}$, and $|[X^d]\sum_{r\ge2}f^r/r|\le2C_\omega s^2\rho^dd^{-2}$ when $C_\omega s\le1/2$.

Write $E_{i,d}=Ai(K\delta)^de^{Bdi/k}d^{-3}$, $B=2C_\tau+1$, $c_0=1-e^{-1}$, and fix $i$; assume the bound for $h_i$, and for $h_{i+1,j}$ with $j<d$. Put $\rho=K\delta e^{B(i+1)/k}$ and $u=(i+1)/k\le2$. Then for $j<d$, using $\delta\le\rho/K$,
\[
j|\tau_i|E_{i+1,j}\le C_\tau Au\,\rho^jj^{-2},\quad (j-1)|\vartheta_i|E_{i+1,j-1}\le4C_\vartheta Au\,K^{-1}\rho^jj^{-2},\quad i|\vartheta_i|\le C_\vartheta u\delta\le C_\vartheta uK^{-1}\rho ,
\]
so $|\Theta_{i,j}|\le\sigma u\rho^jj^{-2}$ with $\sigma=C_\tau A+C_\vartheta(4A+1)/K$. The term $h_{i,d}$, multiplied by $(1+d\tau_i)^{-1}$, is at most $e^{2C_\tau d/k}E_{i,d}$, and
\[
E_{i+1,d}-e^{2C_\tau d/k}E_{i,d}=A\rho^dd^{-3}\bigl[(i+1)-i\,e^{-d/k}\bigr]\ge A\rho^dd^{-3}\bigl(1+c_0id/k\bigr),
\]
since $d\le k$. The other terms of \eqref{rat:logrecA}, multiplied by $|1+d\tau_i|^{-1}\le3$, must be at most this margin. Each is at most one third of it under the following choices. Nonlinear term: $3\cdot2C_\omega\sigma^2u^2\rho^dd^{-2}$; since $u^2d\le(8/c_0)(1+c_0id/k)$, it suffices that $\sigma\le1/(4C_\omega)$ and $\sigma^2\le c_0A/(144C_\omega)$. Shifted term ($d\ge2$): $3(d-1)|\vartheta_i|E_{i+1,d-1}\le12C_\vartheta AuK^{-1}\rho^dd^{-2}$; since $ud\le(4/c_0)(1+c_0id/k)$, it suffices that $K\ge144C_\vartheta/c_0$. Source ($d=1$): $3i|\vartheta_i|\le6C_\vartheta\delta\le6C_\vartheta\rho/K$; it suffices that $AK\ge18C_\vartheta$. These hold if first $A\le c_0/(600C_\omega(1+C_\tau)^2)$ and then $K$ is large. Since $h_1=0$, induction on $i$ and $d$ proves the lemma.
\end{proof}

\begin{lemma}[truncation]\label{rat:trunc}
Let $P$ be a polynomial with $P(0)=1$, $H\ge1$, and $J=\sum_{d=1}^H([X^d]\log P)X^d$. If $\rho>0$ and $|X_0|\le\rho/2$, then
\[
|P(X_0)-e^{J(X_0)}|\le2^{-H}\bigl(\|P-1\|_\rho+e^{\|J\|_\rho}-1\bigr).
\]
\end{lemma}

\begin{proof}
$e^J-P=P(e^{J-\log P}-1)$ has no terms of degree $\le H$, because $J-\log P$ has none. So $|P(X_0)-e^{J(X_0)}|\le2^{-H}\|P-e^J\|_\rho\le2^{-H}(\|P-1\|_\rho+\|e^J-1\|_\rho)$, and $\|e^J-1\|_\rho\le e^{\|J\|_\rho}-1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{rat:away-b}]
Write $\mathcal A=\mathcal A_{\theta_0}(D_0)$ and let $n\ge16k$. \emph{Bounds on $\mathcal A$.} If $\operatorname{Re}z\le1$, the distance from $z$ to $[1,\infty)$ is $|1-z|\ge D_0$; if $\operatorname{Re}z>1$ it is $|\operatorname{Im}z|\ge|1-z|/\sqrt{1+\theta_0^2}\ge D_0/2$. For $0<\gamma\le1/2$, $|1-\gamma z|\ge1-R_0/2\ge15/32$; for $1/2<\gamma\le1$, $|1-\gamma z|=\gamma|1/\gamma-z|\ge D_0/4$. So $|1-\gamma_iz|\ge c_1:=D_0/4$, $B_i\ne0$, $|\vartheta_i|\le1/(c_1n)$, and by \eqref{rat:facts} $|\tau_i|\le(R_0M_i+1)/(c_1n)\le2/(c_1\eta'k)$. Points of $\mathcal A$ with $\operatorname{Re}z\le1$ are in case (b) of Lemma~\ref{key:stay-lemma}, the others in case (c) with $\theta_0$ and $|y|\ge D_0/2$, so $\varepsilon_i\le50\theta_0\gamma_i/(iD_0)$. With \eqref{rat:facts}, $|R_i(c)|\le e^{cC_0/k}$ for $1\le c\le i\le k$, with $C_0=C_0(\eta,D_0)$.

\emph{Formal part.} Put $C_\tau=2/(c_1\eta')$, $C_\vartheta=1/c_1$, $\varepsilon=\min(1,1/(2C_\tau))$, $H=\lfloor\varepsilon k\rfloor$, and take $A,K,B$ from Lemma~\ref{rat:envA}. Let $J=\sum_{d\le H}h_{k+1,d}X^d$. If $2K\delta e^{2B}\le1/2$, then $\|J\|_2\le A(k+1)\sum_d(2K\delta e^{2B})^d\le4AKe^{2B}(k+1)\delta=:C_Jk\delta$ (using $k+1\le2k$ and adjusting $C_J$).

\emph{Full norm.} Let $T_i$ be the linear map $Q\mapsto P'$ defined by $(1+c\tau_i)P'(c)=Q(c)+(i-c+1)\vartheta_iP'(c-1)$, $P'(0)=Q(0)$, for $c\le i$; so $P_{i+1}=T_iP_i$. Put $r_{k+1}=2$ and $r_i=r_{i+1}e^{C_0/k}$, so $r_i\le2e^{C_0}$. For $\deg Q<i$, with $a_c=|P'(c)|r_{i+1}^c$ and $b_c=|Q(c)|r_i^c$, the bound $|R_i(c)|r_{i+1}^c\le r_i^c$ gives
\[
a_c\le b_c+i|\vartheta_i|\,r_i\,(r_i/r_{i+1})^{c-1}a_{c-1}\le b_c+\sigma'a_{c-1},\qquad \sigma'=2e^{2C_0}\delta/c_1,
\]
since $c\le k$. If $\sigma'\le1/2$, then $\|T_iQ\|_{r_{i+1}}\le(1-\sigma')^{-1}\|Q\|_{r_i}$ and $\|T_i1-1\|_{r_{i+1}}\le\sigma'/(1-\sigma')$ (here $a_0=1$, $b_c=0$ for $c\ge1$). Since $P_{i+1}-1=T_i(P_i-1)+(T_i1-1)$ and $P_1=1$, induction gives $\|P_{k+1}-1\|_2\le2k\sigma'e^{2k\sigma'}\le C_Nk\delta e^{C_Nk\delta}$.

\emph{Conclusion.} By Lemma~\ref{rat:trunc} with $\rho=2$, $X_0=1$, and $|e^{-J(1)}|\le e^{C_Jk\delta}$,
\[
\bigl|U(z)e^{-J(1)}-1\bigr|\le2^{-H}\bigl(C_Nk\delta e^{C_Nk\delta}+C_Jk\delta e^{C_Jk\delta}\bigr)e^{C_Jk\delta}\le C_5\,\delta\,k\,2^{-H}e^{C_5k\delta}.
\]
Let $k\ge4/\varepsilon$, so $H\ge\varepsilon k/2$, and $n\ge C_Ak$, so $k\delta\le k/C_A$. If $C_5/C_A\le(\varepsilon\log2)/4$ and $k\ge k_A$ with $C_5k2^{-\varepsilon k/4}\le1$, the right side is at most $\delta\le1/2$. Then $\mathcal L=J(1)+\operatorname{Log}(U e^{-J(1)})$ is a logarithm of $U$ with $|\mathcal L|\le C_Jk\delta+2\delta$. The coefficients $h_{k+1,d}$ are rational functions of $z$ without poles on $\mathcal A$ (every division in \eqref{rat:logrecA} is by $1+d\tau_i\ne0$), so $\mathcal L$ is continuous on $\mathcal A$ and real on $\mathcal A\cap\mathbb R$, in particular at $0$. The conditions on $\delta$ used above follow from $n\ge C_Ak$ for $C_A$ large.
\end{proof}

\subsection{The region near \texorpdfstring{$z=1$}{z=1}}\label{rat:nearsec}
Fix $C_1\ge1$, to be chosen in Lemma~\ref{rat:damp}, and $D_0=\min\bigl(1/16,\eta'/4,1/(8C_1)\bigr)$. Let
\[
\mathcal N=\{z\in\overline{G'}:|1-z|\le D_0\},\qquad D=|1-z|,\qquad S=\lceil C_1(kD+1)\rceil,\qquad i^*=k-S,
\]
and $w_i=\ell_i$ for $i\le i^*$, $w_i=S+i-i^*$ for $i^*<i\le k+1$. We assume $k\ge8(C_1+1)$, so that $S\le k/4$, $i^*\ge3k/4$, and $w_i\le k$. $\mathcal N$ is the union of $\{|z|\le1+\nu/k\}\cap\{|1-z|\le D_0\}$ and $\{\operatorname{Re}(z-1)\le\theta|\operatorname{Im}z|\}\cap\{|1-z|\le D_0\}$, each star-shaped with respect to $1$, so it contains the segment $[1,z]$ for each of its points.

\begin{lemma}[geometry near $z=1$]\label{rat:geom}
Let $n\ge16k/\eta'$ and $z\in\mathcal N$. For $1\le i\le k$:
\begin{itemize}
\item[(i)] $n/(4k)\le|L_i|\le2n/(\eta'k)$ and $|\arg L_i|\le\pi/12$;
\item[(ii)] $c_2(\ell_i/k+D)\le|1-\gamma_iz|\le\ell_i/k+D$ with $c_2=\eta'/4$;
\item[(iii)] if $z\ne1$ then $B_i\ne0$, and $|1+j\tau_i|\ge\frac14(1+j|\tau_i|)$ for every integer $j\ge0$; moreover $c_3/(\ell_i+kD)\le|\tau_i|\le C_3/(\ell_i+kD)$ with $c_3=1/4$ and $C_3=8/\eta'^2$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) $L_i=M_i(z-1/M_i)$ and $z-1/M_i$ lies within $D_0+k/n\le1/8$ of $1$, with $M_i$ bounded by \eqref{rat:facts}.

(ii) The upper bound is $|(1-\gamma_i)+\gamma_i(1-z)|\le\ell_i/k+D$. For the lower bound write $1-\gamma_iz=\alpha+b$ with $\alpha=1-\gamma_i\ge\eta'\ell_i/k$ and $b=\gamma_i(1-z)$. If $\operatorname{Re}z\le1$, the angle between $\alpha$ and $b$ is at most $\pi/2$; if $z=1+\delta'+\mathrm iy$ with $0<\delta'\le\theta|y|$ it is at most $\pi/2+\theta$. In both cases $|\alpha+b|\ge\cos(\pi/4+\theta/2)(\alpha+|b|)\ge\frac12(1-\gamma_i+\gamma_iD)$. If $\gamma_i\ge1/2$ this is at least $\frac{\eta'}4(\ell_i/k+D)$. If $\gamma_i<1/2$, then $\ell_i/k\ge1-\gamma_i>\frac12\ge D$ by \eqref{rat:facts}, so it is at least $\frac12(1-\gamma_i)\ge\frac{\eta'}2\frac{\ell_i}k\ge\frac{\eta'}4\bigl(\frac{\ell_i}k+D\bigr)$. The remaining points have $\operatorname{Re}z>1$, $|z|\le1+\nu/k$ and $\delta'>\theta|y|$, so $|y|<\nu/(\theta k)$ and $D\le(1+1/\theta)\nu/k\le1/(8k)$. For $i<k$, $\operatorname{Re}(1-\gamma_iz)\ge\eta'\ell_i/k-\nu/k\ge\eta'\ell_i/(2k)\ge\frac{\eta'}4(\ell_i/k+D)$, since $\nu\le\eta'/2$ and $\ell_i\ge1\ge8kD$. For $i=k$, $|1-z|=D$.

(iii) $B_i=0$ only at $z=1/\gamma_i\ge1$ real; for $i<k$, $1/\gamma_i-1\ge1-\gamma_i\ge\eta'/k>\nu/k$, so in $\mathcal N$ this happens only for $i=k$, $z=1$. If $\operatorname{Re}z\le1$, or $z$ is a point of the wedge with $\operatorname{Re}z>1$, then $|\arg(1-\gamma_iz)|\le\pi/2+\theta$, so the angle between $1$ and $j\tau_i$ is at most $\pi/2+\theta+\pi/12\le2\pi/3$ and $|1+j\tau_i|\ge\cos(\pi/3)(1+j|\tau_i|)$, using $|x+y|\ge\cos(\phi/2)(|x|+|y|)$ when the angle between $x,y$ is $\phi$. For the remaining points and $i<k$, $\operatorname{Re}(1-\gamma_iz)>0$ by the proof of (ii), and the same holds. For the remaining points and $i=k$, $|\tau_k|=|L_k|/(nD)\ge2$, so $|1+j\tau_k|\ge j|\tau_k|-1\ge\frac14(1+j|\tau_k|)$ for $j\ge1$. The bounds on $|\tau_i|=|L_i|/(n|1-\gamma_iz|)$ follow from (i) and (ii).
\end{proof}

\begin{lemma}[consequences]\label{rat:Rbounds}
Let $n\ge16k/\eta'$, $z\in\mathcal N\setminus\{1\}$, $1\le i\le k$. With $C_R=40C_1C_3/c_3$, for every integer $j\ge1$
\[
|R_i(j)|\le C_R\min(1,w_i/j),\qquad |1-R_i(j)|=|j\tau_iR_i(j)|\le C_R\min(1,j/w_i).
\]
If $i>i^*$ and $1\le j\le i$, then $|R_i(j)|\le e^{jC_4/S}$ with $C_4=C_{\rm st}(1+2C_1)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{rat:geom}(iii), $|R_i(j)|\le4\min(1,1/(j|\tau_i|))\le4\min(1,(\ell_i+kD)/(c_3j))$ and $|j\tau_iR_i(j)|\le4\min(1,j|\tau_i|)\le4\min(1,C_3j/(\ell_i+kD))$. For $i\le i^*$, $\ell_i\ge S\ge C_1kD$, so $w_i=\ell_i\le\ell_i+kD\le2w_i$. For $i>i^*$, $\ell_i+kD\le2S\le2w_i$. If moreover $kD\ge1$, then $w_i\le2S+1\le10C_1kD\le10C_1(\ell_i+kD)$; if $kD<1$, then $w_i\le10C_1$ and $\min(1,j/w_i)\ge1/(10C_1)$, while $|j\tau_iR_i(j)|\le4$. This gives both bounds. The last statement is Lemma~\ref{rat:stay}(b), since $1/k\le1/S$ and $1/(1+kD)\le2C_1/S$.
\end{proof}

\begin{lemma}[damping]\label{rat:damp}
There is $C_1=C_1(\eta,M)$ such that, if $\delta\le\kappa/(2+6\kappa)$, $n\ge16k/\eta'$ and $z\in\mathcal N$, then $\operatorname{Re}\tau_i\ge(1+2\kappa)/\ell_i$ for $1\le i\le i^*$. Hence $|R_i(j)|\le(1+(1+2\kappa)j/\ell_i)^{-1}$ for every $j\ge0$.
\end{lemma}

\begin{proof}
At $z=1$, $M_i-1=(mn-kA_i)/(kA_i)$ and $n(1-\gamma_i)=na\ell_i/(kA_i)$, so
\[
\tau_i(1)=\frac{m-\delta A_i}{a\ell_i}\ge\frac{(1-\delta)m}{a\ell_i}\ge\frac{(1-\delta)(1+3\kappa)}{\ell_i}\ge\frac{1+\frac52\kappa}{\ell_i}.
\]
On the segment $[1,z]\subset\mathcal N$, $\tau_i'(\zeta)=(M_i-\gamma_i)/(n(1-\gamma_i\zeta)^2)$, and by \eqref{rat:facts} and Lemma~\ref{rat:geom}(ii) (also valid at $\zeta=1$, where $|1-\gamma_i|\ge\eta'\ell_i/k$), $|\tau_i'(\zeta)|\le k/(\eta'c_2^2\ell_i^2)$. Since $kD\le S/C_1\le\ell_i/C_1$, $|\tau_i(z)-\tau_i(1)|\le1/(\eta'c_2^2C_1\ell_i)\le\kappa/(2\ell_i)$ when $C_1\ge2/(\eta'c_2^2\kappa)$. Finally $|1+j\tau_i|\ge1+j\operatorname{Re}\tau_i$.
\end{proof}

From now on $C_1=\max\bigl(2/(\eta'c_2^2\kappa),\,(1+2\kappa)/\kappa\bigr)$. For the Möbius gauge we use the notation of the proof of Lemma~\ref{key:gauge-lemma}: $\mu_i=L_i/L_{i-1}$, $g_i$, $h_i$, with $g_1=1$, $h_1=1-v$, $g_{i+1,j}=R_i(j)h_{i,j}$, and $U=(1+1/L_k)^kg_{k+1}(v_*)$ with $v_*=1/(1+L_k)$. Put $\varepsilon_i=\mu_i-1$ and $\tilde\varphi_i(v)=v/(1+\varepsilon_iv)$, so that $h_i(v)=(1-v)(1+\varepsilon_iv)^{i-1}g_i(\mu_i\tilde\varphi_i(v))$. The computation in that proof gives $|\varepsilon_i|\le2/A_i\le2/(\eta'k)$ whenever $|z|M_{i-1}\ge4$, which holds on $\mathcal N$. The relation $g_{i+1,j}=R_i(j)h_{i,j}$ holds for every $j\ge1$ (for $j>i$ both sides vanish) at every $z\in\mathcal N$, since $D_i(j)\ne0$ by Lemma~\ref{rat:geom}(iii) (and $D_k(j)=jL_k$ at $z=1$).

\begin{lemma}[logarithm and a diagonal multiplier]\label{rat:diag}
Let $Y$ be a power series with $Y(0)=1$, $\chi=\log Y$, and $\varrho_j=1/(1+j\tau)$ with $\tau\in\mathbb C$ and $1+j\tau\ne0$ for $j\ge1$. Let $Z=1+\sum_{j\ge1}\varrho_jY_jv^j$ and $\psi=\log Z$. Define $\Theta$ with $\Theta_0=0$ by $\Theta_j=(1-\varrho_j)(\chi_j+N_j)$, where $N=\sum_{r\ge2}(-1)^r\Theta^r/r$; $N_j$ depends only on $\Theta_1,\dots,\Theta_{j-1}$. Then $\psi_j=\varrho_j(\chi_j+N_j)$ for $j\ge1$.
\end{lemma}

\begin{proof}
$Y=(1+\tau v\partial_v)Z=Z(1+\tau v\psi')$, so $\chi=\psi+\log(1+\tau v\psi')$. With $\Theta^\circ=\tau v\psi'$ this reads $(1+j\tau)\psi_j=\chi_j+N^\circ_j$, $N^\circ=\sum_{r\ge2}(-1)^r(\Theta^\circ)^r/r$, and then $\Theta^\circ_j=j\tau\psi_j=(1-\varrho_j)(\chi_j+N^\circ_j)$. By induction on $j$, $\Theta^\circ=\Theta$, and the claim follows.
\end{proof}

At $z=1$ and $i=k$ we have $R_k(j)=0$ for $j\ge1$; then $g_{k+1}=1$, and the formulas of Lemma~\ref{rat:diag} with $\varrho_j=0$ give $\psi=0$ as well. So for every $z\in\mathcal N$ and $1\le i\le k$, with $\psi_i=\log g_i$ and
\[
\chi_i=\log h_i=\sigma_i+\psi_i(\mu_i\tilde\varphi_i(v)),\qquad \sigma_i=\log(1-v)+(i-1)\log(1+\varepsilon_iv)
\]
(for $i=1$: $\chi_1=\log(1-v)$), Lemma~\ref{rat:diag} with $\varrho_j=R_i(j)$ gives $\psi_{i+1,j}=R_i(j)(\chi_{i,j}+N_{i,j})$ and $\Theta_{i,j}=(1-R_i(j))(\chi_{i,j}+N_{i,j})$.

\begin{lemma}[envelope near $z=1$]\label{rat:envN}
Let $\varepsilon_N=\min(\eta'/4,1/2)$ and $H=\lfloor\varepsilon_Nk\rfloor$. There are $A,K,B,B'>0$ such that, if $\delta\le\kappa/(2+6\kappa)$, $n\ge16k/\eta'$ and $z\in\mathcal N$, then with $Q_i=K\exp\bigl(Bi/k+B'(i-i^*)_+/S\bigr)$
\[
|\psi_{i,d}|\le A\,w_i\,Q_i^d\,d^{-3}\qquad(1\le d\le H,\ 1\le i\le k+1).
\]
\end{lemma}

\begin{proof}
It suffices to treat $z\ne1$: the coefficients are continuous in $z$, and at $z=1$ the bound is stated with the limit, as $z\to1$, of $S$ and of the weights; this changes none of the uses below. Let $B=2/\eta'$, $B'=C_4+1$, $c_m=\min\bigl(\kappa/(2+2\kappa),1/5\bigr)$, $C_7=1+2/\eta'$. Since $d\le H$, $|\mu_i|^d\le e^{2d/(\eta'k)}\le2$.

\emph{Margin.} We claim, for $1\le i\le k$ and $1\le d\le H$,
\begin{equation}\label{rat:margin}
w_{i+1}Q_{i+1}^d-|R_i(d)|\,|\mu_i|^dw_iQ_i^d\ge c_m\min(d,w_i)\,Q_{i+1}^d .
\end{equation}
Put $\lambda=1+2\kappa$. If $i<i^*$: $w_i=\ell_i\ge S+1$, $w_{i+1}=\ell_i-1$, $|\mu_i|^d(Q_i/Q_{i+1})^d\le e^{(2/\eta'-B)d/k}=1$, and $|R_i(d)|\le(1+\lambda d/\ell_i)^{-1}$ by Lemma~\ref{rat:damp}. The left side divided by $Q_{i+1}^d$ is at least
\[
\ell_i-1-\frac{\ell_i}{1+\lambda d/\ell_i}=\frac{\ell_i(\lambda d-1)-\lambda d}{\ell_i+\lambda d}\ge\frac{\kappa\ell_id}{(1+\lambda)\max(\ell_i,d)}=\frac{\kappa}{2+2\kappa}\min(\ell_i,d),
\]
because $\lambda d-1\ge2\kappa d$ and $\ell_i\ge C_1\ge\lambda/\kappa$ give $\ell_i(\lambda d-1)-\lambda d\ge\ell_i(\lambda d-1)/2\ge\kappa\ell_id$. If $i=i^*$: $w_i=S=\ell_i$, $w_{i+1}=S+1$, Lemma~\ref{rat:damp} applies and $|\mu_i|^d(Q_i/Q_{i+1})^d\le1$, so the quotient is at least $S+1-S/(1+\lambda d/S)\ge\lambda dS/(S+\lambda d)\ge\frac12\min(d,S)$. If $i>i^*$: all $d\le H<3k/4\le i$ are physical, $|R_i(d)|\le e^{dC_4/S}$ by Lemma~\ref{rat:Rbounds}, so $|R_i(d)||\mu_i|^d(Q_i/Q_{i+1})^d\le e^{-d/S}$; with $w_{i+1}=w_i+1$ and $S\le w_i\le3S$ the quotient is at least $1+w_i(1-e^{-d/S})\ge(1-e^{-1})\min(d,S)\ge\frac15\min(d,w_i)$.

\emph{Induction.} $\psi_1=0$. Fix $i$, assume the bound for $\psi_i$ and for $\psi_{i+1,j}$, $j<d$, and write $w=w_i$, $Q=Q_i\le Q_{i+1}$. By the composition rule $[v^d]\psi(\mu\tilde\varphi(v))=\sum_{e=1}^d\mu^e\psi_e(-\varepsilon)^{d-e}\binom{d-1}{e-1}$, we have $\chi_{i,d}=\mu_i^d\psi_{i,d}+\Gamma_{i,d}+\sigma_{i,d}$, where, using $\binom{d-1}{j}\le d^j/j!$, $(d/(d-j))^3\le(j+1)^3$ and $d|\varepsilon_i|/Q\le2/(\eta'K)\le1$,
\[
|\Gamma_{i,d}|\le2AwQ^dd^{-3}\sum_{j\ge1}\Bigl(\frac{2d}{\eta'kK}\Bigr)^j\frac{(j+1)^3}{j!}\le\frac{C_6}KA\min(d,w)\,Q^dd^{-3},
\]
with $C_6=200/\eta'$, since $\sum_{j\ge1}(j+1)^3/j!<50$ and $wd/k\le\min(d,w)$ (both $w,d\le k$). Also $|\sigma_{i,d}|\le1/d+k(2/(\eta'k))^d/d\le C_7^d/d$, and $C_7^d/d\le(C_7/K)Q^dd^{-2}$ if $K\ge2C_7$. So
\[
|\chi_{i,d}|\le4AwQ^dd^{-3}+C_7^dd^{-1}\qquad(K\ge C_6).
\]
\emph{The series $\Theta_i$.} Let $s_*=2C_R(4A+C_7/K)$. We show $|\Theta_{i,j}|\le s_*Q^jj^{-2}$ for $j<d$ by induction on $j$: by Lemma~\ref{rat:Rbounds}, $|\Theta_{i,j}|\le C_R\min(1,j/w)\bigl(4AwQ^jj^{-3}+C_7^jj^{-1}+|N_{i,j}|\bigr)\le C_R(4A+C_7/K)Q^jj^{-2}+C_R|N_{i,j}|$, and $|N_{i,j}|\le2C_\omega s_*^2Q^jj^{-2}\le s_*Q^jj^{-2}/(2C_R)$ if $s_*\le1/(4C_RC_\omega)$. The same bound gives $|N_{i,d}|\le2C_\omega s_*^2Q^dd^{-2}$.

\emph{Closing.} $\psi_{i+1,d}=R_i(d)\mu_i^d\psi_{i,d}+R_i(d)(\Gamma_{i,d}+\sigma_{i,d}+N_{i,d})$, and by Lemma~\ref{rat:Rbounds}
\[
|R_i(d)(\Gamma_{i,d}+\sigma_{i,d}+N_{i,d})|\le C_R\Bigl(\frac{C_6}K+\frac{C_7}{AK}+\frac{2C_\omega s_*^2}A\Bigr)A\min(d,w)\,Q^dd^{-3},
\]
using $\min(1,w/d)C_7^dd^{-1}\le\min(d,w)(C_7/K)Q^dd^{-3}$ and $\min(1,w/d)d^{-2}=\min(d,w)d^{-3}$. Choose $A$ with $256C_R^3C_\omega A\le c_m/8$, then $K\ge\max(2C_7,C_6)$ so large that $C_RC_6/K$, $C_RC_7/(AK)$ and $16C_R^3C_\omega C_7^2/(AK^2)$ are each at most $c_m/8$; then $s_*\le1/(4C_RC_\omega)$ and the bracket times $C_R$ is at most $c_m/2$. With \eqref{rat:margin}, $|\psi_{i+1,d}|\le A Q_{i+1}^dd^{-3}\bigl(w_{i+1}-c_m\min(d,w)+\frac{c_m}2\min(d,w)\bigr)\le Aw_{i+1}Q_{i+1}^dd^{-3}$.
\end{proof}

\begin{proposition}[near $z=1$]\label{rat:near}
There are $C_N$, $k_N$ and $\delta_N>0$ such that, if $k\ge k_N$, $n\ge k/\delta_N$ and $z\in\mathcal N$, then $U(z)\ne0$, and there is a continuous logarithm $\mathcal L_N$ of $U$ on $\mathcal N$, real on $\mathcal N\cap\mathbb R$, with
\[
\bigl|\mathcal L_N(z)-\Lambda_1\bigr|\le C_N\,\delta\,(k|1-z|+1),\qquad \Lambda_1=k\log\bigl(1+1/L_k(1)\bigr)=k\log\frac{n}{n-k}.
\]
\end{proposition}

\begin{proof}
\emph{Full norm.} Let $\xi_i$ be as in Lemma~\ref{rat:stay}, $\hat\rho_{k+1}=4/|L_k|$ and, for $i=k,\dots,1$, $\varrho_i=\hat\rho_{i+1}e^{\xi_i}$ and $\hat\rho_i=|\mu_i|\varrho_i/(1-|\varepsilon_i|\varrho_i)$. By Lemma~\ref{rat:stay}(a), Lemma~\ref{rat:geom}(i) and $|\varepsilon_i|,|\mu_i-1|\le2/(\eta'k)$, all $\hat\rho_i,\varrho_i\le C_8\delta$ once $C_8\delta\le1$. As in the proof of Lemma~\ref{key:gauge-lemma}, $\|g_{i+1}\|_{\hat\rho_{i+1}}\le\|h_i\|_{\varrho_i}$ and $\|g_{i+1}-1\|_{\hat\rho_{i+1}}\le\|h_i-1\|_{\varrho_i}$ (the multipliers have $R_i(0)=1$ and $|R_i(j)|\hat\rho_{i+1}^j\le\varrho_i^j$, and $\deg h_i\le i$), and $\|g_i(\mu_i\tilde\varphi_i)-1\|_{\varrho_i}\le\|g_i-1\|_{\hat\rho_i}$. Writing $h_i-1=\bigl[(1-v)(1+\varepsilon_iv)^{i-1}-1\bigr]g_i(\mu_i\tilde\varphi_i)+\bigl(g_i(\mu_i\tilde\varphi_i)-1\bigr)$ and using $\varrho_i(1+i|\varepsilon_i|)\le C_9\delta$,
\[
\|g_{i+1}\|_{\hat\rho_{i+1}}\le e^{C_9\delta}\|g_i\|_{\hat\rho_i},\qquad \|g_{i+1}-1\|_{\hat\rho_{i+1}}\le(e^{C_9\delta}-1)\|g_i\|_{\hat\rho_i}+\|g_i-1\|_{\hat\rho_i}.
\]
Since $g_1=1$, $\|g_{k+1}-1\|_{\hat\rho_{k+1}}\le C_9'k\delta e^{C_9k\delta}$.

\emph{Formal part.} Let $J=\sum_{d\le H}\psi_{k+1,d}v^d$. By Lemma~\ref{rat:envN}, $w_{k+1}=2S+1$ and $Q_{k+1}\le Q_*:=Ke^{2B+2B'}$. Since $\hat\rho_{k+1}\le16\delta$, if $16\delta Q_*\le1/2$ then $\|J\|_{\hat\rho_{k+1}}\le32AQ_*(2S+1)\delta\le C_{10}\delta(kD+1)$; the same bounds $|J(v_*)|$, since $|v_*|\le1/(|L_k|-1)\le\hat\rho_{k+1}/2$.

\emph{Conclusion.} By Lemma~\ref{rat:trunc} with $\rho=\hat\rho_{k+1}$ and $X_0=v_*$, and $|e^{-J(v_*)}|\le e^{C_{10}k\delta}$, $\epsilon:=g_{k+1}(v_*)e^{-J(v_*)}-1$ satisfies $|\epsilon|\le C_{11}k\delta2^{-H}e^{C_{11}k\delta}$, which is at most $\delta\le1/2$ for $k\ge k_N$ and $\delta\le\delta_N$, as in the proof of Proposition~\ref{rat:away-b} (with $H\ge\varepsilon_Nk/2$). Put $\mathcal L_N=k\operatorname{Log}(1+1/L_k)+J(v_*)+\operatorname{Log}(1+\epsilon)$. It is a logarithm of $U$, continuous on $\mathcal N$ (all coefficients are analytic in $z$ there, including $z=1$), and real at real points. Finally, on $[1,z]\subset\mathcal N$, $\bigl|\frac{d}{d\zeta}\operatorname{Log}(1+1/L_k)\bigr|=\frac{n/k}{|L_k||L_k+1|}\le\frac{16k}n$, so $|k\operatorname{Log}(1+1/L_k(z))-\Lambda_1|\le16\delta kD$. Adding $|J(v_*)|\le C_{10}\delta(kD+1)$ and $|\operatorname{Log}(1+\epsilon)|\le2\delta$ proves the bound.
\end{proof}

\begin{proposition}\label{rat:logU}
There are $C_*$, $k_*$ and $\delta_*>0$ such that, for $k\ge k_*$, $(1+\eta)k\le m\le Mk$ and $n\ge k/\delta_*$: $U$ has no zero on $\overline{G'}$, and the branch of $\log U$ on $\overline{G'}$ that is real on $\overline{G'}\cap\mathbb R$ satisfies
\[
|\log U(z)-\Lambda_1|\le C_*\,\delta\,(k|1-z|+1)\qquad(z\in\overline{G'}).
\]
\end{proposition}

\begin{proof}
With $C_A,k_A$ from Proposition~\ref{rat:away-b} for $(\theta,D_0,\eta)$, take $k_*\ge\max\bigl(k_A,k_N,8(C_1+1),1/(8D_0)+1\bigr)$ and $\delta_*\le\min\bigl(\delta_N,1/C_A,\eta'/16,\kappa/(2+6\kappa)\bigr)$. Points of $\overline{G'}$ with $|1-z|\ge D_0$ lie in $\mathcal A_\theta(D_0)$: points with $|z|\le1+\nu/k$ outside the wedge have $|1-z|\le1/(8k)<D_0$ (proof of Lemma~\ref{rat:geom}(ii)). By Proposition~\ref{rat:away-b} with $\theta_0=\theta$ and Proposition~\ref{rat:near}, $U\ne0$ on $\overline{G'}$. $G'$ is star-shaped with respect to $0$, and so is $\{z:\operatorname{dist}(z,G')<\epsilon\}$, on which $U\ne0$ for small $\epsilon>0$; hence $\log U$ exists on a neighbourhood of $\overline{G'}$; it is real on $\overline{G'}\cap\mathbb R$, where $U$ is real and nonzero and $U(0)>0$. The sets $\overline{G'}\cap\mathcal A_\theta(D_0)$ and $\mathcal N$ are connected and contain real points; on each, $\log U$ and the logarithm of Proposition~\ref{rat:away-b}, resp.\ \ref{rat:near}, differ by a constant in $2\pi\mathrm i\mathbb Z$ that vanishes at a real point. Near $z=1$ the bound is Proposition~\ref{rat:near}. Away, $|\log U|\le C_Ak\delta$ and $|\Lambda_1|\le2k\delta$, while $k\delta\le\delta k|1-z|/D_0$.
\end{proof}

\subsection{Weighted coefficients at a tilt}\label{rat:coefsec}
Fix $z_0\in[0,1)$, $w=1-z_0$, $z=z_0+wv$, and put $\Phi(v)=\log U(z_0+wv)-\Lambda_1$ and $e_p=[v^p]\Phi$ for $p\ge1$ (real numbers).

\begin{lemma}\label{rat:coef}
Under the hypotheses of Proposition~\ref{rat:logU}, for $j\in\{0,1,2\}$ and $p\ge1$,
\[
\bigl|[v^p](1-v)^j\Phi(v)\bigr|\le C_c\,\delta\Bigl(\frac{kw}{p^{j+2}}+\frac1{p^{j+1}}\Bigr).
\]
\end{lemma}

\begin{proof}
Let $\eta_v=\nu/(kw)$ and $V=\{|v|\le1+\eta_v\}\cup\{|v|\le R_0,\ \operatorname{Re}v\le1+\theta|\operatorname{Im}v|\}$. If $v\in V$ then $z\in\overline{G'}$: in the first case $|z|\le z_0+w+\nu/k$; in the second $|z|\le z_0+wR_0\le R_0$ and $\operatorname{Re}z-1=w(\operatorname{Re}v-1)\le\theta|\operatorname{Im}z|$. Since $|1-z|=w|1-v|$, Proposition~\ref{rat:logU} gives $|\Phi(v)|\le C_*\delta(kw|1-v|+1)$ on $V$, and Cauchy's formula gives $|[v^p](1-v)^j\Phi|\le\frac{C_*\delta}{2\pi}\int_{\partial V}(kw|1-v|+1)|1-v|^j|v|^{-p-1}|dv|$.

If $1+\eta_v\ge R_0$ we integrate over $|v|=R_0$ instead, a circle in $V$; there $|1-v|\le3$ and the integral is at most $C(kw+1)R_0^{-p}\le C'(kw\,p^{-j-2}+p^{-j-1})$, as $\sup_pp^4R_0^{-p}<\infty$. Otherwise $\partial V$ has three parts. \emph{Rays} $v=1+\theta h\pm\mathrm ih$, $h_*\le h\le h^*$, where $|1+\theta h_*+\mathrm ih_*|=1+\eta_v$ and $|1+\theta h^*+\mathrm ih^*|=R_0$, so $h^*<0.4$: here $|v|^2\ge1+X$ with $X=2\theta h+h^2\le0.2$, so $\log|v|\ge0.4(\theta h+h^2)$, and $|1-v|\le1.01h$, $|dv|\le1.01dh$; the contribution is at most
\[
C\int_0^\infty(kwh+1)h^je^{-0.4p\theta h}dh\le C_\theta\Bigl(\frac{kw}{p^{j+2}}+\frac1{p^{j+1}}\Bigr).
\]
\emph{Inner arc}, the part of $|v|=1+\eta_v$ with $\operatorname{Re}v-1\ge\theta|\operatorname{Im}v|$: from $2\eta_v+\eta_v^2=2\theta h_*+(1+\theta^2)h_*^2$ and $\eta_v<1/16$ we get $\eta_v\le\theta h_*+h_*^2\le h_*$ and $\eta_v\ge0.48(\theta h_*+h_*^2)$; the arc has length at most $\pi h_*$, and on it $|1-v|\le\eta_v+\frac\pi2h_*\le3h_*$ and $|v|^{-p-1}\le e^{-0.45p\theta h_*}$. Its contribution is at most $C(kwh_*^{j+2}+h_*^{j+1})e^{-0.45p\theta h_*}\le C_\theta(kw\,p^{-j-2}+p^{-j-1})$, since $\sup_{h>0}h^be^{-ch}=(b/(ec))^b$. \emph{Outer arc}, on $|v|=R_0$: bounded as in the first case.
\end{proof}

\subsection{Proof of Theorem~\ref{rat:thm}}\label{rat:proof}
\emph{Small $k$.} Let $C_{\rm key}$ be the constant of Theorem~\ref{key:thm}. If $k<k_*$ and $C\ge C_{\rm key}k_*^2$, then $n\ge Ck\ge C_{\rm key}k^3$ and Theorem~\ref{key:thm}(i) gives the claim. Let now $k\ge k_*$ and $C\ge1/\delta_*$, so that Proposition~\ref{rat:logU} and Lemma~\ref{rat:coef} apply.

\emph{The product part.} As in Subsection~\ref{key:product}, $p[v^p]\log F_{k,m,n}=s_p+E_p$ with $s_p=\sum_i\lambda_i^p$, $\lambda_i=\gamma_iw/(1-\gamma_iz_0)\in(0,1]$, and $E_p=pe_p$ (the constant $\Lambda_1$ does not enter for $p\ge1$). We claim
\begin{equation}\label{rat:sp}
s_q\ge\frac1{4e}\Bigl(1+\frac{kw}q\Bigr)\qquad(q\ge1).
\end{equation}
If $kw\le1$, this follows from $s_q\ge1$. If $kw>1$, Lemma~\ref{key:slow} (whose proof applies to every $q\ge1$) gives $s_q\ge(4e)^{-1}(1+\min(k,kw/(q\beta)))$, and $\min(k,kw/(q\beta))\ge kw/q$ because $\beta\le1$ and $w\le1$.

\emph{Bounds on $E$.} Let $p\ge2$. By Lemma~\ref{rat:coef} with $j=0$, $|E_q|\le C_c\delta(kw/q+1)$, so by \eqref{rat:sp} and $kw/(p\pm1)\le2kw/p$, $|E_q|\le C_{12}\delta s_p$ for $q\in\{p-1,p,p+1\}$. Since $p\ge2$, $e_{p+1}-e_p=[v^{p+1}](1-v)\Phi$, $e_p-e_{p-1}=[v^p](1-v)\Phi$ and $e_{p+1}-2e_p+e_{p-1}=[v^{p+1}](1-v)^2\Phi$. With the identities after \eqref{key:Ebounds} and $E_{p-1}-E_p=-p(e_p-e_{p-1})-e_{p-1}$, Lemma~\ref{rat:coef} and \eqref{rat:sp} give
\begin{equation}\label{rat:Ebounds}
|E_q|\le C_{12}\delta s_p\ (q=p,p\pm1),\qquad |E_{p\pm1}-E_p|\le C_{12}\delta\frac{s_p}p,\qquad |E_{p+1}-2E_p+E_{p-1}|\le C_{12}\delta\frac{s_p}{p^2}.
\end{equation}

\emph{The determinant.} With $\mathcal B_q=s_q+E_q$ and $N(\mathcal B)$ as in Subsection~\ref{key:det}, we must show $N(\mathcal B)>0$. For $p\in\{2,3\}$: for every $q\ge1$, Lemma~\ref{rat:coef} with $j=0$ and \eqref{rat:sp} give $|E_q|\le C_c\delta(kw/q+1)\le4eC_c\delta\,s_q$, so $\mathcal B_q=s_q(1+\epsilon_q)$ with $|\epsilon_q|\le4eC_c\delta\le1/72$ for $q\le4$ if $\delta$ is small, and the proof of Lemma~\ref{key:small} applies verbatim. For $p\ge4$: the expansion of $N(\mathcal B)-N(s)$ in Subsection~\ref{key:det}, the bounds \eqref{key:sig} and \eqref{rat:Ebounds} give, term by term as there, with $Z$ replaced by $\delta$,
\[
|N(\mathcal B)-N(s)|\le C_{13}(\delta+\delta^2)\,s_p^2 ,
\]
and $N(s)\ge s_p^2$. So $N(\mathcal B)\ge s_p^2/2>0$ once $C_{13}(\delta+\delta^2)\le1/2$. All requirements on $\delta$ are of the form $\delta\le\delta_0(\eta,M)$, so $C=\max(C_{\rm key}k_*^2,1/\delta_0,1/\delta_*)$ works. \qed

\emph{Order of the constants.} First $\eta$ and $M$ fix $\eta',\kappa,\theta,\nu$; then $C_1$ (Lemma~\ref{rat:damp}) and $D_0$; then $C_R$, $C_4$; then the constants of Proposition~\ref{rat:away-b} for $(\theta,D_0,\eta)$; then $B,B'$, then $A$, then $K$ (Lemma~\ref{rat:envN}); then $k_*$ and $\delta_*$; finally $C$. No constant depends on $k$, $m$, $n$, $z_0$ or $p$. None of them is given numerically.

\emph{What is not covered.} The proof uses $m\ge(1+\eta)k$ in \eqref{rat:facts} for every row, and $m\le Mk$ only through $\kappa$, that is, in Lemma~\ref{rat:damp}, in the constants $c_m$ and $C_1$ of Lemma~\ref{rat:envN}, and in the smallness conditions on $\delta$. It does not cover $m-k=o(k)$, in particular $m=k$, or $m/k\to\infty$ with $n/k$ bounded. Proposition~\ref{rat:away-b} is not proved here for $m$ close to $k$.

\section{\texorpdfstring{Width $Ck\log(k+1)$ when the shorter side is at least $2k$}{Width Ck log(k+1) when the shorter side is at least 2k}}\label{wid:sec}

This section proves the following theorem.

\begin{theorem}\label{wid:main}
There is an absolute constant $C$ such that for all integers $k\ge2$ and $2k\le m\le n$ with $n\ge Ck\log(k+1)$, every $p\ge2$ and every real $t_0$ with $0\le t_0<mn/k$,
\[
a_p(t_0)^2<a_{p-1}(t_0)\,a_{p+1}(t_0).
\]
Since $F_{k,m,n}=F_{k,n,m}$, the same holds whenever $\min(m,n)\ge2k$ and $\max(m,n)\ge Ck\log(k+1)$.
\end{theorem}

The constant $C$ is absolute, but it is not given numerically. For $m\ge2k$ Theorem~\ref{key:thm}(iii) needs $n\ge4Ck^2$, with the constant of that theorem; Theorem~\ref{wid:main} lowers this to $Ck\log(k+1)$. The logarithm comes from the degree-one coefficients of the gauge in Subsection~\ref{wid:Hsec}, which grow like $(k-i)\log(k/(k-i))$ when $m/k$ is large; whether it is needed for the conclusion is not known.

The proof has two parts. The first shows that one estimate for the correction factor $U=F_{k,m,n}/(p_0F_0)$ of Subsection~\ref{key:setting} near the first pole implies strict log-convexity at every order and every nonnegative tilt. The estimate allows $\log U$ to be large, of size $Bk$, provided that it grows at most linearly in $k|1-z|$ with slope $B$ and that $B$ is small. It is stated as a hypothesis, (H) below, and Theorem~\ref{wid:thm} derives log-convexity from it. The second part, Subsection~\ref{wid:Hsec}, proves (H) with $B=\delta\log(k+1)$, $\delta=k/n$, when $\min(m,n)\ge2k$, using Section~\ref{rat:sec}; together they give Theorem~\ref{wid:main}. Section~\ref{key:sec} uses the much stronger bound $|\log U|\le220\,x$, $x=k^2/n$, which forces $n\ge Ck^2$ or more.

Theorem~\ref{wid:thm} asks nothing of the shape beyond (H); in contrast with Section~\ref{key:sec}, the domain below does not shrink when $m-k$ is small, and the reference sums need no lower bound on $(m-k)/m$.

\subsection{The hypothesis}\label{wid:hyp}

We keep the notation of Subsection~\ref{key:setting}: $1\le k\le m\le n$, $n>k$, $z=kt/(mn)$, $\gamma_i=mi/(k(m-k+i))$, $F_0(z)=\prod_{i=1}^k(1-\gamma_iz)^{-1}$, $p_0=\prod_{i=1}^k(1-i/n)$ and $F_{k,m,n}(t)=p_0F_0(z)U(z)$. For $\theta\in(0,1/100]$ and $\nu\in(0,1/4]$ let
\[
\Omega_k=\Omega_k(\theta,\nu)=\Bigl\{|z|\le1+\frac\nu k\Bigr\}\cup\Bigl\{|z|\le\frac{17}{16},\ \operatorname{Re}z\le1+\theta|\operatorname{Im}z|\Bigr\}.
\]
Both sets are star-shaped with respect to $0$: for the second, if $0\le\tau\le1$ then $\operatorname{Re}(\tau z)\le\tau+\tau\theta|\operatorname{Im}z|\le1+\theta|\operatorname{Im}(\tau z)|$. So $\Omega_k$ is star-shaped and simply connected. Its intersection with the positive real axis is $[0,1+\nu/k]$. If $n\ge2k$, the poles of $U$ lie in $[1+1/(2k),\infty)$ (Lemma~\ref{key:poles}), and since $\nu\le1/4$, $U$ is analytic on an open neighbourhood of $\Omega_k$.

\begin{quote}
\textbf{Hypothesis (H)} with parameters $\theta,\nu,C_H\ge1$ and $B>0$, for given $k,m,n$ with $n\ge2k$: $U$ has no zero on an open neighbourhood of $\Omega_k(\theta,\nu)$, and the branch $\Lambda$ of $\log U$ on it which is real on $[0,1)$ satisfies, for some complex number $P$,
\[
|\Lambda(z)-P|\le C_H\,B\,\bigl(1+k|1-z|\bigr)\qquad(z\in\Omega_k).
\]
\end{quote}

The branch exists because the neighbourhood can be taken star-shaped and $U>0$ on $[0,1)$, where $F_{k,m,n}$ and $p_0F_0$ are positive. For the intended application $B=\delta\log(k+1)$ with $\delta=k/n$; then $|\Lambda|$ may be of order $k\delta$, which is unbounded when $n$ is of order $k\log(k+1)$.

\begin{theorem}\label{wid:thm}
Let $\theta\in(0,1/100]$, $\nu\in(0,1/4]$ and $C_H\ge1$. There is $B_0>0$, depending only on $\theta$, $\nu$ and $C_H$, with the following property. Let $k\ge2$, $k\le m\le n$ and $n\ge2k$, and suppose that (H) holds with these parameters and some $B\le B_0$. Then
\[
a_p(t_0)^2<a_{p-1}(t_0)\,a_{p+1}(t_0)
\]
for every integer $p\ge2$ and every real $t_0$ with $0\le t_0<mn/k$, where $a_p(t_0)=[(t-t_0)^p]\log F_{k,m,n}(t)$.
\end{theorem}

Under (H), $U(1)\ne0$, so $t=mn/k$ is a pole of $F_{k,m,n}$ (the factor $(1-\gamma_kz)^{-1}=(1-z)^{-1}$ is not cancelled) and the tilts in the theorem are all the nonnegative tilts at which the tilted law exists. The constant $B_0$ could be made explicit from the proof; this is not done.

\subsection{Weighted coefficients}\label{wid:coef}

Fix $z_0\in[0,1)$, put $w=1-z_0\in(0,1]$ and $z=z_0+wv$. Assume (H) and put
\[
\Phi(v)=\Lambda(z_0+wv)-P,\qquad e_q=[v^q]\Lambda(z_0+wv)=[v^q]\Phi(v)\quad(q\ge1).
\]
Let $R=17/16$ and $\eta=\nu/(2kw)$. Let
\[
V=\{|v|\le1+\eta\}\cup\{|v|\le R,\ \operatorname{Re}v\le1+\theta|\operatorname{Im}v|\}.
\]

\begin{lemma}\label{wid:map}
$z_0+wV\subset\Omega_k$, and for $v\in V$, $|1-z|=w|1-v|$.
\end{lemma}

\begin{proof}
If $|v|\le1+\eta$ then $|z|\le z_0+w+w\eta=1+\nu/(2k)$. If $|v|\le R$ and $\operatorname{Re}v\le1+\theta|\operatorname{Im}v|$, then $|z|\le z_0+wR=R-z_0(R-1)\le R$ and $\operatorname{Re}z-1=w(\operatorname{Re}v-1)\le w\theta|\operatorname{Im}v|=\theta|\operatorname{Im}z|$. The last claim is $1-z=w(1-v)$.
\end{proof}

By Lemma~\ref{wid:map} and (H), $\Phi$ is analytic on a neighbourhood of $V$ and
\begin{equation}\label{wid:amp}
|\Phi(v)|\le C_HB\,(1+kw|1-v|)\qquad(v\in V).
\end{equation}

\begin{lemma}\label{wid:coef-lemma}
There is a constant $C_A$, depending only on $\theta$, $\nu$ and $C_H$, such that for $j\in\{0,1,2\}$ and every integer $q\ge1$,
\[
\bigl|[v^q](1-v)^j\Phi(v)\bigr|\le C_A\,B\,q^{-j-1}\Bigl(1+\frac{kw}q\Bigr).
\]
\end{lemma}

\begin{proof}
Write $g=(1-v)^j\Phi$. We use Cauchy's formula $[v^q]g=(2\pi\mathrm i)^{-1}\oint_\Gamma g(v)v^{-q-1}dv$ over the boundary $\Gamma$ of $V$ (or a circle inside $V$), together with \eqref{wid:amp}. In this proof $c_1,c_2,\dots$ denote positive constants depending only on $\theta,\nu,C_H$. We use repeatedly that $\sup_{h>0}h^ae^{-bh}=(a/(eb))^a$ for $a,b>0$.

\emph{Case $1+\eta\ge R$.} The circle $|v|=R$ lies in $V$. On it $|1-v|\le1+R\le3$, so $|g|\le 9C_HB(1+3kw)$, and $|v|^{-q-1}\le(16/17)^{q}$. Hence $|[v^q]g|\le 9C_HB(1+3kw)(16/17)^q$. Since $q^{j+2}(16/17)^q\le c_1$ for $j\le2$, and $(1+3kw)q^{-j-2}\le3q^{-j-1}(1+kw/q)$, this is at most $c_2Bq^{-j-1}(1+kw/q)$.

\emph{Case $1+\eta<R$.} On the ray $v=1+\theta h+\mathrm ih$, $h\ge0$, the modulus $|v|$ increases with $h$; let $h^*$ and $h_*<h^*$ be the values with $|1+\theta h^*+\mathrm ih^*|=R$ and $|1+\theta h_*+\mathrm ih_*|=1+\eta$. Since $(h^*)^2\le R^2-1=33/256$, $h^*<0.36$. Then $\Gamma$ consists of the arc $\Gamma_1$ of $|v|=1+\eta$ on which $\operatorname{Re}v-1\ge\theta|\operatorname{Im}v|$, the two segments $\Gamma_2^\pm=\{1+\theta h\pm\mathrm ih:\ h_*\le h\le h^*\}$, and the arc $\Gamma_3$ of $|v|=R$ on which $\operatorname{Re}v\le1+\theta|\operatorname{Im}v|$. The domain bounded by $\Gamma$ is $V$, which is star-shaped with respect to $0$, and $g$ is analytic on a neighbourhood of $V$.

On $\Gamma_2^\pm$: $|v|^2=1+X$ with $X=2\theta h+(1+\theta^2)h^2\le0.27$ (as $h\le0.36$), and $\log(1+X)\ge X/(1+X)\ge0.78X$, so $\log|v|\ge0.39X\ge0.78\,\theta h$. Also $|1-v|=h(1+\theta^2)^{1/2}\le2h$ and $|dv|\le2\,dh$. Hence the contribution of $\Gamma_2^+\cup\Gamma_2^-$ to $|[v^q]g|$ is at most
\[
\frac{2}{2\pi}\int_0^\infty(2h)^j\,C_HB(1+2kwh)\,e^{-0.78\theta qh}\,2\,dh\le c_3B\bigl(q^{-j-1}+kw\,q^{-j-2}\bigr).
\]

On $\Gamma_1$: from $2\eta+\eta^2=2\theta h_*+(1+\theta^2)h_*^2$ we get $\eta\le\theta h_*+h_*^2\le2h_*$ and, since $\eta<R-1=1/16$, $2.125\,\eta\ge2\theta h_*$, so $\eta\ge0.94\,\theta h_*$. Every point of $\Gamma_1$ has $|\operatorname{Im}v|\le h_*$ (moving along the circle away from the real axis decreases $\operatorname{Re}v$ and increases $|\operatorname{Im}v|$), so $\Gamma_1$ has length at most $\pi h_*$ and on it $|1-v|\le\eta+\pi h_*/2\le4h_*$. With $\log(1+\eta)\ge0.94\eta$ the contribution of $\Gamma_1$ is at most
\[
\frac{\pi h_*}{2\pi}(4h_*)^jC_HB(1+4kwh_*)e^{-0.88\,\theta qh_*}\le c_4B\sup_{h>0}h^{j+1}(1+kwh)e^{-0.88\theta qh}\le c_5B\bigl(q^{-j-1}+kw\,q^{-j-2}\bigr).
\]

On $\Gamma_3$ the bound of the first case applies.

Adding the parts gives the lemma, with $C_A$ the largest of the constants obtained.
\end{proof}

Since $[v^q](1-v)P=0$ for $q\ge2$ and $[v^q](1-v)^2P=0$ for $q\ge3$, Lemma~\ref{wid:coef-lemma} gives, for $q\ge1$, $q\ge2$ and $q\ge3$ respectively,
\begin{equation}\label{wid:e}
|e_q|\le C_AB\frac{1+kw/q}{q},\qquad |e_q-e_{q-1}|\le C_AB\frac{1+kw/q}{q^2},\qquad |e_q-2e_{q-1}+e_{q-2}|\le C_AB\frac{1+kw/q}{q^3}.
\end{equation}
The constant $P$ therefore plays no role.

\subsection{Reference sums}\label{wid:ref}

As in Subsection~\ref{key:product}, near $v=0$,
\[
q\,[v^q]\log F_{k,m,n}(t)=s_q+E_q,\qquad s_q=\sum_{i=1}^k\lambda_i^q,\qquad E_q=q\,e_q,\qquad \lambda_i=\frac{\gamma_iw}{1-\gamma_iz_0}\in(0,1],
\]
with $\lambda_k=1$; here the branch of $\log F_{k,m,n}$ near $t_0$ is $\log p_0+\log F_0+\Lambda$, and the choice of branch does not affect coefficients of positive degree.

\begin{lemma}\label{wid:s}
For every integer $q\ge1$, $s_q\ge(1+kw/q)/(4e)$. This holds for all $k\le m\le n$.
\end{lemma}

\begin{proof}
By \eqref{key:lambda}, $\lambda_{k-d}=1/(1+\psi_d)$ with $\psi_d=\varkappa d/(k-d)$, $\varkappa=\beta/w$, $\beta=(m-k)/m\in[0,1)$. For $0\le d\le k/2$ we have $\psi_d\le2d/(kw)$, which is at most $1/q$ when $d\le kw/(2q)$. Since $w\le1\le q$, the integers $d$ in $[0,kw/(2q)]$ satisfy $d\le k/2$, and each gives $\lambda_{k-d}^q\ge(1+1/q)^{-q}\ge e^{-1}$. Their number is at least $\max(1,kw/(2q))\ge(1+kw/(2q))/2$. Hence $s_q\ge(1+kw/(2q))/(2e)\ge(1+kw/q)/(4e)$.
\end{proof}

For $p\ge4$ we also use \eqref{key:sig}, which rests on Lemma~\ref{key:sums} and holds for all $k\le m\le n$: with $s=s_p$, $\sigma_-=s_{p-1}-s_p$, $\sigma_+=s_p-s_{p+1}$ and $\omega=\sigma_--\sigma_+$,
\[
0\le\sigma_+\le\sigma_-\le C_2\,s/p,\qquad 0\le\omega\le C_2\,s/p^2 .
\]

\subsection{Proof of Theorem~\ref{wid:thm}}\label{wid:proof}

Put $\mathcal B_q=s_q+E_q$. As in Subsection~\ref{key:det},
\[
a_{p-1}(t_0)a_{p+1}(t_0)-a_p(t_0)^2=\Bigl(\frac k{mnw}\Bigr)^{2p}\frac{N(\mathcal B)}{p^2(p^2-1)},\qquad N(\mathcal B)=\mathcal B_p^2+p^2\bigl(\mathcal B_{p-1}\mathcal B_{p+1}-\mathcal B_p^2\bigr),
\]
and $N(s)\ge s_p^2$ by the Cauchy--Schwarz inequality. We show $N(\mathcal B)>0$.

\emph{Orders $p=2,3$.} For $1\le q\le4$, \eqref{wid:e} and Lemma~\ref{wid:s} give $|E_q|\le C_AB(1+kw/q)\le4eC_AB\,s_q$. Let $B_0\le1/(288\,e\,C_A)$, so that $|E_q|\le\epsilon_0s_q$ with $\epsilon_0=1/72\le1/(8p^2)$. Then, as in the proof of Lemma~\ref{key:small},
\[
\frac{\mathcal B_{p-1}\mathcal B_{p+1}}{\mathcal B_p^2}\ge\frac{s_{p-1}s_{p+1}}{s_p^2}\Bigl(\frac{1-\epsilon_0}{1+\epsilon_0}\Bigr)^2\ge1-4\epsilon_0\ge1-\frac1{2p^2}>\frac{p^2-1}{p^2},
\]
which is $N(\mathcal B)>0$.

\emph{Orders $p\ge4$.} Put $\Gamma_p=B(1+kw/p)$. For $q\in\{p-1,p,p+1\}$ we have $q\ge p/2$, hence $1+kw/q\le2(1+kw/p)$ and $1/q\le2/p$. Write $E=E_p$, $\alpha_-=E_{p-1}-E_p$, $\alpha_+=E_{p+1}-E_p$. From
\[
E_{p+1}-E_p=(p+1)(e_{p+1}-e_p)+e_p,\qquad E_p-E_{p-1}=p(e_p-e_{p-1})+e_{p-1},
\]
\[
E_{p+1}-2E_p+E_{p-1}=p\,(e_{p+1}-2e_p+e_{p-1})+(e_{p+1}-e_p)+(e_p-e_{p-1})
\]
and \eqref{wid:e} (used with $q=p+1\ge3$ for the second difference and $q\ge2$ for the first differences) we get
\[
|E_q|\le2C_A\Gamma_p\ (q=p,p\pm1),\qquad |\alpha_\pm|\le\frac{5C_A\Gamma_p}p,\qquad |\alpha_-+\alpha_+|\le\frac{3C_A\Gamma_p}{p^2}.
\]
By Lemma~\ref{wid:s}, $\Gamma_p\le4eB\,s$. With $\epsilon=20e\,C_AB$ this gives
\[
|E|\le\epsilon s,\qquad |\alpha_\pm|\le\epsilon s/p,\qquad |\alpha_-+\alpha_+|\le\epsilon s/p^2 .
\]
Expanding the products, with $\mathcal B_p=s+E$, $\mathcal B_{p-1}=s+\sigma_-+E+\alpha_-$, $\mathcal B_{p+1}=s-\sigma_++E+\alpha_+$,
\[
N(\mathcal B)-N(s)=2sE+E^2+p^2\bigl[(s+E)(\alpha_-+\alpha_+)+E\,\omega+\sigma_-\alpha_+-\sigma_+\alpha_-+\alpha_-\alpha_+\bigr].
\]
By the bounds above and on $\sigma_\pm,\omega$,
\[
|N(\mathcal B)-N(s)|\le s^2\bigl[(2\epsilon+\epsilon^2)+\epsilon(1+\epsilon)+C_2\epsilon+2C_2\epsilon+\epsilon^2\bigr]\le s^2\,\epsilon\,(3+3C_2+3\epsilon).
\]
Let $B_0$ also satisfy $20eC_AB_0(6+3C_2)\le1/2$ and $20eC_AB_0\le1$. Then $|N(\mathcal B)-N(s)|\le s^2/2$, and $N(\mathcal B)\ge N(s)-s^2/2\ge s^2/2>0$.

In both cases $a_{p-1}(t_0)a_{p+1}(t_0)-a_p(t_0)^2>0$. The constant $B_0$ depends only on $C_A$ and on the absolute constant $C_2$ of Lemma~\ref{key:sums}, hence only on $\theta$, $\nu$ and $C_H$. \qed

\subsection{Remarks}\label{wid:rem}

\emph{What follows from (H).} If (H) holds with $B=\delta$ on a class of shapes, Theorem~\ref{wid:thm} gives the conclusion there for $n\ge Ck$; Proposition~\ref{rat:logU} is such a statement for $(1+\eta)k\le m\le Mk$. Subsection~\ref{wid:Hsec} proves (H) with $B=\delta\log(k+1)$ for $m\ge2k$. For $k\le m<2k$ (H) is not proved here.

\emph{The shape plays no role in the reduction.} Theorem~\ref{wid:thm} is uniform in $k\le m\le n$, including $m=k$: Lemma~\ref{wid:s} and Lemma~\ref{key:sums} hold for all $k\le m\le n$, and the domain $\Omega_k$ is fixed. The dependence on the shape is entirely in (H). In Section~\ref{key:sec} the wedge angle is proportional to $\beta=(m-k)/m$ because the bound on $\log U$ there is obtained from stay factors whose outward excess is controlled only through $\beta$ (Lemma~\ref{key:extra}).

\emph{Size of the hypothesis.} At $z=1$ we have $B_k=0$, hence $R_k(j)=0$ for $j\ge1$, and \eqref{key:diag} with $i=k$ gives $g_{k+1}\equiv1$; so the last identity in the proof of Lemma~\ref{key:gauge-lemma} gives $U(1)=(1+1/L_k(1))^k=(n/(n-k))^k$ when $n\ge16k$. Thus $\log U(1)\ge k\delta$ is unbounded when $n$ is of order $k\log(k+1)$, and (H) is a statement about the variation of $\log U$ near the pole, not about its size.

\subsection{The hypothesis holds when the smaller side is at least \texorpdfstring{$2k$}{2k}}\label{wid:Hsec}

In this subsection we prove (H) with $B=\delta\log(k+1)$ for all $2k\le m\le n$, with constants that do not depend on $m$, and deduce Theorem~\ref{wid:main}.

\begin{theorem}\label{wid:H}
There are absolute constants $c_H>0$, $C_H\ge1$ and $k_H$ such that, with $\theta=1/32768$ and $\nu=\theta/16$, the following holds. If $k\ge k_H$, $2k\le m\le n$ and $\delta\log(k+1)\le c_H$, where $\delta=k/n$, then (H) holds with $B=\delta\log(k+1)$ and $P=k\log(n/(n-k))$.
\end{theorem}

\emph{Proof of Theorem~\ref{wid:H}: what is used.} We use Section~\ref{rat:sec} with $\eta=1$, so $\eta'=1/2$, $\theta=1/32768$, $\nu=\theta/16$, $R_0=17/16$, and then $\Omega_k(\theta,\nu)=\overline{G'}$. In Section~\ref{rat:sec} the upper bound $m\le Mk$ enters only through $\kappa$: in Lemma~\ref{rat:damp}, in the margin constant $c_m$ and the constant $C_1$ of Lemma~\ref{rat:envN}, and in the conditions $\delta\le\kappa/(2+6\kappa)$ of Propositions~\ref{rat:near} and~\ref{rat:logU}; all of these are replaced below. The constant $C_1$ of Subsection~\ref{rat:nearsec} enters Lemma~\ref{rat:Rbounds} only through $C_R$ and $C_4$, and that lemma holds for every fixed $C_1\ge1$. The constant $C_{\rm st}$ of Lemma~\ref{rat:stay} depends only on $\eta$: for $m\ge2k$ we have $\beta=(m-k)/m\ge1/2$, so $\theta=1/32768\le\beta/16384$, and the wedge used in its proof does not depend on the shape. So the following hold for all $m\ge2k$ (with $n\ge m$), with constants depending only on $C_1$, which we fix below as an absolute constant: \eqref{rat:facts}; Lemmas~\ref{rat:stay}, \ref{rat:trunc}, \ref{rat:geom}, \ref{rat:Rbounds} and~\ref{rat:diag}; Proposition~\ref{rat:away-b}; and the part ``Full norm'' of the proof of Proposition~\ref{rat:near}. We replace Lemma~\ref{rat:damp} and Lemma~\ref{rat:envN}, which use $m\le Mk$, by Lemmas~\ref{wid:damp} and~\ref{wid:envN}, and then repeat the rest of the proofs of Propositions~\ref{rat:near} and~\ref{rat:logU} with the larger envelope.

Fix
\[
C_d=128,\qquad C_1=1024,\qquad D_0=\min\Bigl(\frac1{16},\frac{\eta'}4,\frac1{8C_1}\Bigr)=\frac1{8192},
\]
and let $\mathcal N$, $D=|1-z|$, $S=\lceil C_1(kD+1)\rceil$, $i^*=k-S$, $w_i$ and $\ell_i=k-i$ be as in Subsection~\ref{rat:nearsec}, with $k\ge8(C_1+1)$, so that $S\le k/4$. Note $C_d=1/(\eta'c_2^2)$ with $c_2=\eta'/4$ from Lemma~\ref{rat:geom}.

\begin{lemma}\label{wid:damp}
Let $m\ge2k$, $\delta\le1/8$, $n\ge32k$ and $z\in\mathcal N$. For $1\le i\le i^*$,
\[
\operatorname{Re}\tau_i\ge\frac{\lambda_i}{\ell_i},\qquad \lambda_i=1-\delta-\frac{C_dkD}{\ell_i}\ge\frac34,
\]
and hence $|R_i(j)|\le(1+\lambda_ij/\ell_i)^{-1}$ for every integer $j\ge0$.
\end{lemma}

\begin{proof}
At $z=1$, as in the proof of Lemma~\ref{rat:damp}, $\tau_i(1)=(m-\delta A_i)/(a\ell_i)$. Since $A_i\le m$ and $a\le m$, $\tau_i(1)\ge(1-\delta)m/(a\ell_i)\ge(1-\delta)/\ell_i$. On the segment $[1,z]\subset\mathcal N$, $|\tau_i'(\zeta)|\le k/(\eta'c_2^2\ell_i^2)=C_dk/\ell_i^2$, by the computation in the proof of Lemma~\ref{rat:damp}, which uses only \eqref{rat:facts} and Lemma~\ref{rat:geom}(ii). Hence $|\tau_i(z)-\tau_i(1)|\le C_dkD/\ell_i^2$ and $\operatorname{Re}\tau_i\ge\lambda_i/\ell_i$. Since $\ell_i\ge S\ge C_1kD$, $C_dkD/\ell_i\le C_d/C_1=1/8$, so $\lambda_i\ge1-1/8-1/8=3/4$. Finally $|1+j\tau_i|\ge1+j\operatorname{Re}\tau_i$.
\end{proof}

For the gauge we use the notation $\mu_i$, $\varepsilon_i=\mu_i-1$, $g_i$, $h_i$, $\psi_i=\log g_i$, $\chi_i=\log h_i$, $\sigma_i$, $\Gamma_{i,d}$, $\Theta_i$, $N_i$ of Subsection~\ref{rat:nearsec}, with $\psi_{i+1,j}=R_i(j)(\chi_{i,j}+N_{i,j})$ for $j\ge1$ and $|\varepsilon_i|\le2/(\eta'k)=4/k$. Define, for $1\le i\le k+1$, with $i'=\min(i,i^*)$,
\[
\Upsilon_i=1+\sum_{j=1}^{i'-1}\frac1{\ell_j},\qquad b_j=\frac\delta{\ell_j}+\frac{4+C_dkD}{\ell_j^2},\qquad
Q_i=K\,\Upsilon_i\exp\Bigl(\frac{\varpi i}k+\sum_{j=1}^{i'-1}b_j+\frac{\varpi'(i-i^*)_+}S\Bigr),
\]
with $\varpi =2/\eta'=4$ and $\varpi'=C_4+1$, where $C_4$ is the constant of Lemma~\ref{rat:Rbounds}, and $K$ to be chosen. Thus for $i<i^*$, $Q_{i+1}/Q_i=e^{\varpi /k+b_i}\Upsilon_{i+1}/\Upsilon_i$ with $\Upsilon_{i+1}=\Upsilon_i+1/\ell_i$; for $i=i^*$, $Q_{i+1}/Q_i=e^{\varpi /k+\varpi'/S}$; for $i>i^*$, $Q_{i+1}/Q_i=e^{\varpi /k+\varpi'/S}$. Always $Q_i\ge K$ and $Q_{i+1}\ge Q_i$. The factor $\Upsilon_i$ and the terms $b_j$ are what is new compared with Lemma~\ref{rat:envN}.

\begin{lemma}\label{wid:margin}
Let $m\ge2k$, $\delta\le1/8$, $n\ge32k$, $z\in\mathcal N\setminus\{1\}$, $1\le i\le k$ and $1\le d\le H=\lfloor k/8\rfloor$. Put $\Delta_{i,d}=w_{i+1}Q_{i+1}^d-|R_i(d)|\,|\mu_i|^dw_iQ_i^d$. Then
\begin{itemize}
\item[(a)] $\Delta_{i,d}\ge\frac1{16}\min(d,w_i)\,Q_{i+1}^d$ if $d\ge2$ or $i\ge i^*$;
\item[(b)] $\Delta_{i,1}\ge Q_{i+1}/\Upsilon_i\ge K$ if $i<i^*$.
\end{itemize}
\end{lemma}

\begin{proof}
In all cases $|\mu_i|^d\le e^{4d/k}=e^{\varpi d/k}$.

(a), $i<i^*$, $d\ge2$. Here $w_i=\ell_i\ge S+1\ge C_1$, $w_{i+1}=\ell_i-1$ and $|\mu_i|^d(Q_i/Q_{i+1})^d\le1$. By Lemma~\ref{wid:damp}, with $\ell=\ell_i$ and $\lambda=\lambda_i\in[3/4,1]$,
\[
\frac{\Delta_{i,d}}{Q_{i+1}^d}\ge\ell-1-\frac{\ell^2}{\ell+\lambda d}=\frac{\ell(\lambda d-1)-\lambda d}{\ell+\lambda d}\ge\frac{\ell d/8}{2\max(\ell,d)}=\frac1{16}\min(\ell,d),
\]
because $\lambda d-1\ge\frac34d-1\ge\frac d4$ for $d\ge2$ and $\ell\ge8$ give $\ell(\lambda d-1)-\lambda d\ge\frac{\ell d}4-d\ge\frac{\ell d}8$, while $\lambda\le1$ gives $\ell+\lambda d\le2\max(\ell,d)$.

(a), $i=i^*$. Here $w_i=S=\ell_i$, $w_{i+1}=S+1$, Lemma~\ref{wid:damp} applies and $|\mu_i|^d(Q_i/Q_{i+1})^d\le1$, so $\Delta_{i,d}/Q_{i+1}^d\ge S+1-S^2/(S+\lambda d)=1+S\lambda d/(S+\lambda d)\ge\frac1{16}\min(d,S)$.

(a), $i>i^*$. Exactly as in the proof of Lemma~\ref{rat:envN}: $d\le H<3k/4\le i$, $|R_i(d)|\le e^{dC_4/S}$ by Lemma~\ref{rat:Rbounds}, so $|R_i(d)||\mu_i|^d(Q_i/Q_{i+1})^d\le e^{-d/S}$, and with $w_{i+1}=w_i+1$, $S\le w_i\le3S$ the quotient is at least $\frac15\min(d,w_i)$.

(b) Let $i<i^*$, $\ell=\ell_i\ge C_1\ge20$, $x=1/\ell$, $\Upsilon=\Upsilon_i$, $\lambda=\lambda_i$, $b=b_i$. By Lemma~\ref{wid:damp} and $|\mu_i|e^{-\varpi /k}\le1$,
\[
\frac{|R_i(1)||\mu_i|w_iQ_i}{Q_{i+1}}\le\frac{\ell\,e^{-b}}{(1+\lambda x)(1+x/\Upsilon)}=:\ell e^{-y'} .
\]
Using $\log(1+u)\ge u-u^2/2$ for $u\ge0$, and $\lambda x\le x$, $x/\Upsilon\le x$, we get $y'\ge\lambda x+b+x/\Upsilon-x^2$. Since $\lambda x+b\ge(1-\delta-C_dkDx)x+\delta x+(4+C_dkD)x^2=x+4x^2$, we have $y'\ge y:=x(1+1/\Upsilon)+3x^2$, and $y\le2x+3x^2$. With $e^{-y}\le1-y+y^2/2$ and $(2x+3x^2)^2/2\le\frac52x^2$ for $x\le1/20$,
\[
\ell e^{-y'}\le\ell\Bigl(1-x-\frac x\Upsilon-3x^2+\frac52x^2\Bigr)\le\ell-1-\frac1\Upsilon .
\]
Hence $\Delta_{i,1}\ge Q_{i+1}(\ell-1-(\ell-1-1/\Upsilon))=Q_{i+1}/\Upsilon_i$. Finally $Q_{i+1}\ge K\Upsilon_{i+1}\ge K\Upsilon_i$.
\end{proof}

\begin{lemma}\label{wid:envN}
There are absolute constants $A,K>0$ such that, if $m\ge2k$, $\delta\le1/8$, $n\ge32k$ and $z\in\mathcal N$, then
\[
|\psi_{i,d}|\le A\,w_i\,Q_i^d\,d^{-3}\qquad(1\le d\le H,\ 1\le i\le k+1).
\]
\end{lemma}

\begin{proof}
It suffices to treat $z\ne1$; at $z=1$ the bound is stated with limit weights, as in Lemma~\ref{rat:envN}. We follow the proof of Lemma~\ref{rat:envN} with $c_m=1/16$ and with Lemma~\ref{wid:margin} in place of \eqref{rat:margin}. Its paragraphs ``Induction'' and ``The series $\Theta_i$'' use only $Q=Q_i\ge K$, $|\varepsilon_i|\le2/(\eta'k)$ and Lemma~\ref{rat:Rbounds}, so they hold verbatim: with $C_6=200/\eta'$, $C_7=1+2/\eta'$, $s_*=2C_R(4A+C_7/K)$, and if $K\ge\max(2C_7,C_6)$ and $s_*\le1/(4C_RC_\omega)$, then for $d\ge2$
\[
|R_i(d)(\Gamma_{i,d}+\sigma_{i,d}+N_{i,d})|\le C_R\Bigl(\frac{C_6}K+\frac{C_7}{AK}+\frac{2C_\omega s_*^2}A\Bigr)A\min(d,w_i)\,Q_i^dd^{-3}.
\]
Choose $A$ with $256C_R^3C_\omega A\le c_m/8$, then $K\ge\max(2C_7,C_6,5C_R/A)$ so large that $C_RC_6/K$, $C_RC_7/(AK)$ and $16C_R^3C_\omega C_7^2/(AK^2)$ are each at most $c_m/8$. Then the right side is at most $\frac{c_m}2A\min(d,w_i)Q_i^dd^{-3}$.

$\psi_1=0$. Assume the bound for $\psi_i$. For $d\ge2$, and for $d=1$ when $i\ge i^*$, the closing step of the proof of Lemma~\ref{rat:envN} with Lemma~\ref{wid:margin}(a) gives $|\psi_{i+1,d}|\le AQ_{i+1}^dd^{-3}(w_{i+1}-c_m\min(d,w_i)+\frac{c_m}2\min(d,w_i))\le Aw_{i+1}Q_{i+1}^dd^{-3}$. For $d=1$ (any $i$), $\Gamma_{i,1}=0$ and $N_{i,1}=0$, so $\psi_{i+1,1}=R_i(1)(\mu_i\psi_{i,1}+\sigma_{i,1})$ with $\sigma_{i,1}=-1+(i-1)\varepsilon_i$, $|\sigma_{i,1}|\le1+4=5$. If $i<i^*$, Lemma~\ref{wid:margin}(b) and $|R_i(1)|\le1$ (Lemma~\ref{wid:damp}) give
\[
|\psi_{i+1,1}|\le|R_i(1)||\mu_i|Aw_iQ_i+5\le Aw_{i+1}Q_{i+1}-AK+5\le Aw_{i+1}Q_{i+1},
\]
since $AK\ge5C_R\ge5$. Induction on $i$ and $d$ proves the lemma.
\end{proof}

\begin{proposition}\label{wid:near}
There are absolute constants $C_N$, $k_N$ and $c_N>0$ such that, if $k\ge k_N$, $2k\le m\le n$, $\delta\log(k+1)\le c_N$ and $z\in\mathcal N$, then $U(z)\ne0$, and there is a continuous logarithm $\mathcal L_N$ of $U$ on $\mathcal N$, real on $\mathcal N\cap\mathbb R$, with
\[
\bigl|\mathcal L_N(z)-\Lambda_1\bigr|\le C_N\,\delta\log(k+1)\,(k|1-z|+1),\qquad\Lambda_1=k\log\frac n{n-k}.
\]
\end{proposition}

\begin{proof}
Take $c_N\le(\log2)/32$, so that $\delta\le1/32$; then $\delta\le1/8$ and $n\ge32k$.

\emph{Size of $Q_{k+1}$.} $\Upsilon_{k+1}=\Upsilon_{i^*}\le1+\sum_{\ell=S+1}^{k-1}1/\ell\le1+\log k\le3\log(k+1)$. In the exponent, $\varpi (k+1)/k\le2\varpi$; $\sum_{j<i^*}b_j\le\delta(1+\log k)+(4+C_dkD)\sum_{\ell>S}\ell^{-2}\le3\delta\log(k+1)+(4+C_dkD)/S\le1+(4+C_d)/C_1\le2$; and $\varpi'(k+1-i^*)/S=\varpi'(S+1)/S\le2\varpi'$. So $Q_{k+1}\le Q_*:=3Ke^{2\varpi +2\varpi'+2}\log(k+1)$.

\emph{Full norm.} As in the proof of Proposition~\ref{rat:near}, $\hat\rho_{k+1}=4/|L_k|\le16\delta$ and $\|g_{k+1}-1\|_{\hat\rho_{k+1}}\le C_9'k\delta e^{C_9k\delta}$, with absolute constants.

\emph{Formal part.} Let $J=\sum_{d\le H}\psi_{k+1,d}v^d$. By Lemma~\ref{wid:envN} and $w_{k+1}=2S+1$, if $16\delta Q_*\le1/2$ (which holds when $c_N$ is small, since $\delta Q_*\le3Ke^{2\varpi +2\varpi'+2}\,\delta\log(k+1)$) then
\[
\|J\|_{\hat\rho_{k+1}}\le A(2S+1)\sum_{d\ge1}(16\delta Q_*)^d\le32A(2S+1)\delta Q_*\le C_{10}\,\delta\log(k+1)\,(kD+1),
\]
using $2S+1\le2C_1(kD+1)+3$. Also $|v_*|\le\hat\rho_{k+1}/2$ (proof of Proposition~\ref{rat:near}), so $|J(v_*)|$ obeys the same bound. Since $kD\le k$, $\|J\|_{\hat\rho_{k+1}}\le2C_{10}\,k\,\delta\log(k+1)$.

\emph{Conclusion.} By Lemma~\ref{rat:trunc} with $\rho=\hat\rho_{k+1}$ and $X_0=v_*$, $\epsilon:=g_{k+1}(v_*)e^{-J(v_*)}-1$ satisfies
\[
|\epsilon|\le2^{-H}\bigl(C_9'k\delta e^{C_9k\delta}+\|J\|e^{\|J\|}\bigr)e^{\|J\|}\le C_{11}\,k\,\delta\log(k+1)\,2^{-H}e^{C_{11}k\,\delta\log(k+1)} .
\]
With $H\ge k/16$ (for $k\ge16$) and $C_{11}c_N\le(\log2)/32$, the right side is at most $C_{11}k\log(k+1)2^{-k/32}\delta$, which is at most $\delta\le1/2$ for $k\ge k_N$. Put $\mathcal L_N=k\operatorname{Log}(1+1/L_k)+J(v_*)+\operatorname{Log}(1+\epsilon)$. As in the proof of Proposition~\ref{rat:near}, it is a continuous logarithm of $U$ on $\mathcal N$, real at real points, and $|k\operatorname{Log}(1+1/L_k(z))-\Lambda_1|\le16\delta kD$. Adding $|J(v_*)|\le C_{10}\delta\log(k+1)(kD+1)$ and $|\operatorname{Log}(1+\epsilon)|\le2\delta$ proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{wid:H}]
Let $k_H\ge\max(k_N,k_A,8(C_1+1),1/D_0)$, where $k_A$ and $C_A$ are the constants of Proposition~\ref{rat:away-b} for $\theta_0=\theta$, $D_0$ and $\eta=1$, and let $c_H\le c_N$ be so small that $\delta\log(k+1)\le c_H$ implies $n\ge C_Ak$. We repeat the proof of Proposition~\ref{rat:logU}. Points of $\overline{G'}$ with $|1-z|\ge D_0$ lie in $\mathcal A_\theta(D_0)$, where by Proposition~\ref{rat:away-b} $U\ne0$ and a continuous logarithm real at $0$ satisfies $|\mathcal L|\le C_Ak\delta$. On $\mathcal N$ Proposition~\ref{wid:near} applies. So $U$ has no zero on the compact set $\overline{G'}=\Omega_k(\theta,\nu)$, hence none on an open star-shaped neighbourhood of it, and the branch $\Lambda$ of $\log U$ real on $[0,1)$ agrees with $\mathcal L$ and with $\mathcal L_N$ on the respective connected sets, each of which contains real points. On $\mathcal N$, $|\Lambda-\Lambda_1|\le C_N\delta\log(k+1)(1+k|1-z|)$. Away, $|\Lambda-\Lambda_1|\le(C_A+2)k\delta\le\frac{C_A+2}{D_0\log2}\,\delta\log(k+1)\,k|1-z|$. This is (H) with $P=\Lambda_1$ and $C_H=\max(C_N,(C_A+2)/(D_0\log2),1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{wid:main}]
Let $B_0$ be the constant of Theorem~\ref{wid:thm} for $\theta=1/32768$, $\nu=\theta/16$ and the constant $C_H$ of Theorem~\ref{wid:H}, and let $C_{\rm key}$ be the constant of Theorem~\ref{key:thm}. Put $C=\max\bigl(1/c_H,\,1/B_0,\,C_{\rm key}k_H^2/\log2,\,2\bigr)$. If $k<k_H$, then $n\ge Ck\log(k+1)\ge C_{\rm key}k_H^2k\ge C_{\rm key}k^3$ and Theorem~\ref{key:thm}(i) applies. If $k\ge k_H$, then $B=\delta\log(k+1)\le1/C\le\min(c_H,B_0)$ and $n\ge2k$; by Theorem~\ref{wid:H}, (H) holds with this $B$, and Theorem~\ref{wid:thm} applies.
\end{proof}

\section{Every shape at width \texorpdfstring{$k^{5/2}$}{k to the 5/2}}\label{nar:sec}

This section improves case (i) of Theorem~\ref{key:thm} from $n\ge Ck^3$ to $n\ge Ck^{5/2}$ for every shape. It also improves case (ii) from $m=k$, $n\ge Ck^{5/2}$, to $n\ge C(1+m-k)^{1/2}k^{9/4}$. What is new is the following. The first Taylor coefficient of the gauged function $g_{k+1}$ of Lemma~\ref{key:gauge-lemma} satisfies an exact first-order recursion (Lemma~\ref{nar:first}). A summation by parts splits it into a part that is analytic on a fixed disk about $z=1$ and a part that is small near $z=1$ (Lemmas~\ref{nar:sbp} and~\ref{nar:Ups}). The remaining coefficients of $g_{k+1}$ are bounded by Lemma~\ref{key:gauge-lemma} at a larger radius (Lemma~\ref{nar:T}). For the small part we need a sharper bound on the stay factors $R_j(1)$ near $z=1$, on a region bounded by a parabola (Lemma~\ref{nar:stay1}). Everything else is taken from Section~\ref{key:sec}.

\begin{theorem}\label{nar:thm}
There is an absolute constant $C$ with the following property. Let $1\le k\le m\le n$ and $a=m-k$, and suppose that
\[
\text{(i) } n\ge Ck^{5/2},\qquad\text{or}\qquad\text{(ii) } n\ge C(1+a)^{1/2}k^{9/4}.
\]
Then for every real $t_0$ with $0\le t_0<mn/k$ and every $p\ge2$, $a_p(t_0)^2<a_{p-1}(t_0)\,a_{p+1}(t_0)$. By $F_{k,m,n}=F_{k,n,m}$ the same holds with $n=\max(m,n)$ and $m=\min(m,n)$ for every rectangle.
\end{theorem}

At $m=k$, case (ii) is $n\ge Ck^{9/4}$. Which term decides the exponent is stated after Lemma~\ref{nar:Zb}: in case (ii) it is the second-order remainder of Lemma~\ref{nar:T}, of size $x^2$ with $x=k^2/n$; in case (i) it is the same remainder together with the term $x\beta$ of Lemma~\ref{nar:Ups}. The constant is absolute but not numerical, as in Section~\ref{key:sec}.

\subsection{Setting}\label{nar:setting}
We use the notation of Subsection~\ref{key:setting}: $1\le k\le m\le n$, $n>k$, $a=m-k$, $A_i=a+i$, $M_i$, $\gamma_i$, $z=kt/(mn)$, $x=k^2/n$, $L_i=M_iz-1$, $B_i=n(1-\gamma_iz)$, $D_i(c)=B_i+cL_i$, $R_i(c)=B_i/D_i(c)$. Further $\beta=a/m$, $\theta=\beta/16384$, $r_G=1+1/(32k)$, and $G$ is the region of Subsection~\ref{key:stay} with this $\theta$. As in Section~\ref{sec:allk} put $T=mn/k$ and
\[
c_i=\frac{A_i}{Tz-A_i}=\frac1{L_i}\quad(1\le i\le k),\qquad c_0=0,
\]
where $c_i=1/L_i$ because $M_iz=Tz/A_i$. Throughout, $x\le10^{-4}$; then $n\ge10^4k^2$, so $n\ge3200k^2$ and $n\ge64k$, and Proposition~\ref{key:logU} applies. Where $L_i\ne0$ we put
\begin{equation}\label{nar:chi}
\chi_i=\frac{B_i}{L_i}=\frac{\beta(k-i)+i(1-z)}{z-kA_i/(mn)},\qquad R_i(1)=\frac{\chi_i}{1+\chi_i}.
\end{equation}
The second expression for $\chi_i$ follows by multiplying numerator and denominator by $kA_i/(mn)$ and using $kA_i-mi=a(k-i)$. Let $D_0=1/200$,
\[
G'=\{|z|<r_G\}\cup\Bigl\{|z|<\tfrac98,\ \operatorname{Re}z<1-\tfrac25(\operatorname{Im}z)^2+\theta|\operatorname{Im}z|\Bigr\}\subset G,
\]
$N=\overline G\cap\{|z-1|\le D_0\}$ and $N'=\overline{G'}\cap\{|z-1|\le D_0\}\subset N$. Points of $N$ have $|z|\ge0.99$.

\begin{lemma}\label{nar:N}
$N$ is path-connected and contains the real segment $[1-D_0,1]$. At every $z\in N$ one has $D_i(c)\ne0$ for $1\le c\le i\le k$, the numbers $\xi_i$ of Lemma~\ref{key:stay-lemma} (case (b) if $\operatorname{Re}z\le1$, case (a) with $r=r_G$ if $|z|\le r_G$ and $\operatorname{Re}z>1$, case (c) otherwise) satisfy $|R_i(c)|\le e^{c\xi_i}$, and the numbers $S_i$ of Lemma~\ref{key:gauge-lemma} satisfy $S_i/|L_i|\le50(k/n)(k/i)^{3/16}\le1/64$.
\end{lemma}

\begin{proof}
Let $z=x_0+\mathrm iy\in N$. If $x_0\le1$, the vertical segment from $z$ to $x_0$ lies in $\{\operatorname{Re}\le1,\ |\cdot|\le|z|\}\subset\overline G$ and in $\{|\cdot-1|\le|z-1|\}$. If $x_0>1$, the horizontal segment from $z$ to $1+\mathrm iy$ lies in $\overline G$: if $z$ is in the closed wedge part, so is the segment, and if $|z|\le r_G$, the segment has smaller modulus. Then the vertical segment from $1+\mathrm iy$ to $1$ follows. All these points are within distance $|z-1|$ of $1$. This proves path-connectedness.

A point of $\overline G$ with $\operatorname{Re}z>1$ and $|z|>r_G$ is of the form $1+\delta+\mathrm iy$ with $0<\delta\le\theta|y|$ and $|z|\le9/8$, so it is a point of case (c). As in the proof of Lemma~\ref{key:radii}, $r_G\le|z|\le1+(1+\theta)|y|$ gives $k|y|\ge1/64$. Lemma~\ref{key:stay-lemma} gives $D_i(c)\ne0$ and the stay bounds, and Lemma~\ref{key:extra} applies. The proof of Lemma~\ref{key:radii} uses of $z$ only which case applies and, in case (c), $k|y|\ge1/64$. So its bound holds at $z$, and $(k/n)(k/i)^{3/16}\le x\le1/3200$.
\end{proof}

\subsection{The first coefficient of the gauge}\label{nar:first-sec}
We use the objects of the proof of Lemma~\ref{key:gauge-lemma} at a point $z$ with $|z|\ge5/8$ and $D_i(c)\ne0$ for all $1\le c\le i\le k$, when $n\ge16k$. These are the polynomials $p_i$ and $g_i$ (with $g_1=1$), the polynomials $h_i$, $\mu_i=L_i/L_{i-1}$, and the identities \eqref{key:diag} and
\begin{equation}\label{nar:Urep}
U=\Bigl(1+\frac1{L_k}\Bigr)^k g_{k+1}(v_*),\qquad v_*=\frac1{1+L_k}.
\end{equation}
There $|L_i|\ge8$. These identities are exact algebra and need no bound. Write $g_{i,1}$ for the coefficient of $v$ in $g_i$.

\begin{lemma}\label{nar:first}
Under these assumptions put $y_i=c_i\,g_{i+1,1}$ for $1\le i\le k$, $y_0=0$, and
\[
\kappa_i=(i-1)c_{i-1}-ic_i\qquad(1\le i\le k).
\]
Then $y_i=R_i(1)\,(y_{i-1}+\kappa_i)$ for $1\le i\le k$. Hence, with $\varpi_l=\prod_{j=l}^kR_j(1)$,
\[
y_k=\sum_{l=1}^k\kappa_l\,\varpi_l,\qquad\text{and}\qquad g_{k+1,1}\,v_*=\frac{y_k}{1+c_k}=:\Upsilon .
\]
\end{lemma}

\begin{proof}
By \eqref{key:diag}, $g_{i+1,1}=R_i(1)h_{i,1}$. For $i=1$, $h_1=1-v$ gives $h_{1,1}=-1$, so $y_1=R_1(1)(-c_1)=R_1(1)\kappa_1$. For $i\ge2$, the coefficient of $v$ in $h_i(v)=(1-v)(1+(\mu_i-1)v)^{i-1}g_i(\mu_iv/(1+(\mu_i-1)v))$ is $-1+(i-1)(\mu_i-1)+\mu_ig_{i,1}$, because $g_i(0)=1$. Multiply by $c_i$ and use $c_i\mu_i=c_{i-1}$. This gives $c_ih_{i,1}=-c_i+(i-1)(c_{i-1}-c_i)+c_{i-1}g_{i,1}=\kappa_i+y_{i-1}$, so $y_i=R_i(1)(y_{i-1}+\kappa_i)$. Unrolling the recursion from $y_0=0$ gives the sum. Finally $v_*=c_k/(1+c_k)$, so $g_{k+1,1}v_*=y_k/(1+c_k)$.
\end{proof}

\begin{lemma}[summation by parts]\label{nar:sbp}
Put $\phi_l=\chi_l\kappa_l$. At every $z$ as in Lemma~\ref{nar:first},
\[
y_k=\phi_k-\phi_1\varpi_1-\sum_{l=2}^k(\phi_l-\phi_{l-1})\,\varpi_l .
\]
\end{lemma}

\begin{proof}
All terms are rational functions of $z$, and both sides are finite wherever $D_j(1)\ne0$ and $L_j\ne0$ for all $j$. It is therefore enough to prove the identity on the dense set where moreover $\chi_l\notin\{0,-1\}$ for all $l$. There $\kappa_l=\phi_l/\chi_l$, and $\varpi_l(1+1/\chi_l)=\varpi_{l+1}$, with $\varpi_{k+1}=1$. Hence $\kappa_l\varpi_l=\phi_l(\varpi_{l+1}-\varpi_l)$, and
\[
\sum_{l=1}^k\phi_l(\varpi_{l+1}-\varpi_l)=\phi_k\varpi_{k+1}+\sum_{l=2}^k\phi_{l-1}\varpi_l-\sum_{l=1}^k\phi_l\varpi_l ,
\]
which is the claim.
\end{proof}

\subsection{The other coefficients}\label{nar:T-sec}

\begin{lemma}\label{nar:T}
Let $x\le10^{-4}$ and $z\in N$. Then, with the branch of Proposition~\ref{key:logU} and the principal logarithm $\operatorname{Log}$,
\[
\log U(z)=k\operatorname{Log}(1+c_k)+\Upsilon+\mathrm{Rem},\qquad|\Upsilon|\le200x,\qquad|\mathrm{Rem}|\le10^6x^2 .
\]
\end{lemma}

\begin{proof}
Let $\sigma=1/(3200x)\ge3$. The proof of Lemma~\ref{key:gauge-lemma} uses the numbers $S_i$ only through $\rho_i=S_i/|L_{i-1}|$ and $\varrho_i=S_ie^{-1/(16i)}/|L_i|$, and the hypothesis $S_i\le|L_i|/64$ only through $\varrho_i\le1/64$, which gives $|\mu_i-1|\varrho_i\le1/(32i)$. Its induction is unchanged if every $S_i$ is replaced by $\sigma S_i$, provided $\sigma S_i\le|L_i|/64$. The induction then gives
\[
\|g_{k+1}\|_{r}\le\exp\Bigl(3\sigma\sum_{i=1}^k\varrho_i\Bigr),\qquad r=\frac{2\sigma}{|L_k|}.
\]
By Lemma~\ref{nar:N}, $\sigma S_i/|L_i|\le50\sigma x=1/64$, and $\sum_i\varrho_i\le\sum_iS_i/|L_i|\le50(k/n)\sum_{i\le k}(k/i)^{3/16}\le50\cdot\frac{16}{13}x$. So $3\sigma\sum_i\varrho_i<0.058$ and $\|g_{k+1}\|_r\le1.06$.

Write $g=g_{k+1}=1+g_1v+\sum_{d\ge2}g_dv^d$. Since $|L_k|\ge8$, $|1+L_k|\ge|L_k|/2$ and $|v_*|\le2/|L_k|=r/\sigma$. Hence $|g_1|r\le\|g\|_r-1\le0.06$ and
\[
|\Upsilon|=|g_1v_*|\le\frac{0.06}{\sigma}\le192x,\qquad |T_*|:=\Bigl|\sum_{d\ge2}g_dv_*^d\Bigr|\le\sigma^{-2}\sum_{d\ge2}|g_d|r^d\le\frac{0.06}{\sigma^2}\le6.2\cdot10^5x^2 ,
\]
where we used Lemma~\ref{nar:first} for $\Upsilon=g_1v_*$. Put $u=\Upsilon+T_*$. Since $x\le10^{-4}$, $|u|\le192x+62x\le0.03$. By \eqref{nar:Urep} and $1+1/L_k=1+c_k$, $U=(1+c_k)^k(1+u)$. On $N$, $c_k=k/(nz-k)$ has modulus at most $2k/n\le1/64$. The function $k\operatorname{Log}(1+c_k)+\operatorname{Log}(1+u)$ is continuous on $N$, its exponential is $U$, and it is real at the real point $1-D_0$, as is the branch of Proposition~\ref{key:logU}. Since $N$ is connected (Lemma~\ref{nar:N}), the two agree. So $\mathrm{Rem}=T_*+(\operatorname{Log}(1+u)-u)$, and $|\operatorname{Log}(1+u)-u|\le|u|^2\le(254x)^2$. Hence $|\mathrm{Rem}|\le6.2\cdot10^5x^2+6.5\cdot10^4x^2\le10^6x^2$.
\end{proof}

\subsection{Stay factors of the first column near \texorpdfstring{$z=1$}{z=1}}\label{nar:stay-sec}

\begin{lemma}\label{nar:stay1}
Let $x\le10^{-4}$ and $z\in N'$. Put $\tau=(\operatorname{Im}z)^2+\frac98\max(0,\operatorname{Re}z-1)$. Then $D_j(1)\ne0$, and for $1\le j\le k$
\[
\log|R_j(1)|\le\frac1{n-k}+\frac{0.71}j+\varepsilon'_j,\qquad\varepsilon'_j\ge0,\qquad\sum_{j=1}^k\varepsilon'_j\le0.2 .
\]
Moreover $|R_j(1)|\le1$ for every $j$ with $8j\tau\le1$. Consequently
\[
|\varpi_l|\le2.6\,(k/l)^{0.71}\quad(1\le l\le k),\qquad |\varpi_1|\le2.6\,(1+8k\tau).
\]
\end{lemma}

\begin{proof}
$D_j(1)\ne0$ by Lemma~\ref{nar:N}. As in the proof of Lemma~\ref{key:stay-lemma}, $\log|R_j(1)|=\log\frac n{n-1}+f(\gamma_j)-f(\gamma_{j,1})$ with $f(u)=\log|1-uz|$, $\log\frac n{n-1}\le\frac1{n-k}$, and $\gamma_j-\gamma_{j,1}\le\gamma_j/j\le1/j$. Three cases cover $N'$.

(a') $|z|\le r_G$. The proof of Lemma~\ref{key:stay-lemma}(a) with $c=1$ shows that the maximum of $|R_j(1)|$ on $|z|\le r_G$ is attained at $z=\pm r_G$, that $|R_j(1)|\le1$ at $z=r_G$, and that at $z=-r_G$ the logarithm is at most $\frac1{n-k}+\frac1j\log(1+\gamma_jr_G)\le\frac1{n-k}+\frac1j\log(2.032)$, because $r_G\le1+\frac1{32}$. Here $\log2.032<0.71$. Put $\varepsilon'_j=0$.

(b') $\operatorname{Re}z\le1-\frac25y^2$, where $y=\operatorname{Im}z$. We show $f'(u)\le0.65$ for $0\le u\le1$ at every such $z$ with $|z-1|\le2D_0$ and $1-uz\ne0$. Write $z=1-h+\mathrm iy$, so $h\ge\frac25y^2\ge0$ and $|h|,|y|\le1/100$. Then $f'(u)=(u|z|^2-\operatorname{Re}z)/|1-uz|^2$. If $y=0$, the numerator is $(1-h)(u(1-h)-1)\le0$. If $y\ne0$ and $f'(u)>0$, then $u>\operatorname{Re}z/|z|^2\ge0.99/1.0201>0.97$. Also the numerator is at most $|z|^2-\operatorname{Re}z=y^2-h(1-h)\le y^2-\frac25y^2(1-h)\le0.604\,y^2$, and the denominator is at least $(uy)^2\ge0.94\,y^2$. So $f'(u)\le0.65$. If $1-uz=0$ for some $u\in[\gamma_{j,1},\gamma_j]$, then $y=0$, $z=1/u\ge1$, so $z=1=u=\gamma_j$, and then $B_j=0$ and $R_j(1)=0$. Otherwise $f(\gamma_j)-f(\gamma_{j,1})\le0.65/j$. Put $\varepsilon'_j=0$.

(c') The remaining points: $|z|>r_G$ and $1-\frac25y^2<\operatorname{Re}z\le1-\frac25y^2+\theta|y|$. Then $y\ne0$. Put $\delta''=\operatorname{Re}z-1+\frac25y^2\in(0,\theta|y|]$ and $z'=z-\delta''$, a point of case (b') with $|z'-1|\le2D_0$. From $|z|^2\le(1+\theta|y|)^2+y^2\le1+3|y|$ and $|z|^2\ge r_G^2\ge1+1/(16k)$ we get $k|y|\ge1/64$. We claim that $|1-uw|\ge(1-u+|y|)/5$ for $w\in\{z,z'\}$ and $0\le u\le1$. If $u\le1/2$, then $|1-uw|\ge1-\frac9{16}=\frac7{16}\ge\frac{1+9/8}5$. If $u\ge1/2$, then $|\operatorname{Im}(1-uw)|=u|y|\ge|y|/2$ and $\operatorname{Re}(1-uw)\ge1-u(1+\theta|y|)\ge(1-u)-\theta|y|$. If $3|y|\ge2(1-u)$, the first bound gives the claim. Otherwise $4(1-u)>6|y|\ge(1+5\theta)|y|$ gives $(1-u)-\theta|y|\ge(1-u+|y|)/5$. Since $f_w'(u)=\operatorname{Re}\frac{-w}{1-uw}$,
\[
f_z'(u)-f_{z'}'(u)\le\frac{\delta''}{|1-uz|\,|1-uz'|}\le\frac{25\,\theta|y|}{(1-u+|y|)^2}\le\frac{25\,\theta|y|}{(1-\gamma_j+|y|)^2}\qquad(u\le\gamma_j).
\]
Integrating over $[\gamma_{j,1},\gamma_j]$ and using (b') at $z'$ gives the claim with $\varepsilon'_j=25\theta(\gamma_j/j)|y|/(1-\gamma_j+|y|)^2$. This is the $\varepsilon_j$ of Lemma~\ref{key:stay-lemma}(c), and Lemma~\ref{key:extra} ($k|y|\ge1/64$) gives $\sum_j\varepsilon'_j\le0.2$.

For the second claim, $|R_j(1)|\le1$ is equivalent to $\operatorname{Re}\chi_j\ge-\frac12$ (and holds trivially if $L_j=0$, because then $R_j(1)=1$). In \eqref{nar:chi} write $\chi_j=\mathcal N/\mathcal Q$, with $\mathcal Q=z-kA_j/(mn)$. Then $|\mathcal Q|\ge0.99-1/64\ge\frac12$ and $0<\operatorname{Re}\mathcal Q\le1.02$. Also
\[
\operatorname{Re}(\mathcal N\overline{\mathcal Q})=\bigl(\beta(k-j)+j(1-\operatorname{Re}z)\bigr)\operatorname{Re}\mathcal Q-jy^2\ge-j\bigl(y^2+1.02\max(0,\operatorname{Re}z-1)\bigr)\ge-j\tau ,
\]
so $\operatorname{Re}\chi_j\ge-4j\tau\ge-\frac12$ when $8j\tau\le1$.

Finally, $|\varpi_l|\le\exp\bigl(\frac k{n-k}+0.2+0.71\sum_{j=l}^k\frac1j\bigr)\le e^{0.92}(k/l)^{0.71}$, using $\sum_{j=l}^k1/j\le1+\log(k/l)$ and $k/(n-k)\le0.01$. Let $j_0=k$ if $8k\tau\le1$, and $j_0=\lfloor1/(8\tau)\rfloor$ otherwise. Then $|\varpi_1|\le|\varpi_{j_0+1}|$, with $\varpi_{k+1}=1$. If $j_0<k$, then $k/(j_0+1)<8k\tau$, so $|\varpi_1|\le2.6\,(8k\tau)^{0.71}$.
\end{proof}

\subsection{The first coefficient near \texorpdfstring{$z=1$}{z=1}}\label{nar:Ups-sec}

\begin{lemma}\label{nar:Ups}
Let $x\le10^{-4}$, $z\in N'$, $D=|1-z|$ and $\tau$ as in Lemma~\ref{nar:stay1}. Then $\Upsilon=\Upsilon^{a}+\Upsilon^{s}$ with $\Upsilon^{a}=\chi_k\kappa_k/(1+c_k)$ and
\[
|\Upsilon^{s}|\le800\,x(\beta+D)+\frac{40\,(\beta k+1)(\beta k+D)(1+8k\tau)}n .
\]
The function $Q=k\operatorname{Log}(1+c_k)+\Upsilon^{a}$ is analytic on $|z-1|<1/2$, and $|Q|\le30x$ there.
\end{lemma}

\begin{proof}
For fixed $z$ with $|z|\ge1/2$ and real $s\in[0,k]$, put $\nu(s)=s(a+s)/(Tz-a-s)$. Then $\kappa_l=\nu(l-1)-\nu(l)$. Since $T\ge3200m$, $|Tz-a-s|\ge T|z|-m\ge T/4$. So
\begin{gather*}
|\nu'(s)|\le\frac{4(a+2s)}T+\frac{16s(a+s)}{T^2}\le\frac{8k}n+\frac{16k^2}{n^2}\le\frac{9k}n,\\
|\nu''(s)|\le\frac8T+\frac{32(a+2s)}{T^2}+\frac{128s(a+s)}{T^3}\le\frac9n ,
\end{gather*}
because $a+2s\le2m$, $s(a+s)\le km$ and $T=mn/k$. If $|z|\ge0.99$, then $|Tz-a-s|\ge T/2$ and the same computation gives $|\nu'|\le5k/n$ and $|\nu''|\le5/n$. Hence, on $N'$, $|\kappa_l|\le5k/n$ and $|\kappa_l-\kappa_{l-1}|\le5/n$. Moreover $|\kappa_1|=|c_1|\le2(a+1)/T\le2(\beta k+1)/n$, since $(a+1)k/m\le\beta k+1$.

In \eqref{nar:chi}, $|\mathcal Q_l|\ge\frac12$, $|\mathcal N_l|\le\beta(k-l)+lD\le k(\beta+D)$, $\mathcal N_l-\mathcal N_{l-1}=-\beta+(1-z)$ and $\mathcal Q_l-\mathcal Q_{l-1}=-k/(mn)$. Hence $|\chi_l|\le2k(\beta+D)$, $|\chi_1|\le2(\beta k+D)$, and
\[
|\chi_l-\chi_{l-1}|\le\frac{|\mathcal N_l-\mathcal N_{l-1}|}{|\mathcal Q_l|}+\frac{|\mathcal N_{l-1}|\,|\mathcal Q_l-\mathcal Q_{l-1}|}{|\mathcal Q_l|\,|\mathcal Q_{l-1}|}\le2(\beta+D)+\frac{4k^2(\beta+D)}{mn}\le6(\beta+D).
\]
So, for $l\ge2$, $|\phi_l-\phi_{l-1}|\le|\chi_l-\chi_{l-1}||\kappa_l|+|\chi_{l-1}||\kappa_l-\kappa_{l-1}|\le40k(\beta+D)/n$, and $|\phi_1|\le4(\beta k+D)(\beta k+1)/n$.

By Lemmas~\ref{nar:first} and~\ref{nar:sbp}, $\Upsilon-\Upsilon^{a}=-(1+c_k)^{-1}\bigl(\phi_1\varpi_1+\sum_{l\ge2}(\phi_l-\phi_{l-1})\varpi_l\bigr)$. Also $|1+c_k|\ge\frac12$, and $\sum_{l=1}^kl^{-0.71}\le k^{0.29}/0.29\le3.5\,k^{0.29}$. With Lemma~\ref{nar:stay1} this gives
\[
|\Upsilon^{s}|\le2\Bigl(\frac{40k(\beta+D)}n\cdot2.6\cdot3.5\,k+\frac{4(\beta k+D)(\beta k+1)}n\cdot2.6(1+8k\tau)\Bigr),
\]
which is the bound.

On $|z-1|<\frac12$ we have $|z|>\frac12$ and $|nz-k|\ge n/4$. So $c_k=k/(nz-k)$ satisfies $|c_k|\le4k/n\le\frac12$, and $|k\operatorname{Log}(1+c_k)|\le2k|c_k|\le8x$. Next, $\chi_k=k(1-z)/(z-k/n)$ has modulus at most $1.1k$, and $|\kappa_k|\le9k/n$ by the first estimate. All these functions are analytic there, because their denominators do not vanish. Hence $|\Upsilon^{a}|\le2\cdot1.1k\cdot9k/n\le20x$ and $|Q|\le28x$.
\end{proof}

\subsection{Coefficients at a tilt}\label{nar:coef-sec}
Fix $z_0\in[0,1)$, $w=1-z_0$, $z=z_0+wv$, $\Phi(v)=\log U(z_0+wv)$, $K=\max(1,kw)$, $\eta=1/(32kw)$, and $\Lambda_p=\min(\theta^{-1},\sqrt p)$ ($\Lambda_p=\sqrt p$ if $\beta=0$), as in Subsection~\ref{key:coef}. Put $v_w(h)=1+\theta h-\frac25wh^2+\mathrm ih$, $R_w=|v_w(1/2)|$, and
\[
V'=\{|v|\le1+\eta\}\cup\{|v|\le R_w,\ \operatorname{Re}v\le1+\theta|\operatorname{Im}v|-\tfrac25w(\operatorname{Im}v)^2\}.
\]

\begin{lemma}\label{nar:V}
(a) $z_0+w\overline{V'}\subset\overline{G'}$. (b) $1.029\le R_w<9/8$, and $|v_w(h)|$ increases on $[0,\frac12]$. For $|\operatorname{Im}v|\ge\frac12$, the points of $|v|=R_w$ satisfy the inequality defining $V'$. (c) There are absolute $C,c>0$ such that for integers $p\ge1$ and $0\le e\le5$,
\[
I_e(p):=\int_{\partial V'}|1-v|^e|v|^{-p-1}|dv|\le C\,p^{-e-1}\Lambda_p^{\,e+1}e^{-p/(cK)} .
\]
\end{lemma}

\begin{proof}
(a) $|z|\le z_0+w|v|$, and $1+\eta=1+1/(32kw)$ gives $|z|\le r_G$ on the first part. On the second part $|z|\le R_w<9/8$, and $\operatorname{Re}z-1=w(\operatorname{Re}v-1)\le\theta|\operatorname{Im}z|-\frac25(\operatorname{Im}z)^2$.

(b) $R_w^2=(1+\theta/2-w/10)^2+\frac14\in[0.81+0.25,\ (1+\theta/2)^2+0.25]$. The derivative of $|v_w(h)|^2$ is $2h(1-0.8w(1+\theta h-0.4wh^2))+2\theta(1+\theta h-0.4wh^2)>0$. For $\frac12\le y\le R_w$, the right point $\sqrt{R_w^2-y^2}$ of the circle has derivative $-y/\sqrt{R_w^2-y^2}\le-y/R_w<-0.8y$. The curve $1+\theta y-\frac25wy^2$ has derivative at least $-0.8y$, and the two agree at $y=\frac12$.

(c) On the curve, for $0\le h\le\frac12$: $|v_w(h)|^2\ge1+2\theta h(1-0.4h^2)+(1-0.8w)h^2\ge1+1.8\theta h+0.2h^2$, and $|v_w(h)|^2\le1.3$. So $\log|v_w(h)|\ge0.07(\theta h+h^2)$. Also $|1-v_w(h)|\le1.3h$ and $|v_w'(h)|\le1.5$. If $1+\eta\ge R_w$, then $V'\supset\{|v|\le R_w\}$ and we integrate over $|v|=R_w$ instead. There the integrand is at most $2.2^eR_w^{-p-1}$, and $kw\le1/(32\cdot0.029)$, so $K\le2$; the claim follows because $\Lambda_p\ge1$. Otherwise $\partial V'$ consists of three parts. The first is the curve $v_w(\pm h)$, $h_*\le h\le\frac12$, where $|v_w(h_*)|=1+\eta$. The second is the inner arc of $|v|=1+\eta$ through $1+\eta$, between $v_w(\pm h_*)$. The third is the outer arc of $|v|=R_w$. From $2\eta+\eta^2=|v_w(h_*)|^2-1\in[1.8\theta h_*+0.2h_*^2,\ 2.1\theta h_*+1.1h_*^2]$ and $\eta<0.13$, we get $0.09(\theta h_*+h_*^2)\le\eta\le1.1(\theta h_*+h_*^2)\le h_*$. On the inner arc $|\operatorname{Im}v|\le h_*$, its length is at most $\pi h_*$, and $|1-v|\le\eta+\pi h_*\le5h_*$. The rest is the proof of Lemma~\ref{key:coef-lemma} with these constants. The curve contributes at most $Ce^{-0.03p\eta}\int_0^\infty h^ee^{-0.03p(\theta h+h^2)}dh\le Ce^{-0.03p\eta}\min((\theta p)^{-e-1},p^{-(e+1)/2})$. The inner arc contributes at most $(5h_*)^e\pi h_*(1+\eta)^{-p}\le Ce^{-0.4p\eta}\sup_{h>0}h^{e+1}e^{-0.04p(\theta h+h^2)}$, which has the same bound. The outer arc contributes at most $C\,1.029^{-p}$. Finally $e^{-0.03p\eta}\le e^{-p/(1100K)}$ when $kw\ge1$; when $kw<1$, $\eta>1/32$.
\end{proof}

For $p\ge1$ put $P=(\beta k+1)/n$ and
\begin{gather*}
\mathcal A_0=x^2+x\beta+P\beta k,\qquad\mathcal A_1=xw+Pw+P\beta k\cdot kw\theta,\\
\mathcal A_2=P\beta k\cdot kw^2+Pw\cdot kw\theta,\qquad\mathcal A_3=Pw\cdot kw^2 .
\end{gather*}

\begin{lemma}\label{nar:coef}
There are absolute constants $C,c>0$ and $k_1$ such that, if $x\le10^{-4}$, and $k\ge k_1$ or $w\le1/500$, then for $j\in\{0,1,2\}$ and $p\ge1$
\[
\bigl|[v^p](1-v)^j\Phi\bigr|\le C\Bigl(\sum_{b=0}^3\mathcal A_b\,p^{-j-b-1}\Lambda_p^{\,j+b+1}e^{-p/(cK)}+x\,e^{-cp}\Bigr).
\]
\end{lemma}

\begin{proof}
On $z_0+w\partial V'\cap N'$ we have $D=w|1-v|$ and $\tau\le w^2|1-v|^2+\frac98w(\operatorname{Re}v-1)^+$. On the inner arc $(\operatorname{Re}v-1)^+\le\eta$. Elsewhere on $\partial V'$, $\operatorname{Re}v-1\le\theta|\operatorname{Im}v|\le\theta|1-v|$. So $1+8k\tau\le\frac43(1+8kw^2|1-v|^2+9kw\theta|1-v|)$. Lemmas~\ref{nar:T} and~\ref{nar:Ups} give, at such points,
\begin{equation}\label{nar:amp}
|\Upsilon^{s}+\mathrm{Rem}|\le C\sum_{b=0}^3\mathcal A_b|1-v|^b .
\end{equation}

\emph{Case $w\le1/500$.} Then $|z-1|=w|1-v|\le2.2w<D_0$ on $z_0+w\overline{V'}$, so this set lies in $N'$ by Lemma~\ref{nar:V}(a), and $\Phi=Q+\Upsilon^{s}+\mathrm{Rem}$ there. The function $Q(z_0+wv)$ is analytic for $|v-1|<1/(2w)$, a disk that contains $|v|\le1/(4w)$, and it is bounded by $30x$ there (Lemma~\ref{nar:Ups}). By Cauchy's estimate on $|v|=125\le1/(4w)$, $|[v^s]Q(z_0+wv)|\le30x\cdot125^{-s}$ for $s\ge0$, so its contribution to $[v^p](1-v)^j\Phi$ is at most $30x\sum_{i\le\min(j,p)}\binom ji125^{i-p}\le4\cdot30x\cdot125^{2-p}$. The contribution of $\Upsilon^{s}+\mathrm{Rem}$ is at most $(2\pi)^{-1}\int_{\partial V'}|\Upsilon^{s}+\mathrm{Rem}||1-v|^j|v|^{-p-1}|dv|$. By \eqref{nar:amp} and Lemma~\ref{nar:V}(c) this is the sum.

\emph{Case $w>1/500$ and $k\ge k_1$.} Let $h_0=1/600$. Then $\eta\le500/(32k)$, so $h_*\le(12\eta)^{1/2}\le h_0/4$ for $k\ge k_1$, with $k_1$ absolute. Let $\Gamma_n$ be the inner arc together with the curve pieces $h_*\le h\le h_0$, and let $\Gamma_f=\partial V'\setminus\Gamma_n$. On $\Gamma_n$, $|1-v|\le\max(1.3h_0,5h_*)\le1.3h_0$, so $|z-1|\le w|1-v|<D_0$ and $z\in N'$. On $\Gamma_f$, $|v|\ge\min(e^{0.07h_0^2},1.029)=:1+c_f$, and $|\Phi|\le220x$ by Proposition~\ref{key:logU}. So $\Gamma_f$ contributes at most $Cx(1+c_f)^{-p}$. On $\Gamma_n$ write $\Phi=Q+\Upsilon^{s}+\mathrm{Rem}$. The part $\Upsilon^{s}+\mathrm{Rem}$ is bounded as in the first case. For $Q$, let $\Gamma'_n$ be the arc of $|v|=|v_w(h_0)|$ from $v_w(-h_0)$ to $v_w(h_0)$ through the positive real axis. Both arcs lie in the disk $|v-1|\le2h_0$, and so does the region they bound. There $|z-1|\le2h_0<\frac12$ and $v\ne0$, so $Q(z_0+wv)(1-v)^jv^{-p-1}$ is analytic on it, and its integral over $\Gamma_n$ equals that over $\Gamma'_n$. On $\Gamma'_n$, $|v|\ge1+c_f$ and $|Q|\le30x$. So this part is at most $Cx(1+c_f)^{-p}$.
\end{proof}

Write $E_q=q[v^q]\Phi$ as in Subsection~\ref{key:coef}, and put
\[
\Theta'_p=\sum_{b=0}^3\mathcal A_b\Bigl(\frac{\Lambda_p}p\Bigr)^be^{-p/(cK)}+x\,p^3e^{-cp}.
\]
Lemma~\ref{nar:coef} with $j=0,1,2$, the identities for $E_{p+1}-E_p$ and $E_{p+1}-2E_p+E_{p-1}$ of Subsection~\ref{key:coef}, $\Lambda_{p\pm1}\le\sqrt2\Lambda_p$, $\Lambda_p\ge1$ and $e^{-(p\pm1)/(cK)}\le e^{1/c}e^{-p/(cK)}$ give, with an absolute $C_1'$ and for $p\ge2$,
\begin{equation}\label{nar:Ebounds}
|E_q|\le C_1'\Lambda_p\Theta'_p\ (q=p,p\pm1),\qquad|E_{p\pm1}-E_p|\le C_1'\frac{\Lambda_p^2}p\Theta'_p,\qquad|E_{p+1}-2E_p+E_{p-1}|\le C_1'\frac{\Lambda_p^3}{p^2}\Theta'_p .
\end{equation}
This is \eqref{key:Ebounds} with $\Theta'_p$ in place of $\Theta_p$. The derivation of \eqref{key:rel} uses only \eqref{key:Ebounds}, \eqref{key:sig}, $s_p\ge1$ and $\Lambda_p\ge1$. So for $p\ge4$
\begin{equation}\label{nar:rel}
|N(\mathcal B)-N(s)|\le C_3'(Z'+Z'^2)s_p^2,\qquad Z'=\frac{\Lambda_p^3\Theta'_p}{s_p}=\sum_{b=0}^3\mathcal A_bY_b+\frac{x\,p^3e^{-cp}\Lambda_p^3}{s_p},\qquad Y_b=\frac{\Lambda_p^{3+b}e^{-p/(cK)}}{p^b\,s_p}.
\end{equation}

\begin{lemma}\label{nar:Zb}
There is an absolute $C_6$ such that for all $p\ge4$ and $z_0\in[0,1)$
\[
Z'\le C_6\Bigl(x+x^2\bigl(\sqrt k+\min(k,\beta k^{3/2})\bigr)+x\min(\sqrt k,\beta k)+\frac{(\beta k+1)k^{3/2}}n+\frac{k^2}n\Bigr).
\]
\end{lemma}

\begin{proof}
The last term of $Z'$ is at most $xp^{9/2}e^{-cp}\le Cx$. If $a\ge1$, then $\beta k=ak/(k+a)\ge\frac12$, so $\beta k+1\le3\beta k$ whenever $\beta>0$. We use $\Lambda_p^2\le p$, Lemma~\ref{key:slow}, and $\sup_{H>0}H^se^{-H/c}<\infty$ for each fixed $s$; $C$ denotes absolute constants.

\emph{$kw\le1$.} Then $K=1$, $Y_b\le p^{3/2}e^{-p/c}\le C$, and $w\le1/k$. So $\mathcal A_0+\mathcal A_1+\mathcal A_2+\mathcal A_3\le C(x^2+x\beta+x+P\beta k+P)\le C(x+(\beta k+1)^2/n)$.

\emph{$kw>1$, and $\beta=0$ or $H\beta k\le1$, where $H=p/(kw)$.} Then $s_p\ge k/(4e)$ and $Y_b\le Cp^{(3-b)/2}e^{-H/c}/k$. Since $p=Hkw$, $Y_0\le C\sqrt k$, $Y_1\le CHwe^{-H/c}\le Cw$, $Y_2\le C\sqrt p\,e^{-H/c}/k$ and $Y_3\le C/k$. Hence:
$\mathcal A_0Y_0\le C(x^2\sqrt k+x\beta\sqrt k+P\beta k^{3/2})$;
$xwY_1+PwY_1\le C(x+P)$;
$P\beta k\cdot kw\theta\,Y_1\le CP\beta k\cdot kw\beta\cdot Hw\le CP\beta k$, using $\beta\le1/(Hk)$;
$P\beta k\cdot kw^2Y_2\le CP\beta k\cdot kw^2(kw)^{1/2}/k\le CP\beta k^{3/2}$;
$Pw\cdot kw\theta\,Y_2\le CPw^2\beta\sqrt k\le CP\beta k$;
$\mathcal A_3Y_3\le CP$.

\emph{$kw>1$, $\beta>0$ and $H\beta k>1$.} Then $1/s_p\le4eH\beta$, $\Lambda_p\le\min(16384\beta^{-1},\sqrt p)$, and $\Lambda_p^{3+b}p^{-b}\le\Lambda_p^3p^{-b/2}$. So $Y_b\le CH\beta e^{-H/c}\min(\beta^{-3},p^{3/2})p^{-b/2}$, and also $kw=p/H$. Hence:
$x^2Y_0\le Cx^2\min(\beta^{-2},\beta k^{3/2})\le Cx^2\min(k,\beta k^{3/2})$;
$x\beta Y_0\le Cx\min(\beta^{-1},\beta^2k^{3/2})\le Cx\min(\sqrt k,\beta k)$ (for the first bound, $\min(\beta^{-1},\beta^2k^{3/2})\le k^{1/2}$; for the second, $\beta^2k^{3/2}\le\beta k$ if $\beta\le k^{-1/2}$, and $\beta^{-1}\le\beta k$ otherwise);
$P\beta kY_0\le 3\beta^2k^2\min(\beta^{-2},\beta k^{3/2})/n\le3k^2/n$;
$(xw+Pw)Y_1\le C(x+P)He^{-H/c}\min(\beta^{-2}p^{-1/2},\beta p)\le C(x+P)\min(\sqrt k,\beta k)$;
$P\beta k\cdot kw\theta\,Y_1\le CP\beta^3k\,p^{1/2}\min(\beta^{-3},p^{3/2})He^{-H/c}/H\le CPk\sqrt p\,e^{-H/c}\le CPk^{3/2}$;
$P\beta k\cdot kw^2Y_2\le CP\beta k\min(\beta^{-2},\beta p^{3/2})He^{-H/c}\le3Ck^2/n$;
$Pw\cdot kw\theta\,Y_2\le CP\beta\min(\beta^{-2},\beta p^{3/2})\le CP\sqrt k$;
$\mathcal A_3Y_3\le CPw\cdot(p/H)w\cdot H\beta e^{-H/c}\le CP\beta k$.

In all cases, $P(1+\sqrt k+\beta k)+(\beta k+1)^2/n+P\beta k^{3/2}\le C(\beta k+1)k^{3/2}/n$. Collecting the terms gives the bound.
\end{proof}

The bound shows which terms decide. For $n\ge Ck^{5/2}$ all terms are small; the terms $x^2k$, $x\sqrt k$ and $\beta k^{5/2}/n$ need this width, the first two at $\beta\approx k^{-1/2}$. At $m=k$ only $x^2\sqrt k$ needs more than $n\ge Ck^2$, and it needs $n\ge Ck^{9/4}$. The term $x^2$ comes from $\mathrm{Rem}$ in Lemma~\ref{nar:T}.

\begin{proof}[Proof of Theorem~\ref{nar:thm}]
Let $C_{\mathrm{key}}$ be the constant of Theorem~\ref{key:thm}, $x_1$ that of Lemma~\ref{key:small}, $z_*'=\min(1,1/(4C_3'))$, and $k_1$ that of Lemma~\ref{nar:coef}. In case (ii) with $a\ge\sqrt k$ we have $n\ge Ck^{5/2}$, so case (i) applies; hence in case (ii) we may assume $a<\sqrt k$. If $k<k_1$, then $n\ge Ck^{9/4}\ge C_{\mathrm{key}}k^3$ once $C\ge C_{\mathrm{key}}k_1^{3/4}$, and Theorem~\ref{key:thm}(i) applies. Let $k\ge k_1$. Both hypotheses give $x\le k^{-1/4}/C$, so $x\le\min(10^{-4},x_1)$ for $C$ large. For $p\in\{2,3\}$, Lemma~\ref{key:small} gives $N(\mathcal B)>0$. Let $p\ge4$. We show that $Z'\le z_*'$ for $C$ large; then \eqref{nar:rel} gives $N(\mathcal B)\ge s_p^2/2>0$, which, as in Subsection~\ref{key:det}, is the claim.

In case (i), $x\le k^{-1/2}/C$. So $x^2k\le C^{-2}$, $x\sqrt k\le C^{-1}$, $(\beta k+1)k^{3/2}/n\le2k^{5/2}/n\le2C^{-1}$ and $k^2/n\le C^{-1}$, and Lemma~\ref{nar:Zb} gives $Z'\le7C_6/C$ for $C\ge1$.

In case (ii) with $a<\sqrt k$, $\beta k\le a$ and $x\le k^{-1/4}(1+a)^{-1/2}/C$. So $x^2\sqrt k\le C^{-2}$ and $x^2\beta k^{3/2}\le x^2a\sqrt k\le C^{-2}$. Also $x\min(\sqrt k,\beta k)\le xa\le a^{1/2}k^{-1/4}/C\le C^{-1}$, then $(\beta k+1)k^{3/2}/n\le(1+a)^{1/2}k^{-3/4}/C\le2C^{-1}$, and $k^2/n\le C^{-1}$. Again $Z'\le7C_6/C$.
\end{proof}

\paragraph{Smaller widths.} The method above uses the bounds $|U-1|\le Cx$ and $|\log U|\le Cx$ of Section~\ref{key:sec} away from $z=1$ and the exact first coefficient near $z=1$. Both need $x$ small, that is, $n\ge Ck^2$ at least. Sections~\ref{rat:sec} and~\ref{wid:sec} reach smaller widths when $\min(m,n)/k$ is bounded away from $1$; for $\min(m,n)$ close to $k$ no smaller width is proved here.

\section{The third cumulant of the square assignment cost}\label{sec:cum3}
In this section $k=m=n$, and the cost $C_{n,n,n}$ of a minimum perfect matching in an $n\times n$ matrix of independent unit-rate exponential costs is written $C_n$. The letters $A,B,D,E,F,H,I,K,L,M,P,Q,R,S,T,U,V$ and the constant $c_0$ (an absolute constant, possibly different at each occurrence) have their local meaning in this section only. We write $\zeta(s,t)=\sum_{m>j\ge1}m^{-s}j^{-t}$ for $s\ge2$, $t\ge1$.

\begin{theorem}\label{thm:cum3}
As $n\to\infty$,
\[
 \kappa_3(C_n)=\frac{K}{n^2}+O\!\left(n^{-13/6}(1+\log n)^4\right),\qquad
 K=24\zeta(2)-48\zeta(3)+18\zeta(4)+48\zeta(5)-24\zeta(2)\zeta(3).
\]
Numerically $K=3.5787322992440458506\ldots$
\end{theorem}

The coefficient $K$ was predicted by W\"astlund in \cite[\S1.4]{W26}, where the formula is presented as the outcome of a preliminary calculation that agrees well with exact values for small $n$ and that still has to be confirmed, because some supposedly minor terms were discarded without estimates. The contribution of this section is a proof with an explicit remainder. W\"astlund also proved \cite[Theorem~7.1]{W05} that $\operatorname{Var}C_n=(4\zeta(2)-4\zeta(3))/n+O(n^{-2})$. Together with Theorem~\ref{thm:cum3} this gives the skewness
\[
 \frac{\kappa_3(C_n)}{\kappa_2(C_n)^{3/2}}
 =\frac{K}{(4\zeta(2)-4\zeta(3))^{3/2}}\,n^{-1/2}+O\!\left(n^{-2/3}(1+\log n)^4\right).
\]
A rate for the third cumulant is not a rate of convergence in distribution.

The proof has three parts. Subsections~\ref{ss:urn}--\ref{ss:sums} reduce $\kappa_3(C_n)$ exactly to finite harmonic sums. Subsections~\ref{ss:bounds}--\ref{ss:limits} identify their limits with an error bound. Subsection~\ref{ss:eval} evaluates the limits.

\subsection{The urn identity}\label{ss:urn}
We use the setting of \cite[\S5]{W05} with all weights equal to one. There are two urns, each containing $n$ balls. Every ball is drawn at an independent exponential time of rate one, and the two urns are independent. For a point $p=(x,y)$ of the positive quadrant, let $c(p)$ be the number of balls drawn from the first urn in $[0,x]$ plus the number drawn from the second urn in $[0,y]$, and put
\[
 d(p)=n-1-c(p).
\]
Let $r\ge1$, and let $p_i=(x_i,y_i)$, $1\le i\le r$, be auxiliary points carrying Lebesgue measure on the positive quadrant. For an event concerning the urn process and the auxiliary points, $\E^*$ denotes the expected value, over the urn process, of the $2r$-dimensional Lebesgue measure of the set of auxiliary points for which the event holds. Let $r_i$ be the rank of $x_i$ among the $n$ draw times of the first urn together with $x_1,\dots,x_r$, and let $s_i$ be the rank of $y_i$ in the same sense for the second urn (ties have measure zero). Theorem~5.2 of \cite{W05}, printed on p.~12 there, states, in this case,
\begin{equation}\label{eq:urn}
 \E C_n^{\,r}=\E^*\bigl(r_i+s_i\le n+r\ \text{for}\ i=1,\dots,r\bigr).
\end{equation}
The number of auxiliary points is written $N$ in \cite{W05}; we write $r$, and keep $N$ for $n+1$ below.

Write $q\prec p$ if both coordinates of $q$ are smaller than those of $p$. For the point $p_i$, let $D_i$ be the number of other auxiliary points $q$ with $q\prec p_i$, let $U_i$ be the number with $p_i\prec q$, and let $I_i=r-1-D_i-U_i$ be the number of the remaining ones, which are incomparable with $p_i$ (up to a null set). Then $r_i=1+c_x(x_i)+\#\{j\ne i:x_j<x_i\}$, where $c_x$ counts draws of the first urn, and similarly for $s_i$. A point $q\prec p_i$ is counted in both coordinate counts, an incomparable point in exactly one, and a point $q\succ p_i$ in neither. Hence
\[
 r_i+s_i=2+c(p_i)+2D_i+I_i=2+c(p_i)+(r-1)+D_i-U_i,
\]
and the condition in \eqref{eq:urn} for the point $p_i$ is
\begin{equation}\label{eq:rank}
 D_i-U_i\le d(p_i).
\end{equation}

Let $S=\{p:d(p)\ge0\}$ and $A=|S|$. The function $d$ is nonincreasing in each coordinate, so $S$ is a down-set: if $p\in S$ and $q\prec p$, then $q\in S$.

\begin{lemma}\label{lem:inS}
If some auxiliary point lies outside $S$, then \eqref{eq:rank} fails for some $i$.
\end{lemma}
\begin{proof}
Let $d(p_i)<0$. Among the auxiliary points that weakly dominate $p_i$ (both coordinates at least those of $p_i$), including $p_i$ itself, choose one, $p_m$, that is maximal for $\prec$. Then $U_m=0$, because a point dominating $p_m$ would also weakly dominate $p_i$. Also $D_m\ge0$, and $d(p_m)\le d(p_i)<0$ by monotonicity. So \eqref{eq:rank} fails at $p_m$.
\end{proof}

\subsection{The first three moments}\label{ss:moments}
For $r=1$, \eqref{eq:rank} reads $d(p_1)\ge0$, so $\E C_n=\E A$, which is \cite[Theorem~2.1]{W05}.

For $r=2$, Lemma~\ref{lem:inS} restricts both points to $S$. If they are incomparable, both sides of \eqref{eq:rank} vanish and both conditions hold. If $q\prec p$, then $q$ has $D-U=-1$ and passes, while $p$ has $D-U=1$ and fails exactly when $d(p)=0$. For $p$ with $d(p)=0$, the points $q\prec p$ form the rectangle $[0,x_p]\times[0,y_p]$, which lies in $S$. With
\[
 B=\int_{d(p)=0}x_py_p\,dp
\]
and two choices of the label of the upper point, we get $\E C_n^2=\E(A^2-2B)$.

For $r=3$, all three points lie in $S$ by Lemma~\ref{lem:inS}. Call an ordered pair $(i,j)$ of labels \emph{bad} if $p_j\prec p_i$ and $d(p_i)=0$. For a labelled triple in $S^3$ put
\[
 \chi=\mathbf 1[\eqref{eq:rank}\text{ holds for }i=1,2,3]-1+\#\{\text{bad pairs}\},
 \qquad T=\int_{S^3}\chi .
\]
For each of the $6$ ordered pairs $(i,j)$ the integral over $S^3$ of the indicator that $(i,j)$ is bad equals $AB$: the third point ranges over $S$, and $p_j$ ranges over the rectangle below $p_i$. Hence
\[
 \E^*\bigl(\eqref{eq:rank}\text{ for }i=1,2,3\bigr)=\E\bigl(A^3-6AB+T\bigr).
\]
We compute $\chi$ for each dominance order of three points, up to null sets. Two comparabilities with a common point $q$ in the middle ($o\prec q\prec p$) force the third one, by transitivity. So the possible orders are: an antichain; a single comparable pair; a top fork, in which $p$ dominates $q$ and $o$ and these are incomparable; a bottom fork, in which $p$ and $q$ are incomparable and both dominate $o$; and a chain $o\prec q\prec p$. The values of $D-U$ and $\chi$ are as follows. Recall that $d(q)\ge d(p)$ whenever $q\prec p$.
\begin{itemize}
\item Antichain: $D-U=0$ for all three points, all conditions hold, there are no bad pairs, and $\chi=0$.
\item One pair $q\prec p$, with $o$ incomparable to both: $D-U$ equals $1,-1,0$ for $p,q,o$. The triple is feasible iff $d(p)\ge1$, and there are $[d(p)=0]$ bad pairs, so $\chi=0$.
\item Top fork: $D-U$ equals $2$ at $p$ and $-1$ at $q$ and $o$. The triple is feasible iff $d(p)\ge2$, and there are $2[d(p)=0]$ bad pairs. So $\chi=1$ if $d(p)=0$, $\chi=-1$ if $d(p)=1$, and $\chi=0$ otherwise.
\item Bottom fork: $D-U$ equals $1$ at $p$ and $q$, and $-2$ at $o$. The triple is feasible iff $d(p),d(q)\ge1$, and there are $[d(p)=0]+[d(q)=0]$ bad pairs. So $\chi=1$ if $d(p)=d(q)=0$, and $\chi=0$ otherwise.
\item Chain $o\prec q\prec p$: $D-U$ equals $2,0,-2$ for $p,q,o$. The triple is feasible iff $d(p)\ge2$, and the bad pairs are $(p,q)$ and $(p,o)$ if $d(p)=0$, and $(q,o)$ if $d(q)=0$. Hence $\chi=1+[d(q)=0]$ if $d(p)=0$. If $d(p)=1$, then $\chi=-1$, because $d(q)\ge1$. Otherwise $\chi=0$.
\end{itemize}
Thus $\chi$ is the sum of three contributions:
\begin{itemize}
\item $[d(p)=0]-[d(p)=1]$ for a point $p$ dominating both others (top fork or chain);
\item $[d(p)=d(q)=0]$ for the upper two points $q\prec p$ of a chain;
\item $[d(p)=d(q)=0]$ for the two maxima of a bottom fork.
\end{itemize}
Now integrate over labelled triples. In the first contribution there are $3$ choices of the label of the top point, and the other two points range independently over the rectangle below it, of measure $(x_py_p)^2$. In the second there are $3!=6$ assignments of the labels to top, middle and bottom, and the bottom point ranges over a rectangle of measure $x_qy_q$. In the third there are $3$ choices of the bottom label; the other two labels give the ordered pair $(p,q)$, and the bottom point ranges over $[0,\min(x_p,x_q)]\times[0,\min(y_p,y_q)]$. Therefore
\begin{equation}\label{eq:T}
 \begin{split}
 T={}&3\Bigl(\int_{d(p)=0}-\int_{d(p)=1}\Bigr)(x_py_p)^2\,dp
    +6\int_{\substack{d(p)=d(q)=0\\ q\prec p}} x_qy_q\,dp\,dq\\
   &+3\int_{\substack{d(p)=d(q)=0\\ p,q\ \text{incomparable}}}
           \min(x_p,x_q)\min(y_p,y_q)\,dp\,dq ,
 \end{split}
\end{equation}
and $\E C_n^3=\E(A^3-6AB+T)$. Since $\kappa_3=\E C^3-3\E C\,\E C^2+2(\E C)^3$,
\begin{equation}\label{eq:conn3}
 \kappa_3(C_n)=\kappa_3(A)-6\operatorname{Cov}(A,B)+\E T,
 \qquad
 \operatorname{Var}C_n=\operatorname{Var}A-2\E B .
\end{equation}

\subsection{Exact finite sums}\label{ss:sums}
Put $N=n+1$. For $1\le a\le n$, let $X_a$ be the time between the $(n-a)$-th and the $(n-a+1)$-th draw from the first urn (the $0$-th draw is at time $0$). While $a$ balls remain, the next draw comes at rate $a$, so the $X_a$ are independent with $X_a\sim\mathrm{Exp}(a)$. Define $Y_b$ in the same way for the second urn. The $x$-interval on which exactly $n-a$ balls of the first urn have been drawn is the \emph{cell} $[\tau_a,\tau_a+X_a)$, where $\tau_a=\sum_{u>a}X_u$. A point of the product of cell $a$ and cell $b$ has $d=n-1-(n-a)-(n-b)=a+b-N$. So $S$ is the union of these products over $a+b\ge N$, the set $\{d=0\}$ is the union over $a+b=N$, and $\{d=1\}$ is the union over $a+b=N+1$, $2\le a,b\le n$. Write
\[
 H_a=\sum_{u=a}^{n}\frac1u,\qquad Q_a=\sum_{u=a}^{n}\frac1{u^2},
 \qquad U_a=H_{N-a},\qquad V_a=Q_{N-a},
\]
with the empty sums $H_N=Q_N=0$. We use $\E X_a=1/a$, and $\xi_a=X_a-1/a$ has $\E\xi_a^2=a^{-2}$ and $\E\xi_a^3=2a^{-3}$.

\paragraph{The third cumulant of the area.}
We have $A=\sum_{a+b\ge N}X_aY_b$. With $\eta_b=Y_b-1/b$, the identity $X_aY_b-\frac1{ab}=\frac{\xi_a}b+\frac{\eta_b}a+\xi_a\eta_b$ gives
\[
 A-\E A=L_X+L_Y+\Pi,\qquad L_X=\sum_aU_a\xi_a,\quad L_Y=\sum_bU_b\eta_b,\quad \Pi=\sum_{a+b\ge N}\xi_a\eta_b,
\]
since $\sum_{b\ge N-a}1/b=U_a$. In the expansion of $\E(L_X+L_Y+\Pi)^3$, every term containing exactly one centered variable of an axis vanishes. This removes $L_X^2L_Y$, $L_XL_Y^2$, $L_X^2\Pi$ and $L_Y^2\Pi$. The remaining terms are as follows:
\begin{itemize}
\item $\E L_X^3+\E L_Y^3=4\sum_aU_a^3/a^3$;
\item $\E \Pi^3=4\sum_{a+b\ge N}a^{-3}b^{-3}$, since all three indices must agree on each axis;
\item $6\E L_XL_Y\Pi=6\sum_{a+b\ge N}U_aU_b\,a^{-2}b^{-2}$;
\item $3\E L_X\Pi^2+3\E L_Y\Pi^2=12\sum_aU_aV_a/a^3$. Indeed $3\E L_X\Pi^2=3\sum_aU_a\cdot2a^{-3}\sum_{b\ge N-a}b^{-2}$, and the term with $L_Y$ is the same by symmetry.
\end{itemize}
Hence
\begin{equation}\label{eq:k3A}
 \kappa_3(A)=4\sum_a\frac{U_a^3}{a^3}
 +4\sum_{a+b\ge N}\frac1{a^3b^3}
 +6\sum_{a+b\ge N}\frac{U_a U_b}{a^2b^2}
 +12\sum_a\frac{U_a V_a}{a^3}.
\end{equation}

\paragraph{The covariance.}
We have $B=\sum_{a+b=N}B^x_aB^y_b$ with $B^x_a=\int_{\tau_a}^{\tau_a+X_a}x\,dx=\tau_aX_a+X_a^2/2$, and $\E B^x_a=H_{a+1}/a+1/a^2=H_a/a$. Let $\gamma_{u,a}=\operatorname{Cov}(X_u,B^x_a)$.
\begin{itemize}
\item If $u<a$, then $X_u$ is independent of $\tau_a$ and $X_a$, so $\gamma_{u,a}=0$.
\item If $u>a$, then $\gamma_{u,a}=\E X_a\operatorname{Var}X_u=1/(au^2)$.
\item If $u=a$, then $\gamma_{a,a}=\E \tau_a\operatorname{Var}X_a+\frac12(\E X_a^3-\E X_a\E X_a^2)=H_{a+1}/a^2+2/a^3=(H_a+1/a)/a^2$.
\end{itemize}
For independent pairs $(P,R)$ and $(P',R')$,
\[
 \operatorname{Cov}(PP',RR')=\operatorname{Cov}(P,R)\,\E P'\,\E R'+\E P\,\E R\,\operatorname{Cov}(P',R')+\operatorname{Cov}(P,R)\operatorname{Cov}(P',R').
\] Apply this to $X_uY_v$ and $B^x_aB^y_b$, sum over $u+v\ge N$ and $a+b=N$, and use $\sum_{v\ge N-u}1/v=U_u$. The first two products give equal sums after exchanging the axes. The third is supported on $u\ge a$, $v\ge b$, where $u+v\ge N$ holds automatically. With $\Gamma_a=\sum_{u\ge a}\gamma_{u,a}=(H_a+1/a)/a^2+Q_{a+1}/a$,
\begin{equation}\label{eq:cov}
 \operatorname{Cov}(A,B)
 =2\sum_{a+b=N}\frac{H_b}{b}\sum_{u\ge a}\gamma_{u,a}U_u
    +\sum_{a+b=N}\Gamma_a\Gamma_b .
\end{equation}

\paragraph{The correction term.}
We have $\E\int_{\tau_a}^{\tau_a+X_a}x^2\,dx=\E(\tau_a^2X_a+\tau_aX_a^2+X_a^3/3)$, and $\E \tau_a^2=Q_{a+1}+H_{a+1}^2$. So this equals $(Q_{a+1}+H_{a+1}^2)/a+2H_{a+1}/a^2+2/a^3=d_a$, where
\[
 d_a=\frac{H_a^2+Q_a}{a}\quad(1\le a\le n),\qquad d_N=0,\qquad M_h=\sum_{\substack{a+b=N+h\\1\le a,b\le n}}d_ad_b .
\]
By independence of the axes, the expected first term of \eqref{eq:T} is $3(M_0-M_1)$.

For the other two terms, note that cell $a'$ lies to the left of cell $a$ when $a'>a$. If $q\prec p$ and $d(p)=d(q)=0$, with $p$ in cells $(a,b)$ and $q$ in cells $(a',b')$, then $a'\ge a$, $b'\ge b$ and $a+b=a'+b'$, so both points are in the same pair of cells. For one axis, the ordered integral of the smaller coordinate over two points of cell $a$ is
\[
 \int_{\tau_a}^{\tau_a+X_a}\!\int_{\tau_a}^{x'}x\,dx\,dx'=\tfrac12\tau_aX_a^2+\tfrac16X_a^3,
\]
with mean $H_{a+1}/a^2+1/a^3=H_a/a^2$. So the second term of \eqref{eq:T} has mean $6\sum_{a+b=N}H_aH_b/(a^2b^2)$.

In the third term there are two cases:
\begin{itemize}
\item \emph{Two incomparable points in the same pair of cells.} The two orientations each give the product of two one-axis ordered integrals of this kind, so these contribute $3\cdot2\sum_{a+b=N}H_aH_b/(a^2b^2)$.
\item \emph{Points in different pairs of cells,} $p$ in $(a,b)$ and $q$ in $(a',b')$ with $a<a'$, hence $b>b'$. Such points are always incomparable, $\min x=x_q$ lies in cell $a'$, and $\min y=y_p$ lies in cell $b$. The integral is $X_aB^x_{a'}\cdot Y_{b'}B^y_b$. Here $X_a$ is independent of $B^x_{a'}$, which depends only on $X_u$ with $u\ge a'$, and $Y_{b'}$ is independent of $B^y_b$. Both orderings of the labels occur, so these contribute $3\cdot2\sum_{a<a'}H_{a'}H_b/(aa'bb')$.
\end{itemize}
Altogether, with $a+b=a'+b'=N$ in all sums,
\begin{equation}\label{eq:ET}
 \E T=3(M_0-M_1)+12\sum_{a+b=N}\frac{H_aH_b}{a^2b^2}
 +6\sum_{a<a'}\frac{H_{a'}H_b}{a'\,b\,a\,b'} .
\end{equation}
The identities \eqref{eq:conn3}--\eqref{eq:ET} were compared in exact rational arithmetic by the program \texttt{cum3\_exact.py} with the cumulants obtained from the recurrence \cite[Eq.~(41)]{W26}. They agree, for the mean, the variance and the third cumulant, for every $n\le30$. For example, $\kappa_3(C_2)=23/32$ and $\kappa_3(C_3)=8185/23328$.

\subsection{Elementary bounds and negligible terms}\label{ss:bounds}
Put $x=a/N$, $L(x)=-\log(1-x)$, $\ell(x)=-\log x$ and $\Lambda=1+\log N$. Comparing the decreasing summands with integrals gives, for $1\le a\le n$,
\begin{equation}\label{eq:hb}
 \begin{gathered}
 0\le H_a-\ell(x)\le\frac1a,\qquad 0\le U_a-L(x)\le\frac1{N-a},\qquad
 H_a,\ U_a\le\Lambda,\\
 H_a\le\frac{N-a}{a}=\frac{1-x}{x},\qquad U_a\le\frac{a}{N-a}=\frac x{1-x},\qquad
 Q_a\le\min\Bigl(\frac{N-a}{a^2},\frac2a\Bigr).
 \end{gathered}
\end{equation}
For instance, $H_a\ge\int_a^N du/u=\ell(x)$ and $H_a\le1/a+\int_a^n du/u$. The bound $H_a\le(N-a)/a$ holds because $H_a$ has $N-a$ terms, each at most $1/a$. As consequences,
\begin{equation}\label{eq:hb2}
 \frac{U_a}{x}\le\min\Bigl(\frac1{1-x},2\Lambda\Bigr),\qquad
 \frac{U_a}{x(1-x)}\le\min\Bigl(\frac1{(1-x)^2},\frac{2\Lambda}{1-x}\Bigr)\ \text{ for } x\ge\tfrac12,
\end{equation}
and in particular $U_a/(x(1-x))\le4$ for $x\le\frac12$. The functions $L$ and $\ell$ satisfy the same bounds: $L(x)\le x/(1-x)$ and $\ell(x)\le(1-x)/x$.

\begin{lemma}\label{lem:negl}
The following four sums are each at most $c_0\Lambda^2N^{-3}$:
\[
 \sum_{a+b\ge N}\frac1{a^3b^3},\qquad \sum_a\frac{U_aV_a}{a^3},\qquad \sum_{a+b=N}\Gamma_a\Gamma_b,\qquad \sum_{a+b=N}\frac{H_aH_b}{a^2b^2}.
\]
\end{lemma}
\begin{proof}
\emph{First sum.} In a term with $a\le b$ we have $b\ge N/2$, and for fixed $a$ there are at most $a$ such $b$. So the sum is at most $2\sum_a a\cdot a^{-3}(2/N)^3\le16\zeta(2)N^{-3}$.

\emph{Second sum.} For $a\le N/2$, put $b=N-a\ge N/2$. Then $U_a\le a/b\le2a/N$ and $V_a=Q_b\le a/b^2\le4a/N^2$, so the term is at most $8/(aN^3)$. For $a>N/2$, use $U_a\le\Lambda$, $V_a\le2/b$ and $a^3\ge N^3/8$; the term is at most $16\Lambda/(bN^3)$. Summing gives at most $24\Lambda^2N^{-3}$.

\emph{Third and fourth sums.} Both are symmetric under $a\leftrightarrow b$, so it suffices to sum over $a\le N/2$, where $b\ge N/2$. There $\Gamma_a\le(\Lambda+1)/a^2+1/a^2\le3\Lambda/a^2$. By \eqref{eq:hb}, $H_b\le a/b$ and $Q_{b+1}\le a/b^2$, so $\Gamma_b\le(2a+1)/b^3\le24a/N^3$. Hence $\Gamma_a\Gamma_b\le72\Lambda/(aN^3)$, and likewise $H_aH_b/(a^2b^2)\le\Lambda(2a/N)(4/N^2)/a^2=8\Lambda/(aN^3)$. Summing over $a$ gives at most $c_0\Lambda^2N^{-3}$.
\end{proof}

\paragraph{The layer difference.}
Since $d_N=0$, the substitution $b\mapsto b+1$ gives $M_1=\sum_{a+b=N}d_ad_{b+1}$, so
\[
 M_0-M_1=\sum_{a+b=N}d_a\,\delta_b,\qquad
 \delta_b=d_b-d_{b+1}
 =\frac{H_{b+1}^2+Q_{b+1}}{b(b+1)}+\frac{2H_{b+1}}{b^2}+\frac2{b^3}\ \ge0 .
\]
This follows from $H_b=H_{b+1}+1/b$ and $Q_b=Q_{b+1}+1/b^2$; at $b=n$ it gives $\delta_n=2/n^3=d_n$.

\begin{lemma}\label{lem:layer}
For $a+b=N$ and $x=a/N$, $0\le N^3d_a\delta_b\le168\Lambda^2$.
\end{lemma}
\begin{proof}
Suppose first that $x\le\frac12$, so $b\ge N/2$. By \eqref{eq:hb}, $H_{b+1}\le a/b\le2x$ and $Q_{b+1}\le a/b^2\le4x/N$. Using $1/N\le x\le\frac12$,
\[
 N^2\delta_b\le4\bigl(4x^2+4x/N+4x\bigr)+16/N\le56x .
\]
Also $Nd_a=(H_a^2+Q_a)/x\le(\Lambda^2+2)/x\le3\Lambda^2/x$. The product is at most $168\Lambda^2$.

Suppose now that $x\ge\frac12$. Then $H_a\le(1-x)/x\le2(1-x)$, and $Q_a\le(N-a)/a^2\le4(1-x)/N\le4(1-x)^2$, since $1-x=b/N\ge1/N$. So $Nd_a\le16(1-x)^2$. On the other side, $H_{b+1}\le\Lambda$ and $Q_{b+1}\le2$, and $N/b=(1-x)^{-1}$, so $N^2\delta_b\le(\Lambda^2+2+2\Lambda+2)(1-x)^{-2}\le7\Lambda^2(1-x)^{-2}$. The product is at most $112\Lambda^2$.
\end{proof}

\paragraph{The six retained sums.}
Multiply \eqref{eq:conn3} by $N^2$ and insert \eqref{eq:k3A}, \eqref{eq:cov} and \eqref{eq:ET}. Split $\gamma_{u,a}$ into its diagonal part $u=a$ and the part $u>a$, use $H_{N-a}=U_a$, and write $x=a/N$, $y=b/N$, $z=u/N$ or $z=a'/N$. Then
\begin{equation}\label{eq:six}
 N^2\kappa_3(C_n)=S_1+S_2-6S_3-6S_4+S_5+S_6+E_N,\qquad |E_N|\le c_0\Lambda^2/N,
\end{equation}
where $E_N$ collects the four sums of Lemma~\ref{lem:negl}, with their coefficients $4$, $12$, $-6$ and $12$. The six retained sums are
\[
 \begin{aligned}
 S_1&=\frac1N\sum_{a=1}^nf_1(a),& f_1&=4\frac{U_a^3}{x^3},\\
 S_2&=\frac1{N^2}\sum_{\substack{1\le a,b\le n\\a+b\ge N}}f_2(a,b),& f_2&=6\frac{U_aU_b}{x^2y^2},\\
 S_3&=\frac1N\sum_{a=1}^nf_3(a),& f_3&=2\frac{U_a^2(H_a+1/a)}{x^2(1-x)},\\
 S_4&=\frac1{N^2}\sum_{1\le a<u\le n}f_4(a,u),& f_4&=2\frac{U_aU_u}{x(1-x)z^2},\\
 S_5&=\frac1N\sum_{a=1}^nf_5(a),& f_5&=3N^3d_a\delta_{N-a},\\
 S_6&=\frac1{N^2}\sum_{1\le a<a'\le n}f_6(a,a'),& f_6&=6\frac{U_aH_{a'}}{x(1-x)z(1-z)}.
 \end{aligned}
\]
For example, $N^2\cdot2\sum_a\frac{H_b}{b}\gamma_{a,a}U_a=\frac2N\sum_a\frac{U_a}{1-x}\cdot\frac{(H_a+1/a)U_a}{x^2}$ gives $S_3$, and $N^2\cdot6\frac{H_{a'}H_b}{a'bab'}=\frac6{N^2}\frac{H_{a'}U_a}{z(1-x)x(1-z)}$ gives the summand of $S_6$. The limiting integrands, on the regions $R_1=R_3=R_5=(0,1)$, $R_2=\{(x,y)\in(0,1)^2:x+y\ge1\}$ and $R_4=R_6=\{0<x<z<1\}$, are
\[
 \begin{gathered}
 F_1=\frac{4L^3}{x^3},\quad F_2=\frac{6L(x)L(y)}{x^2y^2},\quad F_3=\frac{2\ell L^2}{x^2(1-x)},\\
 F_4=\frac{2L(x)L(z)}{x(1-x)z^2},\quad F_5=\frac{3\ell^2(L^2+2L)}{x(1-x)^2},\quad F_6=\frac{6L(x)\ell(z)}{x(1-x)z(1-z)} .
 \end{gathered}
\]
Each $F_j$ is obtained from $f_j$ by the following replacements:
\begin{itemize}
\item $H_a\to\ell(x)$ and $U_a\to L(x)$; in $f_5$ also $H_{N-a+1}\to L(x)$, since $\ell(b/N)=L(x)$;
\item $Q_a,Q_{b+1},1/a\to0$;
\item $N^2/(b(b+1))\to(1-x)^{-2}$ and $2N^2/b^3\to0$.
\end{itemize}

\subsection{Strips and the interior}\label{ss:riemann}
Fix $\varepsilon$ with $1/N\le\varepsilon\le1/4$, and put $\Lambda_\varepsilon=1+|\log\varepsilon|\le\Lambda$. The \emph{interior} $R_j^\varepsilon$ is $R_j\cap[\varepsilon,1-\varepsilon]^\nu$, where $\nu\in\{1,2\}$ is the dimension. The \emph{strips} are $R_j\setminus R_j^\varepsilon$, and the lattice points of $S_j$ outside $R^\varepsilon_j$. A coordinate below $\varepsilon$ or above $1-\varepsilon$ is taken by at most $\varepsilon N$ indices.

\begin{lemma}[Discrete strips]\label{lem:dstrip}
For each $j$, the part of $S_j$ coming from lattice points outside $R_j^\varepsilon$ is at most $c_0\varepsilon\Lambda^3$.
\end{lemma}
\begin{proof}
All summands are nonnegative, so it suffices to bound the contribution of each condition $x<\varepsilon$, $x>1-\varepsilon$, $y$ or $z<\varepsilon$, $y$ or $z>1-\varepsilon$ separately. The first two facts below follow from \eqref{eq:hb} and $\sum_{b\le n}1/b\le\Lambda$:
\begin{itemize}
\item $\sum_b U_b/y^2\le\sum_{b\le N/2}2N/b+\sum_{b>N/2}4\Lambda\le6N\Lambda$, since $U_b/y^2\le1/(y(1-y))$;
\item $\sum_aU_a/(x(1-x))\le\sum_{a\le N/2}4+\sum_{a>N/2}2\Lambda N/(N-a)\le4N\Lambda^2$;
\item $\sum_{a'}H_{a'}/(z(1-z))\le\sum_{a'\le N/2}2\Lambda N/a'+\sum_{a'>N/2}4\le6N\Lambda^2$, using $H_{a'}/(z(1-z))\le\min(2\Lambda/z,\,1/z^2)$ for $z\le\frac12$ and $\le1/z^2\le4$ for $z\ge\frac12$.
\end{itemize}

$S_1$: by \eqref{eq:hb2}, $f_1\le32\Lambda^3$, so the strips give at most $2\varepsilon N\cdot32\Lambda^3/N$.

$S_3$: for $x\le\frac12$, $f_3\le2\cdot4\cdot2(\Lambda+1)$. For $x\ge\frac12$, use $(U_a/x)^2\le4\Lambda^2$, $H_a/(1-x)\le1/x\le2$, and $1/(a(1-x))=N/(ab)\le2$; then $f_3\le32\Lambda^2$. The strips give at most $c_0\varepsilon\Lambda^2$.

$S_5$: by Lemma~\ref{lem:layer}, $f_5\le504\Lambda^2$, so the strips give at most $c_0\varepsilon\Lambda^2$.

$S_2$, row $x<\varepsilon$: here $U_a/x^2\le1/(x(1-x))\le2N/a$, and the partners satisfy $N-a\le b\le n$. There are $a$ of them, each with $y\ge\frac12$ and $U_b/y^2\le4\Lambda$. The row is at most $6N^{-2}(2N/a)\,a\,4\Lambda=48\Lambda/N$, and the strip at most $48\varepsilon\Lambda$.

$S_2$, row $x>1-\varepsilon$: here $U_a/x^2\le4\Lambda$, and the row is at most $6N^{-2}\cdot4\Lambda\cdot6N\Lambda$. The strip is at most $144\varepsilon\Lambda^2$.

$S_2$, strips in $y$: these follow by the symmetry $a\leftrightarrow b$ of $S_2$.

$S_4$, write $g(a)=U_a/(x(1-x))$ and $\varphi(u)=U_u/z^2$:
\begin{itemize}
\item Row $x<\varepsilon$: $g\le4$ and $\sum_u\varphi(u)\le6N\Lambda$, so the strip is at most $48\varepsilon\Lambda$.
\item Row $x>1-\varepsilon$: $g\le2\Lambda N/b$ with $b=N-a$. There are fewer than $b$ partners $u\in(a,n]$, each with $\varphi\le4\Lambda$. The row is at most $16\Lambda^2/N$, and the strip at most $16\varepsilon\Lambda^2$.
\item $z<\varepsilon$: this forces $x<z<\varepsilon$, which is already counted.
\item $z>1-\varepsilon$: $\varphi\le4\Lambda$ and $\sum_ag(a)\le4N\Lambda^2$, so each such $u$ contributes at most $2N^{-2}\cdot4\Lambda\cdot4N\Lambda^2$. The strip is at most $32\varepsilon\Lambda^3$.
\end{itemize}

$S_6$, with $g$ as before and $\psi(a')=H_{a'}/(z(1-z))$:
\begin{itemize}
\item Row $x<\varepsilon$: $g\le4$ and $\sum \psi\le6N\Lambda^2$, so the strip is at most $144\varepsilon\Lambda^2$.
\item Row $x>1-\varepsilon$: $g\le2\Lambda N/b$, with fewer than $b$ partners, each with $\psi\le4$. The strip is at most $48\varepsilon\Lambda$.
\item $z<\varepsilon$: already counted.
\item $z>1-\varepsilon$: $\psi\le4$ and $\sum g\le4N\Lambda^2$. The strip is at most $96\varepsilon\Lambda^2$.
\end{itemize}
\end{proof}

\begin{lemma}[Integral strips]\label{lem:istrip}
For each $j$, $\int_{R_j\setminus R_j^\varepsilon}F_j\le c_0\varepsilon\Lambda_\varepsilon^3$. In particular every $\int_{R_j}F_j$ is finite.
\end{lemma}
\begin{proof}
We use the following facts, for $0<x<1$ and $0<z<1$:
\begin{itemize}
\item $\int_0^\varepsilon\ell^m\le m!\,\mathrm e\,\varepsilon\Lambda_\varepsilon^m$ for $m\le3$;
\item $\int_{1-x}^1L(y)\,dy=\int_0^x\ell=x(1+\ell(x))$;
\item for $x\ge\frac12$, $\int_{1-x}^1L(y)y^{-2}\,dy\le\int_{1-x}^{1/2}2y^{-1}dy+4\int_{1/2}^1L\le2L(x)+4$;
\item $\int_x^1L(z)z^{-2}\,dz\le2\ell(x)+4$, and $\int_x^1L(z)z^{-2}\,dz\le4(1-x)(1+L(x))$ for $x\ge\frac12$;
\item $\int_x^1\frac{\ell(z)}{z(1-z)}\,dz\le\ell(x)^2+2$, and this integral is at most $4(1-x)$ for $x\ge\frac12$;
\item $\int_0^z\frac{L(x)}{x(1-x)}\,dx=\operatorname{Li}_2(z)+\tfrac12L(z)^2\le\zeta(2)+\tfrac12L(z)^2$.
\end{itemize}
The bounds on $\int_x^1$ split the range at $\frac12$ and use $L(z)/z^2\le1/(z(1-z))\le2/z$ for $z\le\frac12$, $\ell(z)/(z(1-z))\le1/z^2\le4$ for $z\ge\frac12$, and $\ell(z)/(z(1-z))\le2\ell(z)/z$ for $z\le\frac12$. The last identity holds because $(\operatorname{Li}_2)'(x)=L(x)/x$ and $(\frac12L^2)'=L/(1-x)$.

For $F_1$ and $F_3$ near $0$, use $L\le2x$ for $x\le\frac12$. Near $1$, use $1/x\le2$ and, for $F_3$, $\ell/(1-x)\le1/x\le2$. Then $F_1\le32$ and $F_3\le16\ell$ on $(0,\varepsilon)$, while $F_1\le32L^3$ and $F_3\le16L^2$ on $(1-\varepsilon,1)$.

For $F_5$ near $0$, use $L\le2x$ and $(1-x)^{-2}\le4$, so $F_5\le96\ell^2$. Near $1$, use $\ell\le2(1-x)$, so $F_5\le24(L^2+2L)$.

For $F_2$: on the slice of a fixed $x<\varepsilon$, $\int_{1-x}^1F_2\,dy\le6\cdot\frac2x\cdot4x(1+\ell(x))$. For $x>1-\varepsilon$ it is at most $6\cdot4L(x)(2L(x)+4)$. The strips in $y$ follow by symmetry.

For $F_4$, with the factor $g=L(x)/(x(1-x))$:
\begin{itemize}
\item $x<\varepsilon$: $g\le4$, and the slice is at most $8(2\ell(x)+4)$.
\item $x>1-\varepsilon$: $g\le2L(x)/(1-x)$, and the slice is at most $16L(x)(1+L(x))$.
\item $z>1-\varepsilon$: the factor $L(z)/z^2\le4L(z)$ multiplies $\int_0^zg\le\zeta(2)+\frac12L(z)^2$.
\item $z<\varepsilon$: contained in $x<\varepsilon$.
\end{itemize}

For $F_6$:
\begin{itemize}
\item $x<\varepsilon$: the slice is at most $24(\ell(x)^2+2)$.
\item $x>1-\varepsilon$: the slice is at most $6\cdot2L(x)(1-x)^{-1}\cdot4(1-x)$.
\item $z>1-\varepsilon$: $\ell(z)/(z(1-z))\le4$ multiplies $\int_0^zg\le\zeta(2)+\frac12L(z)^2$.
\item $z<\varepsilon$: contained in $x<\varepsilon$.
\end{itemize}
In every case the strip integrand is at most $c_0(1+\ell^3)$ or $c_0(1+L^3)$ over an interval of length $\varepsilon$ at the corresponding end, and the first fact gives the claim.
\end{proof}

\begin{lemma}[Interior]\label{lem:interior}
For each $j$,
\[
 \Bigl|N^{-\nu}\sum_{p\in R_j^\varepsilon}f_j(p)-\int_{R_j^\varepsilon}F_j\Bigr|\le\frac{c_0\Lambda^4}{N\varepsilon^5}.
\]
\end{lemma}
\begin{proof}
On $R_j^\varepsilon$ every coordinate $w$ satisfies $\varepsilon\le w\le1-\varepsilon$. So $\ell$ and $L$ of a coordinate are at most $\log(1/\varepsilon)\le\Lambda$, and every reciprocal coordinate factor $w^{-1}$ or $(1-w)^{-1}$ is at most $\varepsilon^{-1}$. Each $F_j$ is a product of at most four logarithmic factors and at most four reciprocal factors; $F_5$ is a sum of two such products. Hence:

(i) Values: $|F_j|\le c_0\Lambda^4\varepsilon^{-4}$ on $R_j^\varepsilon$.

(ii) Derivatives: differentiating a logarithmic factor replaces it by a reciprocal factor, $\ell'=-1/x$ and $L'=1/(1-x)$. Differentiating $w^{-m}(1-w)^{-m'}$ multiplies it by at most $(m+m')\varepsilon^{-1}$. Since $\Lambda\ge1$, $|\nabla F_j|\le c_0\Lambda^4\varepsilon^{-5}$ on $R_j^\varepsilon$.

(iii) Replacement: at a lattice point of $R_j^\varepsilon$ we have $a,N-a\ge\varepsilon N$. By \eqref{eq:hb}:
\begin{itemize}
\item every replaced logarithmic factor changes by at most $1/(N\varepsilon)$. For $H_{b+1}$ with $b=N-a$, write $H_{b+1}=H_b-1/b$, so the change is at most $1/b$;
\item the exact factors are at most $\Lambda+1\le2\Lambda$;
\item the quantities replaced by $0$ are at most $2/(N\varepsilon)$, except $2N^2/b^3\le2/(N\varepsilon^3)$;
\item $|N^2/(b(b+1))-(1-x)^{-2}|\le(1-x)^{-3}/N\le1/(N\varepsilon^3)$.
\end{itemize}
By $|\prod_i\varphi_i-\prod_i\psi_i|\le\sum_i|\varphi_i-\psi_i|\prod_{i'\ne i}\max(|\varphi_{i'}|,|\psi_{i'}|)$, applied to the at most eight factors of each product, $|f_j(p)-F_j(p)|\le c_0\Lambda^4/(N\varepsilon^5)$.

(iv) Riemann sum: assign to each lattice point $p$ the cell $p-[0,1/N)^\nu$. Distinct points have disjoint cells. Call $p\in R^\varepsilon_j$ good if its cell lies in $R_j^\varepsilon$. The set $P=R_j^\varepsilon$ is convex, being an intersection of a square with a half-plane, or an interval. For a good point, the mean value theorem gives
\[
 \Bigl|N^{-\nu}F_j(p)-\int_{\mathrm{cell}}F_j\Bigr|\le N^{-\nu}\sqrt\nu\,N^{-1}\sup_P|\nabla F_j|,
\]
and there are at most $N^\nu$ cells. A point of $P$ outside the good cells, and the cell of a lattice point of $P$ that is not good, lie within distance $2\sqrt\nu/N$ of the boundary of $P$. The set of such points has measure at most $c_0/N$: for a convex set in the unit square, the band of width $\delta$ about the boundary has area at most $2\delta$ times the perimeter (which is at most $4$) plus $\pi\delta^2$. Hence the measure of $P$ outside the good cells, and $N^{-\nu}$ times the number of bad points, are both at most $c_0/N$. Combining (i)--(iv),
\[
 \Bigl|N^{-\nu}\sum_{p\in P}f_j(p)-\int_PF_j\Bigr|\le
 \frac{c_0\Lambda^4}{N\varepsilon^5}+\frac{c_0\Lambda^4}{N\varepsilon^5}+\frac{c_0\Lambda^4}{N\varepsilon^4}.
\]
\end{proof}

\begin{proposition}\label{prop:sixlim}
For $N\ge4^6$ and each $j$, $\bigl|S_j-\int_{R_j}F_j\bigr|\le c_0\Lambda^4N^{-1/6}$.
\end{proposition}
\begin{proof}
Take $\varepsilon=N^{-1/6}$, so that $1/N\le\varepsilon\le1/4$. By Lemmas~\ref{lem:dstrip}, \ref{lem:istrip} and~\ref{lem:interior}, the difference is at most $c_0\varepsilon\Lambda^3+c_0\varepsilon\Lambda_\varepsilon^3+c_0\Lambda^4/(N\varepsilon^5)\le c_0\Lambda^4N^{-1/6}$.
\end{proof}

\subsection{The limits}\label{ss:limits}
Set, with all single integrals over $(0,1)$,
\[
 \begin{gathered}
 I_1=\int\frac{L^3}{x^3},\qquad
 I_2=\iint_{x+y>1}\frac{L(x)L(y)}{x^2y^2},\qquad
 I_3=\int\frac{\ell L^2}{x^2(1-x)},\\
 I_4=\int\frac{\ell^2 L^2}{x^2(1-x)},\qquad
 B_0=\iint_{0<x<z<1}\frac{L(x)\ell(z)}{x(1-x)z(1-z)} .
 \end{gathered}
\]
Directly from the definitions, $\int_{R_1}F_1=4I_1$, $\int_{R_2}F_2=6I_2$, $\int_{R_3}F_3=2I_3$ and $\int_{R_6}F_6=6B_0$. For $F_4$ we need the antiderivative
\[
 \frac{d}{dz}\Bigl(-\frac{(1-z)L(z)}{z}-\ell(z)\Bigr)=\frac{L(z)}{z^2},
\]
whose bracket tends to $0$ as $z\to1$. It gives
\begin{equation}\label{eq:inner}
 \int_x^1\frac{L(z)}{z^2}\,dz=\frac{(1-x)L(x)}{x}+\ell(x).
\end{equation}
By Tonelli's theorem,
\[
 \int_{R_4}F_4=2\int\frac{L}{x(1-x)}\Bigl(\frac{(1-x)L}{x}+\ell\Bigr)=2\int\frac{L^2}{x^2}+2\int\frac{\ell L}{x(1-x)} .
\]
The substitution $y\mapsto1-y$ in \eqref{eq:inner}, together with $L(1-x)=\ell(x)$, gives $\int_{1-x}^1L(y)y^{-2}\,dy=x\ell(x)/(1-x)+L(x)$. So the same sum appears in
\begin{equation}\label{eq:I2split}
 I_2=\int\frac{L^2}{x^2}+\int\frac{\ell L}{x(1-x)},
\end{equation}
and $\int_{R_4}F_4=2I_2$. Finally, $x\mapsto1-x$ exchanges $\ell$ and $L$, so
\[
 \int_{R_5}F_5=3\int\frac{L^2(\ell^2+2\ell)}{x^2(1-x)}=3(I_4+2I_3).
\]
By \eqref{eq:six} and Proposition~\ref{prop:sixlim}, $N^2\kappa_3(C_n)=K_0+O(\Lambda^4N^{-1/6})$, where the bookkeeping of signs is
\[
 \begin{aligned}
 K_0&=\underbrace{4I_1+6I_2}_{N^2\kappa_3(A)}
 \;\underbrace{-\,6\cdot2I_3-6\cdot2I_2}_{-6N^2\operatorname{Cov}(A,B)}
 \;\underbrace{+\,3(I_4+2I_3)+6B_0}_{N^2\E T}\\
 &=(4I_1-6I_2)+3I_4-6I_3+6B_0 .
 \end{aligned}
\]
Since $N^{-2}=n^{-2}+O(n^{-3})$ and $\Lambda\le c_0(1+\log n)$, and since for the finitely many $N<4^6$ there is nothing to prove, Theorem~\ref{thm:cum3} follows once we show $K_0=K$.

\subsection{Evaluation of the integrals}\label{ss:eval}
Let $h_j=\sum_{i\le j}1/i$ denote the ordinary harmonic numbers. We use the following facts:
\begin{itemize}
\item $L(x)=\sum_{j\ge1}x^j/j$;
\item $L(x)^2=\sum_{j\ge2}2h_{j-1}x^j/j$, since $\sum_{i=1}^{j-1}\frac1{i(j-i)}=\frac{2h_{j-1}}j$;
\item $\int_0^1x^{j-1}\ell(x)^m\,dx=m!/j^{m+1}$.
\end{itemize}
All series below have nonnegative terms, so termwise integration is justified by monotone convergence. Three basic values follow:
\[
 P_1=\int\frac{\ell L^2}{x}=2\zeta(3,1),\qquad P_2=\int\frac{\ell^2L}{x}=2\zeta(4),\qquad P_3=\int\frac{\ell^2L^2}x=4\zeta(4,1).
\]

\paragraph{The integral $I_1$.} The substitution $x=1-e^{-t}$ gives $L=t$ and $dx=e^{-t}dt$. With $(1-q)^{-3}=\sum_{i\ge0}\binom{i+2}{2}q^i$,
\[
 I_1=\int_0^\infty\frac{t^3e^{-t}}{(1-e^{-t})^3}\,dt=\sum_{m\ge1}\binom{m+1}2\frac{6}{m^4}=3\sum_{m\ge1}\Bigl(\frac1{m^2}+\frac1{m^3}\Bigr)=3(\zeta(2)+\zeta(3)).
\]

\paragraph{The integral $I_2$.} First,
\[
 \int\frac{L^2}{x^2}=\sum_{j\ge2}\frac{2h_{j-1}}{j(j-1)}=2\sum_{i\ge1}\frac1i\sum_{j>i}\frac1{j(j-1)}=2\sum_{i\ge1}\frac1{i^2}=2\zeta(2).
\]
Second, $\int\ell L/x=\sum_j j^{-3}=\zeta(3)$, and $x\mapsto1-x$ gives $\int\ell L/(1-x)=\int L\ell/x$, so $\int\ell L/(x(1-x))=2\zeta(3)$. By \eqref{eq:I2split}, $I_2=2(\zeta(2)+\zeta(3))$, and $4I_1-6I_2=0$.

\paragraph{The integral $A_3$.} Let $A_3=\int\ell L^2/x^2$. On $[\delta,1-\delta]$, integrate by parts with $v=-1/x$. The boundary term $\ell L^2/x$ tends to $0$ at both ends, since $\ell L^2/x\le\ell x/(1-x)^2$ near $0$, and $\ell\le(1-x)/x$ near $1$. Using $(\ell L^2)'=-L^2/x+2\ell L/(1-x)$,
\[
 A_3=-\int\frac{L^2}{x^2}+2\int\frac{\ell L}{x(1-x)}=-2\zeta(2)+4\zeta(3).
\]

\paragraph{The integral $I_3$.} Since $\frac1{x^2(1-x)}=\frac1{x^2}+\frac1x+\frac1{1-x}$, and $x\mapsto1-x$ turns $\int\ell L^2/(1-x)$ into $P_2$,
\[
 I_3=A_3+P_1+P_2=A_3+2\zeta(3,1)+2\zeta(4).
\]

\paragraph{The integral $I_4$.} By the same partial fractions, and since the last two pieces are equal by the symmetry of $\ell^2L^2$ under $x\mapsto1-x$, $I_4=\int\ell^2L^2/x^2+2P_3$. Integrate by parts with $v=-1/x$; the boundary terms vanish as before. Using $(\ell^2L^2)'=-2\ell L^2/x+2\ell^2L/(1-x)$, and $x\mapsto1-x$ in the last step,
\[
 \int\frac{\ell^2L^2}{x^2}=-2A_3+2\int\frac{\ell^2L}{x(1-x)}=-2A_3+2P_2+2P_1 .
\]
Hence $I_4=-2A_3+2P_1+2P_2+2P_3=-2A_3+4\zeta(3,1)+4\zeta(4)+8\zeta(4,1)$.

\paragraph{The integral $B_0$.} The inner integral is $\int_0^zL(x)/(x(1-x))\,dx=\operatorname{Li}_2(z)+\frac12L(z)^2$ (Lemma~\ref{lem:istrip}). With $\frac1{z(1-z)}=\frac1z+\frac1{1-z}$,
\[
 B_0=\int\frac{\ell\operatorname{Li}_2}{z}+\int\frac{\ell\operatorname{Li}_2}{1-z}+\frac12\int\frac{\ell L^2}{z(1-z)} .
\]
The three pieces are as follows.
\begin{itemize}
\item The first is $\sum_jj^{-2}\cdot j^{-2}=\zeta(4)$.
\item The third is $\frac12(P_1+P_2)$, by the same partial fractions and reflection as for $I_3$.
\item For the second, $\frac{d}{dz}\operatorname{Li}_2(1-z)=-\ell(z)/(1-z)$. Integration by parts gives $\int\ell\operatorname{Li}_2/(1-z)=\bigl[-\operatorname{Li}_2(1-z)\operatorname{Li}_2(z)\bigr]_0^1+\int\operatorname{Li}_2(1-z)L(z)/z$, and the boundary term is $0$. Euler's reflection formula $\operatorname{Li}_2(z)+\operatorname{Li}_2(1-z)=\zeta(2)-\ell(z)L(z)$ (both sides have derivative $L(z)/z-\ell(z)/(1-z)$ and agree as $z\to0$), together with $\int L/z=\zeta(2)$ and $\int\operatorname{Li}_2L/z=\frac12\operatorname{Li}_2(1)^2$, gives
\[
 \int\frac{\ell\operatorname{Li}_2}{1-z}=\zeta(2)^2-P_1-\frac{\zeta(2)^2}2=\frac{\zeta(2)^2}2-2\zeta(3,1).
\]
\end{itemize}
So $B_0=\zeta(4)+\frac12\zeta(2)^2-\zeta(3,1)+\zeta(4)$.

\paragraph{Two identities of Euler.} For integers $w\ge3$,
\begin{equation}\label{eq:sumthm}
 \sum_{r=2}^{w-1}\zeta(r,w-r)=\zeta(w).
\end{equation}
For $m>j\ge1$, write $m=j+i$. Then $\sum_{r=1}^{w-1}m^{-r}j^{r-w}=(j^{1-w}-m^{1-w})/i$, by telescoping $(m-j)\sum_r$. Removing the term $r=1$ and summing,
\[
 \sum_{m>j}\sum_{r=2}^{w-1}\frac1{m^rj^{w-r}}
 =\sum_{j\ge1}j^{1-w}\sum_{i\ge1}\Bigl(\frac1i-\frac1{j+i}\Bigr)-\sum_{j,i\ge1}\frac{(j+i)^{1-w}}{i}
 =\sum_{j\ge1}\frac{h_j}{j^{w-1}}-\sum_{m\ge2}\frac{h_{m-1}}{m^{w-1}}=\zeta(w).
\]
Here the two double series have nonnegative terms and converge for $w\ge3$, which justifies the splitting.

Together with the relation $\zeta(s)\zeta(t)=\zeta(s,t)+\zeta(t,s)+\zeta(s+t)$ (split $\sum_{m,j}$ into $m>j$, $m<j$, $m=j$):
\begin{itemize}
\item Weight $4$: \eqref{eq:sumthm} gives $\zeta(3,1)+\zeta(2,2)=\zeta(4)$, and $\zeta(2)^2=2\zeta(2,2)+\zeta(4)$. With $\zeta(2)^2=\frac52\zeta(4)$ (from $\zeta(2)=\pi^2/6$, $\zeta(4)=\pi^4/90$), this yields $\zeta(3,1)=\zeta(4)/4$.
\item Weight $5$: $\zeta(4,1)+\zeta(3,2)+\zeta(2,3)=\zeta(5)$ and $\zeta(2)\zeta(3)=\zeta(2,3)+\zeta(3,2)+\zeta(5)$ yield $\zeta(4,1)=2\zeta(5)-\zeta(2)\zeta(3)$.
\end{itemize}

\paragraph{The constant.} Consequently,
\[
 I_3=A_3+\tfrac52\zeta(4),\qquad I_4=-2A_3+5\zeta(4)+8\zeta(4,1),\qquad B_0=2\zeta(4)+\tfrac54\zeta(4)-\tfrac14\zeta(4)=3\zeta(4).
\]
Hence
\[
 \begin{aligned}
 K_0&=3I_4-6I_3+6B_0=-12A_3+18\zeta(4)+24\zeta(4,1)\\
 &=24\zeta(2)-48\zeta(3)+18\zeta(4)+48\zeta(5)-24\zeta(2)\zeta(3)=K,
 \end{aligned}
\]
which completes the proof of Theorem~\ref{thm:cum3}.

The program \texttt{cum3\_integrals.py} evaluates each of $I_1$, $I_2$, $A_3$, $I_3$, $I_4$, $B_0$, $P_1$, $P_2$, $P_3$ by quadrature to $40$ digits; $I_2$ and $B_0$ are also evaluated as double integrals. It compares them with the closed forms above, together with the two identities of Euler and the value of $K$; all differences are below $10^{-35}$.

\paragraph{Numerical behaviour.}
The program \texttt{cum3\_rate.py} evaluates the exact formula \eqref{eq:conn3}--\eqref{eq:ET} in $40$-digit arithmetic, reducing every double sum to single sums, for $n$ up to $10^5$. The table shows $n^2\kappa_3(C_n)-K$.
\begin{center}
\begin{tabular}{rrr}
\toprule
$n$ & $n^2\kappa_3(C_n)-K$ & $n\bigl(n^2\kappa_3(C_n)-K\bigr)$\\
\midrule
$10$ & $-1.1756\times10^{-1}$ & $-1.1756$\\
$100$ & $-1.3262\times10^{-2}$ & $-1.3262$\\
$1{,}000$ & $-1.3527\times10^{-3}$ & $-1.3527$\\
$10{,}000$ & $-1.3555\times10^{-4}$ & $-1.3555$\\
$100{,}000$ & $-1.3558\times10^{-5}$ & $-1.3558$\\
\bottomrule
\end{tabular}
\end{center}
Thus $n^2\kappa_3(C_n)-K$ behaves like $-1.356/n$ over this range, and the error term of Theorem~\ref{thm:cum3} is far from sharp. Proposition~\ref{prop:sixlim} bounds each retained sum $S_j$ separately and uses no cancellation between them. At $n=10^5$ the individual sums $S_j$ still differ from their limits by up to about $1.4\times10^{-2}$, much more than their combination does.

\section{Square assignment: cumulants of every fixed order and the normal limit}\label{sec:connected}
In this section we write $C_N=C_{N,N,N}$ for the minimum cost of a perfect matching in the $N\times N$ array of independent rate-one exponential costs. For a random variable $X$ with a finite moment generating function near the origin, $\kappa_p(X)=p!\,[t^p]\log\E e^{tX}$ is its $p$-th cumulant. Since $C_N$ is at most the sum of the $N$ diagonal costs, $F_{N,N,N}(t)=\E e^{tC_N}$ is finite for $t<1$, and
\[
 \kappa_p(C_N)=p!\,[t^p]\log F_{N,N,N}(t).
\]
The size is written $N$ here and $n$ in Section~\ref{sec:cum3}. Apart from $C_N$, $\kappa_p$, $\zeta$ and the bibliography keys, all letters have their local meaning in this section only. In particular $A$, $B$, $D$, $K$, $L$, $P$, $Q$, $R$ and $T$ do not refer to Section~\ref{sec:cum3}, and the constant $K$ of Theorem~\ref{thm:cum3} is written $K_3$ here.

\begin{theorem}\label{thm:cumbound}
For every fixed integer $p\ge1$ there is a constant $M_p<\infty$ such that for all $N\ge1$
\[
 |\kappa_p(C_N)|\le M_p\,N^{1-p}.
\]
Consequently, with the exact mean \cite{LW04,NPS05} and \cite[Theorem~7.1]{W05}, $\sqrt N\,(C_N-\zeta(2))$ converges in distribution, and in every fixed moment, to the centered normal law with variance $4\zeta(2)-4\zeta(3)$.
\end{theorem}

The normal limit was conjectured in \cite{W05} (its Conjecture~1.1) and is Conjecture~12 of \cite{W26}.
The normal limit itself is known. Mordant \cite[Theorem~1.1]{M26} proved it for uniform costs, using an exact change of variables to rooted shortest-path dual potentials. For exponential costs, W\"astlund announced the Gaussian limit in a talk at Lund University on 24 September 2026, crediting Mordant; the talk is reported in \cite{TM26}. The notes \cite{TM26} contain cumulant bounds of every fixed order on all rectangular boards, which on square boards are of the order $N^{1-p}$ of Theorem~\ref{thm:cumbound}; a bound of the form $\exp(O(p^2\log p))$ that holds for all orders at once; the normal limit for $k$-matchings on $m\times n$ boards along every sequence with $m,n\ge k\to\infty$; and, on square boards, a bound of order $N^{-1/2}$, with an unspecified constant, for the Kolmogorov distance to the normal law. What this section adds is a different proof in the exponential model, by the recurrence of \cite{W26}, the limits of $N^{p-1}\kappa_p(C_N)$ for every $p$ (Proposition~\ref{prop:limits}; for $p=2$ this is the variance constant of \cite[Theorem~7.1]{W05}, and for $p=3$ the value was predicted in \cite[\S1.4]{W26} and is proved in Theorem~\ref{thm:cum3}), the first Edgeworth term with error $O(1/N)$ (Theorem~\ref{thm:edge1}), and the sharp constants for the Kolmogorov and the Wasserstein distance (Proposition~\ref{cor:dist}).

Throughout the section, $[z^dt^s]$ extracts a coefficient of a formal power series in $z$ and $t$ with rational coefficients. For a fixed index pair $(d,s)$ we write $a\lesssim b$ if $|a|\le c\,b$ with a constant $c$ that depends only on $(d,s)$ (later only on $p$), and never on $N$ or on the step $k$.

\subsection{The connected recurrence}
\paragraph{The ghost transform.}
We use the ghost transform of \cite[\S2.2, Eq.~(8)]{W26}. A ghost vertex $g$ is added to the side of size $m$ of $K_{m,n}$, and the edges at $g$ get independent exponential costs of rate $h$. In a $k$-matching of the enlarged graph the vertex $g$ may be used by several edges, and every other vertex at most once. If $C^{\mathrm g}$ denotes the minimum cost of such a $k$-matching and $I_{k,m,n}(d)$ the indicator that exactly $d$ ghost edges occur in the optimum, then
\[
 F^{(d)}_{k,m,n}(t)=\lim_{h\to0}h^{-d}\,\E\bigl[e^{tC^{\mathrm g}}\,I_{k,m,n}(d)\bigr].
\]
For $d=0$ the ghost disappears in the limit and $F^{(0)}_{k,m,n}=F_{k,m,n}$. Wästlund proves \cite[Eq.~(9) and Theorem~8]{W26} that for $1\le d\le k$
\[
 F^{(d)}_{k,m,n}=\Bigl(1-\frac{dt}{(m-k+d)n}\Bigr)^{-1}
 \Bigl(\frac{F^{(d-1)}_{k-1,m,n-1}}{m-k+d}+\frac{(d+1)t}{n}F^{(d+1)}_{k,m,n}+F^{(d)}_{k-1,m,n-1}\Bigr),
\]
and that for $d=0$
\[
 F^{(0)}_{k,m,n}=\frac tn F^{(1)}_{k,m,n}+F^{(0)}_{k-1,m,n-1},
\]
with $F^{(0)}_{0,m,n'}=1$. A term whose upper index exceeds its first lower index is zero: a $k$-matching has at most $k$ ghost edges. We use these identities only as identities between formal power series in $t$, that is, between Taylor series at $t=0$.

\paragraph{The path $(k,N,k)$.}
Fix $N\ge1$. The recurrence passes from $(k,m,n)$ to $(k-1,m,n-1)$, so the set of triples $(k,N,k)$, $0\le k\le N$, is closed under it. For $1\le k\le N$ put
\[
 F_{k,d}=F^{(d)}_{k,N,k}(t),\qquad r=N-k+1,\qquad x=\frac tk ,
\]
so that $m-k+d=r+d-1$ and $n=k$. Set $F_{k,d}=0$ for $d<0$ or $d>k$, $F_{0,0}=1$, and $F_{0,d}=0$ for $d\ne0$. For $d\ge1$ we have $r+d-1\ge1$, and multiplying the first identity by $r+d-1$ gives
\begin{equation}\label{cc:rec}
 (r+d-1-dx)\,F_{k,d}=F_{k-1,d-1}+(r+d-1)F_{k-1,d}+(r+d-1)(d+1)\,x\,F_{k,d+1}.
\end{equation}
The second identity reads
\begin{equation}\label{cc:rec0}
 F_{k,0}=F_{k-1,0}+x\,F_{k,1}.
\end{equation}
Multiplied by $r-1$, \eqref{cc:rec0} is \eqref{cc:rec} at $d=0$, because $F_{k-1,-1}=0$. Hence \eqref{cc:rec} holds for every $d\ge0$; at $d=0$, $r=1$ both sides vanish, and for $d>k$ every term is zero. At $t=0$, \eqref{cc:rec0} gives $F_{k,0}(0)=F_{k-1,0}(0)=1$, so $F_{k,0}$ is invertible as a power series. The target is
\[
 F_{N,0}=F^{(0)}_{N,N,N}=F_{N,N,N}=\E e^{tC_N}.
\]
Equations \eqref{cc:rec} and \eqref{cc:rec0} are triangular. For each order $j$ in $t$, the coefficient $[t^j]F_{k,d}$ is determined by $F_{k-1,\cdot}$ and by $[t^{j-1}]F_{k,d}$ and $[t^{j-1}]F_{k,d+1}$.

\paragraph{The connected series.}
For $0\le k\le N$ define, in $\mathbb Q[[t]][z]$ and $\mathbb Q[[z,t]]$,
\[
 G_k=\sum_{d=0}^{k}\frac{F_{k,d}}{F_{k,0}}\,z^d,\qquad
 K_k=\log G_k=\sum_{n\ge1}\frac{(-1)^{n+1}}{n}(G_k-1)^n .
\]
The logarithm is a well-defined formal series because $G_k-1$ is divisible by $z$. For $1\le k\le N$ put
\[
 q=q_k=K_k-K_{k-1},\qquad h=h_k=[z]K_k=\frac{F_{k,1}}{F_{k,0}},\qquad
 A=r-1+zK_z,\qquad T=\frac{x}{1-xh},
\]
\[
 B=(r-1)(K_z-h)+z\bigl\{K_z+K_{zz}+K_z(K_z-h)\bigr\},
\]
where $K=K_k$ (the current step), and subscripts $z$ denote $\partial_z$. Here $h=[z]K_k=[z]G_k$ because $G_k-1$ is divisible by $z$. The series $T$ is well defined because $xh$ is divisible by $t$. We write
\[
 K_{d,s}=K_{d,s}(k)=[z^dt^s]K_k,\qquad q_{d,s}=q_{d,s}(k)=[z^dt^s]q_k,\qquad h_s=K_{1,s}(k).
\]
Since $G_k(0,t)=1$, we have $K_{0,s}=q_{0,s}=0$ for all $s$, and $K_0=0$ because $G_0=1$.

\begin{lemma}\label{lem:cc-identity}
For $1\le k\le N$,
\[
 \frac{F_{k-1,0}}{F_{k,0}}=1-xh_k ,\qquad [z^0]B=0,
\]
and, with $K=K_k$ and $q=q_k$,
\begin{equation}\label{cc:q}
 (r-1)\,q+z\,q_z=z-zK_z\,q-A\,(e^q-1-q)+T\,B\,e^q .
\end{equation}
In particular $q_{1,0}=1/r$.
\end{lemma}

\begin{proof}
Dividing \eqref{cc:rec0} by $F_{k,0}$ gives $F_{k-1,0}/F_{k,0}=1-xF_{k,1}/F_{k,0}=1-xh_k$. Also $[z^0]K_z=[z^1]K=h$, so $[z^0](K_z-h)=0$, and the other part of $B$ is divisible by $z$. Hence $[z^0]B=0$.

Put $\Phi_k=\sum_dF_{k,d}z^d=F_{k,0}G_k$. Multiply \eqref{cc:rec} by $z^d$ and sum over $d\ge0$. We use $\sum_d d\,a_dz^d=z\partial_z\sum_da_dz^d$ and $\sum_d(d+1)a_{d+1}z^d=\partial_z\sum_da_dz^d$. Then $\sum_d(r+d-1)(d+1)F_{k,d+1}z^d=(r-1+z\partial_z)\partial_z\Phi_k$, and we obtain
\[
 (r-1+z\partial_z-xz\partial_z)\Phi_k
 =z\Phi_{k-1}+(r-1+z\partial_z)\Phi_{k-1}+x\,(r-1+z\partial_z)\partial_z\Phi_k .
\]
Divide by $F_{k,0}$ and use $F_{k-1,0}/F_{k,0}=1-xh$:
\[
 (r-1+z\partial_z-xz\partial_z)G_k
 =(1-xh)(r-1+z\partial_z+z)G_{k-1}+x\,(r-1+z\partial_z)\partial_zG_k .
\]
Now divide by $G_k=e^{K}$. We have $\partial_zG_k/G_k=K_z$ and $\partial_z^2G_k/G_k=K_{zz}+K_z^2$. Since $K_{k-1}=K-q$, also $G_{k-1}/G_k=e^{-q}$ and $\partial_zG_{k-1}/G_k=(K_z-q_z)e^{-q}$. This gives
\[
 A-xzK_z=(1-xh)\,e^{-q}\,(A+z-zq_z)+x\bigl\{(r-1)K_z+zK_{zz}+zK_z^2\bigr\}.
\]
Write $Y=zK_z+(r-1)K_z+zK_{zz}+zK_z^2$, so the identity reads $(1-xh)e^{-q}(A+z-zq_z)=A-xY$. Divide by $1-xh$. Since $1/(1-xh)=1+Th$ and $x/(1-xh)=T$,
\[
 e^{-q}(A+z-zq_z)=A+T\,(hA-Y)=A-T\,B ,
\]
because $Y-hA=(r-1)(K_z-h)+z\{K_z+K_{zz}+K_z^2-hK_z\}=B$. Multiply by $e^q$ to get $A+z-zq_z=Ae^q-TBe^q$. Writing $Ae^q=A+Aq+A(e^q-1-q)$ and $Aq=(r-1)q+zK_zq$ gives \eqref{cc:q}.

For the last claim take $[z^1t^0]$ in \eqref{cc:q}. The left side gives $r\,q_{1,0}$. The term $TBe^q$ is divisible by $t$. The terms $zK_zq$ and $A(e^q-1-q)$ are divisible by $z^2$, since $K$ and $q$ are divisible by $z$. Hence $rq_{1,0}=1$.
\end{proof}

All identities here are identities between formal power series. No region of analyticity or absence of zeros is used.

For later use note that $[z^dt^s]$ of the left side of \eqref{cc:q} is $(r+d-1)\,q_{d,s}$.

\subsection{Weight estimates}
Put $L_r=1+\log(N/r)\ge1$. A step $k$ is \emph{early} if $k\le\lfloor N/2\rfloor$ and \emph{late} otherwise. At an early step $r=N-k+1>N/2$. At a late step $k>N/2$ and $1\le r\le\lceil N/2\rceil$.

\begin{proposition}\label{prop:cc-weights}
For every pair of integers $d\ge1$, $s\ge0$ there are constants $c$ and $C$, depending only on $(d,s)$, such that for all $N\ge1$:
\begin{alignat}{2}
 &k\le\lfloor N/2\rfloor:\qquad
 &&|q_{d,s}(k)|\le c\,N^{-d-s},\qquad\ \ |K_{d,s}(k)|\le c\,k\,N^{-d-s},\label{cc:early}\\
 &k>\lfloor N/2\rfloor:\qquad
 &&|q_{d,s}(k)|\le c\,L_r^{C}N^{-s}r^{-d},\qquad |K_{d,s}(k)|\le c\,L_r^{C}N^{-s}r^{1-d}.\label{cc:late}
\end{alignat}
\end{proposition}

\paragraph{Uniform notation.}
The two halves can be treated together. For a step $k$ define
\[
 (\rho,\nu,\ell)=(N,\;k,\;1)\ \text{if $k$ is early},\qquad
 (\rho,\nu,\ell)=(r,\;r,\;L_r^{C})\ \text{if $k$ is late},\qquad
 \omega(d,s)=N^{-s}\rho^{-d}.
\]
In the late case the exponent $C$ in $\ell$ may change from one occurrence to the next, but it always depends only on the index pair under consideration. Then \eqref{cc:early}--\eqref{cc:late} say exactly
\begin{equation}\label{cc:unified}
 q_{d,s}(k)\lesssim\ell\,\omega(d,s),\qquad K_{d,s}(k)\lesssim\ell\,\nu\,\omega(d,s).
\end{equation}
We use the following elementary facts:
\begin{enumerate}
\item $\omega(d_1,s_1)\,\omega(d_2,s_2)=\omega(d_1+d_2,s_1+s_2)$, and $\omega(0,0)=1$;
\item $1\le\nu\le\rho$, $\ r-1\le\rho$, and $\ \rho\le2(r+d-1)$ for $d\ge1$ (at an early step $r>N/2$);
\item $1/k=1/\nu$ at an early step, and $1/k<2/N$ at a late step;
\item $\ell\ge1$, and a product of boundedly many factors $\ell$ is again of the form $\ell$.
\end{enumerate}

\begin{lemma}\label{lem:cc-order}
Order the index pairs by $(d',s')\prec(d,s)$ if $d'+s'<d+s$, or $d'+s'=d+s$ and $s'<s$. For $d\ge1$, $s\ge0$, the coefficient $[z^dt^s]$ of the right side of \eqref{cc:q} is a finite sum of terms. Each term is a rational multiple of a product of: at most one factor $r-1$; a power $k^{-j}$; and coefficients $K_{d',s'}(k)$ and $q_{d',s'}(k)$ with $d'\ge1$ and $(d',s')\prec(d,s)$. The number of terms, the multipliers and the powers $j$ are bounded in terms of $(d,s)$ alone.
\end{lemma}

\begin{proof}
We go through the four terms of the right side of \eqref{cc:q}. The bounds on the numbers of terms and on the multipliers are clear from the formulas below, since every index is at most $d+1$ or $s$.

\emph{The term $z$} contributes only at $(1,0)$, with no source coefficient.

\emph{The term $zK_zq$} has coefficient $\sum aK_{a,s_1}q_{b,s_2}$ over $a+b=d$, $s_1+s_2=s$, $a,b\ge1$. Each factor has total degree at most $d+s-1$.

\emph{The term $A(e^q-1-q)=(r-1)(e^q-1-q)+zK_z(e^q-1-q)$.} The series $e^q-1-q$ is a sum of products of at least two factors $q$, each divisible by $z$. So every $q$-factor has $z$-index at most $d-1$ and total degree at most $d+s-1$. The factor $K_a$ from $zK_z$ has $a\le d-2$.

\emph{The term $TBe^q$.} We have $T=\sum_{j\ge1}x^jh^{j-1}$, so
\begin{equation}\label{cc:Tcoef}
 [t^i]T=\sum_{j=1}^{i}k^{-j}\,[t^{i-j}]h^{j-1}\qquad(i\ge1),\qquad [t^0]T=0 .
\end{equation}
Thus $[t^i]T$ involves $h_l=K_{1,l}$ only with $l\le i-2$. For $j\ge1$,
\begin{equation}\label{cc:Bcoef}
 [z^jt^l]B=(r-1)(j+1)K_{j+1,l}+jK_{j,l}+j(j+1)K_{j+1,l}
 +\sum_{\substack{a+b=j+1\\a\ge1,\ b\ge2}}\ \sum_{l_1+l_2=l}ab\,K_{a,l_1}K_{b,l_2},
\end{equation}
since $[z^j]zK_z(K_z-h)=[z^{j-1}]K_z(K_z-h)$, $K_z=\sum_aaK_az^{a-1}$ and $K_z-h=\sum_{b\ge2}bK_bz^{b-1}$. In $[z^dt^s]TBe^q$ the factor $T$ takes $t^i$ with $i\ge1$. The factor $B$ takes $z^jt^l$ with $j\ge1$ (because $[z^0]B=0$), so $j\le d$ and $l\le s-i\le s-1$. The factor $e^q$ takes the rest. The sources in \eqref{cc:Bcoef} have total degree at most $j+1+l\le d+1+s-i\le d+s$. Equality forces $i=1$, $j=d$ and $l=s-1<s$, so the source is $\prec(d,s)$. The coefficients $h_l$ in $[t^i]T$ have total degree $1+l\le i-1\le s-1<d+s$. The $q$-factors from $e^q$ have $z$-index at most $d-j\le d-1$ and $t$-index at most $s-1$, so total degree at most $d+s-2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cc-weights}]
We prove \eqref{cc:unified} by induction on $(d,s)$ along $\prec$, which is a well-order on pairs with $d\ge1$, $s\ge0$. The inductive hypothesis is that \eqref{cc:unified} holds for every pair $(d',s')\prec(d,s)$ with $d'\ge1$, \emph{at every step $1\le k\le N$}, both for $q_{d',s'}(k)$ and for $K_{d',s'}(k)$. The current-step series $K_k=K_{k-1}+q_k$ is therefore covered. For the smallest pair $(1,0)$ the hypothesis is empty. By Lemma~\ref{lem:cc-order}, $(r+d-1)q_{d,s}(k)$ is a bounded polynomial in quantities covered by the hypothesis. So no separate induction over $k$ is needed: we first bound $q_{d,s}(k)$ for all $k$, and then sum.

\emph{Auxiliary weights.} Fix a step $k$. By the hypothesis, $h_l=K_{1,l}\lesssim\ell\nu\rho^{-1}N^{-l}$ for the indices that occur. A coefficient $[t^{w}]h^{j-1}$ is a sum, with at most $(w+1)^{j}$ terms, of products $h_{l_1}\cdots h_{l_{j-1}}$ with $\sum l_i=w$. Hence $[t^{w}]h^{j-1}\lesssim\ell(\nu/\rho)^{j-1}N^{-w}$. With \eqref{cc:Tcoef}, the term $j$ of $[t^i]T$ is $\lesssim\ell\,k^{-j}(\nu/\rho)^{j-1}N^{j-i}$:
\begin{itemize}
\item at an early step this is $k^{-j}k^{j-1}N^{1-j}N^{j-i}=k^{-1}N^{1-i}=(\rho/\nu)N^{-i}$;
\item at a late step $\nu=\rho$ and $k^{-j}<2^jN^{-j}$, so it is $\lesssim\ell N^{-i}=\ell(\rho/\nu)N^{-i}$.
\end{itemize}
Thus
\begin{equation}\label{cc:Tw}
 [t^i]T\lesssim\ell\,\frac{\rho}{\nu}\,N^{-i}\qquad(1\le i\le s).
\end{equation}
In the late half this uses $k>N/2$ (fact~3). In the early half the factor $k^{-1}$, which equals $1$ at $k=1$, is compensated by the factor $\nu=k$ in \eqref{cc:Bw} below.

Next we bound \eqref{cc:Bcoef} term by term with $K_{a,l}\lesssim\ell\nu\omega(a,l)$ and facts 1, 2:
\begin{itemize}
\item $(r-1)(j+1)K_{j+1,l}\lesssim\rho\,\ell\nu\,\omega(j,l)\rho^{-1}=\ell\nu\,\omega(j,l)$;
\item $jK_{j,l}\lesssim\ell\nu\,\omega(j,l)$;
\item $j(j+1)K_{j+1,l}\lesssim\ell\nu\,\omega(j,l)\rho^{-1}\le\ell\nu\,\omega(j,l)$;
\item for the quadratic term, $K_{a,l_1}K_{b,l_2}\lesssim\ell\nu^2\,\omega(a+b,l)=\ell\nu\,\omega(j,l)\cdot\nu/\rho\le\ell\nu\,\omega(j,l)$, since $a+b=j+1$.
\end{itemize}
Hence
\begin{equation}\label{cc:Bw}
 [z^jt^l]B\lesssim\ell\,\nu\,\omega(j,l)\qquad(j\ge1).
\end{equation}
The series $e^q-1$ and $e^q-1-q$ are sums of products of one or more, respectively two or more, factors $q$, each divisible by $z$. By fact~1,
\begin{equation}\label{cc:Ew}
 [z^at^b](e^q-1)\lesssim\ell\,\omega(a,b),\qquad [z^at^b](e^q-1-q)\lesssim\ell\,\omega(a,b),
\end{equation}
both coefficients being zero for $a=0$. So $[z^at^b]e^q\lesssim\ell\,\omega(a,b)$ for all $(a,b)$.

\emph{The four terms of \eqref{cc:q}.} We show that each is $\lesssim\ell\rho\,\omega(d,s)$.
\begin{itemize}
\item $[z^dt^s]z\le1=\rho\,\omega(1,0)$, and it vanishes unless $(d,s)=(1,0)$.
\item $[z^dt^s]zK_zq\lesssim\sum\ell\nu\,\omega(a,s_1)\,\ell\,\omega(b,s_2)=\ell\nu\,\omega(d,s)\le\ell\rho\,\omega(d,s)$.
\item $[z^dt^s](r-1)(e^q-1-q)\lesssim\rho\,\ell\,\omega(d,s)$. Also $[z^dt^s]zK_z(e^q-1-q)\lesssim\ell\nu\,\omega(d,s)\le\ell\rho\,\omega(d,s)$, by \eqref{cc:Ew}.
\item By \eqref{cc:Tw}, \eqref{cc:Bw} and \eqref{cc:Ew}, each product in $[z^dt^s]TBe^q$ is
\[
 \lesssim\ell\frac{\rho}{\nu}N^{-i}\cdot\ell\nu\,\omega(j,l)\cdot\ell\,\omega(d-j,s-i-l)=\ell\rho\,\omega(d,s),
\]
and there are boundedly many products.
\end{itemize}
Thus $(r+d-1)\,q_{d,s}(k)\lesssim\ell\rho\,\omega(d,s)$. Since $\rho\le2(r+d-1)$, we get $q_{d,s}(k)\lesssim\ell\,\omega(d,s)$ at every step. This is the bound for $q$ in \eqref{cc:early} and in \eqref{cc:late}.

\emph{Summation.} Since $K_0=0$, $K_{d,s}(k)=\sum_{k'=1}^{k}q_{d,s}(k')$.
\begin{itemize}
\item If $k$ is early, every $k'\le k$ is early, and $|K_{d,s}(k)|\le k\cdot cN^{-d-s}$.
\item If $k$ is late, let $k_0=\lfloor N/2\rfloor$. The early part is $|K_{d,s}(k_0)|\le ck_0N^{-d-s}\le cN^{-s}N^{1-d}\le cN^{-s}r^{1-d}$, because $r\le N$ and $d\ge1$. The late steps $k_0<k'\le k$ have $r'=N-k'+1\in[r,N]$ and $L_{r'}\le L_r$, so
\[
 \Bigl|\sum_{k'=k_0+1}^{k}q_{d,s}(k')\Bigr|\le cL_r^{C}N^{-s}\sum_{j=r}^{N}j^{-d}.
\]
For $d\ge2$, $\sum_{j\ge r}j^{-d}\le r^{-d}+\int_r^\infty v^{-d}\,dv\le2r^{1-d}$. For $d=1$, $\sum_{j=r}^{N}j^{-1}\le r^{-1}+\log(N/r)\le L_r$. In both cases $|K_{d,s}(k)|\le c'L_r^{C+1}N^{-s}r^{1-d}$.
\end{itemize}
This is the bound for $K$, and it completes the induction.
\end{proof}

\paragraph{Remark (the factor $L_r$ is needed).}
At $t^0$ the term $TBe^q$ of \eqref{cc:q} vanishes, and $[z^2t^0]$ of \eqref{cc:q} gives $(r+1)q_{2,0}=-K_{1,0}q_{1,0}-\tfrac12(r-1)q_{1,0}^2$. By Lemma~\ref{lem:cc-identity}, $q_{1,0}(k')=1/(N-k'+1)$ at every step, so $K_{1,0}(k)=\sum_{j=r}^{N}j^{-1}$ and
\[
 q_{2,0}(k)=-\frac{1}{r+1}\Bigl(\frac1r\sum_{j=r}^{N}\frac1j+\frac{r-1}{2r^2}\Bigr).
\]
At the last step ($r=1$) this is $-\frac12\sum_{j\le N}j^{-1}\sim-\frac12\log N$, while $r^{-2}=1$. So the late bound \eqref{cc:late} cannot hold without a power of $L_r$.

\subsection{Cumulants and the normal limit}
\begin{proof}[Proof of Theorem~\ref{thm:cumbound}]
\emph{Step contributions.} Since $F_{0,0}=1$ and $F_{k-1,0}/F_{k,0}=1-xh_k$ by Lemma~\ref{lem:cc-identity}, where $h_k=[z]K_k$ is taken at the current step $k$,
\[
 \log F_{N,0}=\sum_{k=1}^{N}\bigl(\log F_{k,0}-\log F_{k-1,0}\bigr)
 =\sum_{k=1}^{N}-\log\Bigl(1-\frac{t\,h_k}{k}\Bigr).
\]
The $t^p$ coefficient of the $k$-th term is
\[
 \sum_{j=1}^{p}\frac{1}{j\,k^{j}}\,[t^{p-j}]h_k^{\,j}.
\]
By Proposition~\ref{prop:cc-weights} applied to the finitely many pairs $(1,l)$ with $l\le p-1$, we have $h_l\lesssim\ell\nu\rho^{-1}N^{-l}$ with constants depending only on $p$. As in the proof of \eqref{cc:Tw}, $[t^{p-j}]h_k^{\,j}\lesssim\ell(\nu/\rho)^jN^{j-p}$.
\begin{itemize}
\item At an early step, $k^{-j}(\nu/\rho)^jN^{j-p}=k^{-j}k^jN^{-j}N^{j-p}=N^{-p}$.
\item At a late step, $\nu=\rho$ and $k^{-j}<2^jN^{-j}$, so the term is $\lesssim L_r^{C}N^{-p}$.
\end{itemize}
Since $L_r\ge1$, the $t^p$ coefficient of the $k$-th term is at most $c_pL_r^{C_p}N^{-p}$ in both halves, with $c_p,C_p$ depending only on $p$.

\emph{Sum over the steps.} The function $f(y)=(1-\log y)^{C_p}$ is decreasing on $(0,1]$, so $f(r/N)\le N\int_{(r-1)/N}^{r/N}f(y)\,dy$. Since $L_r^{C_p}=(1-\log(r/N))^{C_p}=f(r/N)$ and the intervals $((r-1)/N,r/N]$ tile $(0,1]$,
\[
 \sum_{r=1}^{N}L_r^{C_p}\le N\int_0^1(1-\log y)^{C_p}\,dy=N\int_0^\infty(1+v)^{C_p}e^{-v}\,dv=:N\,I_p<\infty .
\]
Therefore $|[t^p]\log F_{N,0}|\le c_pI_p\,N^{1-p}$. Since $\kappa_p(C_N)=p!\,[t^p]\log F_{N,0}$, the first assertion holds with $M_p=p!\,c_pI_p$, for all $N\ge1$.

\emph{Normal limit.} Put $Y_N=\sqrt N(C_N-\zeta(2))$ and $\sigma^2=4\zeta(2)-4\zeta(3)$.
\begin{itemize}
\item The exact mean is $\E C_N=\sum_{j=1}^{N}j^{-2}$ \cite{LW04,NPS05}. Hence $0<\zeta(2)-\E C_N=\sum_{j>N}j^{-2}<1/N$, and $|\kappa_1(Y_N)|=\sqrt N\,(\zeta(2)-\E C_N)<N^{-1/2}\to0$. So centering at $\zeta(2)$ instead of at $\E C_N$ changes nothing in the limit.
\item By \cite[Theorem~7.1]{W05}, $\operatorname{Var}C_N=\sigma^2/N+O(N^{-2})$, so $\kappa_2(Y_N)=N\operatorname{Var}C_N\to\sigma^2$.
\item For $p\ge3$, cumulants of order at least two are invariant under shifts and homogeneous of degree $p$, so $|\kappa_p(Y_N)|=N^{p/2}|\kappa_p(C_N)|\le M_pN^{1-p/2}\to0$.
\end{itemize}
By the moment--cumulant formula, $\E Y_N^p=\sum_{\pi}\prod_{b\in\pi}\kappa_{|b|}(Y_N)$, the sum running over the set partitions $\pi$ of $\{1,\dots,p\}$. For fixed $p$ this is a fixed polynomial in $\kappa_1(Y_N),\dots,\kappa_p(Y_N)$. It therefore converges to the same polynomial evaluated at $(0,\sigma^2,0,\dots,0)$, which is the $p$-th moment of the normal law $\mathcal N(0,\sigma^2)$. So every fixed moment converges. The normal law is determined by its moments, since its moment generating function is finite everywhere. Hence, by the method of moments, $Y_N$ converges in distribution to $\mathcal N(0,\sigma^2)$.
\end{proof}

\paragraph{Remark (numerical values).}
Table~\ref{tab:cc-cumulants} lists $N^{p-1}\kappa_p(C_N)$ for $p=2,\dots,6$, computed from \eqref{cc:rec}--\eqref{cc:rec0} by the program \texttt{square\_cumulants.py}. It uses exact rational arithmetic for $N\le40$ and $80$-digit floating point beyond. The two agree at $N=30$ to a relative difference below $10^{-74}$. The program also confirms that $\E C_N=\sum_{j\le N}j^{-2}$ exactly for $N\le30$. Each column increases with $N$, and its increments roughly halve when $N$ doubles, as for a correction of order $1/N$. The first column approaches $4\zeta(2)-4\zeta(3)=1.7715087$. The program \texttt{connected\_identity.py} verifies Lemma~\ref{lem:cc-identity} in exact arithmetic for $N\le7$ and every step $k$: identity \eqref{cc:q} to order $z^4t^4$, the ratio $F_{k-1,0}/F_{k,0}=1-xh_k$, $[z^0]B=0$, $q_{1,0}=1/r$, and the sum of the step contributions against $\log F_{N,0}$.

\begin{table}[ht]
\centering
\begin{tabular}{rlllll}
\toprule
$N$ & $N\kappa_2$ & $N^2\kappa_3$ & $N^3\kappa_4$ & $N^4\kappa_5$ & $N^5\kappa_6$\\
\midrule
5    & 1.63502 & 3.34536 & 10.0562 & 40.3140 & 202.570\\
10   & 1.71157 & 3.46118 & 10.4190 & 41.9761 & 211.373\\
20   & 1.74424 & 3.51692 & 10.6213 & 42.8311 & 215.564\\
40   & 1.75864 & 3.54655 & 10.7259 & 43.2429 & 217.627\\
80   & 1.76528 & 3.56224 & 10.7775 & 43.4457 & 218.665\\
160  & 1.76845 & 3.57038 & 10.8029 & 43.5471 & 219.185\\
320  & 1.76999 & 3.57453 & 10.8155 & 43.5980 & 219.444\\
640  & 1.77075 & 3.57662 & 10.8217 & 43.6236 & 219.574\\
1280 & 1.77113 & 3.57768 & 10.8248 & 43.6364 & 219.638\\
2560 & 1.77132 & 3.57820 & 10.8263 & 43.6428 & 219.671\\
\bottomrule
\end{tabular}
\caption{Values of $N^{p-1}\kappa_p(C_N)$, computed by \texttt{square\_cumulants.py}.}\label{tab:cc-cumulants}
\end{table}

\subsection{Limits at each fixed order}\label{sec:limits}

We keep the notation introduced above: $N$ is fixed, $k$ is the step,
$r=N-k+1$, $x=t/k$, and $K=K_k$, $q=K_k-K_{k-1}$, $h=[z]K$,
$A=r-1+zK_z$, $T=x/(1-xh)$ and $B=(r-1)(K_z-h)+z\{K_z+K_{zz}+K_z(K_z-h)\}$.
All coefficients of $K$ and $q$ have $z$-degree at least one. We write
$K_{d,s}=[z^dt^s]K$, $q_{d,s}=[z^dt^s]q$ ($d\ge1$, $s\ge0$), and
$L_r=1+\log(N/r)$. We call a step \emph{early} if $k\le\lfloor N/2\rfloor$ and
\emph{late} otherwise.

\paragraph{Grades.}
To a coefficient $K_{d,s}$ or $q_{d,s}$ we assign the \emph{grade} $d+2s$.
We expand the coefficient of $z^dt^s$ on the right of \eqref{cc:q} into a sum
of products of coefficients. Here
\[
 e^q-1-q=\sum_{m\ge2}\frac{q^m}{m!},\qquad
 e^q=\sum_{m\ge0}\frac{q^m}{m!},\qquad
 T=\sum_{j\ge1}k^{-j}t^jh^{j-1},
\]
and every power of a series is expanded as a sum over ordered tuples of
coefficients. We split $B=B_1+B_2+B_3+B_4$, where
\begin{align*}
 B_1&=(r-1)(K_z-h)=(r-1)\sum_{a\ge1,\,\eta\ge0}(a+1)K_{a+1,\eta}\,z^at^\eta,&
 B_2&=zK_z=\sum_{a\ge1,\,\eta\ge0}aK_{a,\eta}\,z^at^\eta,\\
 B_3&=zK_{zz}=\sum_{a\ge1,\,\eta\ge0}(a+1)aK_{a+1,\eta}\,z^at^\eta,&
 B_4&=zK_z(K_z-h),
\end{align*}
and $B_4=\sum(a_1+1)(a_2+1)K_{a_1+1,\eta_1}K_{a_2+1,\eta_2}\,z^{1+a_1+a_2}t^{\eta_1+\eta_2}$
over $a_1\ge0$, $a_2\ge1$, $\eta_1,\eta_2\ge0$.
In such an expansion, each \emph{term} is a product
\[
 \gamma\,w\,Y_1\cdots Y_v ,
\]
where every \emph{source} $Y_i$ is a coefficient $K_{d_i,s_i}$ or $q_{d_i,s_i}$ of
the current step $k$, $\gamma$ is a rational number, and $w$ is a product of a
power of $k^{-1}$ and possibly one factor $r-1$. We call $v$ the number of
sources and $D_i=d_i+2s_i\ge1$ their grades. The terms come in the following
families.
\begin{itemize}
\item[(F0)] The term $z$: only at $(d,s)=(1,0)$, with $v=0$ and $\gamma w=1$.
\item[(F1)] From $-zK_zq$: the terms $-aK_{a,\eta}q_{c,\theta}$ with $a+c=d$, $\eta+\theta=s$.
\item[(F2)] From $-(r-1)(e^q-1-q)$: the terms
 $-(r-1)\frac{1}{m!}q_{c_1,\theta_1}\cdots q_{c_m,\theta_m}$ with $m\ge2$,
 $\sum c_l=d$ and $\sum\theta_l=s$.
\item[(F3)] From $-zK_z(e^q-1-q)$: the terms
 $-\frac{a}{m!}K_{a,\eta}q_{c_1,\theta_1}\cdots q_{c_m,\theta_m}$ with $m\ge2$,
 $a+\sum c_l=d$ and $\eta+\sum\theta_l=s$.
\item[(F4)] From $TBe^q$: the terms
 \[
  k^{-j}\,K_{1,\sigma_1}\cdots K_{1,\sigma_{j-1}}\cdot\beta\cdot
  \frac{1}{m!}q_{c_1,\theta_1}\cdots q_{c_m,\theta_m},
 \]
 with $j\ge1$ and $m\ge0$. Here $\beta$ is one term of the coefficient of
 $z^{\alpha}t^{\tau}$ in one of $B_1,\dots,B_4$, and
 $\alpha+\sum c_l=d$, $j+\sum\sigma_i+\tau+\sum\theta_l=s$.
\end{itemize}

\begin{lemma}\label{lem:grade}
Let $D=d+2s$. The left side of \eqref{cc:q} has the coefficient
$(r+d-1)q_{d,s}$ at $z^dt^s$. In every term on the right with $v\ge1$ sources,
\[
 \sum_{i=1}^vD_i\le D\qquad\text{and}\qquad D_i<D\quad(1\le i\le v).
\]
More precisely, $\sum_iD_i=D$ in the families (F1)--(F3). In (F4),
$\sum_iD_i\le D-j\le D-1$. The only term with $v=0$ is (F0).
\end{lemma}

\begin{proof}
The left side has coefficient $(r-1)q_{d,s}+dq_{d,s}$ at $z^dt^s$.
In (F1)--(F3) the $z$- and $t$-indices of the sources add up to $(d,s)$, so the
grades add up to $D$. Each of these terms has at least two sources, each of
grade at least one, so each grade is less than $D$.

In (F4) we count the sources one group at a time.
\begin{itemize}
\item The $j-1$ factors $K_{1,\sigma_i}$ have grades $1+2\sigma_i$, with sum
 $(j-1)+2\sum\sigma_i$. The explicit factors $t^j$ and $k^{-j}$ belong to no
 source.
\item The sources of $\beta$ have total grade $\alpha+2\tau+\iota$, where
 $\iota=0$ for $B_2$ and $\iota=1$ for $B_1$, $B_3$ and $B_4$. For $B_1$ and
 $B_3$ the source is $K_{\alpha+1,\tau}$. For $B_2$ it is $K_{\alpha,\tau}$. For
 $B_4$ the two sources have grades $(a_1+1+2\eta_1)+(a_2+1+2\eta_2)=\alpha+2\tau+1$,
 because $\alpha=1+a_1+a_2$ and $\tau=\eta_1+\eta_2$.
\item The factors $q_{c_l,\theta_l}$ have total grade $\sum c_l+2\sum\theta_l$.
\end{itemize}
Adding the three groups and using the two index relations gives
\[
 \sum_iD_i=(j-1)+\iota+d+2(s-j)=D-j-1+\iota\le D-j .
\]
Since $j\ge1$ and every grade is at least one, every grade is less than $D$.
\end{proof}

In particular, the right side of \eqref{cc:q} at $z^dt^s$ involves only
coefficients of grade less than $d+2s$, evaluated at the same step $k$. This
includes the linear terms ($v=1$). They all lie in (F4) with $j=1$, $m=0$ and
$\beta$ from $B_1$, $B_2$ or $B_3$. For instance, $(t/k)(r-1)(d+1)K_{d+1,s-1}$
has grade $D-1$.

\paragraph{The limit equation.}
Put $u=k/N$ and $b=1-u$, so that $(r-1)/N=b$ exactly. We use the scaled
coefficients
\[
 \bar K^N_{d,s}(k)=N^{d+s-1}K_{d,s}(k),\qquad \bar q^N_{d,s}(k)=N^{d+s}q_{d,s}(k).
\]
These are the coefficients of $\tilde K=K(Nz,Nt)/N$ and of $\tilde q=q(Nz,Nt)$.
Let $\mathcal L(u,z,t)=\sum_{d\ge1,s\ge0}\mathcal L_{d,s}(u)z^dt^s$, and put $P=\mathcal L_z$ and
$h_*(u,t)=P(u,0,t)=\sum_{s\ge0}\mathcal L_{1,s}(u)t^s$. The limit equation is
\begin{equation}\label{cc:limit}
 \partial_u\mathcal L=\log\frac{(u-th_*)(b+z+zP)}{(u-tP)(b+zP)-tzP},\qquad \mathcal L(0,z,t)=0 .
\end{equation}
Here we divide the numerator and the denominator by $ub$. The quotient then has
constant term one, and the logarithm is the formal one.

\begin{proposition}\label{prop:limits}
The equation \eqref{cc:limit} has a unique solution whose coefficients
$\mathcal L_{d,s}$ are continuous on $[0,1)$ with $\mathcal L_{d,s}(u)=O(u)$ as $u\to0$. Each
$\mathcal L_{d,s}$ is obtained from coefficients of smaller grade by one integration.
For every $(d,s)$ and every $\varepsilon\in(0,\tfrac12)$,
\[
 \bar K^N_{d,s}(k)\to \mathcal L_{d,s}(k/N)\qquad\text{uniformly in }1\le k\le(1-\varepsilon)N .
\]
For every fixed integer $p\ge1$ the limit $K_p=\lim_{N\to\infty}N^{p-1}\kappa_p(C_N)$
exists, and
\begin{equation}\label{cc:Kp}
 K_p=p!\int_0^1[t^p]\{-\log(1-t\,h_*(u,t)/u)\}\,du ,
\end{equation}
where the integral converges absolutely.
\end{proposition}

\begin{proof}
\emph{Step 1: the scaled identity.}
The substitution $z\mapsto Nz$, $t\mapsto Nt$ is a ring automorphism of formal
power series, and it commutes with $z\partial_z$. Under it,
\begin{itemize}
\item $zK_z$ becomes $Nz\tilde K_z$ and $K_z$ becomes $\tilde K_z$;
\item $zK_{zz}$ becomes $z\tilde K_{zz}$, and $h(Nt)=\tilde h:=[z]\tilde K$;
\item $x$ becomes $Nt/k=t/u$, so $T(Nt)=t/(u-t\tilde h)$.
\end{itemize}
Apply the substitution to \eqref{cc:q} and divide by $N$. With
\[
 \tilde A=b+z\tilde K_z,\qquad
 \tilde T=\frac{t}{u-t\tilde h},\qquad
 \tilde B=b(\tilde K_z-\tilde h)+z\Big\{\tilde K_z+\frac1N\tilde K_{zz}
     +\tilde K_z(\tilde K_z-\tilde h)\Big\},
\]
this gives the exact identity
\begin{equation}\label{cc:scaled}
 b\,\tilde q+\frac1Nz\tilde q_z
 =z-z\tilde K_z\tilde q-\tilde A(e^{\tilde q}-1-\tilde q)+\tilde T\tilde Be^{\tilde q}.
\end{equation}
For generic series $\Lambda,\Psi$ without $z^0$ terms and scalars
$\chi,\epsilon,u$, let $\Theta_{d,s}(\chi,u,\epsilon;\Lambda,\Psi)$ be the
coefficient of $z^dt^s$ in
\[
 z-z\Lambda_z\Psi-(\chi+z\Lambda_z)(e^\Psi-1-\Psi)
 +\frac{t}{u-t\Lambda_z(0,t)}\Big[\chi(\Lambda_z-\Lambda_z(0,t))
 +z\{\Lambda_z+\epsilon\Lambda_{zz}+\Lambda_z(\Lambda_z-\Lambda_z(0,t))\}\Big]e^\Psi ,
\]
where $\Lambda_z(0,t)=[z^0]\Lambda_z$.
The substitution multiplies each source coefficient by a power of $N$, so the
terms of $\Theta_{d,s}$ correspond one to one to the terms of
Lemma~\ref{lem:grade}. Hence $\Theta_{d,s}$ is a polynomial in $\chi$,
$\epsilon$, $u^{-1}$ and the coefficients of $\Lambda$ and $\Psi$ of grade less
than $d+2s$. In this notation the coefficient of $z^dt^s$ in
\eqref{cc:scaled} reads
\begin{equation}\label{cc:scaledcoef}
 \Big(b+\frac dN\Big)\bar q^N_{d,s}(k)
 =\Theta_{d,s}\big(b,u,N^{-1};\bar K^N(k),\bar q^N(k)\big).
\end{equation}

\emph{Step 2: bounds on the scaled coefficients.}
By \eqref{cc:early} and \eqref{cc:late}, for each $(d,s)$ there are constants
$c,C$ such that, for all $N$ and $k$,
\begin{alignat*}{2}
 |\bar q^N_{d,s}(k)|&\le c,&\qquad |\bar K^N_{d,s}(k)|&\le c\,k/N\qquad\text{(early $k$)},\\
 |\bar q^N_{d,s}(k)|&\le cL_r^C(N/r)^d,&\qquad |\bar K^N_{d,s}(k)|&\le cL_r^C(N/r)^{d-1}\qquad\text{(late $k$)}.
\end{alignat*}
If $k\le(1-\varepsilon)N$, then $r>\varepsilon N$ and $L_r\le1+\log(1/\varepsilon)$.
So on $k\le(1-\varepsilon)N$ all scaled coefficients of a fixed index are
bounded by a constant $c_\varepsilon$ independent of $N$.

\emph{Step 3: the limiting connected equation and its logarithmic form.}
Take $\chi=b$ and $\epsilon=0$, and let $\Lambda=\mathcal L$ with $P=\mathcal L_z$ and
$h_*=P(0)$. Then the series in the definition of $\Theta$ has
$T_*=t/(u-th_*)$ and
\[
 B_*=b(P-h_*)+zP+zP(P-h_*)=(b+zP)(P-h_*)+zP .
\]
The relation $bf=\Theta(b,u,0;\mathcal L,f)$ for all coefficients is
\[
 bf=z-zPf-(b+zP)(e^f-1-f)+T_*B_*e^f .
\]
Its right side minus its left side equals
$z-(b+zP)(e^f-1)+T_*B_*e^f$. So the relation is equivalent to
\[
 e^f\,(b+zP-T_*B_*)=b+z+zP .
\]
Now multiply $b+zP-T_*B_*$ by $u-th_*$:
\[
 (b+zP)(u-th_*)-t(b+zP)(P-h_*)-tzP=(b+zP)(u-tP)-tzP .
\]
Therefore
\[
 f=\log\frac{(u-th_*)(b+z+zP)}{(u-tP)(b+zP)-tzP}.
\]
Every step multiplies by an invertible series, so the steps can be reversed.
Moreover, for a given $\mathcal L$ the relation $bf=\Theta(b,u,0;\mathcal L,f)$ determines $f$
uniquely, by recursion on the grade. It follows that, for any $\mathcal L$, the unique
solution $f$ of the limiting connected equation is the right side of
\eqref{cc:limit}.

\emph{Step 4: triangularity of \eqref{cc:limit}.}
Dividing the numerator and the denominator by $ub$ and factoring, we get
\[
 \partial_u\mathcal L=\log\Big(1-\frac{th_*}{u}\Big)-\log\Big(1-\frac{tP}{u}\Big)
 +\log\Big(1+\frac{z}{b+zP}\Big)
 -\log\Big(1-\frac{tzP}{(u-tP)(b+zP)}\Big).
\]
This uses two identities:
$(1-tP/u)(1+zP/b)-tzP/(ub)=(1+zP/b)(1-tP/u)\{1-tzP/((u-tP)(b+zP))\}$ and
$(b+z+zP)/(b+zP)=1+z/(b+zP)$.
A coefficient $\mathcal L_{d',s'}$ enters $P$ at the monomial $z^{d'-1}t^{s'}$.
Hence its grade $d'+2s'$ exceeds the monomial grade (with $z\mapsto1$,
$t\mapsto2$) of its place in $P$ by one. It equals the monomial grade of its
place in $zP$, and is one less than the monomial grade of its place in $tP$.
\begin{itemize}
\item In the first two logarithms, every factor $P$ comes with a factor $t$. A
 product of $m\ge1$ such factors at monomial grade $D$ uses coefficients of
 total grade $D-m$.
\item In the third, $z/(b+zP)=(z/b)\sum_{n\ge0}(-zP/b)^n$. Each monomial of
 $z/(b+zP)$ uses coefficients of total grade one less than its monomial grade.
 So the $m$-th power uses total grade $D-m$.
\item In the fourth, the explicit factor $tz$ lowers the total grade by at
 least two.
\end{itemize}
All grades are at least one. So the coefficient of $z^dt^s$ on the right is a
function $\Xi_{d,s}$ of $u$ and of the $\mathcal L_{d',s'}$ with $d'+2s'<d+2s$. It is a
polynomial in $u^{-1}$, $b^{-1}$ and these coefficients. Every factor $u^{-1}$
comes together with one coefficient of $P$: through $tP/u$, $th_*/u$, or
$1/(u-tP)=u^{-1}(1-tP/u)^{-1}$. Hence, if the lower coefficients are continuous
on $[0,1)$ and $O(u)$ at $0$, then $\Xi_{d,s}$ is continuous on $(0,1)$ and
bounded near $0$. In that case $\mathcal L_{d,s}=\int_0^u\Xi_{d,s}$ is continuous on
$[0,1)$ and $O(u)$. By induction on the grade, this gives existence and
uniqueness of the solution described in the statement. At grade one,
$\Xi_{1,0}=[z]\log(1+z/b)=1/b$, so $\mathcal L_{1,0}(u)=-\log(1-u)$.

\emph{Step 5: convergence.}
We prove by induction on $D=d+2s$ that for every $\varepsilon\in(0,\tfrac12)$
two statements hold. Here $f_{d,s}=\partial_u\mathcal L_{d,s}=\Xi_{d,s}$.
\begin{itemize}
\item[(a)] $\sup_{\varepsilon N\le k\le(1-\varepsilon)N}|\bar q^N_{d,s}(k)-f_{d,s}(k/N)|\to0$.
\item[(b)] $\sup_{1\le k\le(1-\varepsilon)N}|\bar K^N_{d,s}(k)-\mathcal L_{d,s}(k/N)|\to0$.
\end{itemize}
Assume (a) and (b) for all grades less than $D$, and fix $\varepsilon$.
\begin{itemize}
\item For $\varepsilon N\le k\le(1-\varepsilon)N$, the right side of
 \eqref{cc:scaledcoef} is a fixed polynomial in $b$, $N^{-1}$, $u^{-1}\le\varepsilon^{-1}$
 and lower-grade scaled coefficients. By Step 2 these are bounded by
 $c_\varepsilon$, and by the induction hypothesis they converge uniformly. A
 polynomial is uniformly continuous on bounded sets. So the right side
 converges uniformly to $\Theta_{d,s}(b,u,0;\mathcal L(u),f(u))$. Since $b+d/N\ge\varepsilon$,
 $\bar q^N_{d,s}(k)$ converges uniformly to $\Theta_{d,s}(b,u,0;\mathcal L(u),f(u))/b$.
\item By Step 3 this limit equals the coefficient $\Xi_{d,s}(u)$ of the right
 side of \eqref{cc:limit}. Coefficients of grade at least $D$ do not enter
 either side at $z^dt^s$, so $\mathcal L$ may be completed arbitrarily beyond grade
 $D-1$ for this comparison. This proves (a). The function $f_{d,s}$ is
 continuous on $(0,1)$.
\item The early bound of Step 2 gives $|\bar q^N_{d,s}(k)|\le c$ for
 $k\le N/2$. Together with (a), this gives $|f_{d,s}(u)|\le c$ on $(0,\tfrac12]$.
 The same bound also follows from Step 4. So $|\mathcal L_{d,s}(u)|\le cu$ there.
\item For (b), write $\bar K^N_{d,s}(k)=N^{-1}\sum_{k'\le k}\bar q^N_{d,s}(k')$,
 using $K_0=0$. Fix $\delta\in(0,\varepsilon]$. The terms with $k'\le\delta N$
 contribute at most $c\delta$, by the early bound. Likewise
 $|\int_0^\delta f_{d,s}|\le c\delta$.
\item On $\delta N<k'\le k\le(1-\varepsilon)N$, compare
 $N^{-1}\sum\bar q^N_{d,s}(k')$ with $N^{-1}\sum f_{d,s}(k'/N)$. The difference
 is at most $\sup|\bar q^N_{d,s}-f_{d,s}|$, which tends to $0$ by (a) with
 $\delta$ in place of $\varepsilon$. The Riemann sums
 $N^{-1}\sum f_{d,s}(k'/N)$ converge to $\int_\delta^{k/N}f_{d,s}$ uniformly in
 $k$, since $f_{d,s}$ is uniformly continuous on $[\delta,1-\varepsilon]$.
\item For $k\le\delta N$ both $\bar K^N_{d,s}(k)$ and $\mathcal L_{d,s}(k/N)$ are at most
 $c\delta$ in absolute value.
\end{itemize}
Hence $\limsup_N\sup_k|\bar K^N_{d,s}(k)-\mathcal L_{d,s}(k/N)|\le4c\delta$ for every
$\delta$, which proves (b). At $D=1$ there are no lower coefficients and
$\Theta_{1,0}=1$, so the same argument applies.

\emph{Step 6: the cumulants.}
Since $F_{k-1,0}/F_{k,0}=1-xh_k$ by Lemma~\ref{lem:cc-identity} and $F_{0,0}=1$, we have
$\log F_{N,0}(t)=\sum_{k=1}^N-\log(1-th_k(t)/k)$, where $h_k=[z]K_k$. Hence
\[
 N^{p-1}\kappa_p(C_N)=p!\,\frac1N\sum_{k=1}^Ng^N_p(k),
\]
\[
 g^N_p(k)=N^p[t^p]\{-\log(1-th_k(t)/k)\}
 =\sum_{j=1}^p\frac1{ju^j}\sum_{\sigma_1+\dots+\sigma_j=p-j}\ \prod_{i=1}^j\bar K^N_{1,\sigma_i}(k).
\]
Indeed, $N^p[t^p]g(t)=[t^p]g(Nt)$ and
$-\log(1-Nt\,h_k(Nt)/k)=-\log(1-t\tilde h_k(t)/u)$ with
$\tilde h_k(t)=\sum_s\bar K^N_{1,s}(k)t^s$. Let $g_p(u)$ be the same
expression with $\mathcal L_{1,\sigma_i}(u)$ in place of $\bar K^N_{1,\sigma_i}(k)$, that is,
$g_p(u)=[t^p]\{-\log(1-th_*(u,t)/u)\}$. Only grades up to $2p-1$ occur.

The sum splits into three ranges.
\begin{itemize}
\item \emph{Middle range.} For $\delta\le k/N\le1-\varepsilon$, the
 function $g^N_p(k)$ is a fixed polynomial in $u^{-1}\le\delta^{-1}$ and in
 coefficients that converge uniformly by (b). So $g^N_p(k)-g_p(k/N)\to0$
 uniformly there, and the Riemann sums of the continuous function $g_p$
 converge.
\item \emph{Near $0$.} For early $k$, Step 2 gives
 $|\bar K^N_{1,\sigma}(k)|\le c\,u$. The factors $u^{-j}$ then cancel, so
 $|g^N_p(k)|\le c'$, and likewise $|g_p(u)|\le c'$ on $(0,\tfrac12]$. The range
 $k\le\delta N$ contributes at most $c'\delta$ to both the sum and the integral.
\item \emph{Near $1$.} For late $k$, $u\ge\tfrac12$ and
 $|\bar K^N_{1,\sigma}(k)|\le cL_r^C$. Hence $|g^N_p(k)|\le c''L_r^{C'}$ for
 some $C'$. Since $L_r$ decreases in $r$, we have
 $N^{-1}L_r^{C'}\le\int_{(r-1)/N}^{r/N}(1-\log v)^{C'}dv$. Hence
 \[
 \frac1N\sum_{k>(1-\varepsilon)N}|g^N_p(k)|
 \le c''\int_0^{\varepsilon+1/N}(1-\log v)^{C'}dv .
 \]
 This tends to $0$ as $\varepsilon\to0$, uniformly in large $N$. Since
 $r\ge N(1-u)$, also $L_r\le1-\log(1-u)$. Passing to the limit gives
 $|g_p(u)|\le c''(1-\log(1-u))^{C'}$, which is integrable on $[\tfrac12,1)$.
\end{itemize}
Letting first $N\to\infty$ and then $\delta,\varepsilon\to0$ gives
$N^{-1}\sum_kg^N_p(k)\to\int_0^1g_p(u)\,du$, with absolute convergence.
This is \eqref{cc:Kp}.
\end{proof}

\paragraph{Values.}
For $p=1$, Step 4 gives $h_*(u,0)=\mathcal L_{1,0}(u)=-\log(1-u)$. So
$K_1=\int_0^1-\log(1-u)\,du/u=\zeta(2)$, in agreement with the exact mean
$\E C_N=\sum_{j\le N}j^{-2}$. The value $K_2=4\zeta(2)-4\zeta(3)$ is the known
variance asymptotic used for Theorem~\ref{thm:cumbound}.

The program \texttt{limit\_ode.py} solves \eqref{cc:limit} numerically up to
grade $7$, using truncated power series in $(z,t)$ and an explicit
Runge--Kutta method of order eight in the variable $-\log(1-u)$. It then
evaluates \eqref{cc:Kp} for $p\le4$. It returns
\begin{align*}
 K_1&\approx1.64493406684822,& K_2&\approx1.77150865475453,\\
 K_3&\approx3.57873229924408,& K_4&\approx10.8278876771932 .
\end{align*}
The first three agree with $\zeta(2)$, with $4\zeta(2)-4\zeta(3)$ and with the
constant $K$ of Theorem~\ref{thm:cum3}; the absolute differences are below
$4\cdot10^{-14}$. The fourth agrees with the value of Theorem~\ref{thm:cum4}
to within $2\cdot10^{-12}$. The values do not
change when the integration is cut off at $1-u=4\cdot10^{-18}$ instead of
$2\cdot10^{-22}$. The formula \eqref{cc:Kp} gives numerical values at any
order. Closed forms are proved in this paper only for $p\le4$, and for $p=4$
the evaluation is computer-assisted (Section~\ref{sec:cum4}).

\subsection{Bounds that hold for all orders at once}\label{sec:simul}

Let $\mu_N=\E C_N$, $\sigma_N^2=\operatorname{Var}(C_N)$ and
$Z_N=(C_N-\mu_N)/\sigma_N$. The bounds \eqref{cc:early} and \eqref{cc:late} have
constants that depend on $(d,s)$ in an unspecified way. The expansion in the
next subsection needs cumulants of order growing like $\log N$, so here we
make the dependence explicit.

\begin{proposition}\label{prop:fact}
There is an absolute constant $C_1$ such that, for all integers $N\ge1$ and
$p\ge3$,
\begin{equation}\label{cc:fact}
 |\kappa_p(Z_N)|\le N^{1-p/2}\exp\big(C_1\,p\log(p+1)\big).
\end{equation}
\end{proposition}

The proof rests on the following explicit form of \eqref{cc:early} and
\eqref{cc:late}. Put
\[
 R_D=C_0\,D\log(D+1),\qquad c_*=\log4 ,
\]
where $C_0$ is an absolute constant, fixed in Step 6 of the proof below ($C_0=50$
suffices). For $D\ge1$, let $H(D)$ be the statement that for all $N\ge1$,
all steps $1\le k\le N$ and all $(d,s)$ with $d+2s=D$ the following four
bounds hold:
\begin{alignat*}{3}
 &\text{early $k$:}\qquad &|q_{d,s}|&\le e^{R_D-c_*}N^{-d-s},\qquad &|K_{d,s}|&\le e^{R_D}\,k\,N^{-d-s},\\
 &\text{late $k$:}\qquad &|q_{d,s}|&\le e^{R_D-c_*}N^{-s}r^{-d}L_r^{2D-2},\qquad &|K_{d,s}|&\le e^{R_D}N^{-s}r^{1-d}L_r^{2D-1}.
\end{alignat*}

\begin{lemma}\label{lem:simul}
With $C_0=50$, the statement $H(D)$ holds for every $D\ge1$.
\end{lemma}

\begin{proof}
We use induction on $D$, over all $N$ and all steps at once. By
Lemma~\ref{lem:grade}, the coefficient $q_{d,s}$ at step $k$ is $(r+d-1)^{-1}$
times a sum of terms whose sources are coefficients of grade less than $D$ at
the same step $k$. Moreover $K_{d,s}(k)=\sum_{k'\le k}q_{d,s}(k')$, since
$K_0=0$. So $H(1),\dots,H(D-1)$ at all steps give the $q$-bounds of $H(D)$ at
all steps (Steps 3 to 6), and these give the $K$-bounds (Step 2).

\emph{Step 0: elementary facts.}
\begin{itemize}
\item If $k$ is early, then $r\ge N/2+1$, so $r+d-1\ge N/2$.
\item If $k$ is late, then $k>N/2$, so $k^{-1}<2/N$. Also $1\le r\le N$ and $r+d-1\ge r$.
\item $L_r\ge1$, and $L_{r'}\le L_r$ for $r'\ge r$.
\item $R$ is increasing and convex on $[1,\infty)$, since
 $R''(x)=C_0\{(x+1)^{-1}+(x+1)^{-2}\}>0$.
\item $R$ is superadditive: $R_a+R_b\le R_{a+b}$, because $\log(x+1)$ is increasing.
\end{itemize}

\emph{Step 1: grade one.}
By Lemma~\ref{lem:grade}, only (F0) contributes at $(1,0)$, so
$rq_{1,0}=1$ and $q_{1,0}=1/r$ at every step.
\begin{itemize}
\item Early: $1/r\le2/N\le e^{R_1-c_*}N^{-1}$, because $e^{R_1-c_*}=2^{C_0}/4\ge2$.
\item Late: $1/r\le e^{R_1-c_*}r^{-1}L_r^0$.
\end{itemize}
The $K$-bounds follow from Step 2, which uses only the $q$-bounds.

\emph{Step 2: from $q$ to $K$.}
Assume the $q$-bounds of $H(D)$ at all steps.
\begin{itemize}
\item Early $k$: $|K_{d,s}(k)|\le k\,e^{R_D-c_*}N^{-d-s}\le e^{R_D}kN^{-d-s}$.
\item Late $k$, early steps: these contribute at most
 \[
 \tfrac N2e^{R_D-c_*}N^{-d-s}=\tfrac12e^{R_D-c_*}N^{-s}N^{1-d}
 \le\tfrac12e^{R_D-c_*}N^{-s}r^{1-d}L_r^{2D-1},
 \]
 since $r\le N$, $d\ge1$ and $L_r\ge1$.
\item Late $k$, late steps $k'\le k$: these have $r'=N-k'+1\ge r$. With
 $M=2D-2$ they contribute at most $e^{R_D-c_*}N^{-s}\sum_{r'=r}^{N}r'^{-d}L_{r'}^M$.
 \begin{itemize}
 \item If $d\ge2$, the sum is at most
 $L_r^M(r^{-d}+\int_r^\infty y^{-d}dy)\le2r^{1-d}L_r^{M}\le 2r^{1-d}L_r^{M+1}$.
 \item If $d=1$, the summand $L_{r'}^M/r'$ is at most
 $\int_{r'-1}^{r'}(1+\log(N/y))^M\,dy/y$ for $r'\ge r+1$, because the integrand
 decreases. Hence
 \[
 \sum_{r'=r}^{N}\frac{L_{r'}^M}{r'}\le\frac{L_r^M}{r}+\int_r^N(1+\log(N/y))^M\frac{dy}{y}
 =\frac{L_r^M}{r}+\frac{L_r^{M+1}-1}{M+1}\le2L_r^{M+1}.
 \]
 \end{itemize}
\end{itemize}
Adding up, $|K_{d,s}(k)|\le\frac52e^{R_D-c_*}N^{-s}r^{1-d}L_r^{2D-1}
=\frac58e^{R_D}N^{-s}r^{1-d}L_r^{2D-1}$. The summation adds one power of $L_r$
only when $d=1$. Its constant does not depend on $D$.

\emph{Step 3: the size of one term.}
Let $D\ge2$ and assume $H(1),\dots,H(D-1)$. Consider a term
$\gamma wY_1\cdots Y_v$ of Lemma~\ref{lem:grade} at $(d,s)$, with $v\ge1$. Bound
each source by its bound in $H(D_i)$; for a $q$-source we use the weaker
$e^{R_{D_i}}$. Put
\[
 W_E=N^{1-d-s},\qquad W_L=N^{-s}r^{1-d}.
\]
We claim that, for early and late steps respectively,
\begin{equation}\label{cc:oneterm}
 |\gamma wY_1\cdots Y_v|\le(D+1)^2e^{\sum_iR_{D_i}}\,W_E,\qquad
 |\gamma wY_1\cdots Y_v|\le(D+1)^22^ve^{\sum_iR_{D_i}}\,W_L\,L_r^{2D-2}.
\end{equation}
First, $|\gamma|$ is at most $1/m!\le1$ times derivative factors. These are $a$,
$(a+1)$, $(a+1)a$ or $(a_1+1)(a_2+1)$, each at most $(D+1)^2$, and there is
at most one such product per term. It remains to check the weights and the
log powers family by family.

\emph{Early steps.}
\begin{itemize}
\item (F1): $a\,kN^{-a-\eta}N^{-c-\theta}=a\,kN^{-d-s}\le\frac a2W_E$.
\item (F2): $(r-1)N^{-d-s}\le W_E$.
\item (F3): $a\,kN^{-d-s}\le\frac a2W_E$.
\item (F4): the index sums of the sources are $(d,s)$ minus $(0,j)$, plus one
 in the $z$-index for each factor $K_{1,\sigma}$ and plus $\iota\in\{0,1\}$
 from $\beta$, as in the proof of Lemma~\ref{lem:grade}. There are $j-1$
 factors $K_{1,\sigma}$ and one or two further $K$-factors (two for $B_4$),
 each carrying a factor $k$. The weight $k^{-j}w$ times the source weights is
 therefore:
 \begin{itemize}
 \item $B_1$: $(r-1)\,k^{-j}k^{j}N^{-d-s}\le W_E$;
 \item $B_2$: $k^{-j}k^jN^{-(d+s-1)}=W_E$;
 \item $B_3$: $k^{-j}k^jN^{-d-s}\le W_E$;
 \item $B_4$: $k^{-j}k^{j+1}N^{-d-s}\le\frac12W_E$.
 \end{itemize}
 For example, in (F4) with $B_1$ the sources $K_{1,\sigma_i}$, $K_{\alpha+1,\tau}$
 and $q_{c_l,\theta_l}$ have index sum $(j-1)+\sum\sigma_i+\alpha+1+\tau+\sum(c_l+\theta_l)=d+s$.
\end{itemize}

\emph{Late steps.} Here a $K$-source of grade $D_i$ carries $L_r^{2D_i-1}$ and
a $q$-source carries $L_r^{2D_i-2}$. In (F1)--(F3) we have $v\ge2$, so the log
power is at most $2\sum D_i-v\le2D-2$. The weights are as follows.
\begin{itemize}
\item (F1): $a\,N^{-\eta}r^{1-a}\cdot N^{-\theta}r^{-c}=a\,W_L$.
\item (F2): $(r-1)N^{-s}r^{-d}\le W_L$.
\item (F3): $a\,N^{-\eta}r^{1-a}N^{-\sum\theta_l}r^{-\sum c_l}=a\,W_L$.
\item (F4): $k^{-j}\le2^jN^{-j}$. Each $K_{1,\sigma_i}$ has weight $N^{-\sigma_i}$.
 The sources of $\beta$ at $z^\alpha t^\tau$ have weight at most
 $N^{-\tau}r^{1-\alpha}$:
 \begin{itemize}
 \item $B_1$: $(r-1)N^{-\tau}r^{-\alpha}\le N^{-\tau}r^{1-\alpha}$;
 \item $B_2$: $N^{-\tau}r^{1-\alpha}$;
 \item $B_3$: $N^{-\tau}r^{-\alpha}\le N^{-\tau}r^{1-\alpha}$;
 \item $B_4$: $N^{-\eta_1-\eta_2}r^{-a_1}r^{-a_2}=N^{-\tau}r^{1-\alpha}$.
 \end{itemize}
 The $q$-factors have weight $N^{-\sum\theta_l}r^{-\sum c_l}$. The product is
 $2^jN^{-s}r^{1-d}=2^jW_L$. Since $v=(j-1)+(1\text{ or }2)+m\ge j$, we have
 $2^j\le2^v$. The log power is at most $2\sum D_i-v\le2(D-j)-v\le2D-3$.
\end{itemize}
Since $L_r\ge1$, smaller powers are bounded by $L_r^{2D-2}$. This proves
\eqref{cc:oneterm}.

\emph{Step 4: the number of terms.}
A term with $v$ sources is determined by:
\begin{itemize}
\item its family and, in (F4), the branch $B_1,\dots,B_4$: at most $7$ choices;
\item the integers $j$ and $m$: at most $(D+1)^2$ choices, since $j\le s\le D$ and $m\le v\le D$;
\item the ordered list of the index pairs $(d_i,s_i)$ of its sources, with
 $0\le d_i\le d+1\le D+1$ and $0\le s_i\le s\le D$: at most $(D+2)^{2v}$ choices.
\end{itemize}
So the number $N_v$ of terms with $v$ sources satisfies $N_v\le7(D+2)^{2v+2}$.
Since $\sum D_i\ge v$, only $1\le v\le D$ occur.

\emph{Step 5: convexity and deficits.}
If $v=1$, then $D_1\le D-1$ and
\[
 R_D-R_{D_1}\ge R_D-R_{D-1}=C_0\{D\log(D+1)-(D-1)\log D\}\ge C_0\log(D+1).
\]
If $v\ge2$, first increase $D_1$ until $\sum D_i=D$; since $R$ is increasing,
this does not decrease $\sum R_{D_i}$. The vector $(D-v+1,1,\dots,1)$ majorizes
every vector of $v$ numbers at least $1$ with sum $D$. Since $R$ is convex,
Karamata's inequality gives
\[
 \sum_iR_{D_i}\le R_{D-v+1}+(v-1)R_1 .
\]
Since $(D-v+1)\log(D-v+2)\le(D-v+1)\log(D+1)$, it follows that
\[
 R_D-\sum_iR_{D_i}\ge C_0\{(v-1)\log(D+1)-(v-1)\log2\}=C_0(v-1)\log\tfrac{D+1}2 .
\]
Note that $v\ge2$ forces $D\ge2$, so $\log\frac{D+1}2\ge\log\frac32>0$.

\emph{Step 6: closing the induction.}
Let $D\ge2$. By \eqref{cc:oneterm}, Step 4 and Step 5, the coefficient of
$z^dt^s$ on the right of \eqref{cc:q} is bounded as follows: at early steps by
$e^{R_D}W_E\,\Sigma_D$, and at late steps by $e^{R_D}W_LL_r^{2D-2}\,\Sigma_D$,
where
\[
 \Sigma_D=14(D+2)^{6}(D+1)^{-C_0}
 +\sum_{v=2}^{D}7\cdot2^v(D+2)^{2v+4}\Big(\frac{D+1}2\Big)^{-C_0(v-1)} .
\]
\begin{itemize}
\item \emph{The term $v=1$.} For $D\ge2$ we have
 $\log(D+2)\le\frac{\log4}{\log3}\log(D+1)$, so $(D+2)^6\le(D+1)^{8}$. With
 $C_0=50$, the first term is at most $14\cdot3^{-42}$.
\item \emph{The terms $v\ge2$.} The ratio $\log(D+2)/\log\frac{D+1}2$ decreases
 for $D\ge2$, so it is at most $\alpha_0=\log4/\log1.5<3.42$. Also
 $2\le(\frac{D+1}2)^{1.71}$. Hence the summand is at most
 $7(\frac{D+1}2)^{E_v}$, where
 \[
 E_v=(2\alpha_0+1.71)v+4\alpha_0-C_0(v-1).
 \]
 Since $v\le2(v-1)$, we get $E_v\le(v-1)(8\alpha_0+3.42-C_0)\le-19(v-1)$ for
 $C_0=50$. With $\frac{D+1}2\ge\frac32$, the sum over $v\ge2$ is at most
 $7\sum_{v\ge2}1.5^{-19(v-1)}<0.004$.
\end{itemize}
So $\Sigma_D<\frac18=\frac12e^{-c_*}$. Dividing by $r+d-1$ (Step 0) gives:
\begin{itemize}
\item early: $|q_{d,s}|\le\frac2Ne^{R_D}W_E\Sigma_D\le e^{R_D-c_*}N^{-d-s}$;
\item late: $|q_{d,s}|\le\frac1re^{R_D}W_LL_r^{2D-2}\Sigma_D\le e^{R_D-c_*}N^{-s}r^{-d}L_r^{2D-2}$.
\end{itemize}
These are the $q$-bounds of $H(D)$. Step 2 gives the $K$-bounds, which
completes the induction. The base condition of Step 1 needs only $C_0\ge3$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:fact}]
As in Step 6 of the proof of Proposition~\ref{prop:limits},
$\kappa_p(C_N)=p!\,[t^p]\log F_{N,0}$ and
\[
 [t^p]\log F_{N,0}=\sum_{k=1}^N\sum_{j=1}^p\frac1{jk^j}
 \sum_{\sigma_1+\dots+\sigma_j=p-j}\ \prod_{i=1}^jK_{1,\sigma_i}(k).
\]
The inner sum has $\binom{p-1}{j-1}$ terms. The grades satisfy
$\sum_i(1+2\sigma_i)=2p-j$. By superadditivity and monotonicity of $R$, the
constants of Lemma~\ref{lem:simul} multiply to at most $e^{R_{2p}}$.
\begin{itemize}
\item \emph{Early $k$.} Each product is at most
 $e^{R_{2p}}k^jN^{-j-(p-j)}$, so each $j$-term is at most
 $\binom{p-1}{j-1}e^{R_{2p}}N^{-p}$. Summing over $j$ and over at most $N/2$
 early steps gives at most $2^{p-2}e^{R_{2p}}N^{1-p}$.
\item \emph{Late $k$.} We have $k^{-j}\le2^jN^{-j}$, and each product is at most
 \[
 e^{R_{2p}}N^{-(p-j)}L_r^{\sum_i(2D_i-1)}=e^{R_{2p}}N^{j-p}L_r^{4p-3j}\le e^{R_{2p}}N^{j-p}L_r^{4p}.
 \]
 Since $\sum_j\binom{p-1}{j-1}2^j=2\cdot3^{p-1}$, each late step contributes at
 most $2\cdot3^{p-1}e^{R_{2p}}N^{-p}L_r^{4p}$.
\end{itemize}
Since $L_r$ decreases in $r$,
\[
 \sum_{r=1}^NL_r^{4p}\le N\int_0^1(1-\log v)^{4p}\,dv
 =N\int_0^\infty(1+y)^{4p}e^{-y}\,dy=Ne\,\Gamma(4p+1,1)\le Ne\,(4p)!,
\]
where $\Gamma(4p+1,1)=\int_1^\infty y^{4p}e^{-y}dy\le(4p)!$. Altogether
\[
 |\kappa_p(C_N)|\le N^{1-p}\,p!\,e^{R_{2p}}\big(2^{p-2}+2e\cdot3^{p-1}(4p)!\big)
 \le N^{1-p}\,6\cdot3^p\,p!\,(4p)!\,e^{R_{2p}} .
\]
For $p\ge1$ we use the following elementary bounds:
\begin{itemize}
\item $R_{2p}=2C_0p\log(2p+1)\le4C_0p\log(p+1)$;
\item $p!\le\exp(p\log(p+1))$;
\item $(4p)!\le(4p)^{4p}\le\exp(12p\log(p+1))$, since $4p\le(p+1)^3$;
\item $6\cdot3^p\le\exp(5p\log(p+1))$, since $\log18\le5\log2$.
\end{itemize}
Hence $|\kappa_p(C_N)|\le N^{1-p}\exp(C_1p\log(p+1))$ with $C_1=4C_0+18$.
This bound on $\kappa_p(C_N)$ holds for every $p\ge1$.

By Lemma~\ref{lem:gamma} below, whose proof is independent of this
subsection, $C_N$ is the sum of $N$ independent exponential variables of
rate $N$ and an independent remainder. So
$\operatorname{Var}(C_N)\ge N\cdot N^{-2}=1/N$ for every $N\ge1$. Since
$\kappa_p(Z_N)=\kappa_p(C_N)/\sigma_N^p$ and $\sigma_N^{-p}\le N^{p/2}$, we
obtain \eqref{cc:fact} for all $N\ge1$ and all $p\ge3$. No relation between $p$
and $N$ is needed. With $C_0=50$ one may take $C_1=218$. No attempt has been
made to optimize this value.
\end{proof}

\paragraph{Remark (observed growth).}
The program \texttt{cumulant\_growth.py} computes $\kappa_p(C_N)$ exactly, in
rational arithmetic, from the recurrence of \cite{W26}. The table lists
$a(N,p)=\log|\kappa_p(Z_N)|-(1-p/2)\log N$; all these cumulants are positive.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$p$ & $N=8$ & $N=16$ & $N=32$ & $N=64$ & $a(64,p)/(p\log(p+1))$\\
\midrule
3 & 0.443 & 0.426 & 0.420 & 0.418 & 0.101\\
4 & 1.281 & 1.254 & 1.245 & 1.242 & 0.193\\
5 & 2.410 & 2.373 & 2.358 & 2.352 & 0.263\\
6 & 3.763 & 3.713 & 3.693 & 3.684 & 0.316\\
7 & 5.297 & 5.234 & 5.209 & 5.198 & 0.357\\
8 & 6.984 & 6.909 & 6.878 & 6.865 & 0.391\\
9 & 8.804 & 8.716 & 8.680 & 8.665 & 0.418\\
10 & 10.741 & 10.641 & 10.600 & 10.582 & 0.441\\
11 & 12.783 & 12.671 & 12.624 & 12.604 & 0.461\\
12 & 14.921 & 14.795 & 14.743 & 14.721 & 0.478\\
\bottomrule
\end{tabular}
\end{center}
The value $a(N,p)$ hardly depends on $N$, in line with the factor $N^{1-p/2}$.
In this range $N^{p-1}\kappa_p(C_N)/(p-1)!$ stays between $1.7$ and $1.9$. So
the observed growth is of the order $(p-1)!$, well inside \eqref{cc:fact}. This
observation is not used.

\subsection{The first Edgeworth term and the sharp normal-approximation constants}\label{sec:edge}

We keep $\mu_N$, $\sigma_N^2$ and $Z_N$ from Section~\ref{sec:simul}, write $c_{ij}$ for the costs, and put $\psi_N(t)=\E e^{itZ_N}$.
We write $\Phi$ and $\phi$ for the standard normal distribution function and density, $v=4\zeta(2)-4\zeta(3)$, and
\[
 K_3=24\zeta(2)-48\zeta(3)+18\zeta(4)+48\zeta(5)-24\zeta(2)\zeta(3).
\]
By Proposition~\ref{prop:limits} and Theorem~\ref{thm:cum3}, this is the constant $K_3$ of \eqref{cc:Kp}.
By \cite[Theorem~7.1]{W05}, $\sigma_N^2=v/N+O(N^{-2})$.

\begin{lemma}\label{lem:gamma}
For every $N\ge1$, $C_N=S_N+C_N'$, where $S_N$ is a sum of $N$ independent exponential random variables of rate $N$, and $C_N'$ is independent of $S_N$. Consequently $\sigma_N^2\ge1/N$ for every $N\ge1$, and for all real $t$
\begin{equation}\label{cc:gamma}
 |\psi_N(t)|\le\Bigl(1+\frac{t^2}{N^2\sigma_N^2}\Bigr)^{-N/2}\le\Bigl(1+\frac{c_2t^2}{N}\Bigr)^{-N/2},
\end{equation}
where $c_2=1/(2v)<1$, the first inequality holds for every $N\ge1$, and the second holds for all $N\ge N_0$, with $N_0$ an absolute constant.
\end{lemma}

\begin{proof}
Fix a row $i$ and let $M_i=\min_jc_{ij}$. Then $M_i$ is exponential with rate $N$. Put $r_{ij}=c_{ij}-M_i$. The residual row $(r_{ij})_j$ has one zero entry, at the position $k$ of the minimum, and $N-1$ nonnegative entries elsewhere. On the event that the minimum is at position $k$, the joint density of $M_i=m$ and of the entries $r_{ij}=\rho_j$, $j\ne k$, is
\[
 e^{-m}\prod_{j\ne k}e^{-(m+\rho_j)}=e^{-Nm}\prod_{j\ne k}e^{-\rho_j},
\]
which is a product. Hence $M_i$ is independent of the residual row, the position of the zero is uniform, and the other residual entries are independent unit-rate exponentials (the memoryless property). Rows are independent, so $M_1,\dots,M_N$ and the residual matrix $(r_{ij})$ are mutually independent. Every perfect matching $\pi$ uses exactly one entry of each row, so $\sum_ic_{i\pi(i)}=\sum_iM_i+\sum_ir_{i\pi(i)}$. Minimizing over $\pi$ gives $C_N=S_N+C_N'$ with $S_N=\sum_iM_i$ and $C_N'$ the optimum of the reduced matrix $(r_{ij})$, a function of the residual matrix only, hence independent of $S_N$.

Therefore $\sigma_N^2=\operatorname{Var}(S_N)+\operatorname{Var}(C_N')\ge N\cdot N^{-2}=1/N$. Also
\[
 |\psi_N(t)|=\bigl|\E e^{itS_N/\sigma_N}\bigr|\,\bigl|\E e^{itC_N'/\sigma_N}\bigr|
 \le\Bigl|\Bigl(1-\frac{it}{N\sigma_N}\Bigr)^{-N}\Bigr|
 =\Bigl(1+\frac{t^2}{N^2\sigma_N^2}\Bigr)^{-N/2}.
\]
Finally $N\sigma_N^2\to v$ gives $N\sigma_N^2\le2v=1/c_2$ for $N\ge N_0$, whence $t^2/(N^2\sigma_N^2)\ge c_2t^2/N$. Since $v>1/2$, $c_2<1$.
\end{proof}

Let
\[
 G_N(y)=\Phi(y)+\frac{\kappa_3(Z_N)}6(1-y^2)\phi(y),\qquad
 g_N(t)=e^{-t^2/2}\Bigl(1+\frac{\kappa_3(Z_N)}6(it)^3\Bigr).
\]
Since $\frac{d}{dy}\bigl[(1-y^2)\phi(y)\bigr]=(y^3-3y)\phi(y)=-\phi'''(y)$ and $\int e^{ity}\phi'''(y)\,dy=(-it)^3e^{-t^2/2}$ by three integrations by parts, $G_N$ has the integrable derivative $\phi(y)+\kappa_3(Z_N)(y^3-3y)\phi(y)/6$, the limits $G_N(-\infty)=0$, $G_N(+\infty)=1$, and Fourier--Stieltjes transform $\int e^{ity}\,dG_N(y)=g_N(t)$.

\begin{lemma}\label{lem:edgeinv}
Let $F$ be the distribution function of a random variable $X$ with $\E|X|<\infty$, with characteristic function $\psi$, and let $G$ be a function with $G(-\infty)=0$, $G(+\infty)=1$ and an integrable derivative $g$ satisfying $\int|y|\,|g(y)|\,dy<\infty$; let $\hat g(t)=\int e^{ity}g(y)\,dy$. If $\int_{\mathbb R}|\psi(t)-\hat g(t)|\,|t|^{-1}dt<\infty$, then for every $y\in\mathbb R$
\[
 F(y)-G(y)=\frac1{2\pi}\int_{\mathbb R}e^{-ity}\,\frac{\psi(t)-\hat g(t)}{-it}\,dt,
 \qquad\text{hence}\qquad
 \sup_y|F(y)-G(y)|\le\frac1{2\pi}\int_{\mathbb R}\frac{|\psi(t)-\hat g(t)|}{|t|}\,dt .
\]
\end{lemma}

\begin{proof}
Let $\nu$ be the signed measure $\PP(X\in dx)-g(x)\,dx$. Then $\nu(\mathbb R)=0$ and $\int|x|\,d|\nu|(x)<\infty$, and $D=F-G$ satisfies $D(y)=\nu((-\infty,y])=\int k(x,y)\,d\nu(x)$ with $k(x,y)=\mathbf 1\{x\le y\}-\mathbf 1\{0\le y\}$. For fixed $x$ the function $k(x,\cdot)$ is $\pm1$ between $x$ and $0$ and zero elsewhere, so $\int|k(x,y)|\,dy=|x|$. Hence $D$ is integrable, and by Fubini, for $t\ne0$,
\[
 \hat D(t)=\int e^{ity}D(y)\,dy=\int\frac{1-e^{itx}}{it}\,d\nu(x)=-\frac{\psi(t)-\hat g(t)}{it}.
\]
By hypothesis $\hat D$ is integrable. The Fourier inversion theorem for integrable functions with integrable transform gives $D(y)=\frac1{2\pi}\int e^{-ity}\hat D(t)\,dt$ for almost every $y$. The right side is continuous in $y$ and $D$ is right-continuous, so the identity holds for every $y$. (Equivalently, one may let $T\to\infty$ in Esseen's smoothing inequality \cite[\S XVI.3]{Feller71}.)
\end{proof}

\begin{theorem}\label{thm:edge1}
Uniformly in $y\in\mathbb R$,
\begin{equation}\label{cc:edge}
 \PP(Z_N\le y)=\Phi(y)+\frac{\kappa_3(Z_N)}6(1-y^2)\phi(y)+O(N^{-1}),
\end{equation}
where $\kappa_3(Z_N)$ is the exact third cumulant of $Z_N$ for the given $N$, not its leading asymptotic.
\end{theorem}

\begin{proof}
\emph{Constants.} Let $c_2,N_0$ be as in Lemma~\ref{lem:gamma} and $C_1$ as in \eqref{cc:fact}. Choose $D_0>0$ with $D_0^2\ge4/(c_2\log2)$, then $A_0>0$ with $A_0\log2\ge2D_0^2+3$. Put
\[
 T=D_0\sqrt{\log N},\qquad R=2T,
\]
and let $J$ be an even integer with $A_0\log N\le J\le A_0\log N+2$. All statements below hold for $N\ge N_1$, where $N_1\ge\max(N_0,16)$ depends only on $C_1,A_0,D_0$. By Lemma~\ref{lem:edgeinv} applied to $F_N(y)=\PP(Z_N\le y)$ and $G_N$, it suffices to show
\[
 I_N=\int_{\mathbb R}\frac{|\psi_N(t)-g_N(t)|}{|t|}\,dt=O(N^{-1}).
\]
By \eqref{cc:fact} with $p=3$, $|\kappa_3(Z_N)|\le e^{3C_1\log4}N^{-1/2}\le1$ for $N\ge N_1$.

\emph{Tails, $|t|\ge T$.} For $T\le|t|\le\sqrt N$ put $u=c_2t^2/N\in[0,1]$; this uses $c_2\le1$. By concavity, $\log(1+u)\ge u\log2$ on $[0,1]$, so \eqref{cc:gamma} gives $|\psi_N(t)|\le e^{-\beta t^2}$ with $\beta=c_2\log2/2$, and $\beta D_0^2\ge2$. Since $|t|^{-1}\le1$ there,
\[
 \int_{T\le|t|\le\sqrt N}\frac{|\psi_N(t)|}{|t|}\,dt\le2\int_T^\infty e^{-\beta t^2}\,dt\le\frac{e^{-\beta T^2}}{\beta T}\le\frac{N^{-2}}{\beta T}.
\]
For $|t|\ge\sqrt N$, \eqref{cc:gamma} gives $|\psi_N(t)|\le(1+c_2)^{-N/4}(1+c_2t^2/N)^{-N/4}$, and the substitution $t=s\sqrt{N/c_2}$ with $N\ge4$ gives $\int_{\mathbb R}(1+c_2t^2/N)^{-N/4}dt\le\sqrt{N/c_2}\int_{\mathbb R}(1+s^2)^{-1}ds=\pi\sqrt{N/c_2}$. Hence
\[
 \int_{|t|\ge\sqrt N}\frac{|\psi_N(t)|}{|t|}\,dt\le\pi c_2^{-1/2}(1+c_2)^{-N/4}.
\]
Finally $|g_N(t)|\le(1+|t|^3)e^{-t^2/2}$, so $\int_{|t|\ge T}|g_N(t)|\,|t|^{-1}dt=O(T^2e^{-T^2/2})=O(N^{-D_0^2/2}\log N)=O(N^{-2})$, because $D_0^2\ge4/\log2>4$. Thus the part of $I_N$ with $|t|\ge T$ is $O(N^{-2})$.

\emph{The cumulant polynomial.} Let
\[
 H_J(z)=\sum_{j=3}^J\frac{\kappa_j(Z_N)}{j!}z^j,\qquad B_J(z)=\exp\bigl(z^2/2+H_J(z)\bigr).
\]
We claim: if $A,B>0$ are fixed, $J\le A\log N$ and $1\le\rho\le\min(B\sqrt{\log N},\sqrt N)$, then for $N$ large enough, depending only on $C_1,A,B$, and all $|z|\le\rho$,
\begin{equation}\label{cc:Hbound}
 \Bigl|H_J(z)-\frac{\kappa_3(Z_N)}6z^3\Bigr|\le C'N^{-1}|z|^4,\qquad |H_J(z)|\le C''N^{-1/2}|z|^3,
\end{equation}
with $C'=e^{4C_1\log5}/24+1$ and $C''=e^{3C_1\log4}/6+C'$. For $j=4$, \eqref{cc:fact} gives $|\kappa_4(Z_N)||z|^4/4!\le e^{4C_1\log5}N^{-1}|z|^4/24$. For $5\le j\le J$, \eqref{cc:fact} and $|z|\le\rho$ give
\[
 \frac{|\kappa_j(Z_N)|}{j!}|z|^j\le N^{-1}|z|^4\cdot e^{C_1j\log(j+1)}\rho^{\,j-4}N^{-(j-4)/2}.
\]
The inequality $e^{C_1j\log(j+1)}\rho^{\,j-4}\le N^{(j-4)/4}$ holds for all $5\le j\le J$ once $N$ is large: after taking logarithms and dividing by $j-4$ it reads $C_1\frac{j}{j-4}\log(j+1)+\log\rho\le\frac14\log N$, and since $j/(j-4)\le5$ the left side is at most $5C_1\log(A\log N+1)+\log(B\sqrt{\log N})=O(\log\log N)$, uniformly in $j$. Hence the terms with $j\ge5$ sum to at most $N^{-1}|z|^4\sum_{m\ge1}N^{-m/4}\le N^{-1}|z|^4$ for $N\ge16$. (The factor $1/j!$ is not needed.) This is the first bound in \eqref{cc:Hbound}. The second follows from it, from $|\kappa_3(Z_N)|\le e^{3C_1\log4}N^{-1/2}$, and from $|z|\le\rho\le\sqrt N$. We use \eqref{cc:Hbound} with $A=A_0+2$ and $\rho=R$, $B=2D_0$.

\emph{Moments.} $C_N$ is at most the sum of the diagonal costs, so $Z_N$ has finite moments $m_k=\E Z_N^k$ of every order. By the definition of cumulants, $\sum_km_kz^k/k!=\exp\bigl(\sum_{j\ge1}\kappa_j(Z_N)z^j/j!\bigr)$ as formal power series, and $\kappa_1(Z_N)=0$, $\kappa_2(Z_N)=1$. Cumulants of order larger than $J$ only affect coefficients of degree larger than $J$, so
\[
 [z^k]B_J(z)=m_k/k!\qquad(0\le k\le J).
\]
$B_J$ is entire. Let $M=\max_{|z|=R}|B_J(z)|$. By \eqref{cc:Hbound}, $M\le\exp(R^2/2+C''N^{-1/2}R^3)\le e\cdot e^{R^2/2}=e\,N^{2D_0^2}$ for $N\ge N_1$. Cauchy's estimate gives $|[z^k]B_J|\le MR^{-k}$ for all $k$, and since $J$ is even, $\E|Z_N|^J=m_J\le J!\,MR^{-J}$.

\emph{Truncation, $|t|\le T$.} Let $P(t)=\sum_{k<J}m_k(it)^k/k!$; this is the Taylor polynomial of degree $J-1$ of both $\psi_N(t)$ and $B_J(it)$. From $|e^{ix}-\sum_{k<J}(ix)^k/k!|\le|x|^J/J!$ for real $x$, $|\psi_N(t)-P(t)|\le|t|^J\E|Z_N|^J/J!\le M(|t|/R)^J$. Also $|B_J(it)-P(t)|\le M\sum_{k\ge J}(|t|/R)^k\le2M(|t|/R)^J$, since $|t|\le T=R/2$. Therefore $|\psi_N(t)-B_J(it)|\le3M(|t|/R)^J$ and
\[
 \int_{|t|\le T}\frac{|\psi_N(t)-B_J(it)|}{|t|}\,dt\le\frac{6M}{J}\Bigl(\frac TR\Bigr)^J\le6e\,N^{2D_0^2}2^{-J}\le6e\,N^{2D_0^2-A_0\log2}\le6e\,N^{-3}.
\]

\emph{Expansion on the imaginary axis, $|t|\le T$.} Here $B_J(it)=e^{-t^2/2}e^{w}$ with $w=H_J(it)$. By \eqref{cc:Hbound}, $|w|\le C''N^{-1/2}|t|^3\le C''D_0^3N^{-1/2}(\log N)^{3/2}\le1$. Using $|e^w-1-w|\le\frac12|w|^2e^{|w|}$ and the first bound in \eqref{cc:Hbound},
\[
 |B_J(it)-g_N(t)|\le e^{-t^2/2}\Bigl(\tfrac e2C''^2N^{-1}t^6+C'N^{-1}t^4\Bigr)\le C'''N^{-1}(t^4+t^6)e^{-t^2/2},
\]
with $C'''=\max(\frac e2C''^2,C')$. Since $\int_{\mathbb R}(|t|^3+|t|^5)e^{-t^2/2}dt=4+16$, the contribution of this difference to $I_N$ is at most $20C'''N^{-1}$.

\emph{Conclusion.} The three estimates show that $I_N$ is finite (near $t=0$ the integrands are $O(|t|^{J-1})$ and $O(|t|^3)$) and $I_N=O(N^{-1})$. Lemma~\ref{lem:edgeinv} gives $\sup_y|\PP(Z_N\le y)-G_N(y)|\le I_N/(2\pi)=O(N^{-1})$ for $N\ge N_1$; for $N<N_1$ the left side of \eqref{cc:edge} minus the main terms is bounded, which is absorbed in the constant.
\end{proof}

\paragraph{Remark.}
The constant implied in \eqref{cc:edge} and the threshold $N_1$ are not explicit, and the threshold produced by the proof is very large. For instance, with $C_1=3$ and the admissible choices $D_0=5$, $A_0=77$ the sufficient condition $5C_1\log(J+1)+\log R\le\frac14\log N$ used above requires $\log N\ge674$. Theorem~\ref{thm:edge1} is therefore an asymptotic statement. The bound \eqref{cc:edge} uses only Proposition~\ref{prop:fact} and Lemma~\ref{lem:gamma}, and the latter only through the limit $N\sigma_N^2\to v$ \cite[Theorem~7.1]{W05}; it does not use Theorem~\ref{thm:cum3} or the rate in that limit. The error term is of the order of the second Edgeworth term, which is given in Proposition~\ref{cor:second}.

For random variables $X,Y$ with distribution functions $F_X,F_Y$ we use the Kolmogorov distance and the Wasserstein distance of order one,
\[
 d_K(X,Y)=\sup_{y\in\mathbb R}|F_X(y)-F_Y(y)|,\qquad
 W_1(X,Y)=\inf\E|X'-Y'|=\int_{\mathbb R}|F_X(y)-F_Y(y)|\,dy,
\]
where the infimum is over all couplings $(X',Y')$ of the two laws, and the second formula for $W_1$ is \cite{Vallender73}. Let $G$ denote a standard normal random variable.

\begin{proposition}\label{cor:dist}
As $N\to\infty$,
\[
 d_K(Z_N,G)=\frac{|\kappa_3(Z_N)|\,\phi(0)}6+O(N^{-1}),\qquad
 W_1(Z_N,G)=\frac23|\kappa_3(Z_N)|\,\phi(1)+O\bigl(N^{-1}\sqrt{\log N}\bigr).
\]
Moreover, with $a=K_3/v^{3/2}=1.5177991152\ldots$,
\begin{align*}
 \lim_{N\to\infty}\sqrt N\,d_K(Z_N,G)&=\frac{a\,\phi(0)}6=0.1009190400\ldots,\\
 \lim_{N\to\infty}\sqrt N\,W_1(Z_N,G)&=\frac23a\,\phi(1)=0.2448419677\ldots
\end{align*}
No rate is claimed in these two limits.
\end{proposition}

\begin{proof}
Write $F_N(y)=\PP(Z_N\le y)$, $\kappa_3=\kappa_3(Z_N)$, $f(y)=(1-y^2)\phi(y)$, and $F_N-\Phi=\kappa_3f/6+E_N$ with $\sup|E_N|\le C/N$ by Theorem~\ref{thm:edge1}.

\emph{Kolmogorov distance.} $f'(y)=(y^3-3y)\phi(y)$ vanishes only at $0$ and $\pm\sqrt3$, $f(0)=\phi(0)=0.3989\ldots$, $f(\pm\sqrt3)=-2\phi(\sqrt3)=-0.1780\ldots$, and $f(y)\to0$ as $|y|\to\infty$. Hence $\sup_y|f(y)|=\phi(0)$, and $\bigl|d_K(Z_N,G)-|\kappa_3|\phi(0)/6\bigr|\le\sup|E_N|\le C/N$.

\emph{Wasserstein distance.} A primitive of $f$ is $y\phi(y)$, so $\int_{-1}^1f=2\phi(1)$, and $\int_{\mathbb R}f=0$ gives $\int_{|y|>1}f=-2\phi(1)$. Thus $\int_{\mathbb R}|f|=4\phi(1)$.

For the tails, let $J'$ be an even integer with $2\log N\le J'\le2\log N+2$ and $\rho=\sqrt{J'}$, so $1\le\rho\le2\sqrt{\log N}$ for $N\ge3$. By \eqref{cc:Hbound} with $A=3$, $B=2$ (and $J'$ in place of $J$), $|H_{J'}|\le C''N^{-1/2}\rho^3\le1$ on $|z|=\rho$ for $N$ large. As in the proof of Theorem~\ref{thm:edge1}, Cauchy's estimate for the coefficient of degree $J'$ of $B_{J'}$ gives
\[
 \E|Z_N|^{J'}\le J'!\,\rho^{-J'}e^{\rho^2/2+1}=J'!\,J'^{-J'/2}e^{J'/2+1}\le e^2\sqrt{J'}\,J'^{J'/2}e^{-J'/2}\le J'^{J'/2},
\]
using $n!\le e\,n^{n+1/2}e^{-n}$ and $J'\ge6$. Let $L_N=2e\sqrt{\log N}$, so $\sqrt{J'}/L_N\le1/e$. For every $y\ne0$, $|F_N(y)-\Phi(y)|\le\PP(|Z_N|\ge|y|)+\PP(|G|\ge|y|)$. By Markov's inequality,
\[
 \int_{L_N}^\infty\PP(|Z_N|\ge y)\,dy\le\E|Z_N|^{J'}\frac{L_N^{1-J'}}{J'-1}\le L_N\Bigl(\frac{\sqrt{J'}}{L_N}\Bigr)^{J'}\le L_Ne^{-J'}\le L_NN^{-2},
\]
and $\int_{L_N}^\infty\PP(|G|\ge y)\,dy\le2\phi(L_N)/L_N=O(N^{-2})$. Hence $\int_{|y|>L_N}|F_N-\Phi|\,dy=O(N^{-2}\sqrt{\log N})$. Also $\int_{|y|>L_N}|f|\le\int_{|y|>L_N}y^2\phi(y)\,dy=2L_N\phi(L_N)+2(1-\Phi(L_N))=O(N^{-2})$. On $|y|\le L_N$,
\[
 \int_{|y|\le L_N}|F_N-\Phi|\,dy=\frac{|\kappa_3|}6\int_{|y|\le L_N}|f|\,dy+O(L_N/N)
 =\frac{|\kappa_3|}6\,4\phi(1)+O\bigl(N^{-1}\sqrt{\log N}\bigr).
\]
With \cite{Vallender73} this gives the stated formula for $W_1(Z_N,G)$, since $4\phi(1)/6=\frac23\phi(1)$.

\emph{Limits.} By Theorem~\ref{thm:cum3}, $\kappa_3(C_N)=K_3N^{-2}+o(N^{-2})$, and $\sigma_N^2=vN^{-1}(1+O(N^{-1}))$. Hence $\sqrt N\kappa_3(Z_N)=\sqrt N\kappa_3(C_N)/\sigma_N^3\to K_3/v^{3/2}=a$. Since $K_3>0$, $a>0$, and the two error terms are $o(N^{-1/2})$; the limits follow. The numerical values of $K_3$, $v$, $a$ and of the two constants, and the two calculus facts $\sup_y|f(y)|=\phi(0)$ and $\int|f|=4\phi(1)$, are evaluated to thirty digits by the program \texttt{normal\_constants.py}: $v=1.7715086547\ldots$ and $K_3=3.5787322992\ldots$.
\end{proof}

\paragraph{Remark (simulation).}
The program \texttt{normal\_distance\_simulation.py} samples $C_N$ with an exact assignment solver, standardizes with the exact mean $\sum_{i\le N}i^{-2}$ and the exact variance $5S_4-2S_2^2-4S_3/(N+1)$, $S_r=\sum_{i\le N}i^{-r}$ \cite{W05}, and prints the following table ($2\times10^5$ samples for each $N$, seed $20261215$; ``noise'' is the same statistic for an equally large sample of exact normal variables).
\begin{center}
\begin{tabular}{rccccc}
\toprule
$N$ & $\sqrt N\,\hat\kappa_3$ (s.e.) & $\sqrt N\,d_K$ & $\sqrt N\,W_1$ & noise ($d_K$, $W_1$) & $\sqrt N\sup|F_N-G_N|$ \\
\midrule
$20$ & $1.567\ (0.034)$ & $0.1064$ & $0.2485$ & $0.0084,\ 0.0143$ & $0.0097$\\
$50$ & $1.554\ (0.050)$ & $0.1093$ & $0.2537$ & $0.0201,\ 0.0267$ & $0.0114$\\
$100$ & $1.572\ (0.047)$ & $0.1036$ & $0.2504$ & $0.0122,\ 0.0213$ & $0.0118$\\
\bottomrule
\end{tabular}
\end{center}
The limits in Proposition~\ref{cor:dist} are $a=1.518$, $0.1009$ and $0.2448$. The table shows that already for $N$ between $20$ and $100$ both distances, and $\sqrt N\hat\kappa_3$, agree with the first-order constants up to differences of the size of the sampling error, whose size is indicated by the noise column and the standard errors. It cannot show the rate $O(N^{-1})$ of Theorem~\ref{thm:edge1}, since the remainder after the Edgeworth term is at the level of the sampling error, nor anything about the range of $N$ in which the proof's thresholds hold.

\section{Square assignment: the fourth cumulant}\label{sec:cum4}

We keep the notation of Section~\ref{sec:connected} and of Section~\ref{sec:limits}: $C_N$ is the cost of a minimum perfect matching in an $N\times N$ matrix of independent unit-rate exponential costs, $u\in(0,1)$, $b=1-u$, $\mathcal L=\sum_{d\ge1,s\ge0}\mathcal L_{d,s}(u)z^dt^s$ is the solution of \eqref{cc:limit}, $P=\mathcal L_z$, $h_*(u,t)=P(u,0,t)$, and $f_{d,s}=\partial_u\mathcal L_{d,s}$. For integers $a_1\ge2$ and $a_2,\dots,a_d\ge1$ the multiple zeta value is
\[
 \zeta(a_1,\dots,a_d)=\sum_{j_1>j_2>\cdots>j_d\ge1}\ \prod_{i=1}^d j_i^{-a_i},
\]
a convergent series. Its weight is $a_1+\dots+a_d$ and its depth is $d$.

\begin{theorem}\label{thm:cum4}
As $N\to\infty$, $\kappa_4(C_N)=K_4N^{-3}(1+o(1))$, where
\[
\begin{split}
 \frac{K_4}{24}={}&8\zeta(2)-24\zeta(3)+17\zeta(4)+92\zeta(5)-48\zeta(2)\zeta(3)
   +18\zeta(3)^2-\frac{169}{6}\zeta(6)\\
 &-120\zeta(7)+48\zeta(2)\zeta(5)+30\zeta(3)\zeta(4).
\end{split}
\]
Numerically $K_4=10.8278876771944488648\ldots$, and
\[
 10.82788767684788<K_4<10.82788767754088 .
\]
In particular $K_4>0$. The evaluation of $K_4$ is computer-assisted.
\end{theorem}

The same evaluation, carried out at orders two and three, gives
\[
 K_2=4\zeta(2)-4\zeta(3),\qquad
 K_3=24\zeta(2)-48\zeta(3)+18\zeta(4)+48\zeta(5)-24\zeta(2)\zeta(3).
\]
The first value agrees with the variance asymptotic $\operatorname{Var}C_N=(4\zeta(2)-4\zeta(3))/N+O(N^{-2})$ of \cite[Theorem~7.1]{W05}. The second agrees with the constant $K$ of Theorem~\ref{thm:cum3}, which was obtained there by a different method. We use these two values only as consistency checks. Together with \cite[Theorem~7.1]{W05}, Theorem~\ref{thm:cum4} gives the excess kurtosis
\[
 \frac{\kappa_4(C_N)}{\kappa_2(C_N)^2}=\frac{K_4}{(4\zeta(2)-4\zeta(3))^2}\,N^{-1}(1+o(1)).
\]

By Proposition~\ref{prop:limits}, $N^3\kappa_4(C_N)\to K_4$, where $K_4$ is given by \eqref{cc:Kp} with $p=4$. So Theorem~\ref{thm:cum4} is a statement about the value of this integral. The rest of this section computes it. Subsection~\ref{ss:cum4-hpl} sets up iterated integrals and their values at the endpoints. Subsection~\ref{ss:cum4-eval} solves \eqref{cc:limit} exactly in terms of them. Subsection~\ref{ss:cum4-zeta} reduces the result to ordinary zeta values. Subsection~\ref{ss:cum4-encl} gives the enclosures. Subsection~\ref{ss:cum4-programs} lists the programs and says exactly which steps they perform.

\subsection{Iterated integrals and finite parts}\label{ss:cum4-hpl}

A \emph{word} is a finite string in the letters $0$ and $1$, and $\varnothing$ is the empty word. Put $\omega_0(v)=1/v$ and $\omega_1(v)=1/(1-v)$. For $0<u<1$ define $H_\varnothing=1$, $H_{0^n}(u)=(\log u)^n/n!$, and, for a word $w=aw'$ that contains the letter $1$,
\[
 H_w(u)=\int_0^u\omega_a(v)H_{w'}(v)\,dv .
\]
By induction on the length, $H_{w'}(v)=O(v(1+|\log v|)^n)$ as $v\to0$ when $w'$ contains a $1$, and $H_{0^n}$ is integrable at $0$. So the integral converges, and $H_w'=\omega_aH_{w'}$ for every nonempty word. For a word $w=0^{a_1-1}1\,0^{a_2-1}1\cdots0^{a_d-1}1$ we write $\zeta(w)=\zeta(a_1,\dots,a_d)$. Such words, beginning with $0$ and ending with $1$, are called \emph{convergent}. Every index $(a_1,\dots,a_d)$ with $a_1\ge2$ arises from exactly one convergent word.

\paragraph{Series and values at one.}
For $0\le u<1$ and $w=0^{a_1-1}1\cdots0^{a_d-1}1$ (here $a_1\ge1$),
\[
 H_w(u)=\sum_{j_1>\cdots>j_d\ge1}\frac{u^{j_1}}{j_1^{a_1}\cdots j_d^{a_d}} .
\]
For $w=1$ this is $-\log(1-u)=\sum_ju^j/j$. Multiplying a series $\sum_jc_ju^j$ by $1/(1-u)$ gives $\sum_j(\sum_{i\le j}c_i)u^j$. Then integrating, or dividing by $v$ and integrating, gives $\sum_j(\sum_{i<j}c_i)u^j/j$ or $\sum_jc_ju^j/j$. So the formula follows by induction. All terms are positive. Hence, by monotone convergence, $H_w(u)\to\zeta(w)$ as $u\to1$ when $w$ is convergent.

\paragraph{Shuffle.}
The shuffle $v\sqcup\!\sqcup\, w$ of two words is the multiset of the $\binom{|v|+|w|}{|v|}$ interleavings that keep the order within $v$ and within $w$. Then
\[
 H_vH_w=\sum_{x\in v\sqcup\!\sqcup\, w}H_x .
\]
This holds when $v$ or $w$ is empty. Otherwise both sides have the derivative $\omega_{v_1}H_{v'}H_w+\omega_{w_1}H_vH_{w'}$, by induction on $|v|+|w|$, since an interleaving begins with the first letter of $v$ or of $w$. So the two sides differ by a constant. They agree on the words $0^n$, by the binomial theorem. Otherwise both sides tend to $0$ as $u\to0$, by the bound above. So the constant is zero. If $v$ and $w$ are convergent, every interleaving is convergent, and letting $u\to1$ gives $\zeta(v)\zeta(w)=\sum_{x\in v\sqcup\!\sqcup\, w}\zeta(x)$.

\paragraph{Duality.}
Let $\tau(w)$ be the word $w$ read backwards with the letters $0$ and $1$ exchanged. If $w$ is convergent, so is $\tau(w)$, and $\zeta(\tau(w))=\zeta(w)$. Indeed, by Fubini's theorem for the positive integrand,
\[
 \zeta(w)=\int_{1>v_1>\cdots>v_n>0}\omega_{w_1}(v_1)\cdots\omega_{w_n}(v_n)\,dv ,
\]
and the substitution $v_i=1-v'_{n+1-i}$ maps this integral to the one for $\tau(w)$, because $\omega_a(1-v)=\omega_{1-a}(v)$.

\begin{lemma}\label{lem:cum4-local}
For every word $w$ of length $n$ there are functions $\varphi_{w,q}$, analytic for $|u|<1$, and $\psi_{w,q}$, analytic for $|u-1|<1$ ($0\le q\le n$), such that on $(0,1)$
\[
 H_w(u)=\sum_{q=0}^n\varphi_{w,q}(u)(\log u)^q=\sum_{q=0}^n\psi_{w,q}(u)(\log(1-u))^q ,
\]
with $\varphi_{w,0}(0)=0$ for $w\ne\varnothing$.
\end{lemma}

\begin{proof}
We use induction on $n$; the case $n=0$ is clear. Let $w=aw'$. Near $0$, the integrand $\omega_aH_{w'}$ is a finite sum of terms $v^m(\log v)^q$ times analytic functions. Here $m\ge-1$, and $m=-1$ occurs only for $a=0$. Expanding the analytic factors gives convergent series of terms $v^m(\log v)^q$. The primitive of $v^{-1}(\log v)^q$ is $(\log v)^{q+1}/(q+1)$. For $m\ge0$ the primitive of $v^m(\log v)^q$ is $v^{m+1}$ times a polynomial in $\log v$, by repeated integration by parts. Collecting powers of $\log u$ gives the form at $0$. The constant of integration is fixed by the definition: $H_w\to0$ at $0$ if $w$ contains a $1$, and $H_{0^n}$ has $\varphi_{0^n,q}=0$ for $q<n$. So $\varphi_{w,0}(0)=0$. Near $1$ the same argument applies in the variable $1-u$, with $\omega_1(v)=1/(1-v)$ playing the part of $1/v$. The constant of integration goes into $\psi_{w,0}$.
\end{proof}

The functions $\varphi_{w,q}$ and $\psi_{w,q}$ are unique, by the argument in the proof of Lemma~\ref{lem:cum4-fp} below. Put $\operatorname{reg}(w)=\psi_{w,0}(1)$. If $w$ is convergent, then $H_w$ has the limit $\zeta(w)$ at $1$, and Lemma~\ref{lem:cum4-fp} gives $\operatorname{reg}(w)=\zeta(w)$.

The local forms of a product are the products of the local forms. So $\operatorname{reg}$ is multiplicative over the shuffle:
\[
 \operatorname{reg}(v)\operatorname{reg}(w)=\sum_{x\in v\sqcup\!\sqcup\, w}\operatorname{reg}(x).
\]
Also $\operatorname{reg}(0)=0$, because $H_0=\log u$ is analytic at $1$ and vanishes there. And $\operatorname{reg}(1)=0$, because $H_1=-\log(1-u)$.

These identities determine $\operatorname{reg}$, in two steps.
\begin{itemize}
\item Let $w=w'0$ end in exactly $r\ge1$ zeros. The word $w$ occurs $r$ times in $w'\sqcup\!\sqcup\,0$. Every other interleaving ends in fewer zeros and does not begin with more ones than $w$. So $r\operatorname{reg}(w)=-\sum\operatorname{reg}(x)$ over the other interleavings.
\item Let $w=1w'$ end in $1$ and begin with exactly $\ell\ge1$ ones. The word $w$ occurs $\ell$ times in $w'\sqcup\!\sqcup\,1$, and the other interleavings end in $1$ and begin with fewer ones. So $\ell\operatorname{reg}(w)=-\sum\operatorname{reg}(x)$ over them.
\end{itemize}
Applying the first step until no word ends in $0$, and then the second, writes $\operatorname{reg}(w)$ as a rational combination of the values $\zeta(x)$ of convergent words $x$ of the same length. Words $0^n$ and $1^n$ with $n\ge1$ have $\operatorname{reg}=0$.

\paragraph{The algebra and finite parts.}
Let $\mathcal A$ be the $\mathbb Q$-vector space of functions on $(0,1)$ spanned by $u^i(1-u)^jH_w$, with $i,j\in\mathbb Z$ and $w$ a word. By Lemma~\ref{lem:cum4-local}, every $G\in\mathcal A$ has, for small $u>0$, an absolutely convergent expansion
\[
 G(u)=\sum_{q=0}^{Q}\sum_{m\ge-M}c_{q,m}(\log u)^qu^m .
\]
We call $\operatorname{fp}_0(G)=c_{0,0}$ its \emph{finite part at $0$}. In the same way, the expansion in powers of $1-u$ and $\log(1-u)$ defines $\operatorname{fp}_1(G)$. For $G=u^i(1-u)^jH_w$, the finite part $\operatorname{fp}_0(G)$ is a rational number, computed from the Taylor coefficients of $\varphi_{w,q}$ and of $(1-u)^j$. The finite part $\operatorname{fp}_1(G)$ is a rational combination of the values $\operatorname{reg}(x)$, $|x|\le|w|$. Indeed, by induction on the length, every Taylor coefficient at $u=1$ of every $\psi_{w,q}$ is such a combination: for $w=aw'$, $H_w(u)=\operatorname{reg}(w)+\int_1^u\omega_a(v)H_{w'}(v)\,dv$ in the local sense, where $\omega_0(v)=\sum_{m\ge0}(1-v)^m$ near $1$, and the primitives of $(1-v)^m(\log(1-v))^q$ ($m\ge0$) and of $(1-v)^{-1}(\log(1-v))^q$ that vanish at $v=1$ in the local sense, namely $(1-v)^{m+1}$ times a polynomial in $\log(1-v)$ with rational coefficients and $-(\log(1-v))^{q+1}/(q+1)$, have no constant term. Hence the only constants that enter are the values $\operatorname{reg}(x)$, and the reductions above express them by values $\zeta(x)$ of convergent words.

\begin{lemma}\label{lem:cum4-fp}
If $G\in\mathcal A$ has a finite limit as $u\to0^+$, then this limit equals $\operatorname{fp}_0(G)$. The same holds at $1$ with $\operatorname{fp}_1$.
\end{lemma}

\begin{proof}
Let $S(u)$ be the finite sum of the terms $c_{q,m}(\log u)^qu^m$ with $m<0$, or with $m=0$ and $q\ge1$. Then $G(u)=S(u)+c_{0,0}+o(1)$. Suppose some coefficient of $S$ is nonzero. Choose the smallest such $m$ and, for it, the largest $q$. That term dominates all the others in $S$ as $u\to0$, and its modulus tends to infinity. So $S$ is unbounded, which contradicts the existence of the limit of $G$. Hence $S=0$, and the limit is $c_{0,0}$. At $1$ the proof is the same in the variable $1-u$.
\end{proof}

\begin{lemma}\label{lem:cum4-prim}
$\mathcal A$ is closed under multiplication, and every element of $\mathcal A$ has a primitive in $\mathcal A$.
\end{lemma}

\begin{proof}
Closure under products follows from the shuffle identity and from $u^i(1-u)^j\cdot u^{i'}(1-u)^{j'}=u^{i+i'}(1-u)^{j+j'}$. For primitives, the identity $1/(u(1-u))=1/u+1/(1-u)$ writes every element as a combination of $u^iH_w$ ($i\in\mathbb Z$) and $(1-u)^jH_w$ ($j\in\mathbb Z\setminus\{0\}$). We argue by induction on the length of $w$.
\begin{itemize}
\item A primitive of $u^{-1}H_w$ is $H_{0w}$, and a primitive of $(1-u)^{-1}H_w$ is $H_{1w}$.
\item For $i\ne-1$ and $w=aw'$, integration by parts gives
\[
 \int u^iH_w=\frac{u^{i+1}}{i+1}H_w-\frac1{i+1}\int u^{i+1}\omega_aH_{w'} .
\]
The last integrand involves the shorter word $w'$, and $u^{i+1}\omega_1(u)$ is again split by partial fractions.
\item The case $(1-u)^j$ with $j\ne-1$ is the same.
\item For $w=\varnothing$ the primitives are elementary.
\end{itemize}
\end{proof}

\subsection{Evaluation from the limit equation}\label{ss:cum4-eval}

\paragraph{The equation used.}
Dividing the numerator and the denominator in \eqref{cc:limit} by $ub$, the right side of \eqref{cc:limit} becomes
\[
 \log\Big(1-\frac{th_*}{u}\Big)+\log\Big(1+\frac{z(1+P)}{b}\Big)
 -\log\Big(1+\frac{zP}{b}-\frac{tP}{u}-\frac{tz(P^2+P)}{ub}\Big).
\]
Indeed, $(u-th_*)(b+z+zP)/(ub)=(1-th_*/u)(1+z(1+P)/b)$ and $((u-tP)(b+zP)-tzP)/(ub)=1+zP/b-tP/u-tz(P^2+P)/(ub)$.

The coefficient $\mathcal L_{d',s'}$ enters $P$ at $z^{d'-1}t^{s'}$, and $P$ occurs only in $zP/b$, $tP/u$, $tzP/(ub)$, $tzP^2/(ub)$ and $th_*/u$. Hence $\mathcal L_{d',s'}$ enters the coefficient $f_{d,s}$ of $z^dt^s$ on the right only if $d+s\ge d'+s'$. Equality occurs only through linear terms of two kinds:
\begin{itemize}
\item the term $zP/b$, which occurs in the second and in the third logarithm with opposite signs and cancels;
\item the term $tP/u$, at $(d,s)=(d'-1,s'+1)$, so that $s>s'$.
\end{itemize}
So $f_{d,s}$ is a polynomial in $u^{-1}$, $b^{-1}$ and the coefficients $\mathcal L_{d',s'}$ that precede $(d,s)$ in the order of increasing $d+s$ and, for equal $d+s$, increasing $s$. The coefficients are computed in this order. (Proposition~\ref{prop:limits} orders them by the grade $d+2s$. Both orders compute the same functions, because $f_{d,s}$ is a fixed function of the earlier coefficients.)

\paragraph{Each coefficient lies in $\mathcal A$.}
We show by induction in this order that every $\mathcal L_{d,s}$ with $d+s\le4$ lies in $\mathcal A$ and has rational coefficients in the basis $u^i(1-u)^jH_w$. Given the earlier coefficients, $f_{d,s}\in\mathcal A$ by Lemma~\ref{lem:cum4-prim}, since the truncated logarithms are polynomials. Let $G_{d,s}\in\mathcal A$ be the primitive given by Lemma~\ref{lem:cum4-prim}. By Proposition~\ref{prop:limits}, $\mathcal L_{d,s}(u)=\int_0^uf_{d,s}$, where $f_{d,s}$ is continuous on $(0,1)$ and bounded on $(0,\frac12]$. So $\mathcal L_{d,s}-G_{d,s}$ is constant on $(0,1)$. Since $\mathcal L_{d,s}(u)\to0$ as $u\to0$, the function $G_{d,s}$ has a finite limit at $0$. By Lemma~\ref{lem:cum4-fp} this limit is $\operatorname{fp}_0(G_{d,s})$. Therefore
\[
 \mathcal L_{d,s}=G_{d,s}-\operatorname{fp}_0(G_{d,s}).
\]
We start from $\mathcal L_{1,0}=-\log(1-u)=H_1$.

\paragraph{The integral.}
Let $g_p(u)=[t^p]\{-\log(1-th_*(u,t)/u)\}$. It is a polynomial in $u^{-1}$ and $\mathcal L_{1,0},\dots,\mathcal L_{1,p-1}$, so $g_p\in\mathcal A$; let $G_p\in\mathcal A$ be a primitive. By Proposition~\ref{prop:limits}, $\int_0^1g_p$ converges absolutely. So $G_p$ has finite limits at $0$ and at $1$, and their difference is $\int_0^1g_p$. By Lemma~\ref{lem:cum4-fp} and \eqref{cc:Kp},
\[
 \frac{K_p}{p!}=\operatorname{fp}_1(G_p)-\operatorname{fp}_0(G_p).
\]

\paragraph{Result.}
The program \texttt{fourth\_cumulant\_words.js} carries out these steps for $p=2,3,4$ in exact rational arithmetic (Subsection~\ref{ss:cum4-programs}). After the reductions of $\operatorname{reg}$, every word that remains is convergent. The program prints each word with its coefficient. The finite parts at $0$ of the primitives $G_p$ are zero, and no rational constant remains. Written with indices, the output is
\begin{align*}
 \tfrac12K_2={}&2\zeta(2)-\zeta(3)-\zeta(2,1),\\
 \tfrac16K_3={}&4\zeta(2)-4\zeta(3)-4\zeta(2,1)+\zeta(4)+\zeta(3,1)+\zeta(2,2)+\zeta(2,1,1)+2\zeta(4,1)+2\zeta(3,1,1),
\end{align*}
and
\begin{equation}\label{cum4:words}
\begin{split}
 \tfrac1{24}K_4={}&8\zeta(2)-12\zeta(3)-12\zeta(2,1)+6\zeta(4)+2\zeta(3,1)+6\zeta(2,2)+6\zeta(2,1,1)\\
 &-\zeta(5)+23\zeta(4,1)-\zeta(3,2)+23\zeta(3,1,1)-\zeta(2,3)-\zeta(2,2,1)-\zeta(2,1,2)-\zeta(2,1,1,1)\\
 &-16\zeta(5,1)-2\zeta(4,2)-24\zeta(4,1,1)-8\zeta(3,2,1)-2\zeta(3,1,2)-16\zeta(3,1,1,1)\\
 &-2\zeta(2,3,1)-2\zeta(2,2,1,1)-12\zeta(5,1,1)-12\zeta(4,1,1,1).
\end{split}
\end{equation}

\paragraph{Duality.}
The pairs $\{w,\tau(w)\}$ among these words are as follows:
\begin{itemize}
\item at weight $3$: $(3)\leftrightarrow(2,1)$;
\item at weight $4$: $(4)\leftrightarrow(2,1,1)$, while $(3,1)$ and $(2,2)$ are self-dual;
\item at weight $5$: $(5)\leftrightarrow(2,1,1,1)$, $(4,1)\leftrightarrow(3,1,1)$, $(3,2)\leftrightarrow(2,2,1)$ and $(2,3)\leftrightarrow(2,1,2)$;
\item at weight $6$: $(5,1)\leftrightarrow(3,1,1,1)$, $(4,2)\leftrightarrow(2,2,1,1)$ and $(3,1,2)\leftrightarrow(2,3,1)$, while $(4,1,1)$ and $(3,2,1)$ are self-dual;
\item at weight $7$: $(5,1,1)\leftrightarrow(4,1,1,1)$.
\end{itemize}
Merging each pair in \eqref{cum4:words} gives
\begin{equation}\label{cum4:mzv}
\begin{split}
 \tfrac1{24}K_4={}&8\zeta(2)-24\zeta(3)+12\zeta(4)-2\zeta(5)+46\zeta(4,1)-2\zeta(3,2)+6\zeta(2,2)-2\zeta(2,3)\\
 &-4\zeta(4,2)-24\zeta(4,1,1)-32\zeta(5,1)-4\zeta(3,1,2)-8\zeta(3,2,1)-24\zeta(5,1,1)+2\zeta(3,1).
\end{split}
\end{equation}
In the same way $\frac12K_2=2\zeta(2)-2\zeta(3)$, which gives $K_2=4\zeta(2)-4\zeta(3)$. Also
\[
 \tfrac16K_3=4\zeta(2)-8\zeta(3)+2\zeta(4)+\zeta(3,1)+\zeta(2,2)+4\zeta(4,1).
\]

\subsection{Reduction to ordinary zeta values}\label{ss:cum4-zeta}

We use the following identities, and no others.
\begin{itemize}
\item[(E)] $\zeta(2)=\pi^2/6$, $\zeta(4)=\pi^4/90$ and $\zeta(6)=\pi^6/945$. Hence $\zeta(2)^2=\frac52\zeta(4)$ and $\zeta(2)\zeta(4)=\frac74\zeta(6)$.
\item[(D)] Duality $\zeta(\tau(w))=\zeta(w)$, proved in Subsection~\ref{ss:cum4-hpl}.
\item[(Sh)] Shuffle $\zeta(v)\zeta(w)=\sum_{x\in v\sqcup\!\sqcup\, w}\zeta(x)$ for convergent words, proved in Subsection~\ref{ss:cum4-hpl}.
\item[(St)] Stuffle, the product of two nested sums: $\zeta(a)\zeta(b)=\zeta(a,b)+\zeta(b,a)+\zeta(a+b)$, and
 \[
 \zeta(a)\zeta(b_1,\dots,b_e)=\sum_{i=0}^{e}\zeta(b_1,\dots,b_i,a,b_{i+1},\dots,b_e)+\sum_{i=1}^{e}\zeta(b_1,\dots,b_i+a,\dots,b_e).
 \]
 This follows by splitting the sum over $j$ and $j_1>\dots>j_e$ according to the position of $j$ among the $j_i$.
\item[(G)] For $|X|,|Y|<1$,
 \begin{equation}\label{cum4:gen}
 \begin{split}
 \sum_{m,n\ge1}\zeta(m+1,\{1\}^{n-1})X^mY^n&=1-\frac{\Gamma(1-X)\Gamma(1-Y)}{\Gamma(1-X-Y)}\\
 &=1-\exp\Big(\sum_{k\ge2}\frac{\zeta(k)}k\big(X^k+Y^k-(X+Y)^k\big)\Big),
 \end{split}
 \end{equation}
 where $\{1\}^{n-1}$ denotes $n-1$ indices equal to one.
\end{itemize}

\emph{Proof of (G).} The word of $(m+1,\{1\}^{n-1})$ is $0^m1^n$. Since $H_{1^n}(v)=(-\log(1-v))^n/n!$, applying the definition $m$ times and using Fubini's theorem gives
\[
 \zeta(m+1,\{1\}^{n-1})=\int_0^1\frac{(\log(1/v))^{m-1}}{(m-1)!}\frac{(-\log(1-v))^n}{n!}\frac{dv}{v}.
\]
Summing first over $m$ and then over $n$ under the integral (all terms are positive when $X,Y\in(0,1)$; the resulting integral is analytic in $X$ for $\operatorname{Re}X<1$, so the identity extends to real $X\in(-1,1)$) gives
\[
 X\int_0^1v^{-X-1}\big((1-v)^{-Y}-1\big)\,dv .
\]
For $X<0$ this splits into $X\,\mathrm B(-X,1-Y)+1$, and $X\Gamma(-X)=-\Gamma(1-X)$. Both sides of the first identity in \eqref{cum4:gen} are analytic in $X$ for $|X|<1$, so the identity holds there. The second identity follows from $\log\Gamma(1-x)=\gamma x+\sum_{k\ge2}\zeta(k)x^k/k$ for $|x|<1$, since the terms $\gamma x$ cancel. $\square$

To extract coefficients, let $s_{a,b}$ be the coefficient of $X^aY^b$ in $S=\sum_{k\ge2}\frac{\zeta(k)}k(X^k+Y^k-(X+Y)^k)$. It is $-\binom{a+b}{a}\zeta(a+b)/(a+b)$ for $a,b\ge1$ and zero otherwise. So
\[
 s_{1,1}=-\zeta(2),\quad s_{2,1}=s_{1,2}=-\zeta(3),\quad s_{3,1}=s_{1,3}=-\zeta(4),\quad s_{2,2}=-\tfrac32\zeta(4),
\]
\[
 s_{3,2}=s_{2,3}=-2\zeta(5),\qquad s_{4,3}=-5\zeta(7).
\]
\begin{itemize}
\item The coefficient of $X^3Y^2$ in $e^S$ is $s_{3,2}+s_{1,1}s_{2,1}=-2\zeta(5)+\zeta(2)\zeta(3)$.
\item The coefficient of $X^4Y^3$ in $e^S$ is
\[
 s_{4,3}+\big(s_{1,1}s_{3,2}+s_{1,2}s_{3,1}+s_{2,1}s_{2,2}\big)+\tfrac12s_{1,1}^2s_{2,1}
 =-5\zeta(7)+2\zeta(2)\zeta(5)+\tfrac52\zeta(3)\zeta(4)-\tfrac12\zeta(2)^2\zeta(3).
\]
\end{itemize}
Hence, using (E) in the second line,
\begin{align*}
 \zeta(4,1)&=2\zeta(5)-\zeta(2)\zeta(3),\\
 \zeta(5,1,1)&=5\zeta(7)-2\zeta(2)\zeta(5)-\tfrac52\zeta(3)\zeta(4)+\tfrac12\zeta(2)^2\zeta(3)
 =5\zeta(7)-2\zeta(2)\zeta(5)-\tfrac54\zeta(3)\zeta(4).
\end{align*}

\paragraph{Weights two to five.}
\begin{itemize}
\item By (D), $\zeta(2,1)=\zeta(3)$ and $\zeta(2,1,1)=\zeta(4)$.
\item By (St), $\zeta(2)^2=2\zeta(2,2)+\zeta(4)$. With (E), $\zeta(2,2)=\frac34\zeta(4)$.
\item By (Sh), since $01\sqcup\!\sqcup\,01$ consists of $0101$ twice and $0011$ four times, $\zeta(2)^2=2\zeta(2,2)+4\zeta(3,1)$. Hence $\zeta(3,1)=\frac14\zeta(4)$.
\item By (St), $\zeta(3,2)+\zeta(2,3)=\zeta(2)\zeta(3)-\zeta(5)$.
\item $\zeta(4,1)$ is given by (G).
\end{itemize}
In \eqref{cum4:mzv} the weight-four part is therefore $12\zeta(4)+6\zeta(2,2)+2\zeta(3,1)=17\zeta(4)$. The weight-five part is $-2\zeta(5)+46\zeta(4,1)-2(\zeta(3,2)+\zeta(2,3))=92\zeta(5)-48\zeta(2)\zeta(3)$. In $K_3$ the same identities give
\[
 \tfrac16K_3=4\zeta(2)-8\zeta(3)+3\zeta(4)+8\zeta(5)-4\zeta(2)\zeta(3),
\]
which is the stated value of $K_3$.

\paragraph{Weight six.}
The weight-six part of \eqref{cum4:mzv} is
\[
 W_6=-4\zeta(4,2)-24\zeta(4,1,1)-32\zeta(5,1)-4\zeta(3,1,2)-8\zeta(3,2,1).
\]
Table~\ref{tab:cum4-cert} lists thirteen relations among weight-six values, each with a rational multiplier.
\begin{itemize}
\item The relations (R1)--(R4) are instances of (D).
\item The relations (R5)--(R13) are the products $\zeta(2)\zeta(v)$ for the four convergent words $v$ of weight four, and $\zeta(3)\zeta(3)$ and $\zeta(3)\zeta(2,1)$, expanded by (Sh) or by (St).
\item Their right sides use (E) together with $\zeta(4)=\zeta(2,1,1)=4\zeta(3,1)=\frac43\zeta(2,2)$ and $\zeta(2,1)=\zeta(3)$.
\item In (R6) the term $\zeta(6)$ of the stuffle has been moved to the right side.
\end{itemize}
Adding the relations with their multipliers, all other weight-six values cancel, and the left sides add up to $W_6$. This is a finite check in rational arithmetic, which can be done by hand from the table. The right sides add up to
\[
 W_6=18\zeta(3)^2-\frac{169}{6}\zeta(6).
\]

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llr@{}}
\toprule
 & relation & multiplier\\
\midrule
(R1) & $\zeta(4,2)-\zeta(2,2,1,1)=0$ & $-24/5$\\
(R2) & $\zeta(3,3)-\zeta(2,1,2,1)=0$ & $-12/5$\\
(R3) & $\zeta(3,1,2)-\zeta(2,3,1)=0$ & $-16/5$\\
(R4) & $\zeta(2,4)-\zeta(2,1,1,2)=0$ & $-12/5$\\
(R5) & $8\zeta(5,1)+4\zeta(4,2)+2\zeta(3,3)+\zeta(2,4)=\tfrac74\zeta(6)$ \ [(Sh), $\zeta(2)\zeta(4)$] & $-476/15$\\
(R6) & $\zeta(4,2)+\zeta(2,4)=\tfrac34\zeta(6)$ \ [(St), $\zeta(2)\zeta(4)$] & $391/15$\\
(R7) & $9\zeta(4,1,1)+4\zeta(3,2,1)+\zeta(3,1,2)+\zeta(2,3,1)=\tfrac7{16}\zeta(6)$ \ [(Sh), $\zeta(2)\zeta(3,1)$] & $-24/5$\\
(R8) & $\zeta(5,1)+\zeta(3,3)+\zeta(3,2,1)+\zeta(3,1,2)+\zeta(2,3,1)=\tfrac7{16}\zeta(6)$ \ [(St), $\zeta(2)\zeta(3,1)$] & $104/3$\\
(R9) & $4\zeta(3,2,1)+4\zeta(3,1,2)+4\zeta(2,3,1)+3\zeta(2,2,2)=\tfrac{21}{16}\zeta(6)$ \ [(Sh), $\zeta(2)\zeta(2,2)$] & $-133/15$\\
(R10) & $\zeta(4,2)+\zeta(2,4)+3\zeta(2,2,2)=\tfrac{21}{16}\zeta(6)$ \ [(St), $\zeta(2)\zeta(2,2)$] & $121/15$\\
(R11) & $\zeta(4,1,1)+\zeta(2,3,1)+2\zeta(2,2,1,1)+\zeta(2,1,3)+\zeta(2,1,2,1)+\zeta(2,1,1,2)=\tfrac74\zeta(6)$ & \\
 & \hfill [(St), $\zeta(2)\zeta(2,1,1)$] & $-12/5$\\
(R12) & $12\zeta(5,1)+6\zeta(4,2)+2\zeta(3,3)=\zeta(3)^2$ \ [(Sh), $\zeta(3)\zeta(3)$] & $78/5$\\
(R13) & $9\zeta(4,1,1)+5\zeta(3,2,1)+2\zeta(3,1,2)+2\zeta(2,3,1)+\zeta(2,2,2)+\zeta(2,1,3)=\zeta(3)^2$ & \\
 & \hfill [(Sh), $\zeta(3)\zeta(2,1)$] & $12/5$\\
\bottomrule
\end{tabular}
\caption{Thirteen relations among multiple zeta values of weight six. The sum of the relations, each multiplied by its multiplier, is $-4\zeta(4,2)-24\zeta(4,1,1)-32\zeta(5,1)-4\zeta(3,1,2)-8\zeta(3,2,1)=18\zeta(3)^2-\frac{169}6\zeta(6)$.}\label{tab:cum4-cert}
\end{table}

\paragraph{Weight seven and conclusion.}
The only weight-seven term of \eqref{cum4:mzv} is $-24\zeta(5,1,1)$. By (G) and (E) it equals $-120\zeta(7)+48\zeta(2)\zeta(5)+30\zeta(3)\zeta(4)$. Adding the parts of weights two to seven gives the formula of Theorem~\ref{thm:cum4}.

\subsection{Enclosures}\label{ss:cum4-encl}

\paragraph{Ordinary zeta values.}
The program \texttt{fourth\_cumulant\_zeta.js} encloses $\zeta(p)$ for $2\le p\le7$ and then the formula of Theorem~\ref{thm:cum4}. Let $f(x)=x^{-p}$ and $N_0=10000$. Since $f''>0$, on each cell $[j,j+1]$
\[
 0\le\frac{f(j)+f(j+1)}2-\int_j^{j+1}f=\int_j^{j+1}\frac{(x-j)(j+1-x)}2f''(x)\,dx\le\frac18\big(f'(j+1)-f'(j)\big).
\]
Summing over $j\ge N_0$ gives
\[
 \sum_{m>N_0}m^{-p}=\int_{N_0}^\infty x^{-p}dx-\frac{N_0^{-p}}2+E_p,\qquad 0\le E_p\le\frac{p}{8N_0^{p+1}} .
\]
The program adds the terms $m^{-p}$, $m\le N_0$, each rounded down and up to the grid $10^{-40}$. It adds the tail with $E_p$ replaced by $0$ for the lower bound and by $p/(8N_0^{p+1})$, rounded up, for the upper bound. It combines the six intervals with interval arithmetic. All the factors are positive; the ends of the interval are exchanged where a coefficient is negative. The result is
\[
 10.82788767684788<K_4<10.82788767754088 .
\]

\paragraph{Direct enclosure of the multiple zeta form.}
As a check of the reduction in Subsection~\ref{ss:cum4-zeta}, the program \texttt{fourth\_cumulant\_enclosure.js} encloses \eqref{cum4:mzv} directly from the defining series. For a suffix $\boldsymbol a$ of one of the fifteen indices, let $H_m(\boldsymbol a)$ be the partial sum over $m\ge j_1>\cdots$, with $H_m(\varnothing)=1$. Then
\[
 H_m(a,\boldsymbol a)=H_{m-1}(a,\boldsymbol a)+m^{-a}H_{m-1}(\boldsymbol a).
\]
The program updates the longer indices first, so each shorter suffix is still at step $m-1$ when it is used. It runs to $M=2^{16}-1$, with rounding down and up to the grid $10^{-35}$.

The tail $\sum_{m>M}m^{-a}H_{m-1}(\boldsymbol a)$ is bounded in three cases.
\begin{itemize}
\item \emph{$\boldsymbol a$ is empty.} The tail lies between $\int_{M+1}^\infty x^{-a}dx$ and $\int_M^\infty x^{-a}dx$.
\item \emph{The first entry of $\boldsymbol a$ is at least two.} Then $H_M(\boldsymbol a)\le H_{m-1}(\boldsymbol a)\le\zeta(\boldsymbol a)$, and the upper bound for $\zeta(\boldsymbol a)$ is the enclosure computed recursively.
\item \emph{The first entry of $\boldsymbol a$ is one, and $\boldsymbol a$ has depth $d$.} Then $H_{m-1}(\boldsymbol a)\le H_{m-1}(1)^d/d!\le(1+\log m)^d/d!$. On the block $2^{16+j}\le m<2^{17+j}$ this is at most $(18+j)^d/d!$, and $\sum m^{-a}\le2^{(16+j)(1-a)}$ there. The ratio of consecutive block bounds is at most $(19/18)^d2^{1-a}$. The program checks that this is at most $3/4$, in integers, as $4\cdot19^d\le3\cdot18^d\,2^{a-1}$. So the tail lies between $0$ and four times the first block bound.
\end{itemize}
The result is $10.82787324<K_4<10.82788869$, which contains the interval above.

\paragraph{A second numerical evaluation.}
The program \texttt{fourth\_cumulant\_series.py} solves \eqref{cc:limit} without iterated integrals and evaluates \eqref{cc:Kp} for $p\le4$ (Subsection~\ref{ss:cum4-programs}). It gives
\[
 K_4=10.82788767719444886484900828691359371243\ldots,
\]
in agreement with the formula of Theorem~\ref{thm:cum4} to more than sixty digits (the program reports differences below $10^{-69}$). It also gives $K_1=\zeta(2)$, and values of $K_2$ and $K_3$ that agree with their closed forms to the same accuracy. The finite-$N$ values in Table~\ref{tab:cc-cumulants} approach these limits.

\subsection{Programs}\label{ss:cum4-programs}

The steps that use a computer, and the programs that perform them, are listed below. The other steps (Subsection~\ref{ss:cum4-hpl}, the justification of each finite part, the duality merge, every reduction in Subsection~\ref{ss:cum4-zeta}, and the summation of Table~\ref{tab:cum4-cert}) do not use a computer. The JavaScript programs run under Node.js; the Python programs use Python~3.
\begin{itemize}
\item \texttt{fourth\_cumulant\_words.js} performs Subsection~\ref{ss:cum4-eval}, in exact rational arithmetic, with elements of $\mathcal A$ stored as rational combinations of $u^i(1-u)^jH_w$. Its operations are the following.
 \begin{itemize}
 \item Products use the shuffle identity, and partial fractions reduce the rational factors.
 \item Primitives are formed as in Lemma~\ref{lem:cum4-prim}.
 \item Finite parts at $0$ and $1$ are computed from local expansions to order $12$ in $u$ or $1-u$. The program stops with an error if a higher order would be needed.
 \item $\operatorname{reg}$ is reduced as in Subsection~\ref{ss:cum4-hpl}.
 \item When it subtracts $\operatorname{fp}_0$, the program checks that this finite part is a rational number.
 \end{itemize}
 It has no options. It prints three entries, for $p=2$, $3$ and $4$. In each entry, \texttt{answer} lists the convergent words with their coefficients in $K_p/p!$ (the factor $p!$ is not applied), and \texttt{functionTerms} gives the number of basis terms in each computed $\mathcal L_{d,s}$. The output gives \eqref{cum4:words} and the two displays before it.
\item \texttt{fourth\_cumulant\_duality.py} reads the outputs of \texttt{fourth\_cumulant\_words.js} and \texttt{fourth\_cumulant\_enclosure.js}. It checks, in exact rational arithmetic, that the coefficients of \eqref{cum4:words}, summed over each class $\{w,\tau(w)\}$, equal the coefficients of the fifteen terms of \eqref{cum4:mzv} as listed in \texttt{fourth\_cumulant\_enclosure.js}. This is coefficient bookkeeping for the duality merge. It involves no numerical evaluation.
\item \texttt{fourth\_cumulant\_zeta.js} has two parts.
 \begin{itemize}
 \item It sets up $33$ relations among the $16$ multiple zeta values of weight six: the $16$ duality relations, a row stating $\zeta(6)=\zeta(6)$, and the shuffle and stuffle expansions of $\zeta(2)\zeta(v)$ for the four convergent words $v$ of weight four and of $\zeta(3)\zeta(3)$, $\zeta(3)\zeta(2,1)$, $\zeta(2,1)\zeta(3)$ and $\zeta(2,1)\zeta(2,1)$. It solves them by exact Gaussian elimination (rank $16$). It prints the multipliers that express $W_6$, with nonzero multipliers on fourteen rows. Table~\ref{tab:cum4-cert} lists these rows, with the row $\zeta(6)=\zeta(6)$ absorbed into (R6).
 \item It computes the enclosure of ordinary zeta values in Subsection~\ref{ss:cum4-encl}.
 \end{itemize}
\item \texttt{fourth\_cumulant\_enclosure.js} computes the direct enclosure of \eqref{cum4:mzv} in Subsection~\ref{ss:cum4-encl}.
\item \texttt{fourth\_cumulant\_series.py} checks the numbers by a different method. It uses neither iterated integrals nor multiple zeta values.
 \begin{itemize}
 \item It solves \eqref{cc:limit}, in the form displayed in Subsection~\ref{ss:cum4-eval}, for all $\mathcal L_{d,s}$ with $d+s\le4$.
 \item On $[0,\frac12]$ it uses power series in $u$, and on $[\frac12,1)$ series $\sum c_{n,q}b^n(\log b)^q$ in $b=1-u$, matched at $u=\frac12$. All arithmetic is in fixed point with about seventy-two digits.
 \item It then evaluates \eqref{cc:Kp} for $p\le4$.
 \item It checks the following, and ends with ``all checks passed'': every division by $u$ is exact; the two representations agree at interior points; the lowest power of $b$ in $\mathcal L_{d,s}$ is at least $1-d$; the final integrands contain no negative powers of $b$; and the results agree with $\zeta(2)$, with $K_2$, with $K_3$ and with the formula of Theorem~\ref{thm:cum4} to better than $10^{-60}$.
 \end{itemize}
\end{itemize}
The first four programs need about one to four seconds each, and the last needs two to three minutes.

\section{Square assignment: accuracy of the cumulant limits and Edgeworth expansions of every order}\label{sec:edgeall}

This section uses the notation of Section~\ref{sec:connected}, except that the size is again written $n$. Subsection~\ref{sec:rate} shows that each limit of Proposition~\ref{prop:limits} is approached at rate $1/n$ up to a power of $\log n$. Subsection~\ref{sec:edgeworth} uses this rate, Proposition~\ref{prop:fact} and Lemma~\ref{lem:gamma} to give Edgeworth expansions of every fixed order.

\subsection{Accuracy of each fixed cumulant limit}\label{sec:rate}

Throughout, \(C_n\) is the minimum cost of a perfect matching in
\(K_{n,n}\) with independent rate-one exponential costs, and
\(K_p=\lim_{n\to\infty}n^{p-1}\kappa_p(C_n)\), given by \eqref{cc:Kp}.

\begin{proposition}\label{prop:rate}
For each fixed integer \(p\ge1\) there is a finite \(A_p\) such that
\[
 n^{p-1}\kappa_p(C_n)=K_p+O_p\bigl(n^{-1}(1+\log n)^{A_p}\bigr)
 \qquad(n\ge2).
\]
The implied constants and the exponents \(A_p\) depend on \(p\); they are not
uniform in \(p\), and they are not explicit.
\end{proposition}

\paragraph{Notation.}
We use the connected series of Section~\ref{sec:connected}: for
\(1\le k\le n\), \(r=n-k+1\), \(x=t/k\), \(K_k=\log G_k\),
\(q_k=K_k-K_{k-1}\), \(h_k(t)=[z]K_k\), and \(A\), \(T\), \(B\) as in
\eqref{cc:q}. Put
\[
 \varepsilon=\frac1n,\qquad u=\frac kn,\qquad b=1-u,\qquad
 L_b=1+\log\frac1b\quad(0<b\le1).
\]
The scaled discrete series at step \(k\) are
\[
 Q_n(k;z,t)=q_k(nz,nt),\qquad K^*_n(k;z,t)=\frac1nK_k(nz,nt),
\]
\[
 J_n(k;z,t)=\frac{K^*_n(k;z,t)}{u}=\frac1k\sum_{i=1}^kQ_n(i;z,t),
\]
together with
\[
 P_n=\partial_zK^*_n=u\,\partial_zJ_n,\qquad
 g_n(k;t)=\partial_zJ_n(k;0,t).
\]
Subscripts \(z\) denote \(z\)-derivatives, so
\(J_{n,z}=\partial_zJ_n\) and \(J_{n,zz}=\partial_z^2J_n\); we write
\(J_{n,z}-g_n\) for \(J_{n,z}(k;z,t)-J_{n,z}(k;0,t)\).
Coefficients are \(Q_{n,d,s}(k)=[z^dt^s]Q_n(k)=n^{d+s}[z^dt^s]q_k\), and
similarly \(J_{n,d,s}(k)\). Since \(G_k(0,t)=1\), the series \(K_k\), \(q_k\),
\(Q_n\), \(J_n\) have no \(z^0\) term, so \(d\ge1\) throughout.

For the continuum, let \(\mathcal L(u,z,t)\) be the series of \eqref{cc:limit},
with \(\mathcal L(0,z,t)=0\), and put
\[
 Q=\partial_u\mathcal L,\qquad J=\frac{\mathcal L}u=\int_0^1Q(uv,z,t)\,dv,\qquad
 P=\partial_z\mathcal L=u\,J_z,\qquad g(u,t)=J_z(u,0,t).
\]
Thus \(P\) is the series written \(P\) in \eqref{cc:limit}, and
\(g=h_*/u\) in the notation there. A prime denotes \(d/du\) of a continuum
coefficient; for instance \(Q'_{d,s}=\partial_u Q_{d,s}=\partial_u^2\mathcal L_{d,s}\).
We order index pairs by \((d',s')\prec(d,s)\) if \(d'+s'<d+s\), or
\(d'+s'=d+s\) and \(s'<s\).

For fixed \((d,s)\) (and later \(p\)) we write \(X\lesssim Y\) if
\(|X|\le M\,L_b^{M}\,Y\) with a constant \(M\) depending only on \((d,s)\)
(respectively \(p\)), uniformly in \(n\ge2\) and in the stated range of \(k\)
or \(u\); in discrete statements \(b=1-k/n\).

\begin{lemma}[scaled equations]\label{lem:rate-scaled}
Let
\begin{align*}
 \Psi_n={}&z-zP_nQ_n-(b+zP_n)\bigl(e^{Q_n}-1-Q_n\bigr)\\
 &+\frac{t}{1-tg_n}\Bigl((b+zP_n)(J_{n,z}-g_n)+zJ_{n,z}
   +\varepsilon zJ_{n,zz}\Bigr)e^{Q_n},
\end{align*}
all series taken at step \(k\). Then for \(1\le k\le n\) and \(d\ge1\),
\begin{equation}\label{eq:rate-disc}
 (b+d\varepsilon)\,Q_{n,d,s}(k)=[z^dt^s]\Psi_n .
\end{equation}
Let \(\Psi\) be obtained from \(\Psi_n\) by setting \(\varepsilon=0\) and
replacing \(Q_n,J_n,P_n,g_n\) by \(Q,J,P,g\). Then for \(0<u<1\), and also at
\(u=0\) once \(Q_{d,s}\) is extended there by continuity
(Lemma~\ref{lem:rate-cont}),
\begin{equation}\label{eq:rate-cont}
 b\,Q_{d,s}(u)=[z^dt^s]\Psi .
\end{equation}
\end{lemma}

\begin{proof}
Substitute \(z\mapsto nz\), \(t\mapsto nt\) in \eqref{cc:q} at step \(k\). By
the chain rule,
\[
 (\partial_zK_k)(nz,nt)=\partial_zK^*_n=P_n,\qquad
 (\partial_z^2K_k)(nz,nt)=\varepsilon\,\partial_z^2K^*_n
   =\varepsilon u\,J_{n,zz},
\]
\[
 h_k(nt)=(\partial_zK_k)(0,nt)=P_n(k;0,t)=u\,g_n,\qquad
 (z\,\partial_zq_k)(nz,nt)=z\,\partial_zQ_n .
\]
Moreover \(r-1=nb\) and \(x=t/k\) becomes \(nt/k=t/u\). The left side
\((r-1)q_k+z\partial_zq_k\) becomes \(nbQ_n+z\partial_zQ_n\), whose
\(z^dt^s\) coefficient is \((nb+d)Q_{n,d,s}=n(b+d\varepsilon)Q_{n,d,s}\). On
the right side, \(z\mapsto nz\) and \(zK_zq\mapsto nzP_nQ_n\). Next,
\(A=r-1+zK_z\) becomes \(n(b+zP_n)\), and
\[
 T=\frac{x}{1-xh_k}\ \longmapsto\ \frac{t/u}{1-(t/u)\,u g_n}
   =\frac1u\,\frac{t}{1-tg_n}.
\]
Finally \(B=(r-1)(K_z-h)+z\{K_z+K_{zz}+K_z(K_z-h)\}\) becomes
\begin{align*}
 &nb\,u(J_{n,z}-g_n)
  +nz\bigl\{uJ_{n,z}+\varepsilon uJ_{n,zz}+P_n\,u(J_{n,z}-g_n)\bigr\}\\
 &\qquad=nu\Bigl((b+zP_n)(J_{n,z}-g_n)+zJ_{n,z}+\varepsilon zJ_{n,zz}\Bigr),
\end{align*}
using \(P_n-ug_n=u(J_{n,z}-g_n)\). The factor \(u\) cancels against the
\(1/u\) in \(T\), so no coefficient of the scaled equation is singular at
small \(u\). Every term of the right side now carries the factor \(n\), and
dividing by \(n\) gives \eqref{eq:rate-disc}.

For \eqref{eq:rate-cont}, put \(A_0=b+zP\), \(T_0=t/(1-tg)\) and
\(B_0=(b+zP)(J_z-g)+zJ_z\). Since \(P=uJ_z\) and \(h_*=ug\),
\[
 (u-tP)(b+zP)-tzP=u(1-tg)A_0-t\bigl\{(b+zP)(P-h_*)+zP\bigr\}
 =u(1-tg)\,(A_0-T_0B_0),
\]
and \((u-th_*)(b+z+zP)=u(1-tg)(A_0+z)\). Hence \eqref{cc:limit} is
equivalent to \(e^{-Q}(A_0+z)=A_0-T_0B_0\), that is, to
\(A_0(e^Q-1)=z+T_0B_0e^Q\). Writing \(A_0(e^Q-1)=A_0(e^Q-1-Q)+bQ+zPQ\) gives
\(bQ=\Psi\), which is \eqref{eq:rate-cont}.
\end{proof}

By Section~\ref{sec:connected}, the coefficient \([z^dt^s]\) of the right side
of \eqref{cc:q} involves only coefficients of \(K_k\) and \(q_k\) with index
\(\prec(d,s)\); this includes coefficients \((d+1,s')\) with \(s'<s\), which
enter through \(T\). The same holds for \(\Psi_n\) and \(\Psi\), with \(K\)
replaced by \(J\) (or \(P\), \(g\)). The coefficients of \(J_n(k)\) include
the current step \(k\), at earlier indices.

\begin{lemma}[weights]\label{lem:rate-weights}
Fix \((d,s)\), \(d\ge1\). Expand \([z^dt^s]\Psi_n\) as a polynomial, with
coefficients depending only on \((d,s)\), in the following factors:
\(b\); \(u\); \(Q_{n,j,\ell}\) (assigned exponent \(-j\));
\(J_{n,j,\ell}\) (exponent \(1-j\));
\(P_{n,a,\ell}=u(a+1)J_{n,a+1,\ell}\) (exponent \(-a\));
\(g_{n,\ell}=J_{n,1,\ell}\) (exponent \(0\)).
Give \(b\) the exponent \(1\) and \(u\) the exponent \(0\). Then
\[
 [z^dt^s]\Psi_n=\Psi^0_{d,s}+\varepsilon\,\Psi^1_{d,s},
\]
where every monomial of \(\Psi^0_{d,s}\) has exponent sum \(1-d\) and every
monomial of \(\Psi^1_{d,s}\) has exponent sum \(-d\). The same polynomial
\(\Psi^0_{d,s}\), evaluated at the continuum coefficients, equals
\([z^dt^s]\Psi\).
\end{lemma}

\begin{proof}
Count term by term at \(z^d\).
\begin{itemize}
\item The term \(z\) contributes only for \(d=1\), with exponent \(0=1-d\).
\item In \(zP_nQ_n\), the factors are \(P_{n,a}\) and \(Q_{n,c}\) with
\(c\ge1\) and \(1+a+c=d\). The exponent sum is \(-a-c=1-d\).
\item In \(e^{Q_n}-1-Q_n\), the coefficient at \(z^c\) is a sum of products
of at least two factors \(Q_{n,c_i}\) with \(\sum c_i=c\), so its exponent
sum is \(-c\). Multiplication by \(b\) gives \(1-c\) with \(c=d\).
Multiplication by \(zP_{n,a}\) gives \(-a-c\) with \(d=1+a+c\).
\item The factor \(t/(1-tg_n)\) is a polynomial in the \(g_{n,\ell}\) at each
fixed \(t\)-degree, so it has exponent \(0\). The coefficient of \(e^{Q_n}\)
at \(z^c\) has exponent \(-c\), with \(c\ge0\).
\item In the bracket, at \(z^e\): the term \(b(J_{n,z}-g_n)\) gives
\(b(e+1)J_{n,e+1}\) with \(e\ge1\), exponent \(1-e\). The term \(zJ_{n,z}\)
gives \(eJ_{n,e}\), exponent \(1-e\). The term \(zP_n(J_{n,z}-g_n)\) gives
\(P_{n,a}\,(c'+1)J_{n,c'+1}\) with \(c'\ge1\) and \(e=1+a+c'\), exponent
\(-a-c'=1-e\). The term \(\varepsilon zJ_{n,zz}\) gives
\(\varepsilon e(e+1)J_{n,e+1}\), exponent \(-e\), with the factor
\(\varepsilon\).
\item Multiplying the bracket at \(z^e\) by \(e^{Q_n}\) at \(z^c\), with
\(e+c=d\), gives exponent sum \(1-d\), or \(-d\) for the \(\varepsilon\)
term.
\end{itemize}
At fixed \((d,s)\) only finitely many monomials occur, since \(Q_n\) has no
\(z^0\) term. Setting \(\varepsilon=0\) gives the statement for \(\Psi\).
\end{proof}

\paragraph{Fixed-coordinate bounds.}
Since \(r=n(b+\varepsilon)\) and \(1+\log(n/r)=L_{b+\varepsilon}\le L_b\),
\eqref{cc:early} and \eqref{cc:late} give, for \(1\le k\le n\),
\begin{equation}\label{eq:rate-fixed}
 |Q_{n,d,s}(k)|\le M L_b^{M}(b+\varepsilon)^{-d},\qquad
 |J_{n,d,s}(k)|\le M L_b^{M}(b+\varepsilon)^{1-d},
\end{equation}
with \(L_b\) replaced by \(L_\varepsilon=1+\log n\) when \(k=n\).
In the early half \(k\le n/2\), \eqref{cc:early} gives
\(Q_{n,d,s}=O(1)\) and \(K^*_{n,d,s}=O(u)\), so \(J_{n,d,s}=O(1)\).
For \(k\le n-1\) we have \(b\ge\varepsilon\), hence
\(b+\varepsilon\in[b,2b]\). Then \eqref{eq:rate-fixed} reads
\(Q_{n,d,s}\lesssim b^{-d}\), \(J_{n,d,s}\lesssim b^{1-d}\), and so
\(P_{n,a,s}\lesssim b^{-a}\) and \(g_{n,s}\lesssim1\).

\begin{lemma}[continuum coefficients]\label{lem:rate-cont}
For every \((d,s)\) with \(d\ge1\):
\begin{enumerate}
\item \(Q_{d,s}\) and \(J_{d,s}\) are continuously differentiable on
\([0,1)\);
\item on \([0,1)\), \(Q_{d,s}\lesssim b^{-d}\) and \(J_{d,s}\lesssim b^{1-d}\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Induct along \(\prec\). By Lemma~\ref{lem:rate-weights} and the remark
before it, \(bQ_{d,s}\) is a polynomial in \(b\), \(u\) and the continuum
coefficients of index \(\prec(d,s)\). The base case is \(bQ_{1,0}=1\). If the
earlier \(Q\)-coefficients are \(C^1\) on \([0,1)\), then so are the earlier
\(J\)-coefficients, because
\(J=\int_0^1Q(uv)\,dv\) and \(J'=\int_0^1vQ'(uv)\,dv\). Hence
\(Q_{d,s}=b^{-1}[z^dt^s]\Psi\) on \((0,1)\), and the right side is \(C^1\) on
\([0,1)\). We define \(Q_{d,s}(0)\) as its value there; this does not change
\(\mathcal L_{d,s}=\int_0^uQ_{d,s}\), and \eqref{eq:rate-cont} then holds at \(u=0\) by
continuity. Finally \(J_{d,s}\) is \(C^1\) by the same formula.

(2) Items (a) and (b) of Step~5 in the proof of
Proposition~\ref{prop:limits}, with \(\bar q^N_{d,s}(k)=Q_{n,d,s}(k)\),
\(\bar K^N_{d,s}(k)=u\,J_{n,d,s}(k)\) and
\(f_{d,s}=\Xi_{d,s}=\partial_u\mathcal L_{d,s}=Q_{d,s}\),
show that \(Q_{n,d,s}(\lceil un\rceil)\to Q_{d,s}(u)\) and
\(J_{n,d,s}(\lceil un\rceil)\to J_{d,s}(u)\), uniformly for \(u\) in compact
subsets of \((0,1)\); only pointwise convergence is used below. Passing to the
limit in \eqref{eq:rate-fixed}, with \(b+\varepsilon\to b\), gives the bounds
on \((0,1)\). They extend to \(u=0\) by continuity.
\end{proof}

\begin{lemma}[derivative and comparison bounds]\label{lem:rate-induction}
For every \((d,s)\) with \(d\ge1\), for \(0\le u<1\) and for \(1\le k\le n-1\)
(with \(b=1-k/n\) in (c) and (d)):
\begin{align*}
 &\text{(a)}\quad Q'_{d,s}(u)\lesssim b^{-d-1}, &
 &\text{(b)}\quad J'_{d,s}(u)\lesssim b^{-d},\\
 &\text{(c)}\quad Q_{n,d,s}(k)-Q_{d,s}(k/n)\lesssim\varepsilon b^{-d-1}, &
 &\text{(d)}\quad J_{n,d,s}(k)-J_{d,s}(k/n)\lesssim\varepsilon b^{-d}.
\end{align*}
\end{lemma}

\begin{proof}
Induct along \(\prec\). At a given \((d,s)\), prove (a), (b), (c) for all
\(k\), and then (d), assuming all four bounds at every earlier index. Each
factor of Lemma~\ref{lem:rate-weights} with exponent \(e\) is
\(\lesssim b^{e}\), by Lemma~\ref{lem:rate-cont} and \eqref{eq:rate-fixed}.
By induction, the \(u\)-derivative of a continuum factor is
\(\lesssim b^{e-1}\). For \(P_{a}\) this follows from
\(P_a'=(a+1)(J_{a+1}+uJ'_{a+1})\). For \(b\), \(b'=-1=b^{0}\). For \(u\),
\(u'=1\), whose bound is no worse than the bound \(u\le1\).

\emph{Step 1: (a).} By \eqref{eq:rate-cont} and Lemma~\ref{lem:rate-weights},
\(Q_{d,s}=\Psi^0_{d,s}/b\). Hence
\[
 Q'_{d,s}=\frac{(\Psi^0_{d,s})'}{b}+\frac{\Psi^0_{d,s}}{b^2}.
\]
Each monomial of \(\Psi^0_{d,s}\) is \(\lesssim b^{1-d}\), so the second term
is \(\lesssim b^{-d-1}\). By the Leibniz rule, the derivative of a monomial is
a sum of monomials in which exactly one factor is differentiated, each
\(\lesssim b^{1-d}\cdot b^{-1}\). Thus \((\Psi^0_{d,s})'\lesssim b^{-d}\) and
\(Q'_{d,s}\lesssim b^{-d-1}\). For \((d,s)=(1,0)\) this is \(Q_{1,0}=1/b\) and
\(Q'_{1,0}=b^{-2}\).

\emph{Step 2: (b).} For \(u\le1/2\), \(J'_{d,s}(u)=\int_0^1vQ'_{d,s}(uv)\,dv\)
is bounded by \(\sup_{[0,1/2]}|Q'_{d,s}|\lesssim1\), by Step~1. For
\(u\ge1/2\), differentiating \(uJ=\int_0^uQ\) gives \(J'=(Q-J)/u\), so
\(|J'_{d,s}|\le2(|Q_{d,s}|+|J_{d,s}|)\lesssim b^{-d}\) by
Lemma~\ref{lem:rate-cont}.

\emph{Step 3: (c).} Subtract \eqref{eq:rate-cont} at \(u=k/n\) from
\eqref{eq:rate-disc}:
\[
 Q_{n,d,s}-Q_{d,s}
 =\frac{\Psi^0_{d,s}[n]-\Psi^0_{d,s}+\varepsilon\Psi^1_{d,s}[n]}{b+d\varepsilon}
  -\Psi^0_{d,s}\,\frac{d\varepsilon}{b(b+d\varepsilon)},
\]
where \([n]\) denotes evaluation at the discrete coefficients. The last term
is \(\lesssim b^{1-d}\varepsilon b^{-2}=\varepsilon b^{-d-1}\). Each monomial of
\(\Psi^1_{d,s}[n]\) is \(\lesssim b^{-d}\) by \eqref{eq:rate-fixed}, so the
\(\varepsilon\Psi^1\) part contributes \(\lesssim\varepsilon b^{-d-1}\) after
division by \(b+d\varepsilon\ge b\). For \(\Psi^0[n]-\Psi^0\), telescope each
monomial:
\[
 \prod_if_{i,n}-\prod_if_i
 =\sum_i\Bigl(\prod_{l<i}f_{l,n}\Bigr)(f_{i,n}-f_i)\Bigl(\prod_{l>i}f_l\Bigr).
\]
By (c) and (d) at earlier indices, a factor of exponent \(e\) has
\(f_{i,n}-f_i\lesssim\varepsilon b^{e-1}\). This holds for \(Q\) and \(J\)
directly, for \(P_{a}\) via \(u(a+1)(J_{n,a+1}-J_{a+1})\), and for \(g\) via
\(J_{n,1}-J_1\). The factors \(b\) and \(u\) are identical in both. Hence
\(\Psi^0_{d,s}[n]-\Psi^0_{d,s}\lesssim\varepsilon b^{-d}\), and dividing by
\(b+d\varepsilon\ge b\) gives (c). The base case is
\(1/(b+\varepsilon)-1/b=-\varepsilon/(b(b+\varepsilon))\).

\emph{Step 4: (d).} With \(u=k/n\),
\[
 J_{n,d,s}(k)-J_{d,s}(u)=\frac1u\Bigl[\varepsilon\sum_{i=1}^k
   \bigl(Q_{n,d,s}(i)-Q_{d,s}(i/n)\bigr)+R_k\Bigr],
\]
where
\[
 R_k=\sum_{i=1}^k\int_{(i-1)/n}^{i/n}\bigl(Q_{d,s}(i/n)-Q_{d,s}(v)\bigr)dv,
\]
and \(|R_k|\le\varepsilon\int_0^u|Q'_{d,s}|\).

If \(u\le1/2\), every \(b_i=1-i/n\) with \(i\le k\) is at least \(1/2\).
Steps~1 and~3 then give
\(|\varepsilon\sum_{i\le k}(\cdots)|\le M\varepsilon u\) and
\(|R_k|\le M\varepsilon u\). After division by \(u\), the bound is
\(O(\varepsilon)\), uniformly down to \(k=1\).

If \(u>1/2\), then \(1/u<2\). Let \(f(x)=x^{-d-1}L_x^{M}\), which is decreasing
on \((0,1]\). Since \(b_i\ge b_{i+1}\ge b\) for \(i\le k-1\), we have
\(\varepsilon f(b_i)\le\int_{b_{i+1}}^{b_i}f\). For \(i=k\), use
\(\varepsilon f(b)\le b^{-d}L_b^{M}\), since \(\varepsilon\le b\). Hence
\[
 \varepsilon\sum_{i\le k}f(b_i)\le\int_b^1x^{-d-1}L_x^{M}dx+b^{-d}L_b^{M}
 \le\Bigl(\frac1d+1\Bigr)b^{-d}L_b^{M},
\]
using \(L_x\le L_b\) for \(x\ge b\) and \(d\ge1\). Together with Step~3, the
sum term is \(\lesssim\varepsilon b^{-d}\). Likewise
\(\int_0^u|Q'_{d,s}|\lesssim1+\int_b^1x^{-d-1}L_x^{M}dx\lesssim b^{-d}\) by
Step~1, so \(R_k\lesssim\varepsilon b^{-d}\). This proves (d) and closes the
induction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rate}]
By Section~\ref{sec:connected}, \(F_{k-1,0}/F_{k,0}=1-xh_k\) and
\(F_{0,0}=1\), so
\(\log\E e^{tC_n}=\sum_{k=1}^n-\log(1-th_k(t)/k)\). Replacing \(t\) by \(nt\)
and using \(h_k(nt)=u\,g_n(k;t)\) gives
\(n\,t\,h_k(nt)/k=t\,g_n(k;t)\). Put
\[
 \chi_p(g)=[t^p]\bigl\{-\log(1-t\,g(t))\bigr\}
 =\sum_{j=1}^p\frac1j[t^{p-j}]g^j,
\]
a polynomial in \(g_0,\dots,g_{p-1}\), where \(g_\ell=J_{1,\ell}\). Then
\[
 n^{p-1}\kappa_p(C_n)=p!\,\varepsilon\sum_{k=1}^n\chi_p\bigl(g_n(k)\bigr),
 \qquad
 K_p=p!\int_0^1\chi_p\bigl(g(u)\bigr)\,du,
\]
the second being \eqref{cc:Kp}, since \(h_*/u=g\). By
Lemmas~\ref{lem:rate-cont} and~\ref{lem:rate-induction} at \(d=1\), and by
\eqref{eq:rate-fixed}, for \(1\le k\le n-1\) and \(0\le u<1\):
\begin{align*}
 &\chi_p(g_n(k))-\chi_p(g(k/n))\lesssim\varepsilon b_k^{-1}, &
 &\tfrac{d}{du}\chi_p(g(u))\lesssim b^{-1}, \\
 &\chi_p(g(u))\lesssim1, &
 &\chi_p(g_n(n))=O\bigl((1+\log n)^{M}\bigr).
\end{align*}
Now decompose \(n^{p-1}\kappa_p(C_n)/p!-K_p/p!\) as \(E_1+E_2+E_3-E_4\), where
\begin{align*}
 E_1&=\varepsilon\sum_{k=1}^{n-1}\bigl(\chi_p(g_n(k))-\chi_p(g(k/n))\bigr),\\
 E_2&=\sum_{k=1}^{n-1}\int_{(k-1)/n}^{k/n}
       \bigl(\chi_p(g(k/n))-\chi_p(g(v))\bigr)dv,\\
 E_3&=\varepsilon\,\chi_p(g_n(n)),\qquad
 E_4=\int_{1-\varepsilon}^1\chi_p(g(v))\,dv .
\end{align*}
With \(f_1(x)=x^{-1}L_x^{M}\), which is decreasing, the comparison of Step~4
gives
\[
 \varepsilon\sum_{k=1}^{n-1}f_1(b_k)\le\int_\varepsilon^1f_1(x)\,dx+L_\varepsilon^{M}
 \le\frac{(1+\log n)^{M+1}}{M+1}+(1+\log n)^{M}.
\]
Hence \(E_1=O(\varepsilon(1+\log n)^{M+1})\). Also
\(|E_2|\le\varepsilon\int_0^{1-\varepsilon}|\tfrac{d}{du}\chi_p(g)|
=O(\varepsilon(1+\log n)^{M+1})\) and \(E_3=O(\varepsilon(1+\log n)^{M})\).
Finally, substituting \(1-v=\varepsilon y\),
\[
 |E_4|\le M\varepsilon\int_0^1\bigl(1+\log n+\log(1/y)\bigr)^{M}dy
 =O\bigl(\varepsilon(1+\log n)^{M}\bigr).
\]
This proves the proposition with \(A_p=M+1\).
\end{proof}

\paragraph{Numerical illustration.}
The program \texttt{cumulant\_rate.py} computes \(\kappa_p(C_n)\) for
\(p\le4\) from the ghost recurrence of \cite{W26}, in 90-digit arithmetic. It
checks the result against exact rational arithmetic for \(n=10,25\). It uses
\(K_2=v\), \(K_3=24\zeta(2)-48\zeta(3)+18\zeta(4)+48\zeta(5)-24\zeta(2)\zeta(3)\)
and \(K_4=10.8278876771944\ldots\) of Theorem~\ref{thm:cum4}.
\begin{center}
\begin{tabular}{rrrr}
\toprule
\(n\) & \(n(n\kappa_2-K_2)\) & \(n(n^2\kappa_3-K_3)\) & \(n(n^3\kappa_4-K_4)\)\\
\midrule
25 & \(-0.53343\) & \(-1.25480\) & \(-4.11882\)\\
50 & \(-0.50836\) & \(-1.29965\) & \(-4.06249\)\\
100 & \(-0.49521\) & \(-1.32623\) & \(-4.01458\)\\
200 & \(-0.48848\) & \(-1.34064\) & \(-3.98480\)\\
400 & \(-0.48507\) & \(-1.34813\) & \(-3.96833\)\\
800 & \(-0.48336\) & \(-1.35195\) & \(-3.95969\)\\
1600 & \(-0.48250\) & \(-1.35388\) & \(-3.95526\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(\kappa_p=\kappa_p(C_n)\). The successive differences in each column
roughly halve. The data therefore suggest
\(n^{p-1}\kappa_p(C_n)=K_p+c_p/n+O(n^{-2})\), without a logarithmic factor;
this is not proved.

\subsection{Edgeworth expansion to every fixed order}\label{sec:edgeworth}

Let \(Z_n=(C_n-\E C_n)/\sqrt{\operatorname{Var}(C_n)}\), with exact
cumulants \(\kappa_{j,n}\), characteristic function
\(\psi_n(t)=\E e^{itZ_n}\) and cdf \(F_n(x)=\PP(Z_n\le x)\). Let \(\phi\) and
\(\Phi\) be the standard Gaussian density and cdf, and
\(\mathrm{He}_\ell=(-1)^\ell\phi^{(\ell)}/\phi\) the probabilists' Hermite polynomials.
For \(r\ge1\) let \(\mathcal M_r\) be the set of
\(\boldsymbol m=(m_3,\dots,m_{r+2})\in\mathbb Z_{\ge0}^{r}\) with
\(1\le w(\boldsymbol m)\le r\), where
\[
 w(\boldsymbol m)=\sum_{j=3}^{r+2}(j-2)m_j,\qquad
 d(\boldsymbol m)=\sum_{j=3}^{r+2}jm_j,\qquad
 \beta_{\boldsymbol m,n}=\prod_{j=3}^{r+2}
   \frac{(\kappa_{j,n}/j!)^{m_j}}{m_j!}.
\]
Note that \(d(\boldsymbol m)\ge3\) on \(\mathcal M_r\).

\begin{theorem}\label{thm:edgeworth}
For \(n\ge3\), \(Z_n\) has a bounded continuous density \(f_n\). For each
fixed integer \(r\ge1\) there are \(n_0(r)\) and \(M'_r\) such that, for
\(n\ge n_0(r)\) and all \(x\in\mathbb R\),
\begin{align*}
 \Bigl|f_n(x)-\phi(x)\Bigl(1+\sum_{\boldsymbol m\in\mathcal M_r}
   \beta_{\boldsymbol m,n}\mathrm{He}_{d(\boldsymbol m)}(x)\Bigr)\Bigr|
   &\le M'_r\,n^{-(r+1)/2},\\
 \Bigl|F_n(x)-\Phi(x)+\phi(x)\sum_{\boldsymbol m\in\mathcal M_r}
   \beta_{\boldsymbol m,n}\mathrm{He}_{d(\boldsymbol m)-1}(x)\Bigr|
   &\le M'_r\,n^{-(r+1)/2}.
\end{align*}
\end{theorem}

For \(r=1\) the correction to \(F_n\) is
\(-\phi\,\kappa_{3,n}\mathrm{He}_2/6=\kappa_{3,n}(1-x^2)\phi/6\), so the cdf bound
for \(r=1\) is Theorem~\ref{thm:edge1}. The constants \(n_0(r)\) and \(M'_r\)
are not explicit; the statement is asymptotic.

\begin{proof}
We use two facts. The first is \eqref{cc:fact}:
\(|\kappa_{j,n}|\le n^{1-j/2}e^{C_1j\log(j+1)}\) for \(j\ge3\) and all
\(n\ge1\). The second is \eqref{cc:gamma} of Lemma~\ref{lem:gamma}:
\(|\psi_n(t)|\le(1+t^2/(n^2\operatorname{Var}(C_n)))^{-n/2}\) for every
\(n\ge1\) and all real \(t\), and \(|\psi_n(t)|\le(1+c_2t^2/n)^{-n/2}\) for
\(n\ge N_0\), with \(c_2=1/(2v)\). For \(n\ge2\), in particular for \(n\ge3\),
the first bound is integrable in \(t\), so \(Z_n\) has the bounded continuous
density \(f_n(x)=(2\pi)^{-1}\int e^{-itx}\psi_n(t)\,dt\).

Put
\[
 \gamma_n(t)=e^{-t^2/2}\Bigl(1+\sum_{\boldsymbol m\in\mathcal M_r}
 \beta_{\boldsymbol m,n}(it)^{d(\boldsymbol m)}\Bigr).
\]
Since \(\phi \mathrm{He}_\ell=(-1)^\ell\phi^{(\ell)}\), integration by parts gives
\(\int e^{itx}\phi(x)\mathrm{He}_\ell(x)\,dx=(it)^\ell e^{-t^2/2}\). So \(\gamma_n\) is
the Fourier transform of
\(e_n=\phi\bigl(1+\sum_{\mathcal M_r}\beta_{\boldsymbol m,n}\mathrm{He}_{d}\bigr)\).
Since \((\phi \mathrm{He}_{\ell-1})'=-\phi \mathrm{He}_\ell\) and \(\phi \mathrm{He}_{\ell-1}\to0\) at
\(\pm\infty\), the primitive of \(e_n\) vanishing at \(-\infty\) is
\(G_n=\Phi-\phi\sum_{\mathcal M_r}\beta_{\boldsymbol m,n}\mathrm{He}_{d-1}\).

\emph{Parameters.} For \(|t|\le\sqrt n\) we have \(c_2t^2/n\le c_2\). By
concavity, \(\log(1+y)\ge y\log(1+c_2)/c_2\) for \(0\le y\le c_2\), so
\begin{equation}\label{eq:ew-gauss}
 |\psi_n(t)|\le e^{-c_3t^2}\quad(|t|\le\sqrt n),\qquad
 c_3=\tfrac12\log(1+c_2).
\end{equation}
Choose \(D\ge1\) with \(D^2\ge r+2\) and \(c_3D^2\ge(r+2)/2\). Choose \(A\)
with \(A\log2>2D^2+(r+1)/2+1\). Set \(T=D\sqrt{\log n}\), \(R=2T\), and
\(J=2\lceil A\log n/2\rceil\), which is even. Below, \(n_0\ge N_0\) and the
constants \(M\) depend only on \(r\), \(C_1\), \(c_2\), \(D\) and \(A\); they
are not explicit.

\emph{Step 1: the cumulant series on \(|z|\le R\).} Put
\(H(z)=\sum_{j=3}^J\kappa_{j,n}z^j/j!\) and
\(H_{\le}(z)=\sum_{j=3}^{r+2}\kappa_{j,n}z^j/j!\). We claim that for
\(n\ge n_0\) and \(|z|\le R\),
\begin{equation}\label{eq:ew-H}
 |H(z)-H_{\le}(z)|\le Mn^{-(r+1)/2}|z|^{r+3},\qquad
 |H_{\le}(z)|\le Mn^{-1/2}|z|^3,\qquad |H(z)|\le\tfrac12 .
\end{equation}
The term \(j=r+3\) is at most
\(e^{C_1(r+3)\log(r+4)}n^{-(r+1)/2}|z|^{r+3}\). For \(r+4\le j\le J\), use
\(|z|^j\le|z|^{r+3}R^{j-r-3}\) (as \(R\ge1\)) and \(1/j!\le1\). Since
\(j/(j-r-3)\le r+4\),
\[
 C_1j\log(j+1)+(j-r-3)\log R
 \le(j-r-3)\bigl[C_1(r+4)\log(J+1)+\log R\bigr]
 \le(j-r-3)\frac{\log n}{4},
\]
uniformly in \(r+4\le j\le J\). The last inequality holds for \(n\ge n_0\),
because \(J\) and \(R\) grow at most logarithmically, so the bracket is
\(O(\log\log n)\). The \(j\)-th term is therefore at most
\[
 n^{1-j/2+(j-r-3)/4}|z|^{r+3}=n^{-(r+1)/2}\,n^{-(j-r-3)/4}|z|^{r+3}.
\]
Summing the geometric series with ratio \(n^{-1/4}\) proves the first bound.
For \(3\le j\le r+2\),
\[
 |\kappa_{j,n}z^j/j!|\le e^{C_1j\log(j+1)}n^{-1/2}|z|^3
 (n^{-1/2}|z|)^{j-3}\le e^{C_1j\log(j+1)}n^{-1/2}|z|^3,
\]
since \(|z|\le R\le\sqrt n\). This proves the second bound. The third follows
because \(n^{-(r+1)/2}R^{r+3}\le n^{-1/2}R^3\to0\). This is the argument for
\eqref{cc:Hbound}, with the term \(j=r+3\) isolated in place of \(j=4\).

\emph{Steps 2 and 3: moments and comparison on \(|t|\le T\).} Put
\(\mathcal B(z)=\exp(z^2/2+H(z))\). Exactly as in the paragraphs `Moments' and
`Truncation' of the proof of Theorem~\ref{thm:edge1}, with the present \(R\)
and \(J\) and with \eqref{eq:ew-H} in place of \eqref{cc:Hbound}: the Taylor
coefficients of \(\mathcal B\) of degree at most \(J\) are
\(\E Z_n^m/m!\); \(M_{\mathcal B}=\max_{|z|=R}|\mathcal B(z)|\le
e^{R^2/2+1/2}\); \(\E|Z_n|^J/J!\le M_{\mathcal B}R^{-J}\), as \(J\) is even;
and for \(|t|\le T=R/2\),
\[
 |\psi_n(t)-\mathcal B(it)|\le\rho(t):=3e^{R^2/2+1/2}(|t|/R)^J .
\]
Since \(R^2/2=2D^2\log n\) and \(2^{-J}\le n^{-A\log2}\),
\[
 \int_{-T}^T\rho(t)\,dt\le6e^{1/2}T\,n^{2D^2-A\log2},\qquad
 \int_{-T}^T\rho(t)\,\frac{dt}{|t|}\le\frac{6e^{1/2}}{J}\,n^{2D^2-A\log2}.
\]
By the choice of \(A\), both are at most \(n^{-(r+1)/2}\) for \(n\ge n_0\).

\emph{Step 4: truncation of \(e^{H(it)}\).} For \(|t|\le T\),
\(\mathcal B(it)=e^{-t^2/2}e^{H(it)}\). Expanding
\(H_{\le}^l/l!\) by the multinomial formula gives
\(\sum_{l=0}^rH_{\le}(it)^l/l!=\sum_{|\boldsymbol m|\le r}
\beta_{\boldsymbol m,n}(it)^{d(\boldsymbol m)}\), where
\(|\boldsymbol m|=\sum_jm_j\). Since \(j-2\ge1\), \(w(\boldsymbol m)\ge
|\boldsymbol m|\). So every \(\boldsymbol m\in\mathcal M_r\) has
\(|\boldsymbol m|\le r\) and occurs in this sum. Hence
\(e^{H}-1-\sum_{\mathcal M_r}\beta_{\boldsymbol m,n}(it)^{d}\) is
\(\mathrm{I}+\mathrm{II}+\mathrm{III}\), where:
\begin{itemize}
\item \(\mathrm{I}=e^{H_{\le}}(e^{H-H_{\le}}-1)\). By \eqref{eq:ew-H} and
\(|e^w-1|\le2|w|\) for \(|w|\le1\), this is at most
\(2e^{1/2}Mn^{-(r+1)/2}|t|^{r+3}\). This is the cost of the omitted cumulants
\(j\ge r+3\).
\item \(\mathrm{II}=e^{H_{\le}}-\sum_{l\le r}H_{\le}^l/l!\). It is at most
\(|H_{\le}|^{r+1}e^{|H_{\le}|}/(r+1)!\le Mn^{-(r+1)/2}|t|^{3r+3}\).
\item \(\mathrm{III}\) is the sum of \(\beta_{\boldsymbol m,n}(it)^{d}\) over
the finitely many \(\boldsymbol m\) with \(|\boldsymbol m|\le r\) and
\(w(\boldsymbol m)\ge r+1\). By \eqref{cc:fact},
\(|\beta_{\boldsymbol m,n}|\le Mn^{-w(\boldsymbol m)/2}\le Mn^{-(r+1)/2}\),
and \(3\le d(\boldsymbol m)=w+2|\boldsymbol m|\le r^2+2r\).
\end{itemize}
With \(N_r=\max(3r+3,r^2+2r)\), therefore,
\begin{equation}\label{eq:ew-trunc}
 |\mathcal B(it)-\gamma_n(t)|\le M\,n^{-(r+1)/2}e^{-t^2/2}
 \bigl(|t|^3+|t|^{N_r}\bigr)\qquad(|t|\le T).
\end{equation}
The right side is integrable against \(dt\) and against \(dt/|t|\) over
\(\mathbb R\), with integrals \(O(n^{-(r+1)/2})\).

\emph{Step 5: \(|t|>T\).} By \eqref{eq:ew-gauss},
\(\int_{T<|t|\le\sqrt n}|\psi_n|\,dt\le\int_{|t|>T}e^{-c_3t^2}dt\le
Mn^{-c_3D^2}\le Mn^{-(r+2)/2}\). For \(|t|>\sqrt n\) and \(n\ge4\),
\[
 |\psi_n(t)|\le(1+c_2)^{-n/4}(1+c_2t^2/n)^{-n/4},\qquad
 \int_{\mathbb R}(1+c_2t^2/n)^{-n/4}dt\le\pi\sqrt{n/c_2},
\]
because \((1+y^2)^{-n/4}\le(1+y^2)^{-1}\). This part is exponentially small.
For \(\gamma_n\), \eqref{cc:fact} gives
\(|\gamma_n(t)|\le e^{-t^2/2}(1+M(|t|^3+|t|^{N_r}))\), so
\(\int_{|t|>T}|\gamma_n|\le MT^{N_r}e^{-T^2/2}\le M(\log n)^{N_r/2}n^{-(r+2)/2}\).
Since \(T\ge1\), these bounds also hold with \(dt/|t|\) in place of \(dt\).

\emph{Step 6: inversion.} For the density,
\(f_n(x)-e_n(x)=(2\pi)^{-1}\int e^{-itx}(\psi_n(t)-\gamma_n(t))\,dt\), since
both transforms are integrable. Hence, uniformly in \(x\),
\(|f_n(x)-e_n(x)|\le(2\pi)^{-1}\int|\psi_n-\gamma_n|\,dt\). Split at \(T\).
On \(|t|\le T\) use \(|\psi_n-\gamma_n|\le\rho+|\mathcal B(it)-\gamma_n|\) with
Steps~3 and~4; on \(|t|>T\) use Step~5. The result is \(O(n^{-(r+1)/2})\).

For the cdf, \(G_n\) has the derivative \(e_n\), with
\(\int|y|\,|e_n(y)|\,dy<\infty\), \(G_n(-\infty)=0\) and \(G_n(+\infty)=1\)
(as \(\int\phi\mathrm{He}_\ell=0\) for \(\ell\ge1\)), and \(\E|Z_n|<\infty\).
On \(|t|\le T\), \(|\psi_n-\gamma_n|\le\rho+|\mathcal B(it)-\gamma_n|\), and
both bounds are \(O(|t|^3)\) as \(t\to0\); with Step~5,
\(\int|\psi_n-\gamma_n|\,dt/|t|=O(n^{-(r+1)/2})\). Lemma~\ref{lem:edgeinv}
gives \(\sup_x|F_n(x)-G_n(x)|=O(n^{-(r+1)/2})\).
\end{proof}

Let \(K_3=\lim n^2\kappa_3(C_n)
=24\zeta(2)-48\zeta(3)+18\zeta(4)+48\zeta(5)-24\zeta(2)\zeta(3)\), and let
\(K_4\) be the constant of Theorem~\ref{thm:cum4}.

\begin{proposition}[second order]\label{cor:second}
Uniformly in \(x\in\mathbb R\),
\[
 F_n(x)=\Phi(x)-\phi(x)\Bigl[\frac{\kappa_{3,n}}6\mathrm{He}_2(x)
 +\frac{K_4}{24v^2n}\mathrm{He}_3(x)+\frac{K_3^2}{72v^3n}\mathrm{He}_5(x)\Bigr]
 +O(n^{-3/2}),
\]
with the exact third cumulant \(\kappa_{3,n}\) of \(Z_n\).
\end{proposition}

\begin{proof}
For \(r=2\), \(\mathcal M_2\) consists of \((m_3,m_4)=(1,0)\), \((0,1)\) and
\((2,0)\). These have \(\beta=\kappa_{3,n}/6\), \(\kappa_{4,n}/24\),
\(\kappa_{3,n}^2/72\) and \(d=3,4,6\). Theorem~\ref{thm:edgeworth} gives the
display with \(\kappa_{4,n}\) and \(\kappa_{3,n}^2\) in place of
\(K_4/(v^2n)\) and \(K_3^2/(v^3n)\).

By \cite[Theorem~7.1]{W05}, \(\operatorname{Var}(C_n)=vn^{-1}(1+O(n^{-1}))\);
Proposition~\ref{prop:rate} with \(p=2\) gives the same up to a power of
\(\log n\). With \(p=3,4\), Proposition~\ref{prop:rate} gives
\(\kappa_p(C_n)=n^{1-p}(K_p+O(n^{-1}(\log n)^{A}))\). Here
\(A=\max(A_2,A_3,A_4)\) and \(n\ge2\). Hence
\[
 \kappa_{4,n}=\frac{\kappa_4(C_n)}{\operatorname{Var}(C_n)^2}
 =\frac{K_4}{v^2n}+O\bigl(n^{-2}(\log n)^{A}\bigr),\qquad
 \kappa_{3,n}^2=\frac{K_3^2}{v^3n}+O\bigl(n^{-2}(\log n)^{A}\bigr).
\]
Since \(\phi \mathrm{He}_3\) and \(\phi \mathrm{He}_5\) are bounded, the replacement costs
\(O(n^{-2}(\log n)^{A})=O(n^{-3/2})\) uniformly in \(x\).
\end{proof}

\paragraph{Remark.}
The same argument gives
\(\kappa_{3,n}=K_3v^{-3/2}n^{-1/2}+O(n^{-3/2}(\log n)^{A})\). Replacing the
linear term \(\kappa_{3,n}\) by \(K_3/(v^{3/2}n^{1/2})\) in
Proposition~\ref{cor:second} is therefore proved only with the uniform error
\(O(n^{-3/2}(\log n)^{A})\). The numerical illustration in
Section~\ref{sec:rate} suggests that the logarithm is absent, but this is not
proved. Without the rate of Proposition~\ref{prop:rate}, the replacements of
\(\kappa_{4,n}\) and \(\kappa_{3,n}^2\) would cost only \(o(1/n)\).

\section{Large square assignments: low orders}\label{sec:squaresigns}

In this section $m=n=k=N$. We write $C_N=C_{N,N,N}$ for the cost of the
optimal perfect matching of an $N\times N$ matrix of independent unit-rate
exponential costs, and
\[
 a_p(N)=\frac{\kappa_p(C_N)}{p!},\qquad D_p(N)=a_p(N)^2-a_{p-1}(N)a_{p+1}(N).
\]
The square case is not covered by the theorems of Sections~\ref{sec:allk} and~\ref{key:sec}.
The limits $K_p=\lim_{N\to\infty}N^{p-1}\kappa_p(C_N)$ of
Proposition~\ref{prop:limits} give the sign of $D_p(N)$ for large $N$ at each
fixed order. We put
\[
 \beta_p=\frac{K_p}{p!}=\int_0^1[t^p]\{-\log(1-t\,h_*(u,t)/u)\}\,du,
 \qquad
 \Delta_p=\beta_{p-1}\beta_{p+1}-\beta_p^2 ,
\]
where the integral is \eqref{cc:Kp} divided by $p!$. These numbers $\beta_p$
are unrelated to the number $\beta$ of Section~\ref{key:sec} and to the
Edgeworth coefficients of Section~\ref{sec:edgeworth}.

\begin{theorem}\label{thm:squaresigns}
For each $p\in\{2,3,4,5\}$ there is an integer $N_0(p)$ such that
\[
 a_p(N)^2<a_{p-1}(N)\,a_{p+1}(N)\qquad\text{for all }N\ge N_0(p).
\]
The proof is computer-assisted. It gives no explicit value of $N_0(p)$, and
it says nothing about orders $p\ge6$.
\end{theorem}

The theorem follows from two statements. Lemma~\ref{lem:squarelimit} reduces
the sign of $D_p(N)$ for large $N$ to the sign of $\Delta_p$.
Proposition~\ref{prop:squarebox} encloses $\Delta_2,\dots,\Delta_5$.

\begin{lemma}\label{lem:squarelimit}
For every integer $p\ge2$,
\[
 \lim_{N\to\infty}N^{2p-2}D_p(N)=-\Delta_p .
\]
Hence, if $\Delta_p>0$, there is $N_0(p)$ with $D_p(N)<0$ for all $N\ge N_0(p)$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:limits}, for each fixed $j\ge1$ the limit
$\lim_{N\to\infty}N^{j-1}\kappa_j(C_N)=K_j$ exists, so
$N^{j-1}a_j(N)\to\beta_j$. For $j=1$ this is $a_1(N)=\E C_N\to\beta_1$. Since
$(p-2)+p=2(p-1)$,
\[
 N^{2p-2}D_p(N)=\big(N^{p-1}a_p(N)\big)^2
   -\big(N^{p-2}a_{p-1}(N)\big)\big(N^{p}a_{p+1}(N)\big)
 \longrightarrow\beta_p^2-\beta_{p-1}\beta_{p+1}=-\Delta_p .
\]
If $\Delta_p>0$, then $N^{2p-2}D_p(N)<-\Delta_p/2<0$ for all large $N$.
\end{proof}

The lemma uses only the existence of the three limits $\beta_{p-1}$,
$\beta_p$, $\beta_{p+1}$ of Proposition~\ref{prop:limits}. It gives no rate,
and so no explicit $N_0(p)$.

\begin{proposition}\label{prop:squarebox}
The numbers $\beta_1,\dots,\beta_6$ and $\Delta_2,\dots,\Delta_5$ lie in the
open intervals of Table~\ref{sq:table}. In particular
$\Delta_2,\Delta_3,\Delta_4,\Delta_5>0$.
\end{proposition}

\begin{table}[ht]
\centering
\begin{tabular}{@{}ccc@{\qquad}ccc@{}}
\toprule
$p$ & lower bound for $\beta_p$ & upper bound for $\beta_p$ &
$p$ & lower bound for $\Delta_p$ & upper bound for $\Delta_p$\\
\midrule
1 & 1.644934066848226 & 1.644934066848227 & & & \\
2 & 0.885754327377264 & 0.885754327377265 & 2 & 0.1965690507252 & 0.1965690507253\\
3 & 0.596455383207340 & 0.596455383207341 & 3 & 0.0438596577775 & 0.0438596577776\\
4 & 0.451161986549768 & 0.451161986549769 & 4 & 0.0134093831342 & 0.0134093831343\\
5 & 0.363743085149294 & 0.363743085149295 & 5 & 0.0053599321629 & 0.0053599321630\\
6 & 0.305143093303694 & 0.305143093303695 & & & \\
\bottomrule
\end{tabular}
\caption{Certified enclosures. The program prints integer bounds at scale
$10^{80}$ for $\beta_p$ and $10^{160}$ for $\Delta_p$; the digits shown are
those bounds rounded outward.}\label{sq:table}
\end{table}

Theorem~\ref{thm:squaresigns} follows from Lemma~\ref{lem:squarelimit} and
Proposition~\ref{prop:squarebox}. The rest of this section proves the
proposition. The computer-assisted part consists of two steps, carried out
by one program, \texttt{square\_signs.js}. The first step is an exact
reduction of each $\beta_p$, $p\le6$, to a rational combination of values
$\zeta(w)$ of convergent words. The second step evaluates these values in
interval arithmetic with directed rounding.

\subsection{The exact reduction}

We use the iterated integrals $H_w$, the forms $\omega_0,\omega_1$, the algebra
$\mathcal A$, the finite parts $\operatorname{fp}_0,\operatorname{fp}_1$ and the
regularised values $\operatorname{reg}$ of Subsection~\ref{ss:cum4-hpl}, with
Lemmas~\ref{lem:cum4-local}, \ref{lem:cum4-fp} and~\ref{lem:cum4-prim}.
Subsection~\ref{ss:cum4-eval} computes the coefficients $\mathcal L_{d,s}$ of
the solution of \eqref{cc:limit} for $d+s\le4$. The same argument holds for
$d+s\le6$, for the following reasons.
\begin{itemize}
\item The triangular order of the paragraph ``The equation used'' does not
 depend on $d+s$: at $z^dt^s$ the right side involves only coefficients
 $\mathcal L_{d',s'}$ with $d'+s'<d+s$, or with $d'+s'=d+s$ and $s'<s$, for
 every $(d,s)$.
\item The induction of the paragraph ``Each coefficient lies in $\mathcal A$''
 uses, for each $(d,s)$, only Lemmas~\ref{lem:cum4-fp} and~\ref{lem:cum4-prim}
 and the properties of $\mathcal L_{d,s}$ given by Proposition~\ref{prop:limits}
 ($\mathcal L_{d,s}=\int_0^uf_{d,s}$ with $\mathcal L_{d,s}(u)\to0$ as
 $u\to0$). Proposition~\ref{prop:limits} gives them for every $(d,s)$.
 So $\mathcal L_{d,s}=G_{d,s}-\operatorname{fp}_0(G_{d,s})$ for every $(d,s)$,
 where $G_{d,s}\in\mathcal A$ is the primitive of $f_{d,s}$ given by
 Lemma~\ref{lem:cum4-prim}.
\item The paragraph ``The integral'' is stated for every $p$: with
 $g_p=[t^p]\{-\log(1-th_*/u)\}$ and a primitive $G_p\in\mathcal A$,
 $\beta_p=K_p/p!=\operatorname{fp}_1(G_p)-\operatorname{fp}_0(G_p)$.
\end{itemize}
The integrand $g_p$ involves $\mathcal L_{1,0},\dots,\mathcal L_{1,p-1}$, and
$\mathcal L_{1,p-1}$ is preceded by all coefficients with $d+s\le p$. For
$p\le6$ these are the $21$ coefficients with $d\ge1$ and $d+s\le6$. By the
paragraph ``The algebra and finite parts'' of Subsection~\ref{ss:cum4-hpl},
$\operatorname{fp}_0(G_p)$ is rational and $\operatorname{fp}_1(G_p)$ is a
rational combination of values $\zeta(w)$ of convergent words $w$. So
\[
 \beta_p=r_p+\sum_wc_{p,w}\,\zeta(w),
\]
a finite sum with rational $c_{p,w}$ and a rational number $r_p$.

Taking a finite part discards the local terms with negative powers and with
positive powers of the logarithm. In each case where the program takes a
finite part, the function has a finite limit, by Proposition~\ref{prop:limits}
as above. So these terms vanish by Lemma~\ref{lem:cum4-fp}, and the program
does not need to check this separately.

The program stores elements of $\mathcal A$ as rational combinations of
$u^i(1-u)^jH_w$. It multiplies them by the shuffle. It reduces $u^i(1-u)^j$ by
the partial fractions $u^i(1-u)^j=u^i(1-u)^{j-1}-u^{i+1}(1-u)^{j-1}$ ($j>0$),
$u^i(1-u)^j=u^{i-1}(1-u)^j-u^{i-1}(1-u)^{j+1}$ ($i>0>j$) and
$u^i(1-u)^j=u^{i+1}(1-u)^j+u^i(1-u)^{j+1}$ ($i,j<0$), and it forms primitives by
the rules in the proof of Lemma~\ref{lem:cum4-prim}. The finite part of
$u^i(1-u)^jH_w$ at $1$ is $\sum_{l=0}^{-j}\binom il(-1)^lc_{-j-l}$, where
$c_n$ is the coefficient of $(1-u)^n(\log(1-u))^0$ in the local form of $H_w$
at $1$; it is zero for $j>0$. The constants $\operatorname{reg}(w)$ are reduced
to convergent words by the two steps of Subsection~\ref{ss:cum4-hpl}. The local
forms are carried to the power $12$, and the program stops with an error if a
higher power is needed. It never does. For $p=1$ the program uses
$\beta_1=\zeta(2)=\zeta(01)$. For $2\le p\le6$ it performs the reduction
above. All arithmetic in this step is exact rational arithmetic. The finite
parts at $0$ of the primitives $G_p$ are zero, and $\operatorname{fp}_1(G_p)$
has no rational constant term, so $r_p=0$. The values obtained
for $p\le4$ agree with $K_2=4\zeta(2)-4\zeta(3)$, with the constant of
Theorem~\ref{thm:cum3} and with Theorem~\ref{thm:cum4}, each divided by $p!$.
This agreement is used as a check, not as an input.

\subsection{Interval evaluation}

For a word $y=y_1\cdots y_j$, $\tau(y)=(1-y_j)(1-y_{j-1})\cdots(1-y_1)$ is the
word read backwards with the letters exchanged, as in
Subsection~\ref{ss:cum4-hpl}.

\begin{lemma}\label{lem:sqsplit}
If $w$ is convergent, then
\begin{equation}\label{sq:split}
 \zeta(w)=\sum_{w=yz}H_{\tau(y)}(\tfrac12)\,H_{z}(\tfrac12),
\end{equation}
summed over the $|w|+1$ factorizations of $w$ into a prefix $y$ and a suffix $z$.
Every nonempty word $\tau(y)$ and $z$ in \eqref{sq:split} ends with $1$. Every
factor is a positive number, given by the nested series of the paragraph
``Series and values at one'' of Subsection~\ref{ss:cum4-hpl} at $u=\frac12$.
\end{lemma}

\begin{proof}
Let $n=|w|$. For a convergent word, and for a word ending with $1$ at a point
$x<1$, repeated use of the definition gives
$H_w(x)=\int_{x>t_1>\cdots>t_n>0}\prod_i\omega_{w_i}(t_i)\,dt$ with a positive
integrand. For $x=1$ the left side is $\zeta(w)$. Split the simplex for $x=1$
according to the number $j$ of coordinates larger than $\frac12$. By Tonelli's
theorem,
\[
 \zeta(w)=\sum_{j=0}^{n}\Big(\int_{1>t_1>\cdots>t_j>\frac12}\prod_{i\le j}\omega_{w_i}(t_i)\Big)
   \Big(\int_{\frac12>t_{j+1}>\cdots>t_n>0}\prod_{i>j}\omega_{w_i}(t_i)\Big).
\]
The second factor is $H_z(\frac12)$ with $z=w_{j+1}\cdots w_n$. In the first,
put $s_i=1-t_i$. Then $\omega_a(1-s)=\omega_{1-a}(s)$ and the order reverses to
$\frac12>s_j>\cdots>s_1>0$. So the first factor is $H_{\tau(y)}(\frac12)$ with
$y=w_1\cdots w_j$. The change of variables has Jacobian of absolute value
one, so no sign appears. Since $w$ begins with $0$, $\tau(y)$ ends with $1$.
Since $w$ ends with $1$, so does $z$.
\end{proof}

Each $\zeta(w)$ is evaluated by \eqref{sq:split}. Let $y=0^{a_1-1}1\cdots0^{a_d-1}1$
end with $1$, with depth $d$. Then
$H_y(\frac12)=\sum_{n_1>\cdots>n_d\ge1}2^{-n_1}n_1^{-a_1}\cdots n_d^{-a_d}$. Its
$n_1$-th outer term is $2^{-n_1}n_1^{-a_1}$ times a sum over
$n_1>n_2>\cdots>n_d\ge1$ of terms at most one. There are at most $n_1^{d-1}$
such terms, so the outer term is at most $n_1^{d-1}2^{-n_1}$. The program sums
the outer terms with $n_1\le192$. For $n\ge193$ the ratio of consecutive
majorants is
\[
 \frac{(n+1)^{d-1}2^{-n-1}}{n^{d-1}2^{-n}}\le\frac{194^{d-1}}{2\cdot193^{d-1}}\le\frac34 .
\]
The program verifies the last inequality, $2\cdot194^{d-1}\le3\cdot193^{d-1}$,
in integers for every depth that occurs. So the tail after $192$ terms lies in
$[0,\,4\cdot193^{d-1}2^{-193}]$. All quantities are integers at scale $10^{80}$.
The inner sums and the outer sum are accumulated with every division rounded
down for the lower bound and up for the upper bound. All terms are positive,
so these are a lower and an upper bound for the truncated sum, and the tail
bound is added to the upper bound. The products in \eqref{sq:split} multiply
positive lower bounds rounded down and positive upper bounds rounded up. In
the rational combination for $\beta_p$, a negative coefficient multiplies the
upper bound into the lower sum and the lower bound into the upper sum. Each
product is rounded outward. This gives integers $\ell_p<\beta_p10^{80}<h_p$.
All lower bounds are positive. Hence
\[
 \ell_{p-1}\ell_{p+1}-h_p^2<\Delta_p\,10^{160}<h_{p-1}h_{p+1}-\ell_p^2 ,
\]
computed exactly in integers. The program stops with an error unless the left
side is positive. It prints the integers from which Table~\ref{sq:table} was
rounded outward. This proves Proposition~\ref{prop:squarebox}.

\paragraph{Programs.}
The certificate is \texttt{square\_signs.js}. It runs in about $45$ seconds
under Node.js and needs no input. Its output file \texttt{square\_signs.out}
contains the twelve integers for $\beta_1,\dots,\beta_6$ at scale $10^{80}$ and
the eight integers for $\Delta_2,\dots,\Delta_5$ at scale $10^{160}$. A separate
program, \texttt{square\_signs\_check.py}, is not part of the proof. It needs
Python~3 with numpy, scipy and mpmath, and runs in about $90$ seconds. It reads
that output and checks three things. First, the closed forms for
$\beta_1,\dots,\beta_4$ lie in the boxes. Second, a floating-point solution of
\eqref{cc:limit} gives $\beta_1,\dots,\beta_6$ within $10^{-7}$ of the boxes.
Here a Taylor series at $u=0$ is computed by Picard iteration and summed on
$[0,\frac12]$, and an ODE in $-\log(1-u)$ for the rescaled coefficients
$(1-u)^{d-1}\mathcal L_{d,s}$ covers $[\frac12,1)$; the observed differences are
below $5\cdot10^{-11}$. Third, the exact recurrence for $C_N$, evaluated in
$90$-digit arithmetic, gives $D_p(N)<0$ for $p=2,\dots,5$ and $N=1,\dots,200$.

\paragraph{Finite sizes.}
The third check is a computation, not a proof. At every size $N\le200$ it
finds $D_p(N)<0$ for $p=2,3,4,5$. At $N=200$ the scaled values
$-N^{2p-2}D_p(N)$ are $0.193924$, $0.043906$, $0.013346$ and $0.005342$ for
$p=2,3,4,5$, to be compared with the values of $\Delta_p$ in
Table~\ref{sq:table}. Theorem~\ref{thm:squaresigns} asserts the inequality only
for $N\ge N_0(p)$, with $N_0(p)$ not explicit.

\section{A Gamma mixture for perfect matchings}\label{sec:mixture}
In this section $m=n=k$. Write $C_k=C_{k,k,k}$ for the minimum cost of a perfect matching in a $k$ by $k$ matrix $(w_{ij})$ of independent unit-rate exponentials, and $F_{k,k,k}(t)=\E e^{tC_k}$. The distribution of $C_k$ has a representation that does not come from the recurrence of \cite{W26}. It uses the description of an optimal assignment by dual variables (potentials) in the form of shortest-path distances, and the exact change of variables to rooted shortest-path potentials of Mordant \cite[Lemma~2.1 and Proposition~2.3]{M26}, here for exponential instead of uniform costs.

\begin{proposition}\label{prop:mixture}
Let $k\ge1$. There is a probability measure $\mu_k$ on $[k,\infty)$ such that
\[
 F_{k,k,k}(t)=\int_{[k,\infty)}\Big(\frac{\lambda}{\lambda-t}\Big)^{2k-1}d\mu_k(\lambda)
 \qquad\text{for every complex $t$ with $\Re t<k$.}
\]
Equivalently, $C_k$ has the law of $G/\Lambda$, where $G$ has the Gamma distribution of shape $2k-1$ and rate one, and $\Lambda\ge k$ is independent of $G$ with law $\mu_k$.
\end{proposition}

\begin{proof}
\emph{Reduction to the identity.} For a permutation $\sigma$ of $\{1,\dots,k\}$ let $\mathcal D_\sigma$ be the event that $\sigma$ is an optimal assignment. The law of the matrix is invariant under permutations of the columns, and such a permutation does not change $C_k$. Hence $\PP(C_k\in A,\,\mathcal D_\sigma)$ does not depend on $\sigma$. Two distinct permutations have equal cost only on a null set, so the events $\mathcal D_\sigma$ cover the sample space and overlap only in a null set. Therefore
\begin{equation}\label{eq:mix-red}
 \PP(C_k\in A)=k!\,\PP(C_k\in A,\,\mathcal D)\qquad\text{for every Borel set }A,
\end{equation}
where $\mathcal D=\mathcal D_{\mathrm{id}}$ is the event that the diagonal is optimal.

\emph{Optimality as a cycle condition.} Write $x_i=w_{ii}$ and $y_{ij}=w_{ij}$ for $i\ne j$. On the complete directed graph with vertex set $\{1,\dots,k\}$ give the edge $i\to j$ ($i\ne j$) the weight $y_{ij}-x_i$. A permutation $\sigma$ is a disjoint union of directed cycles $i\to\sigma(i)$, and the cost of $\sigma$ minus the cost of the identity equals the sum of the weights of these cycles, because every vertex $i$ moved by $\sigma$ contributes $y_{i\sigma(i)}-x_i$. Conversely, every simple directed cycle is the cycle of the permutation that moves exactly its vertices along it. Since the weight of a closed walk is a sum of weights of simple cycles, $\mathcal D$ holds exactly when no directed cycle has negative weight. Apart from a null set, no directed cycle has weight zero and no two distinct directed paths with the same endpoints have equal weight. Indeed each such equality is a nontrivial linear equation in the independent continuous variables $x_i,y_{ij}$, because two distinct edge sets differ in at least one variable $y_{ij}$. We discard this null set.

\emph{Shortest-path potentials.} On $\mathcal D$ let $u_j$ be the minimum weight of a directed path from $1$ to $j$, with $u_1=0$. This is finite, and shortest walks are simple paths, because there is no negative cycle. By the uniqueness above, the shortest path to each vertex is unique. Its initial segments are shortest paths, so the last edges of these paths form a spanning arborescence $T$ rooted at $1$ (a tree in which every vertex other than $1$ has exactly one incoming edge). Put
\[
 a_{ij}=x_i+u_j-u_i\qquad(i\ne j).
\]
Bellman's inequalities $u_j\le u_i+y_{ij}-x_i$ hold for every edge, with equality on the edges of $T$. That is, $y_{ij}=a_{ij}$ for $ij\in T$ and $y_{ij}\ge a_{ij}$ for $ij\notin T$. The inequality off $T$ is strict, since equality would give a second shortest path or a directed cycle of weight zero. As $y_{ij}\ge0$, we get $a_{ij}\ge0$ on $T$ and $y_{ij}>(a_{ij})_+$ off $T$, apart from a further null set.

\emph{The converse.} Fix an arborescence $T$ rooted at $1$. Take $x\in(0,\infty)^k$ and $u\in\mathbb R^k$ with $u_1=0$ and $a_{ij}\ge0$ for $ij\in T$. Set $y_{ij}=a_{ij}$ for $ij\in T$ and choose $y_{ij}>(a_{ij})_+$ for $ij\notin T$. The reduced weights $y_{ij}-a_{ij}$ are then nonnegative and vanish exactly on $T$. Along a directed cycle the terms $u_j-u_i$ cancel, so the weight of the cycle equals the sum of its reduced weights. An arborescence contains no directed cycle, so every directed cycle uses an edge outside $T$, and its weight is positive; hence the diagonal is optimal. Along a directed path from $1$ to $j$ the weight equals $u_j$ plus the sum of its reduced weights. So every such path has weight at least $u_j$, the path in $T$ has weight exactly $u_j$, and every other path has larger weight. Hence $u$ is the vector of shortest distances and $T$ is the shortest-path arborescence. Consequently, up to null sets, the map $(x,y)\mapsto(x,u,(y_{ij})_{ij\notin T})$ is a bijection from $\mathcal D\cap\{\text{the arborescence is }T\}$ onto
\[
 R_T=\{x\in(0,\infty)^k,\ u_1=0,\ a_{ij}\ge0\ (ij\in T),\ y_{ij}>(a_{ij})_+\ (ij\notin T)\}.
\]
For fixed $x$, the map from the $k-1$ tree values $(y_{ij})_{ij\in T}$ to $(u_2,\dots,u_k)$ is $u_j=u_{q(j)}+y_{q(j)j}-x_{q(j)}$, where $q(j)$ is the parent of $j$ in $T$. Listing the vertices so that each parent precedes its children, this map is affine with a unit triangular matrix. Its Jacobian is one.

\emph{The density.} The joint density of the matrix is $\exp(-\sum_{i,j}w_{ij})$. Under the bijection, the tree entries equal $a_{ij}=(a_{ij})_+$, and integrating each non-tree entry over $y_{ij}>(a_{ij})_+$ gives the factor $e^{-(a_{ij})_+}$. Hence $(x,u_2,\dots,u_k)$ has density
\[
 \mathbf 1\{a_{ij}\ge0\text{ for all }ij\in T\}\exp\Big(-\sum_i x_i-\sum_{i\ne j}(a_{ij})_+\Big)
\]
on $\mathcal D\cap\{\text{the arborescence is }T\}$. Several arborescences can satisfy the indicator for the same $(x,u)$, and all of them carry the same exponential. Summing over $T$, the density of $(x,u_2,\dots,u_k)$ on $\mathcal D$ is
\[
 \mathcal N(x,u)\exp\Big(-\sum_i x_i-\sum_{i\ne j}(a_{ij})_+\Big),
\]
where $\mathcal N(x,u)$ is the number of arborescences rooted at $1$ all of whose edges satisfy $a_{ij}\ge0$. Next,
\[
 \sum_{i\ne j}a_{ij}=(k-1)\sum_i x_i+\sum_{i\ne j}(u_j-u_i)=(k-1)\sum_i x_i,
\]
and $a_+=a+(-a)_+$ for real $a$. Therefore the exponent equals
\[
 -k\sum_i x_i-\sum_{i\ne j}(u_i-u_j-x_i)_+ .
\]

\emph{Scaling.} On $\mathcal D$ the cost is $C_k=r:=\sum_i x_i$. Write $x=rp$ with $p$ in the unit simplex, in the coordinates $p_1,\dots,p_{k-1}$, and $u=rv$ with $v_1=0$. The first change has Jacobian $r^{k-1}$ and the second $r^{k-1}$. The count $\mathcal N$ depends only on the signs of the $a_{ij}$, so $\mathcal N(x,u)=\mathcal N(p,v)$, and the exponent becomes $-r(k+\eta(p,v))$ with
\[
 \eta(p,v)=\sum_{i\ne j}(v_i-v_j-p_i)_+\ \ge0 .
\]
By \eqref{eq:mix-red}, $C_k$ has density
\begin{equation}\label{eq:mix-density}
 \rho_k(r)=k!\int \mathcal N(p,v)\,r^{2k-2}e^{-r(k+\eta(p,v))}\,dp\,dv\qquad(r>0),
\end{equation}
the integral being over the open simplex in $p$ and over $v\in\{0\}\times\mathbb R^{k-1}$.

\emph{Gamma integration.} For real $t<k$ the integrand $e^{tr}\rho_k(r)$ is nonnegative. By Tonelli's theorem and $\int_0^\infty r^{2k-2}e^{-r(\lambda-t)}dr=(2k-2)!\,(\lambda-t)^{-(2k-1)}$,
\[
 F_{k,k,k}(t)=\int k!\,(2k-2)!\,\mathcal N(p,v)\,(k+\eta)^{-(2k-1)}\Big(\frac{k+\eta}{k+\eta-t}\Big)^{2k-1}dp\,dv .
\]
Let $\mu_k$ be the image of the measure $k!\,(2k-2)!\,\mathcal N(p,v)(k+\eta(p,v))^{-(2k-1)}\,dp\,dv$ under $(p,v)\mapsto k+\eta(p,v)$. It is carried by $[k,\infty)$, and $t=0$ gives $\mu_k([k,\infty))=F_{k,k,k}(0)=1$. This proves the formula for real $t<k$. For complex $t$ with $\Re t<k$ we have $|e^{tr}|=e^{r\Re t}$, so the integrals above converge absolutely, and Fubini's theorem gives the same identity. Finally, a Gamma variable of shape $2k-1$ and rate $\lambda$ has moment generating function $(\lambda/(\lambda-t))^{2k-1}$, which gives the equivalent form.
\end{proof}

\begin{corollary}\label{cor:wedge}
Let $k\ge2$, $t\in\mathbb C$ and $z=t/k\ne1$. If $|\arg(1-z)|<\pi/(2k-1)$, with the principal argument, then $F_{k,k,k}(t)\ne0$. (For $k=1$, $F_{1,1,1}(t)=1/(1-t)$ has no zeros in $\Re t<1$.)
\end{corollary}

\begin{proof}
Since $k\ge2$, we have $|\arg(1-z)|<\pi/3<\pi/2$, so $\Re(1-z)>0$, hence $\Re t<k$ and Proposition~\ref{prop:mixture} applies. Write $\theta=\arg(1-z)$ and $s=k/\lambda\in(0,1]$ for $\lambda\ge k$. Then $\lambda/(\lambda-t)=(1-sz)^{-1}$. The point $1-sz=(1-s)\cdot1+s(1-z)$ lies on the segment from $1$ to $1-z$. Both endpoints lie in the closed sector between the rays of angle $0$ and $\theta$, which has opening $|\theta|<\pi/2$ and is convex. Since $\Re(1-sz)=(1-s)+s\Re(1-z)>0$, we have $1-sz\ne0$, and $\arg(1-sz)$ lies in the closed interval between $0$ and $\theta$. It follows that $(1-sz)^{-(2k-1)}$ is nonzero, with argument in the closed interval $J$ between $0$ and $-(2k-1)\theta$, of length $(2k-1)|\theta|<\pi$. Let $\varphi$ be the midpoint of $J$. Then $\Re\big(e^{-i\varphi}(1-sz)^{-(2k-1)}\big)>0$ for every $\lambda\ge k$. Integrating against the probability measure $\mu_k$ gives $\Re\big(e^{-i\varphi}F_{k,k,k}(t)\big)>0$.
\end{proof}

\noindent Corollary~\ref{cor:wedge} is not new. The notes \cite{TM26} state the same wedge, $|\arg(1-kt/(mn))|<\pi/(2k-1)$, for every rectangle and every $k$, from a positive mixture of at most $2k-1$ exponential factors with rates at least $mn/k$ and the same rotation into a half-plane; Corollary~\ref{cor:wedge} is its square case.

\paragraph{Sharpness for the class.}
Corollary~\ref{cor:wedge} uses only that $\mu_k$ is a probability measure on $[k,\infty)$, and for that class and $k\ge2$ the angle cannot be enlarged. Put $\alpha=2k-1$, fix $c>0$, and let $\mu=(\delta_k+c\,\delta_\Lambda)/(1+c)$. As $\Lambda\to\infty$, the corresponding transform $\big((1-z)^{-\alpha}+c(1-zk/\Lambda)^{-\alpha}\big)/(1+c)$ converges, locally uniformly on $\Re z<1$, to $\big((1-z)^{-\alpha}+c\big)/(1+c)$. This limit vanishes at $1-z=c^{-1/\alpha}e^{\pm i\pi/\alpha}$, on the boundary rays $|\arg(1-z)|=\pi/\alpha$; since $\alpha\ge3$, these points satisfy $\Re z<1$. By Hurwitz's theorem, for every $\delta>0$ some such mixture has a zero with $|\arg(1-z)|<\pi/(2k-1)+\delta$.

\paragraph{Larger shapes.}
Let $\alpha>\alpha'>0$. If $G_\alpha$ has the Gamma distribution of shape $\alpha$ and rate one, and $B$ has the Beta$(\alpha',\alpha-\alpha')$ distribution and is independent of $G_\alpha$, then $BG_\alpha$ has the Gamma distribution of shape $\alpha'$ and rate one. Take $\alpha'=2k-1$, with $G_\alpha$, $B$ and $\Lambda$ independent. Then $G/\Lambda$ in Proposition~\ref{prop:mixture} has the law of $G_\alpha/(\Lambda/B)$, where $\Lambda/B\ge\Lambda\ge k$ is independent of $G_\alpha$. So Proposition~\ref{prop:mixture} implies the same representation with any real shape $\alpha\ge2k-1$ and rates at least $k$. A larger shape gives a narrower wedge $\pi/\alpha$ in the argument of Corollary~\ref{cor:wedge}, so the shape $2k-1$ gives the widest one.

\paragraph{Size two.}
For $k=2$ there is one arborescence, $1\to2$. With $p=(p_1,1-p_1)$ and $v=(0,v_2)$ we have $\mathcal N=\mathbf 1\{v_2\ge-p_1\}$, and $\eta=0$ for $-p_1\le v_2\le p_2$ and $\eta=v_2-p_2$ for $v_2>p_2$. The weight $k!\,(2k-2)!=4$ then gives
\[
 \mu_2=\tfrac12\,\delta_2+4\lambda^{-3}\,d\lambda\quad\text{on }(2,\infty),
\]
of total mass $\tfrac12+\tfrac12=1$, and
\[
 F_{2,2,2}(t)=\frac12\Big(\frac{2}{2-t}\Big)^3+4\int_2^\infty\frac{d\lambda}{(\lambda-t)^3}
 =\frac{4}{(2-t)^3}+\frac{2}{(2-t)^2}=\frac{8-2t}{(2-t)^3}.
\]
This agrees with the direct computation. $C_2$ is the minimum of two independent Gamma variables of shape two and rate one, so $\PP(C_2>x)=(1+x)^2e^{-2x}$, its density is $(2x+2x^2)e^{-2x}$, and its transform is $2(2-t)^{-2}+4(2-t)^{-3}$. The only zero, $t=4$, has $z=2$ and lies outside the wedge of Corollary~\ref{cor:wedge}.

\paragraph{The atom at the smallest rate.}
For every $k$ the measure $\mu_k$ has an atom at $\lambda=k$. The set where $\eta=0$, that is $v_i-v_j\le p_i$ for all $i\ne j$, contains a neighbourhood of every point with $v=0$ and $p$ in the open simplex. On this set all $a_{ij}$ are nonnegative, so $\mathcal N$ equals the number $k^{k-2}$ of arborescences rooted at $1$ in the complete directed graph. The atom therefore has mass $k!\,(2k-2)!\,k^{-(2k-1)}k^{k-2}$ times the volume of $\{\eta=0\}$, which is positive. For $k=2$ the mass is $\tfrac12$. In particular the bound $\lambda\ge k$ on the rates cannot be raised.

\paragraph{What the representation does not give.}
In the variable $z=t/k$ the wedge of Corollary~\ref{cor:wedge} is the cone with vertex $z=1$, opening towards the negative real axis, with half-angle $\pi/(2k-1)$. Inside the unit disk it contains the segment $[-1,1)$. Its points on the unit circle are the $e^{i\phi}$ with $|\phi|>\pi(2k-3)/(2k-1)$. It shrinks to the ray $(-\infty,1)$ as $k$ grows. It does not contain the zero-free disk of radius $mn/k=k$ in $t$ conjectured in \cite[Conjecture~11]{W26}, and Corollary~\ref{cor:wedge} proves no case of that conjecture. The representation also gives no information on the signs of the cumulants or on the log-convexity studied in this paper. A mixture of the form in Proposition~\ref{prop:mixture} can have negative cumulants. For example, let $k\in\{2,3\}$, so that the shape $5$ is at least $2k-1$ and the remark on larger shapes applies. If $G$ has shape $5$ and $\Lambda$ takes the values $k$ and $10k$ with probability $\tfrac12$ each, then $\kappa_5(G/\Lambda)<0$ and $\kappa_6(G/\Lambda)<0$. This follows from the exact moments $\E(G/\Lambda)^j=\frac{(j+4)!}{4!}\E\Lambda^{-j}$.

\paragraph{An exact moment test.}
If $C_k$ has the law of $G/\Lambda$ with $G$ of shape $\alpha$ and $\Lambda\ge k$ independent, then $m_j=\E C_k^j\,\Gamma(\alpha)/\Gamma(\alpha+j)$ is the $j$-th moment of $1/\Lambda\in(0,1/k]$. So the Hankel matrices $(m_{i+j})$, $(m_{i+j+1})$, $(m_{i+j}/k-m_{i+j+1})$ and $(m_{i+j+1}/k-m_{i+j+2})$ are positive semidefinite (the fourth family follows from the first three; it is kept as a further check), and all their leading principal minors are nonnegative. The moments $\E C_k^j$ are rational and follow exactly from the recurrence of \cite{W26}. In exact rational arithmetic, with moments up to order $20$ and matrices up to order $10$, all these minors are positive for $\alpha=2k-1$ and $2\le k\le8$, as Proposition~\ref{prop:mixture} requires. For $\alpha=2k-2$ and each $k$ with $2\le k\le7$, one of these leading minors is negative. Hence for $2\le k\le7$, $C_k$ is not a mixture of Gamma distributions of shape $2k-2$ with rates at least $k$. The computation is in the program \texttt{gamma\_mixture\_checks.py}, which also verifies the identity for $k=2$ and the cumulant example above. The program \texttt{gamma\_mixture\_k3\_simulation.py} evaluates \eqref{eq:mix-density} for $k=3$ by Monte Carlo integration with a fixed seed and compares the resulting transform with the exact one at several real and complex points. It is an illustration only and is not part of the proof.

\paragraph{Relation to the literature.}
The first part of the proof (the reduction to the diagonal with the factor $k!$, optimality as the absence of negative cycles, the charts given by shortest-path potentials and arborescences with Jacobian one, and the sum over arborescences) follows Mordant \cite[Section~2]{M26}, with the root fixed at the vertex $1$. For uniform costs Mordant obtains in this way an exact finite-$n$ density of the diagonal costs and the potentials, and uses it to prove a central limit theorem for $C_n$. For exponential costs the non-tree entries integrate to $e^{-(a_{ij})_+}$, and the identity $\sum_{i\ne j}a_{ij}=(k-1)\sum_ix_i$ together with the scaling in $r$ then gives the Gamma mixture of Proposition~\ref{prop:mixture}. For every rectangle the notes \cite{TM26} give a different positive mixture, of at most $2k-1$ exponential factors whose rates are at least $mn/k$ but not common, and from it the wedge of Corollary~\ref{cor:wedge}.

\section{Discussion}
A general reason to expect late-order log-convexity is visible from the rational factorization. If the positive pole of smallest modulus $R$ has multiplicity $d$, and all other poles and all zeros lie strictly farther away, then $a_p=dR^{-p}(1+O(\rho^p))/p$ for some $\rho<1$. Consequently
\[
 D_p\sim-\frac{d^2R^{-2p}}{p^2(p^2-1)}.
\]
Indeed the relative error of the $R^{-2p}/p^2$ leading products is geometric, whereas the strict sign margin is only polynomially small. This fixed-instance observation alone does not give uniform control as the dimensions vary, and an open zero-free disk does not by itself exclude zeros on its boundary. The proofs for sizes three, seven, eight and nine address those gaps separately. Theorem~\ref{thm:allk} gives uniform control for every size when one side of the rectangle is long enough, and Theorem~\ref{key:thm} lowers the order of the length needed, with a constant that is not numerical; Theorem~\ref{nar:thm} lowers it further to $k^{5/2}$ for every shape and to $k^{9/4}$ when $\min(m,n)=k$; Theorem~\ref{rat:thm} makes it linear in $k$ when $\min(m,n)/k$ stays in a fixed compact subinterval of $(1,\infty)$, and Theorem~\ref{wid:main} lowers $k^2$ to $k\log(k+1)$ when $\min(m,n)\ge2k$; whether the logarithm is needed is not known, and for $k\le\min(m,n)<2k$ the widths of Theorems~\ref{key:thm}, \ref{rat:thm} and~\ref{nar:thm} remain. Theorem~\ref{thm:cum3} is of a different kind: it concerns the single order three on the square, where Theorem~\ref{thm:allk} does not apply. Theorem~\ref{thm:cum4} gives the limit at order four in the same way. Sections~\ref{sec:connected} and~\ref{sec:edgeall} treat all orders on the square at once, but only their sizes, their limits, the rate of these limits and the resulting Edgeworth expansions. Theorem~\ref{thm:squaresigns} uses these limits for the signs of the determinants $D_p$ on the square, but only for $p=2,\dots,5$ and only for all sufficiently large sizes, with no explicit size; the inequality on the square at every order, or at every size, is not proved here. Proposition~\ref{prop:mixture} represents the square cost in a different way; it does not imply log-convexity.

\section{How this work was carried out}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, Astra~6.2 (OpenAI) and Claude Fable~5.2 (Anthropic), under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the AI systems were used to derive and check the proofs, to write the programs, to run the computations and to draft the text. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} \emph{Proved in the text:} Propositions~\ref{clk:transfer} and~\ref{clk:clock}, Lemma~\ref{clk:table}, Theorem~\ref{thm:allk}, Corollary~\ref{cor:positive} for $\max(m,n)\ge1000k^3$ and $\max(m,n)\ge1000k^2$, and Theorems~\ref{key:thm}, \ref{rat:thm}, \ref{wid:main} and~\ref{nar:thm}, in full, with the positivity of all cumulants in their ranges, with no computer assistance (programs check the recurrence against W\"astlund's recurrences, the operator bounds and the numerical constants of Section~\ref{sec:allk}, and evaluate the quantities bounded in Section~\ref{key:sec}; no step of the proofs rests on them); Theorem~\ref{thm:cum3}, in full, with no computer assistance (the programs for the third cumulant check its finite formula and its integrals and tabulate the remainder; no step of the proof rests on them); Theorem~\ref{thm:cumbound}, Propositions~\ref{prop:limits} and~\ref{prop:fact}, Theorem~\ref{thm:edge1} and Proposition~\ref{cor:dist}, in full, with no computer assistance (the programs of Section~\ref{sec:connected} check the connected identity, tabulate cumulants, solve the limit equation numerically, evaluate the constants and simulate the distances; no step of the proofs rests on them); Proposition~\ref{prop:rate}, Theorem~\ref{thm:edgeworth} and Proposition~\ref{cor:second}, in full, with no computer assistance (the program of Subsection~\ref{sec:rate} tabulates the remainders; no step of the proofs rests on it; the constant $K_4$ in Proposition~\ref{cor:second} is the value of Theorem~\ref{thm:cum4}); Lemma~\ref{lem:squarelimit}; Proposition~\ref{prop:mixture} and Corollary~\ref{cor:wedge} (the wedge was stated earlier in \cite{TM26}), in full, with no computer assistance (a program checks the case $k=2$ and the cumulant example of Section~\ref{sec:mixture}, and a simulation illustrates the case $k=3$; no step of the proofs rests on them); for Theorem~\ref{thm:cum4}, the setting up of the iterated integrals, the justification of each finite part, the duality merge, the reductions to ordinary zeta values and the checking of Table~\ref{tab:cum4-cert}; Theorem~\ref{thm:main} for $k=1$ and $k=2$, and for $k=3$ the reduction to finitely many orders (zero separation, the sign bound and the three tail thresholds, whose integer tests are checked by a program); for $k=7$ and $k=8$ the general steps (the bound \eqref{eq:rouche7} given the nested identity, the sign bound, the criterion for a zero-free disk and the formula for $b_p$); for $k=9$ the arguments that turn the certified facts into the theorem (Lemmas~\ref{lem:counts9}, \ref{lem:bulkzero9} and~\ref{lem:edgezeros9} given the certified circles, cuts and identities, the bounds of Lemmas~\ref{lem:absorb9} and~\ref{lem:perturb9}, the passage from the orders $54$ and $116$ to all larger orders in Proposition~\ref{prop:tails9}, the Schur--Cohn criterion and the formal expansion of $b_p$); Corollary~\ref{cor:positive} for $k\le3$ and $k=7,8,9$, given Theorems~\ref{thm:main} and~\ref{thm:seven}, which are computer-assisted for $k=3,7,8,9$. \emph{Computer-assisted:} for $k=3$, the identity between the rational form \eqref{eq:F3} and the published recurrence (exact symbolic computation), the orders $2\le p\le110$ on the $276$ rectangles with $3\le m\le n\le25$ (exact integer arithmetic), and the orders $2\le p\le23$ for $n\ge26$ (two interval certificates with directed rounding). For $k=7$ and $k=8$, every step that is specific to the size: the numerators $P_7$ and $P_8$ (for each, two exact computations that agree), the nested identities \eqref{eq:nested} and \eqref{eq:nested8}, the zero-free radii, the tail starts and the orders below them (exact integer arithmetic on the $1{,}711$ and $1{,}653$ rectangles with $n\le64$, one interval certificate with directed rounding for $n\ge64$ in each case). For $k=9$: the numerator $P_9$ (computed in two ways that agree, with the case $m=9$ computed separately), the identities of Lemma~\ref{lem:axis9}, the absence of zeros on the six circles and the signs on the three cuts (exact Bernstein-coefficient certificates), the exact comparisons at the orders $54$ and $116$, the nested identity \eqref{eq:nested9}, the orders below $54$ and $116$ for $n\ge64$ (one interval certificate for $m=9$ and one affine-interval certificate for $m\ge10$, both with directed rounding) and the $1{,}596$ rectangles with $n\le64$ (exact integer arithmetic, with the Schur--Cohn test in directed interval arithmetic). For $k=7$, $8$ and $9$ the rectangles with $n\ge64$ are covered by a single interval certificate (for $k=9$ one for $m=9$ and one for $m\ge10$), not by two separately written ones. For Theorem~\ref{thm:cum4}: the exact solution of the limit equation in iterated integrals and the coefficients of $K_4$ in them (exact rational arithmetic), the coefficient bookkeeping of the duality merge, the elimination among the multiple zeta values of weight six (exact rational arithmetic) and the enclosures of $K_4$ (rounding to a grid in both directions); a further program confirms the value by a method without iterated integrals. For Theorem~\ref{thm:squaresigns}: the exact reduction of $\beta_1,\dots,\beta_6$ to multiple zeta values (exact rational arithmetic), their enclosures and the signs of $\Delta_2,\dots,\Delta_5$ (directed rounding), all by one program; a further program checks the values by a floating-point solution of the limit equation and the signs at the sizes $N\le200$. For Section~\ref{sec:mixture}: the exact moment test (exact rational arithmetic), which shows that for $2\le k\le7$ the cost is not a mixture of Gamma distributions of shape $2k-2$ with rates at least $k$. The certificates are programs, not formal proofs. \emph{Taken from the literature:} the recurrence and the rational representation of the moment generating function; for Sections~\ref{sec:allk} to~\ref{nar:sec}, the ghost recurrence \cite[Theorem~8]{W26}, from which the ordered-opening recurrence is derived, as in \cite{TM26}, where the coefficient criterion of the remark at the end of Section~\ref{key:sec} is also found; for the third cumulant, the urn identity \cite[Theorem~5.2]{W05} and the predicted value of the constant \cite[\S1.4]{W26}; for Section~\ref{sec:connected}, the ghost recurrence \cite[Eq.~(9) and Theorem~8]{W26}, the exact mean \cite{LW04,NPS05}, the variance asymptotic with its rate \cite[Theorem~7.1]{W05}, the formula of \cite{Vallender73} for the Wasserstein distance, the Fourier inversion theorem and, for Section~\ref{sec:edgeall}, the classical form of Edgeworth expansions \cite[Ch.~XVI]{Feller71}; for Section~\ref{sec:cum4}, the duality and the shuffle and stuffle product relations of multiple zeta values, which are standard (see \cite{Hoffman92}) and are proved again in Subsections~\ref{ss:cum4-hpl} and~\ref{ss:cum4-zeta}; for Section~\ref{sec:mixture}, the change of variables to rooted shortest-path potentials of \cite[Section~2]{M26}.

\textbf{Limits:} All rectangles are covered only for matching sizes $k\le3$ and $k=7,8,9$. For every other size the inequality is proved only when $\max(m,n)\ge10^{6}k^{5}$ (Theorem~\ref{thm:allk}), a bound that is explicit and polynomial in $k$ but very large, and in the ranges of Theorems~\ref{key:thm}, \ref{rat:thm}, \ref{wid:main} and~\ref{nar:thm}, whose constants are not numerical, so that they settle no explicit rectangle; the constant of Theorem~\ref{rat:thm} depends on $\eta$ and $M$ and is not uniform as $\min(m,n)/k$ tends to $1$ or to infinity; Theorem~\ref{wid:main} needs $\min(m,n)\ge2k$; for $k=4,5,6$ and $k\ge10$ nothing is asserted for the rectangles below these bounds. The coefficient criterion recalled at the end of Section~\ref{key:sec} is not proved for general $k$. The main statement concerns an unnumbered observation. The conjectures of \cite{W26} on positivity of the cumulants and on a zero-free disk are settled only in the cases of Corollary~\ref{cor:positive}, which overlap with earlier public notes \cite{TM26} (positivity is stated there for $\max(m,n)\ge1024k^4$, for $\min(m,n)=k$ and $\max(m,n)\ge1024k^3$, and for $k=3$; the zero-free disk for $\max(m,n)\ge10k^2$, for $\max(m,n)\ge Ck$ and on every rectangle for $4\le k\le14$), and in the by-products for $k=7$, $8$ and $9$ at the ends of Sections~\ref{sec:seven}, \ref{sec:eight} and~\ref{sec:nine}, which rest on the same certificates as Theorem~\ref{thm:seven} and were reported earlier by others, as said there. The counterexample itself is already implicit in the coefficients printed in \cite{W26}. The transforms used are known. The exponent $13/6$ of the remainder in Theorem~\ref{thm:cum3} is not sharp, and that theorem alone gives no rate of convergence in distribution. In Section~\ref{sec:connected} the constants $M_p$ of Theorem~\ref{thm:cumbound} are not explicit and the constant $C_1=218$ of Proposition~\ref{prop:fact} is not optimized; the threshold beyond which the proof of Theorem~\ref{thm:edge1} works is not explicit and very large, so the Edgeworth expansion and the two distance formulas are asymptotic statements; the limits of $\sqrt n$ times the distances are given without a rate; closed forms of the limits of $n^{p-1}\kappa_p(C_n)$ are proved only for $p\le4$, and for $p=4$ the evaluation is computer-assisted. In Section~\ref{sec:edgeall} the exponents $A_p$ and the constants of Proposition~\ref{prop:rate} and Theorem~\ref{thm:edgeworth} are not explicit and not uniform in the order, so the expansions of every order are asymptotic statements; whether the power of $\log n$ in Proposition~\ref{prop:rate} is needed is not proved. Theorem~\ref{thm:squaresigns} holds only at the orders $p=2,\dots,5$ and only for all sufficiently large sizes, without an explicit size and not uniformly in $p$; nothing is asserted on the square for $p\ge6$ or for small sizes. Proposition~\ref{prop:mixture} does not imply log-convexity or a case of \cite[Conjecture~11]{W26}, the wedge of Corollary~\ref{cor:wedge} was stated earlier in \cite{TM26}, and the exact moment test excludes the shape $2k-2$ only for $2\le k\le7$. Nothing in Sections~\ref{sec:connected} to~\ref{sec:mixture} concerns rectangular boards. The normal limit itself was known \cite{M26,TM26}, and cumulant bounds of order $n^{1-p}$ and a Kolmogorov bound of order $n^{-1/2}$ were stated earlier in \cite{TM26}. No priority is claimed.

{\sloppy\textbf{Programs and saved outputs:} The programs and their saved outputs are at \url{https://github.com/tatashbar/log-convex-cumulants-exponential-matchings}. The file \texttt{code/README.md} gives the command and the run time of each. They need Python~3 (with SymPy for the symbolic identity of size three and the optional symbolic part of one program of Section~\ref{sec:allk}, mpmath for one program of Section~\ref{sec:allk}, two of Section~\ref{sec:cum3}, four of Section~\ref{sec:connected}, one of Section~\ref{sec:cum4}, one of Section~\ref{sec:edgeall} and one of Section~\ref{sec:squaresigns}, NumPy and SciPy for two programs of Section~\ref{sec:connected} and one of Section~\ref{sec:squaresigns}, and NumPy for two programs of Section~\ref{sec:allk}, two of Section~\ref{key:sec} and one of Section~\ref{sec:mixture}) and Node.js for the two interval certificates of size three, the programs of sizes seven, eight and nine, three programs of Section~\ref{sec:cum4} and the certificate of Section~\ref{sec:squaresigns}.\par}

\end{document}